%% file: critical-hard-core.tex
\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}

\usepackage[left=1.01in,right=1.01in,top=1.15in,bottom=1.15in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,bm,booktabs,xcolor,fancyhdr}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage{microtype,enumitem,titlesec}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,
 urlcolor=paperlink,pdfstartview=Fit,bookmarksnumbered=true}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheoremstyle{ts}{9pt plus 2pt minus 1pt}{9pt plus 2pt minus 1pt}
 {\normalfont}{}{\bfseries}{.}{.6em}{}
\theoremstyle{ts}
\newtheorem{theorem}{Theorem}[section]

\fancypagestyle{opening}{%
  \fancyhf{}%
  \fancyfoot[C]{\raisebox{-2.7pt}{\includegraphics{assets/toolmarks.pdf}}}%
  \fancyfoot[R]{\small\thepage}%
}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}

\newcommand{\C}{\mathbb C}
\newcommand{\1}{\mathbf 1}

\newcommand{\eps}{\varepsilon}
\newcommand{\dif}{\,\mathrm d}

\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={An FPTAS for the Critical Hard-Core Model},pdfsubject={Critical hard-core counting}}

\input{figures/colours}
\newcommand{\HCcode}[2]{\href{https://github.com/KeShih/critical-counting/blob/0893b152ce265e9fd0241319eb05460feb38c913/lean-tm2/#1}{#2}}
\newcommand{\newtopic}{\clearpage}
\newcommand{\HCsource}[2]{\ifdefined\OverviewOnly\href{\csname HCurl#1\endcsname}{#2}\else#2~\cite{#1}\fi}
\newcommand{\HCcaption}[1]{\par\smallskip{\small\noindent #1\par}\medskip}
\ifdefined\OverviewOnly
\expandafter\def\csname HCurlWeitz\endcsname{https://doi.org/10.1145/1132516.1132538}
\expandafter\def\csname HCurlLLY\endcsname{https://doi.org/10.1137/1.9781611973105.5}
\expandafter\def\csname HCurlBarvinok\endcsname{https://doi.org/10.1007/978-3-319-51829-9}
\expandafter\def\csname HCurlPatelRegts\endcsname{https://arxiv.org/abs/1607.01167v3}
\expandafter\def\csname HCurlSlySun\endcsname{https://arxiv.org/abs/1203.2602}
\expandafter\def\csname HCurlPetersRegts\endcsname{https://arxiv.org/abs/1701.08049v3}
\expandafter\def\csname HCurlYZ\endcsname{https://arxiv.org/abs/2611.41741v1}
\expandafter\def\csname HCurlCCYZ\endcsname{https://arxiv.org/abs/2411.03413v3}
\fi
\begin{document}
\begingroup
\linespread{1.08}\fontsize{11.5}{14.3}\selectfont
\clubpenalty=8000
\widowpenalty=8000
\displaywidowpenalty=8000
\setlength{\parskip}{2pt plus 0.4pt minus 0.3pt}
\setlength{\parindent}{1.15em}
\setcounter{tocdepth}{2}
\input{overview}

\endgroup
\ifdefined\OverviewOnly\else
\setcounter{tocdepth}{1}
\input{references}
\clearpage
\setcounter{secnumdepth}{2}
\newgeometry{left=18mm,right=18mm,top=18mm,bottom=21mm,footskip=10mm}
\appendix
\fontsize{10}{11.6}\selectfont
\setlength{\abovedisplayskip}{4pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{4pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{3pt plus 2pt minus 1pt}
\setlist{nosep,leftmargin=1.6em}
\titleformat{\section}{\large\bfseries}{\thesection}{0.65em}{}
\titleformat{\subsection}{\fontsize{10.8}{12.5}\selectfont\bfseries}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}[runin]{\normalsize\bfseries}{\thesubsubsection}{0.6em}{}[.]
\titlespacing*{\section}{0pt}{12pt plus 4pt}{5pt}
\titlespacing*{\subsection}{0pt}{8pt plus 3pt}{3pt}
\titlespacing*{\subsubsection}{0pt}{5pt}{.5em}
\titlespacing*{\paragraph}{0pt}{5pt}{.5em}
\renewcommand{\thesection}{A\arabic{section}}
\renewcommand{\theHsection}{proof.\arabic{section}}
\setcounter{secnumdepth}{3}
\setlength{\emergencystretch}{3em}
\clubpenalty=4000
\widowpenalty=4000
\input{contents}
\input{map}
\input{proofs}

\fi
\end{document}

%% file: figures/colours.tex
\definecolor{hcink}{RGB}{20,43,64}
\definecolor{hcpath}{RGB}{0,96,114}
\definecolor{hccaution}{RGB}{158,56,22}
\definecolor{hcneutral}{RGB}{88,101,112}
\definecolor{hctint}{RGB}{226,241,242}

%% file: overview.tex
\input{p01}
\newtopic
\input{p02}
\newtopic
\input{p03}
\newtopic
\input{p04}
\newtopic
\input{p05}
\newtopic
\input{p06}
\newtopic
\input{p07}
\newtopic
\input{p08}
\newtopic
\input{p09}
\newtopic
\input{p10}
\newtopic
\input{p11}
\newtopic
\input{p12}

%% file: p01.tex
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries An FPTAS for the Critical Hard-Core Model\par}
\medskip
{\small\textbf{Lean~4 formalization}\quad
\href{https://github.com/KeShih/critical-counting}{\texttt{github.com/KeShih/critical-counting}}\par}
\end{center}
\begin{abstract}
For every fixed~$\Delta\ge3$, we give a deterministic FPTAS for the hard-core partition function at the tree uniqueness threshold~$\lambda_c(\Delta)$ on graphs of maximum degree at most~$\Delta$.
\end{abstract}

\section{Counting at the tree threshold}\label{sec:main}

An independent set in a graph is a set of vertices no two of which are adjacent. Give each occupied vertex weight~$\lambda>0$ and each vacant vertex weight one. The total weight and the critical activity for degree bound~$\Delta$ are
\begin{equation*}
 Z_G(\lambda)=
 \sum_{I\subseteq V(G)\,:\,I\ \text{independent}}\lambda^{|I|}
 \,,\qquad
 \lambda_c(\Delta)=\frac{(\Delta-1)^{\Delta-1}}{(\Delta-2)^\Delta}\,.
\end{equation*}
At~$\lambda=1$ this is the number of independent sets. Increasing~$\lambda$ favors larger sets. The value~$\lambda_c(\Delta)$ is the uniqueness threshold of the infinite~$\Delta$-regular tree. The input graph may have cycles and vertices of different degrees. We write~$n$ for its number of vertices. Constants~$c,C>0$ may depend on~$\Delta$ and may change from line to line.

\input{statement}

For example, at degree bound three the activity is four. Each occupied vertex can then be given one of four colors. Forget the colors to recover the independent set. The theorem approximates the number of these colored configurations on any graph of maximum degree at most three.

\paragraph{What should we predict?}
Suppose we had a table of answers to all the smaller counting problems that arise as we delete vertices. We could check them locally, comparing each entry with the next few entries. How accurately would these checks have to pass for the first answer to be trustworthy?

We fit two quantities at each step, the weights of all configurations and of those leaving the current vertex vacant, on the same scale. This makes every check linear. A weighted sum of the squared discrepancies controls the error in the first answer. We can make that sum small without listing the table.

\paragraph{Proof in Lean.}
The \HCcode{FPTASBoth/HardMachine.lean}{formal proof} constructs a single polynomial-time machine for each degree bound. The next eleven pages explain its design.\ifdefined\OverviewOnly\else\ The appendix gives the mathematical argument, including the bit bound.\fi

%% file: statement.tex
\begin{theorem}[Critical hard-core model]\label{thm:hc}
Fix an integer~$\Delta\ge3$. There is a deterministic algorithm that, on input an explicitly given finite simple graph~$G$ of maximum degree at most~$\Delta$ and a rational~$0<\eps\le1$, returns a rational~$\widehat Z$ satisfying
\begin{equation*}
 \left|\widehat Z/Z_G(\lambda_c(\Delta))-1\right|\le\eps .
\end{equation*}
Its bit complexity is polynomial in the input length and~$1/\eps$.
\end{theorem}

%% file: p02.tex
\subsection{Why criticality changes the algorithm}\label{sec:hc-history}

The algorithm of \HCsource{Weitz}{Weitz} turns a question about one vertex of a graph into a question about the root of a tree. A branch follows a self-avoiding walk. When an edge would close a cycle, the local order of the neighbors determines the boundary condition there. Below the threshold, at fixed distance from it, boundary influence decays exponentially with depth. A logarithmic number of levels suffices, and the exposed tree has polynomial size.

\paragraph{What happens at the threshold?}
On a tree, the ratio~$R$ of occupied to vacant weights at a vertex is especially simple. Each child must be vacant if the vertex is occupied. With~$d=\Delta-1$ children, each sending the same ratio, the parent receives
\begin{equation*}
 f(R)=\frac{\lambda}{(1+R)^d}\,.
\end{equation*}
At~$\lambda_c$ the fixed point is~$1/(d-1)$ and the derivative there is~$-1$. A small common error changes sign at each level and retains its size to first order.

\paragraph{How far can a leaf be felt?}
For~$\Delta=3$ the fixed point is one. A free leaf sends four. The message after~$2m$ levels on the complete binary tree is
\begin{equation*}
 f^{\circ 2m}(4)=1+x_m\,,\qquad
 x_m\sim\frac{2}{\sqrt m}\,.
\end{equation*}
Indeed $f(f(1+x))=1+x-x^3/8+O(x^4)$. The even iterates decrease to one, so $x_{m+1}^{-2}-x_m^{-2}\to1/4$. At depth~$\log n$ the discrepancy is still of order~$1/\sqrt{\log n}$. Symmetry makes this tree easy to evaluate. A general graph gives no such symmetry among its recursive calls.

\paragraph{One child or all of them?}
For unequal child messages we use the potential of \HCsource{LLY}{Li, Lu and Yin}. In the hard-core model the change of coordinate is given by~$\mathrm dY=\mathrm dR/\sqrt{R(1+R)}$. If the parent and its $i$th child have occupation probabilities~$u$ and~$u_i$, the derivative in these coordinates is
\begin{equation*}
        \frac{\partial Y_{\rm parent}}{\partial Y_i}=-\sqrt{u\,u_i}\,.
\end{equation*}
At the critical fixed point each child carries only~$1/d$ of the error. Yet there are~$d$ children, so errors of the same sign can add up to the full error again. This suggests following one randomly chosen branch and measuring how much error it carries back to the root.

\paragraph{Keeping every level.}
A branch may have length of order~$n$. Even if we could describe its effect by looking at just~$h$ selected positions, there would be~$\binom nh$ ways to place them. For logarithmic~$h$ this can exceed every polynomial. We will use a matrix product to sum over positions. Complex interpolation will tell us which contributions to keep.

%% file: p03.tex
\subsection{What can one interpolate at criticality?}\label{sec:complex-overview}

The independence polynomial has positive coefficients and~$Z_G(0)=1$. If it has no zeros in a fixed complex neighborhood of the segment from zero to the desired activity, one can continue its logarithm from zero. The method of \HCsource{Barvinok}{Barvinok} needs only low-order coefficients after a suitable change of variable. For bounded degree, \HCsource{PatelRegts}{Patel and Regts} show how to compute the requisite coefficients efficiently.

\paragraph{Why a uniform neighborhood would give too much.}
An open set containing the entire closed interval~$[0,\lambda_c]$ would contain a slightly longer interval, ending at some fixed rational~$\lambda'>\lambda_c$. If the same set worked for every graph of degree at most~$\Delta$, the same interpolation method would give an FPTAS at~$\lambda'$. The hardness theorem of \HCsource{SlySun}{Sly and Sun} rules this out unless~$\mathrm{NP}=\mathrm{RP}$.

There is also an unconditional obstruction. \HCsource{PetersRegts}{Peters and Regts} proved that a common zero-free domain exists up to but excluding~$\lambda_c$. Every neighborhood of~$\lambda_c$ contains a zero of the independence polynomial of some graph of the allowed degree. The graph witnessing this can depend on the size of the neighborhood. This is consistent with strict positivity at~$\lambda_c$ on every finite graph.

\medskip
\noindent\makebox[\linewidth]{\input{figures/activity}}
\HCcaption{\textbf{Figure 1.} Any common zero-free neighborhood of~$[0,\lambda_c]$ would contain a tube~$\mathcal T_\delta=\{z\in\C:\operatorname{dist}(z,[0,\lambda_c])<\delta\}$ for some fixed~$\delta>0$. Its right cap includes activities above~$\lambda_c$. On the right only the auxiliary parameters vary.}

\paragraph{A different use of complex analysis.}
Keep the activity fixed. A deletion history specifies a sequence of decisions about the order in which neighbors are removed. We replace each such decision by a weight and interpolate those weights. Starting from a constant, we first couple the sites on a path, then introduce priorities, then recover the actual order. The three coordinates in Figure~1 correspond to these operations.

A zero of an individual polynomial causes no singularity. We continue the polynomials themselves and bound the error in a weighted mean square over histories. This is precisely the kind of error the linear checks can tolerate. The main task is to realize the low-order coefficients by matrices whose size and accuracy we can control.

%% file: figures/activity.tex
\begin{tikzpicture}[font=\small,line cap=round,line join=round,>=stealth,
  every node/.style={text=hcink,inner sep=0pt},
  hcaxis/.style={draw=hcneutral,line width=.5pt},
  hcguide/.style={draw=hcneutral,line width=.43pt},
  hcdomain/.style={draw=hcpath,fill=hcpath!10,line width=.52pt,
    line cap=butt,dash pattern=on 2.65pt off 1.55pt},
  hcroute/.style={draw=hcpath,line width=1.5pt},
  hcray/.style={draw=hccaution,line width=.75pt},
  hcframe/.style={draw=hcneutral,line width=.5pt},
  hchidden/.style={draw=hcneutral!75,line width=.4pt,line cap=butt,
    dash pattern=on 2pt off 2pt}]
  \definecolor{hcink}{RGB}{20,43,64}
  \definecolor{hcpath}{RGB}{0,96,114}
  \definecolor{hccaution}{RGB}{158,56,22}
  \definecolor{hcneutral}{RGB}{88,101,112}

  \node[anchor=base] at (3.52,2.10)
    {\textbf{Hypothetical zero-free tube}};

  \path[hcdomain]
    (.72,.22) -- (5.12,.22)
    arc[start angle=90,end angle=-90,radius=.22cm]
    -- (.72,-.22)
    arc[start angle=-90,end angle=-270,radius=.22cm] -- cycle;
  \draw[hcaxis,->] (0,0)--(7.30,0);
  \draw[hcaxis,->] (.72,-1.23)--(.72,1.51);
  \node[anchor=south east] at (7.30,.12) {$\operatorname{Re}\lambda$};
  \node[anchor=west] at (.86,1.35) {$\operatorname{Im}\lambda$};

  \draw[hcroute] (.72,0)--(5.12,0);
  \draw[hcray] (5.12,0)--(5.26,0);
  \fill[hcpath] (.72,0) circle[radius=.055];
  \fill[hcink] (5.12,0) circle[radius=.052];
  \filldraw[draw=hccaution,fill=white,line width=.72pt]
    (5.26,0) circle[radius=.045];

  \node[anchor=north east] at (.62,-.32) {$0$};
  \node[text=hcpath] at (2.76,.65) {$\mathcal T_\delta$};
  \draw[hcguide,->] (5.12,1.04)--(5.12,.32);
  \node[anchor=base,text=hccaution] at (5.12,1.23)
    {zeros approach $\lambda_c$};
  \draw[hcguide] (5.075,-.085)--(4.75,-.48);
  \node[anchor=north east] at (4.75,-.53) {$\lambda_c$};
  \draw[hcray] (5.31,-.085)--(5.64,-.48);
  \node[anchor=north west,text=hccaution] at (5.64,-.53) {$\lambda'$};

  \draw[hcguide,densely dotted] (5.12,-.28)--(5.12,-1.24);
  \draw[hcray,->] (5.12,-1.30)--(7.30,-1.30);
  \filldraw[draw=hccaution,fill=white,line width=.7pt]
    (5.12,-1.30) circle[radius=.055];
  \node[anchor=base,text=hccaution] at (6.16,-1.75)
    {hard to approximate};

  \node[anchor=base west] at (8.26,2.10)
    {\textbf{Auxiliary path at $\lambda=\lambda_c$}};

  \coordinate (hcO) at (9.50,-.75);
  \coordinate (hcA) at (12.25,-.75);
  \coordinate (hcB) at (13.45,-.03);
  \coordinate (hcC) at (13.45,1.57);
  \coordinate (hcD) at (10.70,-.03);
  \coordinate (hcE) at (9.50,.85);
  \coordinate (hcF) at (12.25,.85);
  \coordinate (hcG) at (10.70,1.57);

  \draw[hchidden] (hcD)--(hcO);
  \draw[hchidden] (hcD)--(hcB);
  \draw[hchidden] (hcD)--(hcG);
  \draw[hcframe] (hcO)--(hcE)--(hcF)--(hcA);
  \draw[hcframe] (hcE)--(hcG)--(hcC)--(hcF);

  \draw[hcroute] (hcO)--(hcA)--(hcB)--(hcC);
  \draw[hcroute,->] (hcO)--(11.08,-.75);
  \draw[hcroute,->] (hcA)--(12.994,-.3036);
  \draw[hcroute,->] (hcB)--(13.45,.92);

  \filldraw[draw=hcpath,fill=white,line width=1pt]
    (hcO) circle[radius=.08];
  \fill[hcpath] (hcA) circle[radius=.065];
  \fill[hcpath] (hcB) circle[radius=.065];
  \fill[hcpath] (hcC) circle[radius=.095];

  \node[anchor=east] at (9.36,-.75) {$(0,0,0)$};
  \node[anchor=base] at (12.25,-1.18) {$(1,0,0)$};
  \node[anchor=west] at (13.60,-.03) {$(1,1,0)$};
  \node[anchor=west] at (13.60,1.57) {$(1,1,1)$};

  \node[anchor=base,text=hcpath] at (10.875,-1.18) {$\zeta$};
  \node[anchor=north west,text=hcpath] at (13.00,-.46) {$x$};
  \node[anchor=west,text=hcpath] at (13.61,.74) {$w$};

  \node[anchor=base] at (11.50,-1.75)
    {Weighted $L^2$ bounds allow zeros};
\end{tikzpicture}

%% file: p04.tex
\section{From one vacancy to a linear system}\label{sec:hc-ideas}

Fix~$\lambda=\lambda_c(\Delta)$ and write~$Z(H)=Z_H(\lambda)$. Under the Gibbs law on~$H$, an independent set~$I$ has probability~$\lambda^{|I|}/Z(H)$. Conditioning a vertex to be vacant just deletes it. Order the~$n$ vertices of~$G$ and let~$z_i$ be the probability that vertex~$i$ is vacant given that all earlier vertices are vacant. The empty set has weight one, so
\begin{equation*}
 \Prb_G(I=\varnothing)=\prod_{i=1}^n z_i=\frac{1}{Z(G)}\,.
\end{equation*}
We can concentrate on a single vertex~$x$ in a remaining graph~$H$.

\paragraph{What the recursion remembers.}
If~$x$ is occupied, all its neighbors must be vacant. Delete~$x$ and inspect its neighbors in some order. Each time we ask for the vacancy probability of the next neighbor, and then delete that neighbor before moving on. Write~$H_i$ for the graph on which we ask the $i$th question. Even the probability requested at a particular vertex depends on the order.

\medskip
\noindent\makebox[\linewidth]{\input{figures/triangle}}
\HCcaption{\textbf{Figure 2.} Two orders on the same triangle. Shading marks the vertex~$y$ whose vacancy probability~$z_y$ we want. Dashed circles mark deleted vertices.}

Asked first,~$y$ competes with~$z$ and has vacancy probability~$5/9$. Asked second,~$y$ is isolated and has vacancy probability~$1/5$. A table indexed only by the name~$y$ cannot supply both answers. Call the sequence of orders and choices leading to a question its \emph{history}.

\paragraph{What the two orders share.}
In either order the successive partition sums after deleting~$x$ are~$9,5,1$. The probability that both~$y$ and~$z$ are vacant in~$H-x$ is the same in either order. The odds of occupation at~$x$ are four times this probability.
\begin{equation*}
     \frac{\Prb_H(x\in I)}{\Prb_H(x\notin I)}
         = 4\cdot\underbrace{\frac{5}{9}}_{\text{first vacancy}}
             \cdot\underbrace{\frac{1}{5}}_{\text{second vacancy}}
         = \frac{4}{9}\,.
\end{equation*}
The resulting probability~$4/13$ agrees with the weight of~$\{x\}$ divided by~$Z(H)$.

The intermediate five cancels. On any graph, the numerator of one vacancy ratio is the denominator of the next. We can test that equality without dividing by a guessed probability.

%% file: figures/triangle.tex
\begin{tikzpicture}[font=\small,line cap=round,line join=round,>=stealth,
  every node/.style={text=hcink,inner sep=0pt},
  hcvertex/.style={circle,draw=hcink,fill=white,line width=.8pt,
    minimum size=6mm},
  hctarget/.style={circle,draw=hcpath,fill=hcpath,line width=.8pt,
    minimum size=6mm,text=white},
  hcghost/.style={circle,draw=hcneutral,line width=.5pt,line cap=butt,
    dash pattern=on 2pt off 1.8pt,minimum size=5.6mm,text=hcneutral},
  hcedge/.style={draw=hcink,line width=1.1pt},
  hcfork/.style={draw=hcneutral,line width=.65pt}]
  \definecolor{hcink}{RGB}{20,43,64}
  \definecolor{hcpath}{RGB}{0,96,114}
  \definecolor{hcneutral}{RGB}{88,101,112}

  \node[hcvertex] (hcX) at (1.22,.75) {$x$};
  \node[hctarget] (hcY) at (.32,-.75) {$y$};
  \node[hcvertex] (hcZ) at (2.12,-.75) {$z$};
  \draw[hcedge] (hcX)--(hcY);
  \draw[hcedge] (hcY)--(hcZ);
  \draw[hcedge] (hcZ)--(hcX);
  \node[anchor=base] at (1.22,-1.57) {$\lambda=4,\quad Z(H)=13$};

  \draw[hcfork] (2.45,0)--(4.10,0);
  \draw[hcfork,->] (4.10,0)
    .. controls (4.72,0) and (4.72,1.05) .. (5.35,1.05) -- (7.87,1.05);
  \draw[hcfork,->] (4.10,0)
    .. controls (4.72,0) and (4.72,-1.05) .. (5.35,-1.05) -- (7.87,-1.05);
  \node[anchor=base] at (3.25,.15) {delete $x$};
  \node[anchor=base] at (6.60,1.21) {ask $y$ first};
  \node[anchor=base] at (6.60,-.89) {ask $z$, then $y$};
  \node[anchor=north] at (6.60,-1.19) {delete $z$};

  \node[hcghost] at (9.00,2.13) {$x$};
  
  \node[hctarget] (hcYa) at (8.35,1.05) {$y$};
  \node[hcvertex] (hcZa) at (9.65,1.05) {$z$};
  \draw[hcedge] (hcYa)--(hcZa);

  \node[hcghost] at (9.00,.03) {$x$};
  \node[hctarget] at (8.35,-1.05) {$y$};
  \node[hcghost] at (9.65,-1.05) {$z$};

  \node[anchor=base west,yshift=-2.5pt] at (10.70,1.05) {$Z(H_1)=9$};
  \node[anchor=base west,yshift=-2.5pt] at (10.70,-1.05) {$Z(H_2)=5$};
  \node[anchor=base west,yshift=-2.7pt,font=\normalsize,text=hcpath]
    at (13.25,1.05) {$z_y=\dfrac{5}{9}$};
  \node[anchor=base west,yshift=-2.7pt,font=\normalsize,text=hcpath]
    at (13.25,-1.05) {$z_y=\dfrac{1}{5}$};
\end{tikzpicture}

%% file: p05.tex
\subsection{Two unknowns at every history}

Start with one of the neighbor queries. Its vertex has lost a neighbor, leaving at most~$d=\Delta-1$ others. Write~$S$ for the starting vertex set, $Z(S)$ for its partition function and~$q=(d-1)/d$. Use~$d$ slots, padding with blanks. After a move, take the original list without the predecessor, keeping slots for deleted vertices.

A history~$P$ records an order of the slots and a chosen position~$i$ at each step. Delete the current vertex and all earlier neighbors in that order. Continue at position~$i$ if its vertex is still present. Otherwise the history ends in failure. On a live history write~$S(P)$ for the remaining set and~$z(P)$ for the current vacancy.

\paragraph{Keeping both partition sums.}
Give each successful move a positive local factor~$b_i$. Let~$D(P)$ be their product and~$h(P)$ the sum of the chosen positions, numbered from one. Set
\[
 A(P)=D(P)q^{-h(P)}\frac{Z(S(P))}{Z(S)},\qquad V(P)=A(P)z(P)\,.
\]
The two entries have the same scaling. In~$V(P)$ the partition sum in the numerator simply omits the current vertex. Thus~$A(\varnothing)=1$ and~$V(\varnothing)$ is the vacancy we want. For a fixed next order let~$P_i$ be the extension at position~$i$. Write~$z_i=z(P_i)$ on success and~$z_i=1$ on failure. Successive deletions give, on success,
\[
 \frac{A(P_i)}{b_i}=\frac{V(P)}q\prod_{j<i}\frac{z_j}q\,.
\]

\paragraph{Checking a forecast.}
Take guesses~$a,v$ for~$A,V$, with~$a(\varnothing)=1$. Start at~$X_0=v(P)/q$. At each present slot we compare the next denominator with the preceding numerator. The residual and the new numerator are
\[
 r_i=a(P_i)/b_i-X_{i-1},\qquad X_i=v(P_i)/(qb_i)\,.
\]
At a missing slot set~$r_i=0$ and~$X_i=X_{i-1}/q$. Finally check~$r_{d+1}=a(P)-v(P)-X_d/d$. For the exact pair, each present slot contributes zero residual by the deletion formula. After all slots, $X_d=(V(P)/q)\prod_j(z_j/q)$. Since~$\lambda=1/(dq^{d+1})$, the occupation odds give~$X_d/d=V(P)(1/z(P)-1)$. All checks vanish. Every check is linear and uses only known coefficients.

\paragraph{The triangle again.}
For illustration take~$x$ as the root in Figure~2 and set~$b_1=b_2=1$. The root pair is~$(1,9/13)$. In either order the two child pairs are
\[
 (A_1,V_1)=(18/13,10/13),\qquad (A_2,V_2)=(20/13,4/13).
\]
The middle check gives~$20/13-2(10/13)=0$. The last check gives~$1-9/13-4/13=0$. The child values depend on the position, even when the child is the same vertex.

%% file: p06.tex
\subsection{How a local error reaches the root}

There are many orders in which to perform the checks. Should we insist that the largest residual be small? A more useful criterion comes from following a single error backwards.

Write~$e=v/z-a$ at the current history and~$e_i$ for the corresponding error at~$P_i$, with~$e_i=0$ and~$b_i=1$ on failure. The update reads~$X_i=(z_i/q)(X_{i-1}+r_i+e_i/b_i)$. A discrepancy entering at position~$i$ passes through every remaining factor. Put~$B_i=\prod_{j=i}^d(z_j/q)$. Substitution in the last check gives
\[
 e+\frac1d\sum_{i=1}^d\frac{B_i}{b_i}e_i
 =-r_{d+1}-\frac1d\sum_{i=1}^d B_i r_i\,.
\]

\paragraph{Averaging over histories.}
Choose an independent uniform order and position at each step. Give each live history of length~$t$ its original probability~$(d!\,d)^{-t}$, and denote this measure by~$\mu_t$. We do not condition on survival. Put~$N=|S|$. Since each move deletes a vertex, $\mu_N=0$. Define the backward multiplier by~$W(\varnothing)=1$ and~$W(P_i)=W(P)B_i/b_i$ on success.

Multiply the identity by~$W(P)$ and average over orders and histories. The factor~$1/d$ averages over positions, so the child term becomes~$\int We\dif\mu_{t+1}$. Summing with alternating signs cancels every error except the root's. There~$ze=v-z$. The residual coefficients have magnitude at most~$q^{-d}$. Apply Cauchy--Schwarz first to the~$d+1$ residuals, then across all levels and histories. With the sum of squares as our loss we obtain
\[
 \begin{aligned}
 L_b(a,v)&=\sum_{t<N}\int \E_\pi\sum_{i=1}^{d+1}r_i^2\dif\mu_t\,,\\
 |v(\varnothing)-z(\varnothing)|
 &\le q^{-d}\sqrt{(d+1)L_b(a,v)\sum_{t<N}\int W^2\dif\mu_t}\,.
 \end{aligned}
\]

\paragraph{Balancing the two directions.}
A larger factor~$b_i$ reduces~$W$ but increases~$A$. The scaling theorem gives a single rational rule inspecting a bounded neighborhood such that, uniformly in the graph and level,
\[
 \int (A^{p_0}+W^{p_0})\dif\mu_t\le C_d\qquad\text{for some }p_0>2\,.
\]
The backward multiplier involves the true vacancies, but it appears only in the proof. The algorithm can seek a small loss without knowing any vacancies. Since each level has mass at most one, the root error is~$O_d(\sqrt{NL_b})$. It remains to describe two forecasts compactly even when their input history is long.

%% file: p07.tex
\section{Representing a long history}

A short description can sum over many choices of positions. For example, to add the products of all pairs of entries of a list, keep the running sum and the sum of pairs. On reading~$b_i$ multiply by
\begin{equation*}
 \begin{pmatrix}1&0&0\\ b_i&1&0\\0&b_i&1\end{pmatrix}
 \begin{pmatrix}1\\ \sum_{j<i}b_j\\ \sum_{j<k<i}b_jb_k\end{pmatrix}
 =
 \begin{pmatrix}1\\ \sum_{j\le i}b_j\\ \sum_{j<k\le i}b_jb_k\end{pmatrix}.
\end{equation*}
For products of~$h$ entries the same idea uses just~$h+1$ coordinates. The choices appear when the product is expanded. They need never be listed.

\paragraph{What a matrix may read.}
At each departure a matrix sees the time, the incoming and current vertices, the order and the chosen position. It may consult the past through a public table. The table supplies a bounded number of independent draws of address lists. An address returns the incoming vertex and letter (order and position) of an earlier departure there, or a blank. No timestamp is returned.

Write~$\omega_i$ for the local data, lists and replies. A test of a length-$t$ history~$P$ is
\[
  \E\!\left[\ip{\eta}{M_{t,\omega_t}\cdots M_{1,\omega_1}g}\mid P\right],
  \qquad \|\eta\|,\|g\|,\|M_{i,\omega_i}\|\le1 .
\]
The expectation is over the table draws. The norm condition matters. Even our small triangular matrices can expand vectors. Dividing every matrix by a constant greater than one can cost an exponential factor at the end.

Queries are also limited. For the lists~$T_i$ drawn at a departure from~$x$ we require
\[
 \sum_i\E\big[e^{c|T_i|}\1_{\{y\in T_i\}}\big]\le J_{xy},
 \qquad \max_x\sum_y J_{xy}+\max_y\sum_x J_{xy}\le C .
\]
The row bound limits what one step can ask. The column bound prevents many steps from concentrating their requests on one old record.

\paragraph{The representation guarantee.}
Put~$L=\log((2n+2)/s)$ for a rational tolerance~$0<s<1/2$. On each level~$t<N$ a single table with lists of length~$O(L)$ supports two signed sums of tests. Each has total absolute coefficient at most~$e^{O(L)}$. They approximate~$A$ and~$V$ respectively to error~$s$ in~$L^2(\mu_t)$.

We construct the table. The tests need only exist. How can a quantity that depends on the whole remaining graph have such a representation?

%% file: p08.tex
\subsection{Replacing a long vacancy event by a polynomial}

The ratio~$Z(S(P))/Z(S)$ is the probability that every deleted vertex is vacant under the original law on~$S$. For a long history, this event can be exponentially rare. Multiplying by the forward scales can then make the contribution of a successful sample enormous. A first moment identity alone is of little use.

\paragraph{Encode a random order.}
At each departure call each unchosen forward slot a side slot. Let~$M$ indicate that such a slot precedes the chosen slot. This is exactly the decision that determined whether~$z$ disappeared before the query at~$y$ in Figure~2. Choose a slot uniformly and give it a priority~$\rho$. Conditional on~$\rho$, each other slot precedes it independently with probability~$\rho$. Ordering the two groups uniformly gives a uniform order after averaging over a uniform priority. A fixed finite law matching the required moments gives the same permutation probabilities.

\paragraph{Interpolate the decisions.}
Write~$\sigma_i$ for the occupation indicator at side slot~$i$, zero for a blank or a vertex outside~$S$. Write~$a_k$ for the spin at the vertex departed at step~$k$. All spins come from the same independent set. Put~$p=1/d$, $p_*=1/(d+1)$ and
\[
 X_i=\frac{1-\sigma_i}{q}-1,\qquad
 \ell_i(x,w)=p_*+x(\rho_k-p_*)+w(M_i-\rho_k).
\]
The two increments play different roles. The first is shared by the whole group. The second has mean zero conditional on the priority. The reference value~$p_*$ is the stationary occupation probability of a chain in which an occupied parent forces a vacancy and a vacant parent gives its child occupation probability~$p$.

Let~$U$ be a positive damping factor chosen from the history to reduce the contribution of short cycles and missing slots. Consider
\[
 H(x,w)=Uq^{-t}\E_\sigma\!\left[
       \prod_{k<t}(1-a_k)\prod_i(1+\ell_i(x,w)X_i)\right].
\]
At~$(1,1)$ every label is the actual mark. A marked slot contributes~$(1-\sigma_i)/q$. If a vertex has been deleted twice, its vacancy indicator squares to itself, but both powers of~$1/q$ remain. Counting one further power per departure gives exactly the scaling by position on page~5. Thus
\[
 H(1,1)=U A/D.
\]
At~$(0,0)$ the order labels are constant. But the first product still asks about every departure. We need one more variable to obtain a starting value we know.

%% file: p09.tex
\subsection{A starting point and three short continuations}

For a nonempty history imagine a row of independent bits, each with probability~$\zeta$ of being one. Attach to each departure a window of~$R$ consecutive bits, starting one place later each time. A window is on if all its bits are one. The overlap is intentional. A run of~$j$ specified consecutive windows is on with probability~$\zeta^{R+j-1}$, regardless of where the run starts.

Turn a departure's vacancy constraint on through its window. At the first departure the factor is
\[
  1+B_0\,\frac{p_*-a_0}{1-p_*},
\]
where~$B_0$ indicates that the window is on. At later departures the transition from a vacant site to the next site uses~$p$ in place of~$p_*$. There are correction terms when a window switches off. They account for correlations along the reference chain, whose second eigenvalue is~$-1/d$.

Averaging the product with these corrections gives a polynomial~$\cC$ with
\[
 \cC(0,0,0)=1,\qquad
 \frac{U}{1-d^{-2}}\,\cC(1,x,w)=H(x,w).
\]
When every window is on, the vacancy factors successively force all departures to be vacant. The constant is the ratio of the two normalizations~$(1-p_*)/q$.

\paragraph{Why logarithmic order is enough.}
Follow the three edges in Figure~1. We measure errors in mean square over live histories and priorities. We discard a set of small weighted contribution using a cutoff on the sum of squared deviations of local occupation probabilities from~$p_*$. On the retained histories the damped polynomial has polynomial norm on a fixed complex tube in~$\zeta$ with~$x,w$ small. At~$\zeta=1$ we have a tube in~$x$ with~$w$ small. At~$\zeta=x=1$ the disk in~$w$ extends past the unit circle.

A change of variable maps a disk of radius greater than one into a tube, fixing zero and one. For a vector polynomial or analytic function of norm at most~$B$ on a closed disk of radius~$r>1$ centered at zero, Cauchy's estimate gives
\[
 \left\|f(1)-\sum_{j=0}^K[z^j]f(z)\right\|
 \le \frac{B\,r^{-K}}{r-1}.
\]
Thus even a polynomial loss in the norm bound costs only a logarithmic increase in degree.

 Work backwards, first truncating in~$w$, then continuing its coefficients in~$x$, then theirs in~$\zeta$. The resulting approximation uses only coefficients of total degree~$O(L)$ at the origin.

Even at this degree there are far too many choices of where the terms arose. We must sum over their positions.

%% file: p10.tex
\subsection{Reading a coefficient without listing its terms}

The power of a variable records how many times we use it. It says little about where we use it. The coefficient construction groups choices on the path into intervals. A matrix product can start an interval as it passes its first position and close it at its last. The difficult cases arise when one choice refers to a site used by another interval. There are two different reasons to keep the signs in this calculation.

\paragraph{A cancellation in the norm.}
Consider two copies of a sum of products of centered variables. When the variables are independent, a term using a variable in just one copy has zero expectation in the square. On a path the order variables are subject to survival. We first fix the orders at sites where a change might delete a later vertex. At the other departures we can redraw the order conditional on the selected slot. Expanding in centered functions of these new letters restores the cancellation. In particular, a position used just once in one copy must also occur in the other. If it is used twice, its contribution can survive even when the other copy omits it. This gives a square estimate even though an estimate by absolute values term by term could grow with the length of the path.

\paragraph{A cancellation in the value.}
Suppose a proposed collection uses addresses~$D'$ and the rest of a term forbids addresses~$K$. Assign one independent uniform sign~$\chi_a$ per address. Then
\[
 \E\!\left[\prod_{a\in D'}(1+\chi_a)
                  \prod_{a\in K}(1-\chi_a)\right]
 =\1_{\{D'\cap K=\varnothing\}} .
\]
A shared address kills the product. An unshared address contributes one on average. If three intervals forbid the same address, that address still occurs only once in~$K$. The formal construction records the tests of absence while reading the path and retains this identity up to the degree needed.

\paragraph{Recovering both forecasts.}
The coefficients first approximate~$UA/D$. A counter accumulates rounded increments of~$\log(D/U)$ and stops above a constant times~$L$. Below the cutoff we can restore the factor exactly with a multiplier~$e^{O(L)}$. The moment estimates make the excluded part small in mean square.

At any nonleaf choose an order with a live first child. Then~$V(P)=qA(P_1)/b_1$. At a leaf~$V(P)=A(P)/(1+\lambda)$. One extra step thus supplies the second forecast. We now know what the tests can express. How do we find suitable tests without knowing the spins?

%% file: p11.tex
\subsection{Fitting the forecasts deterministically}

Fix the initial denominator prediction at one. At each level and for each coordinate allow a signed sum of tests with total absolute coefficient at most~$R_0=e^{O(L)}$. This is a convex class. The preceding representation gives one pair with loss~$O(ns^2)$, because every residual uses values on just two consecutive levels and the branching factor is fixed. The algorithm can compete with this pair without seeing it.

\paragraph{What does a useful direction look like?}
At the current forecasts~$x=(a,v)$, write~$r(x)$ for the vector of residuals with the weights on page~6. For a change~$h$ preserving the fixed entry, linearity gives
\[
 L_b(x+\gamma h)=L_b(x)+2\gamma\ip{r(x)}{r(h)}+\gamma^2 L_b(h).
\]
Choose a new pair~$y$ that nearly minimizes the middle term with~$h=y-x$. The linear minimization splits by level and coordinate. If the loss is high, the comparison pair itself offers a good direction. The last term is bounded uniformly on our class, so a sufficiently small step gives progress.

\paragraph{Three finite computations.}
First, to score a candidate test we need a sum over all live histories. A prefix and a proposed continuation interact through past deletions and the addresses the continuation asks about. For example, let~$\cD(P)$ record the vertex, predecessor and letter of each departure in a prefix~$P$. For two prefixes reaching the same vertex from the same predecessor, the kernel
\[
 \sum_{A\subseteq\cD(P)\cap\cD(P')}\theta^{|A|}
       =(1+\theta)^{|\cD(P)\cap\cD(P')|}
\]
adds all common subsets in one operation. We use a small fixed~$\theta>0$, truncate at logarithmic intersection size and select polynomially many columns. This adapts the scalar integration idea of \HCsource{YZ}{Yin and Zhang}. The error bound holds simultaneously for every candidate contraction product, whatever its dimension.

Second, consider all vectors entering one unknown contraction and their proposed images. Let~$G$ and~$G'$ be their Gram matrices. The condition~$G'\preceq G$ says exactly that every linear combination can only decrease in norm. Thus the assignment of images defines a contraction on the span. We can search using inner products, and recover rational contractions to the chosen accuracy.

Finally, averaging the old and new forecasts would make the description grow at each step. A second column selection keeps the directions carrying appreciable squared mass. We compress the mixture at each level before the next iteration. All three tolerances can be inverse polynomial. The number of iterations and the lengths of the intermediate numbers remain polynomial as well.

%% file: p12.tex
\subsection{From a root vacancy to the count}

\HCsource{CCYZ}{Chen, Chen, Yin and Zhang} proved the first polynomial mixing bound for Glauber dynamics at~$\lambda_c(\Delta)$ on graphs of maximum degree at most~$\Delta$. Our algorithm never draws an independent set. The spin law shows that good forecasts exist. The residual equations let us find them deterministically.

\paragraph{How accurate must a local answer be?}
Put~$m=\lceil1/\eps\rceil$. For a nonempty graph choose the tolerances so that every directed problem gives a vacancy estimate~$\widehat z$ with
\[
 |\widehat z-z|\le\tau=\frac{1}{2m\lambda\Delta n}.
\]
The fitting procedure uses a target residual norm of order~$1/(m(n+1)^2)$ and a level tolerance~$s$ of order~$1/(m(n+1)^3)$. Stability gives the required accuracy, with room for rounding. Project each answer to~$[0,1]$.

\paragraph{Multiply local counts.}
Process the vertices in order. At vertex~$i$ remove it temporarily. Ask for the vacancy of each remaining neighbor in turn, deleting that neighbor before asking the next question. Every queried vertex has lost at least one incident edge. Write~$\widehat z_{ij}$ for these answers. Restore the temporary neighbor deletions, keep~$i$ deleted, and continue. Return
\[
 \widehat Z=\prod_{i=1}^n\left(1+\lambda\prod_j\widehat z_{ij}\right).
\]
Each exact outer factor is the reciprocal vacancy of the vertex just removed. Their product is~$Z(G)$, including the empty graph by convention. Replacing the inner factors one at a time costs at most~$\Delta\tau$ per inner product. Each outer factor is at least one. Hence
\[
 \left|\log\frac{\widehat Z}{Z(G)}\right|\le n\lambda\Delta\tau
       =\frac1{2m},\qquad
 \left|\frac{\widehat Z}{Z(G)}-1\right|\le\frac1m\le\eps .
\]

\paragraph{One algorithm for each degree bound.}
Fix the local rules, radii and polynomial bounds before the input arrives. We can write the vertex count and~$m$ in unary and edge endpoints in binary within the time bound. Each of at most~$n\Delta$ fits returns a rational of polynomial bit length. Multiplying the final factors adds their bit lengths, so the same bound holds through the last output bit.

%% file: references.tex
\clearpage
\phantomsection

%% file: contents.tex
\clearpage
\phantomsection
\addcontentsline{toc}{section}{Contents of the appendix}
\section*{Contents of the appendix}
\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}llr@{}}
\toprule
Section & Argument & Page\\
\midrule
\ref{sec:algorithm} & \hyperref[sec:algorithm]{Fitting signed path ratios} & \pageref{sec:algorithm}\\
\ref{sec:intersection} & \hyperref[sec:intersection]{Two paths at the nonbacktracking weight} & \pageref{sec:intersection}\\
\ref{sec:integration} & \hyperref[sec:integration]{Integrating and compressing products} & \pageref{sec:integration}\\
\midrule
\ref{sec:angles} & \hyperref[sec:angles]{Angular derivatives} & \pageref{sec:angles}\\
\ref{sec:walks} & \hyperref[sec:walks]{Simple paths at weight \(1/d\)} & \pageref{sec:walks}\\
\ref{sec:scale} & \hyperref[sec:scale]{Simultaneous control of the two path weights} & \pageref{sec:scale}\\
\midrule
\ref{sec:clocks} & \hyperref[sec:clocks]{Exterior covariances along a stopped path} & \pageref{sec:clocks}\\
\ref{sec:forest} & \hyperref[sec:forest]{Edges outside the breadth-first forest} & \pageref{sec:forest}\\
\ref{sec:observations} & \hyperref[sec:observations]{Fourth moments after conditioning} & \pageref{sec:observations}\\
\ref{sec:arms} & \hyperref[sec:arms]{Products on exterior arms} & \pageref{sec:arms}\\
\ref{sec:positive} & \hyperref[sec:positive]{Positive comparison} & \pageref{sec:positive}\\
\ref{sec:transport} & \hyperref[sec:transport]{Transported spin averages} & \pageref{sec:transport}\\
\ref{sec:sparse} & \hyperref[sec:sparse]{Hessian comparison after sparse observations} & \pageref{sec:sparse}\\
\midrule
\ref{sec:heat} & \hyperref[sec:heat]{Heat-bath identities on finite trees} & \pageref{sec:heat}\\
\ref{sec:large} & \hyperref[sec:large]{Conditional predictions on regular branches} & \pageref{sec:large}\\
\ref{sec:overlap} & \hyperref[sec:overlap]{The diagonal term} & \pageref{sec:overlap}\\
\ref{sec:batches} & \hyperref[sec:batches]{Transport through several regular balls} & \pageref{sec:batches}\\
\ref{sec:cuts} & \hyperref[sec:cuts]{Predictions on separate balanced cuts} & \pageref{sec:cuts}\\
\midrule
\ref{sec:scores} & \hyperref[sec:scores]{Independent labels at hard pins} & \pageref{sec:scores}\\
\ref{sec:chain} & \hyperref[sec:chain]{Integrating the chain} & \pageref{sec:chain}\\
\ref{sec:interpolation} & \hyperref[sec:interpolation]{From permutation weights to neutral coefficients} & \pageref{sec:interpolation}\\
\ref{sec:pivots} & \hyperref[sec:pivots]{Local spin coefficients} & \pageref{sec:pivots}\\
\ref{sec:static} & \hyperref[sec:static]{Original occupancy biases} & \pageref{sec:static}\\
\midrule
\ref{sec:words} & \hyperref[sec:words]{Local identities for the spin coefficients} & \pageref{sec:words}\\
\ref{sec:projection} & \hyperref[sec:projection]{A separate projection coordinate on each incidence} & \pageref{sec:projection}\\
\ref{sec:levels} & \hyperref[sec:levels]{Predictable corrections to the depth of a cut} & \pageref{sec:levels}\\
\midrule
\ref{sec:geometry} & \hyperref[sec:geometry]{Path intersections in a connected component} & \pageref{sec:geometry}\\
\ref{sec:shortening} & \hyperref[sec:shortening]{Shortening the forward tree} & \pageref{sec:shortening}\\
\ref{sec:stops} & \hyperref[sec:stops]{Evaluating a directional row} & \pageref{sec:stops}\\
\ref{sec:cover} & \hyperref[sec:cover]{Which terms survive the spin expansion?} & \pageref{sec:cover}\\
\ref{sec:ties} & \hyperref[sec:ties]{Rejoining ordinary roles} & \pageref{sec:ties}\\
\midrule
\ref{sec:placement} & \hyperref[sec:placement]{Placement with exclusion intervals} & \pageref{sec:placement}\\
\ref{sec:combination} & \hyperref[sec:combination]{Summing and truncating the expansion} & \pageref{sec:combination}\\
\ref{sec:packets} & \hyperref[sec:packets]{Reading verified portions of a path} & \pageref{sec:packets}\\
\ref{sec:readout} & \hyperref[sec:readout]{Evaluating the translates of implicit intervals} & \pageref{sec:readout}\\
\ref{sec:assembly} & \hyperref[sec:assembly]{Proof of Theorem~\ref*{thm:hc}} & \pageref{sec:assembly}\\
\bottomrule
\end{tabular}
\end{center}

%% file: map.tex
\paragraph{How the proof fits together.}
The overview's two forecasts \(A,V\) have exact values \(DA,DAz\) in the appendix. The reciprocal scale in \(W=A^\vee/D\) allows the errors to telescope in \eqref{eq:A4}. Section~\ref{sec:scale} gives moments above order two for both \(DA\) and \(W\). To exhibit a good fit it then suffices to approximate the one damped function \(UA\) on the public tables of \eqref{eq:A2}. Sections~\ref{sec:angles}--\ref{sec:chain} give the path and conditional spin estimates underlying the analytic continuation in Sections~\ref{sec:interpolation}--\ref{sec:static}. Starting with the coefficients of \eqref{eq:V8}, Sections~\ref{sec:words}--\ref{sec:readout} prove the required approximation. The fitting algorithm in Sections~\ref{sec:algorithm}--\ref{sec:integration} uses only the tables. Section~\ref{sec:assembly} checks the order of choices.

\paragraph{Conventions.}
Live paths retain their original masses. Bare success tests the slot walk before earlier erasures. Symbols are local to each argument. In particular \(Z(G)\) denotes the partition function, while \(Z\) in a path estimate often denotes a random cost. The symbol \S{} followed by a number refers to a local subsection.

%% file: proofs.tex
\Needspace{8\baselineskip}
\input{a-algorithm}
\Needspace{8\baselineskip}
\input{a-intersection}
\Needspace{8\baselineskip}
\input{a-integration}
\Needspace{8\baselineskip}
\input{a-angles}
\Needspace{8\baselineskip}
\input{a-walks}
\Needspace{8\baselineskip}
\input{a-scale}
\Needspace{8\baselineskip}
\input{a-clocks}
\Needspace{8\baselineskip}
\input{a-forest}
\Needspace{8\baselineskip}
\input{a-observations}
\Needspace{8\baselineskip}
\input{a-arms}
\Needspace{8\baselineskip}
\input{a-positive}
\Needspace{8\baselineskip}
\input{a-transport}
\Needspace{8\baselineskip}
\input{a-sparse}
\Needspace{8\baselineskip}
\input{a-heat}
\Needspace{8\baselineskip}
\input{a-large}
\Needspace{8\baselineskip}
\input{a-overlap}
\Needspace{8\baselineskip}
\input{a-batches}
\Needspace{8\baselineskip}
\input{a-cuts}
\Needspace{8\baselineskip}
\input{a-scores}
\Needspace{8\baselineskip}
\input{a-chain}
\Needspace{8\baselineskip}
\input{a-interpolation}
\Needspace{8\baselineskip}
\input{a-pivots}
\Needspace{8\baselineskip}
\input{a-static}
\Needspace{8\baselineskip}
\input{a-words}
\Needspace{8\baselineskip}
\input{a-projection}
\Needspace{8\baselineskip}
\input{a-levels}
\Needspace{8\baselineskip}
\input{a-geometry}
\Needspace{8\baselineskip}
\input{a-shortening}
\Needspace{8\baselineskip}
\input{a-stops}
\Needspace{8\baselineskip}
\input{a-cover}
\Needspace{8\baselineskip}
\input{a-ties}
\Needspace{8\baselineskip}
\input{a-placement}
\Needspace{8\baselineskip}
\input{a-combination}
\Needspace{8\baselineskip}
\input{a-packets}
\Needspace{8\baselineskip}
\input{a-readout}
\Needspace{9\baselineskip}
\input{assembly}

%% file: a-algorithm.tex
\section{Fitting signed path ratios}\label{sec:algorithm}

\Needspace{3.3\baselineskip}
\subsection{Directed vacancies}\label{unit:algorithm:1}

Put \(d=\Delta-1\ge2,\ q=(d-1)/d,\ \lambda=1/(dq^{d+1})\). A directed problem uses an induced graph \(G\) on \(N\le n\) remaining vertices and a root of degree at most \(d\). Use remaining neighbors at the root with dummy incoming port, then original lists excluding predecessors. Keep deleted targets and pad to \(d\) slots. Draw independent uniform raw letters, each a permutation and position \(i\). Delete the current vertex and earlier targets, moving to target \(i\) or failing if absent. Live histories \(P\) of length \(t\) retain mass \(\mu_t(P)=(d!\,d)^{-t}\), with \(L^2(\mu_t)\) norm \(\|\cdot\|_t\). Thus \(\mu_N=0\). The bare walk ignores deletions of earlier targets, stopping at missing or repeated vertices. Given its edges the orders remain independent and uniform since each slot has probability \(1/d\) under every order.

Write \(G_P\) for the residual graph, \(z=Z(G_P-u)/Z(G_P)\) for vacancy at the current vertex, and \(A=q^{-\sum i}Z(G_P)/Z(G)\), counting even missing slots in positions. Fix an order. Let \(z_i\) be vacancy after extension \(P_i\), one on failure. Successive neighbor deletions after deleting \(u\) multiply partition sums by \(z_i\), giving occupation odds \(\lambda\prod z_i\) and
\[
z^{-1}=1+\frac1{dq}\prod_j\frac{z_j}q,\qquad
 A(P_i)=A(P)\frac zq\prod_{j<i}\frac{z_j}q\quad(P_i\text{ live}).
\tag{A1}\label{eq:A1}\]
The overview's scaled forecasts target \(DA,DAz\) here.

\Needspace{3.3\baselineskip}
\subsection{Public tables}\label{unit:algorithm:2}

A public table specifies boundedly many trials per departure, independent given the raw history. Each draws a vertex list \(T\) by a rational law indexed by problem, horizon, time, incoming dart and raw letter. It reports the list and the strict past departure type (incoming vertex and raw letter without timestamp) or blank at each address. For \(0<s<1/2,\ L=\log((2n+2)/s)\), require lengths \(O_d(L)\), deterministic listing in \(e^{O_d(L)}\) bit operations and, uniformly at departures from \(u\),
\[
\sum_{\rm trials}\mathbb E[e^{a|T|}\mathbf1_{\{v\in T\}}]\le J_{uv} .
\tag{A2}\label{eq:A2}\]
Here \(a>0\) is fixed and \(J\ge0\) has bounded row and column sums. Joint alphabets have polynomial size in \(n/s\) by bounded types per address. Fixed balls and boundedly many independent copies preserve \hyperref[eq:A2]{(A2)} by adding majorants.

The contact ball consists of tests \(\mathbb E[\langle v,M_t\cdots M_1u\rangle\mid P]\) with unit-ball endpoints and Euclidean contractions of arbitrary dimension indexed by time, dart, letter and joint report. Gauge at most \(R\) means membership in \(R\) times this ball. Restricting to prefix spans bounds dimensions by word counts, giving compactness. Block sums with square roots of absolute weights at both ends and signs at one give absolute convexity, hence mixtures by compactness. Realification gives real parts and tensoring independent trials gives products.

\textbf{Proposition.} Suppose uniformly for every directed problem and \(t<N\) such tables support approximations to \(UA\) within \(s\) in level norm at gauge \(e^{O_d(L)}\), using \(U\) of Section~\ref{unit:scale:6}. This approximation hypothesis, proved in Section~\ref{sec:readout}, implies the deterministic FPTAS.

\Needspace{3.3\baselineskip}
\subsection{Scales and equations}\label{unit:algorithm:3}

By Section~\ref{sec:scale} \S\S 5--6 use local rational factors \(C_b^{-1}\le b_i\le C_b\), one on failure, with product \(D\). Put \(B_i=\prod_{j\ge i}(z_j/q)\), \(A^\vee=\prod B_i\) along selected moves, \(W=A^\vee/D\). Both \(DA,W\) have uniformly bounded \(p\)-moments for some \(p>2\). Fixed balls suffice for local rules since deletion is visible from departures within one edge.

Compute the cycle sum of Section~\ref{unit:walks:2} as simple return probability times \((d+1)/(2d)\). Each orientation of length \(l\) has mass \(d^{1-l}/(d+1)\) under uniform first port and subsequent nonreverse ports. Use \hyperref[eq:I10]{(I10)} of Section~\ref{unit:integration:1} with dart states, unary availability and return tests and pairwise distinct departure sites, within \(1/(4(n+1)^2)\) per length \(3\le l\le N\). Adding \(1/(4(n+1))\) to the resulting sum and clipping at one gives the required upper bound \(D^+\).

Write \(r_j=D^+(u_j)+I_j\) with \(I_j\) indicating possible bare failure in the fixed window of (11). There \(R_t=\sum_{j<t}r_j\) has an exponential moment and \(b_i/g_j\le2^{cr_j}\) for fixed integer \(c\), since \(b_i\ne1\) requires \(I_j=1\) and \(1-x/2\ge2^{-x}\) on \([0,1]\). For any fixed \(C\), H\"older gives \(\|DA\mathbf1_{R_t>H}\|_t\le s/(2C)\) for a large integer multiple \(H\) of \(\lceil L/\log 2\rceil\). Shift a counter from zero by \(h_j=\lceil(n+1)r_j\rceil\), killing overflow above \(M=(n+1)(H+1)\), with multiplier \((b_i/g_j)2^{-ch_j/(n+1)}\le1\). Terminal weights \(2^{ck/(n+1)}\) restore \(D/U\) on surviving paths, including \(R_t\le H\) by rounding. They cost gauge at most \(\sqrt{M+1}F\) where \(F=2^{c(H+1)}\). Tensor with the hypothesized test at accuracy \(s/(2CF)\), still with logarithmic parameter \(O_d(L)\), obtaining \(a\) within \(s/C\) of \(DA\).

At \(t>0\) choose the first permutation with live first child \(P'\), setting \(v=q a(P')/b_1\), otherwise \(v=a/(1+\lambda)\). By \hyperref[eq:A1]{(A1)} and injectivity with mass ratio \(1/(d!\,d)\), the error for \(DAz\) is at most \(s\) if \(C^2\ge1+(qC_b)^2d!\,d\). At zero use exact scalar witnesses. Combine both horizons' trials, moving the extra departure's trials to the last step for each possible next letter. That step determines the arrival dart and supplies its own type when updating replies. A fixed ball selects the branch. Compose the final contractions with branch masks, charging bounds to gauge. Moved trials have majorant at most adjacency times \(J\), preserving \hyperref[eq:A2]{(A2)}.

Pin \(a(\varnothing)=1\). Use residuals \(r_i\) (left minus right) of
\[
a_1/b_1=v/q,\qquad a_{i+1}/b_{i+1}=v_i/(qb_i)\ (i<d),\qquad
 a=v+v_d/(dqb_d).
\tag{A3}\label{eq:A3}\]
Write \(X_0=v/q,\ X_i=v_i/(qb_i)\), substituting \(a_i=v_i=X_{i-1}\) on failure. The exact pair satisfies \hyperref[eq:A3]{(A3)} by \hyperref[eq:A1]{(A1)}. For loss \(\|\mathcal R\|^2=\sum_{t<N}\int\mathbb E_\pi\sum_i r_i^2\,d\mu_t\) the unpinned linear map has bounded norm \(K\ge1\) from the direct sum of level spaces. Coefficients are bounded and the integrated live child sum uses measure \(d\cdot\mu_{t+1}\). Thus witness loss is at most \(2K^2Ns^2\).

For \(e=v/z-a\), zero at failures, \(X_i=(z_i/q)(X_{i-1}+r_i+e_i/b_i)\). Substituting into the last residual gives \(e+d^{-1}\sum_i B_i e_i/b_i=-r_{d+1}-d^{-1}\sum_i B_i r_i\). Multiply by \(W\), integrate over histories and orders, and alternate signs across levels. Child terms integrate to \(\int We\,d\mu_{t+1}\), cancelling all but the root. Since \(B_i\le q^{-d}\), Cauchy--Schwarz gives
\[
|v(\varnothing)-z(\varnothing)|\le q^{-d}\sqrt{(d+1)N}\max_{t<N}\|W\|_t\,\|\mathcal R\|.
\tag{A4}\label{eq:A4}\]

\Needspace{3.3\baselineskip}
\subsection{Learning without the witness}\label{unit:algorithm:4}

Take contact balls of common integer radius \(R=e^{O_d(L)}\) covering all free coordinates above. Given rational tests \(x\), approximately minimize over \(y\)
\[
2\langle\mathcal R(x),\mathcal R(y)-\mathcal R(0)\rangle .
\tag{A5}\label{eq:A5}\]
Expand by \hyperref[eq:A3]{(A3)} into \(O_d(N)\) terms each pairing one unknown with a known test or constant and bounded local coefficient. At zero sum orders and first-step trials exactly, minimizing on \([-R,R]\). Otherwise integrate against the unknown's own live law with independent known trials. For unknown parent sum next orders uniformly, moving known child trials back as in \S 3. For unknown child at position \(i\) multiply by \(d\mathbf1_{\{\text{last position}=i\}}\), restoring parent mass averaged over orders with this child live. Known parents append identity. Siblings use the same prefix and order with position changed and fresh corresponding trials. Ball queries implement coefficients and survival masks in the last known matrix, taking bounds and radii outside.

Use Section~\ref{unit:integration:4} on the tensor test. Tensor its rational cores with known contractions and sum over enlarged letters giving the same unknown letter. Combine terms per coordinate by block sums with outside scalars on known endpoints. For polynomial total absolute outside weight \(S\), use integration error \(\epsilon/(4+4S)\). Uniform error costs \(\epsilon/4\) each at comparator and output. Divide \(\epsilon/2\) among coordinate optimizations.

\Needspace{3.3\baselineskip}
\subsubsection{Linear minimization}\label{unit:algorithm:4.1}

Negating and padding by zeros gives rational endpoints \(f,e\) and \(r\times r\) cores \(C_{ji}\). Expanding the product gives maximand \(\langle v,X_t e\rangle\), where
\[
X_0=uf^\top,\qquad X_j=\Lambda_j X_{j-1}=\sum_{i=1}^b M_{ji}X_{j-1}C_{ji}^\top .
\]
The Frobenius layer bound \(\|\Lambda_j\|\le\theta=1+1/(t+1)\) follows from integration applied to tensor contractions and survives block sums. Also \(V_j=[C_{j1}\cdots C_{jb}]\) has norm at most \(\theta\) by taking \(M_{ji}\) to extract row \(i\).

For accuracy \(0<\eta\le1\), choose a polynomially bounded integer \(c\ge\max(1,\|e\|,\|f\|)\). Maximize \(D=e^\top G_t e\) under
\[
G_0=ff^\top,\quad G_j=V_jH_jV_j^\top,\quad H_j\succeq0,\quad H_j[i,i]\preceq G_{j-1}+\sigma^2 I_r.
\]
At \(\sigma=0\) the joint Gram matrices of columns of \([M_{ji}X_{j-1}]_i\) are feasible, hence optimum \(D_*\) bounds squared readings. Relax to \(\sigma=\eta/(24c(t+1)(r+1))\). Realize \(H_j,G_{j-1}+\sigma^2 I\) by columns \([Y_i]_i,U\). Maps \(Ua\mapsto Y_i a\) are well-defined contractions by that inequality, extended by zero. Thus \([Y_i]_iV_j^\top=\Lambda_j U\), giving
\(\operatorname{tr}G_j\le\theta^2(\operatorname{tr}G_{j-1}+r\sigma^2)\le A=9(c^2+1)\)
by iteration. Hence \(\operatorname{tr}H_j\le b(A+1), D\le B=c^2 A\), ensuring compactness.

Put \(\delta_0=\eta^2/64,\ \mu=\delta_0/B\). Mixing the original optimum with fraction \(\mu\) of \(H_j^s=\sigma^2 I/2\) loses at most \(\delta_0\), gaining slack \(\mu\sigma^2/2\). The Frobenius ball of radius \(\rho=\mu\sigma^2/(2(1+\theta^2))\) there remains feasible with \(D\ge D_*-2\delta_0\), since constraints change by at most \((1+\theta^2)\rho\), value by \(c^2\theta^2\rho\).

Test relaxed feasibility with each threshold \(D\ge k\delta_0\) through \(B\), starting at \(H^s\). A failed inequality gives an inward normal (use a negative quadratic direction). Abandon if zero. Step along it by length \(l\in[\rho/2,\rho]\) dividing the normal by its norm rounded up to a power of two and multiplying by \(\rho\). The ball center, initially within \(P=2(t+1)(b(A+1)+br+1)\), projects at least \(\rho\) beyond each separating plane whenever the ball passes. Squared distance drops by at least \(2l\rho-l^2\ge3\rho^2/4\). Round symmetrically on grid denominator \(\lceil16P(t(br)^2+1)/\rho^2\rceil\), moving at most \(\rho^2/(16P)\), restoring less than \(\rho^2/4\). Cap each search at \(\lceil4P^2/\rho^2\rceil\) moves. Threshold zero succeeds, so the best success gives \(D\ge D_*-3\delta_0\).

Bounded steps, polynomial move counts and grid rounding bound bit sizes. Eliminate positive diagonal pivots by Schur complements. Negative diagonals or nonzero off-diagonals with zero diagonal give negative forms on coordinates or signed pairs, lifted by solving the eliminated block. Schur entries and solutions are minor ratios of polynomial bit size.

Mix this point again with \(H^s\) as above. Rational triangular elimination and bisection rounding positive pivot square roots down give rational blocks \(F_j=[Y_{ji}]_i\) with
\((1-\tau)H_j\preceq F_j^\top F_j\preceq H_j\), \(\tau=\mu\sigma^2/(4A)\), by relative squared accuracy \(\tau\). Take unit coordinate \(u\), \(Z_0=uf^\top,\ Z_j=F_jV_j^\top\), inserting \(\sigma I_r\) into spare zero rows to form \(\widetilde Z_j\). Since \(G_j-Z_j^\top Z_j\preceq\tau A I\) fits mixing slack, \(M_{ji}=Y_{ji}(\widetilde Z_{j-1}^\top\widetilde Z_{j-1})^{-1}\widetilde Z_{j-1}^\top\) are contractions. Since \(Z_j=\Lambda_j\widetilde Z_{j-1}\), telescoping gives \(\|(X_t-Z_t)e\|\le ct\theta^t\sigma\sqrt r\le\eta/8\). Divide \(Z_t e\) by a positive rational upper norm estimate accurate to \(\eta/8\) for \(v\), losing at most that much. Since \(\|Z_t e\|^2\ge D_*-4\delta_0-\tau B\), total error is below \(\eta\). Width is at most \(br+r+1\). Minor bounds give polynomial bit cost for inversions and bisections.

\Needspace{3.3\baselineskip}
\subsubsection{Convex fitting}\label{unit:algorithm:4.2}

Test values have modulus at most one, so \(B=4K(N+1)R\) bounds diameter and residual norm. Start free coordinates at zero. For gap target \(\delta\in(0,1)\), take \(\gamma=\delta/(8K^2B^2),\ \xi=\gamma\delta/(16BK)\). Choose \(y\) within \(\delta/8\) in \hyperref[eq:A5]{(A5)}, then compress \((1-\gamma)x+\gamma y\) by Section~\ref{unit:integration:5} within \(\xi/(2NR)\) per normalized test. Convexity bounds the derivative towards an optimum by minus the gap \(h\). Expanding the square and using loss Lipschitz constant \(2BK\) gives
\[
h'\le(1-\gamma)h+\gamma\delta/8+\gamma^2K^2B^2+2BK\xi=(1-\gamma)h+3\gamma\delta/8 .
\]
Thus \(\lceil2B^2/(\gamma\delta)\rceil\) iterations suffice by geometric summation from \(h\le B^2\). Compression resets widths and bit lengths independently of previous inputs. All arrays use polynomial sizes and common denominators per array, with inverse-polynomial tolerances.

\Needspace{3.3\baselineskip}
\subsection{Relative error}\label{unit:algorithm:5}

Put \(m=\lceil1/\varepsilon\rceil\). For \(n>0\), \(s=c_d/(m(n+1)^3),\ \delta=c_d^2/(m^2(n+1)^4)\) give loss at most \(2K^2Ns^2+\delta\), hence by \hyperref[eq:A4]{(A4)} directed error at most \(1/(2m\lambda\Delta n)\) for small fixed \(c_d\). Clip to \([0,1]\). Delete vertices successively. After each deletion query remaining neighbors in turn, temporarily deleting each after querying. All queries are directed. Return \(\prod_i(1+\lambda\prod_j\widehat z_{ij})\). Exact factors are reciprocal vacancies telescoping to \(Z\), including the empty graph. Each inner replacement costs at most \(1/(2m\Delta n)\) in log value since outer factors are at least one. Thus log error is at most \(1/(2m)\), giving relative error at most \(1/m\) by \(e^x\le1+2x\) on \([0,1/2]\). Fix constants before input, using binary lengths for logarithmic cutoffs and rounding tolerances down dyadically within factor two. Computing \(m\), reading the explicit graph, at most \(n\Delta\) calls and rational products adding bit lengths take polynomial bit time in input length and \(1/\varepsilon\).

%% file: a-intersection.tex
\section{Two paths at the nonbacktracking weight}\label{sec:intersection}

For oriented simple paths in a simple undirected \(n\)-vertex graph of maximum degree at most \(d+1\), \(d\ge2\), put \(w(P)=d^{-|P|}\) counting edges, allowing length zero. We prove, for positive constants depending only on \(d\),
\[
\sum_{P,Q} w(P)w(Q)e^{c|V(P)\cap V(Q)|}\le C(n+1)^C .
\tag{X1}\label{eq:X1}\]

\Needspace{3.3\baselineskip}
\subsection{A binary matrix lemma}\label{unit:intersection:1}

Over \(\mathbb F_2\) write \(N(M)\) for the number of nonsingular principal minors including the empty one, and \(b(M)=\max_{L\cap R=\varnothing}\operatorname{rank}M[L,R]\). For symmetric \(M\) put \(D=M+I\), \(a=\dim\ker D\). Some \(J\) consisting of disjoint all-one principal blocks and zeros elsewhere satisfies
\[
\operatorname{rank}(D-J)\le90s,\qquad s=\log_2N(M)-a\ge0.
\tag{X2}\label{eq:X2}\]

For symmetric \(K\) the principal minors are coefficients of \(p_K(z)=\det(I+K\operatorname{diag}z)\). Across any partition \(L,R\) their coefficient matrix has rank \(2^{\operatorname{rank}K[L,R]}\). Indeed cycles longer than two cancel by reversal. Group remaining matchings by their crossing endpoint sets \(I,J\). The crossing factor is the direct sum of the exterior powers of \(K[L,R]\), with ranks \(\binom{\operatorname{rank}K[L,R]}j\). The internal factors are unit triangular, on the left with entry \(\det K[A\setminus I,A\setminus I]\) for \(I\subseteq A\subseteq L\), zero otherwise. Translation preserves rank on each side, so
\[
\#\text{monomials of }p_K(1+z)\ge2^{b(K)}.
\tag{X3}\label{eq:X3}\]
Choose coordinate representatives \(R\) of a basis modulo the radical of \(D\). Thus \(D=UCU^T\), \(U_R=I,\ U_B=V\) on the complement \(B\) of size \(a\), \(C=D[R,R]\) invertible. Removing \(X\subseteq B\) and setting remaining \(B\)-variables to zero, the determinant lemma gives
\[
[x_X]\det(M+\operatorname{diag}x)=p_{K_X}(1+x_R),\quad
 K_X=C^{-1}+V_{B\setminus X}^TV_{B\setminus X},
\tag{X4}\label{eq:X4}\]
where \(x_X=\prod_{i\in X}x_i\) in the \(B\)-variables. Indeed the remaining diagonal \(1+x\) clears the inverse diagonal in the lemma. Counting complementary minors and taking \(X\) uniform gives
\[
2^s\ge E2^{b(K_X)},\qquad E b(K_X)\le s.
\tag{X5}\label{eq:X5}\]

Choose maximal size \(m\) nonsingular minors of \(V\) on common rows \(S\) and disjoint columns \(L,L'\). Conditional on selections outside \(S\), \(K_X[L,L']\) is equivalent to a fixed matrix plus fair diagonal by inverting these minors. Complementary diagonals give mean rank at least \(m/2\), hence \(m\le2s\). Reduce each row separately against \(S\) on \(L\) and on \(L'\). Outside their union the two remainders cannot have ones at distinct positions by bordering both minors. Thus one vanishes or both equal one unit vector. Taking that zero or unit row extended by zeros gives \(V'\) with \(\operatorname{rank}(V-V')\le3m\) by the selected rows and omitted columns. Its Gram matrices on row subsets are diagonal, differing in rank distance by at most \(6m\) from the originals. Thus \(b(C^{-1})\le13s\) by \hyperref[eq:X5]{(X5)}.

Any matrix of cut rank \(b\) is within rank \(3b\) of diagonal. Extend a maximal disjoint minor on \(I,J\) by multiplying columns \(J\), inverse minor and rows \(I\). Bordering gives agreement off diagonal outside their union, and rows \(I\) and columns \(J\) agree everywhere. Errors besides the diagonal occupy rows \(J\) or columns \(I\). For \(C^{-1}\) this diagonal has at most \(39s\) zeros by invertibility, so \(\operatorname{rank}(C-I)\le78s\). Replace \(V\) by \(V'\) in \(U\) and \(C\) by identity to obtain \hyperref[eq:X2]{(X2)}.

\Needspace{3.3\baselineskip}
\subsection{Online diagonals}\label{unit:intersection:2}

Reveal symmetric \(D\) one row and column at a time with its off-diagonal entries known before drawing its fair diagonal bit, allowing \(e\) preannounced exceptions. For \(0<\delta<1\), the probability of reaching size \(k\) and violating the following bound is at most \(Ce^{-c\delta^2 k}\).
\[
b(D)\le C(s+e+\delta k).
\tag{X6}\label{eq:X6}\]
Pad stopped experiments with independent bits. Maintain a growing principal basis by eliminating its old invertible block. The remaining old square vanishes. A surviving one in the new column gives a two-index pivot, accepting both indices. Otherwise accept the new index exactly for a nonzero residual diagonal. Color accepted indices independently red or blue with equal probabilities, without influencing the process.

With current blue and red sets \(B,R\), announce a trial when the new row on \(R\) is outside the row span on \(B,R\). Ordinary trials have probability at least \(1/4\) of accepting the new index blue, increasing this cut rank. Thus except with probability \(Ce^{-c\delta k}\),
\[
\#\text{ordinary trials}\le8\operatorname{rank}D[B_{\rm final},R_{\rm final}]+\delta k.
\tag{X7}\label{eq:X7}\]
Indeed for predictable trials of success probability at least \(p\), fewer than \(pm/2\) successes in the first \(m\) costs \(e^{-mp(1/2-e^{-1})}\) by iterating the conditional negative exponential moment, padding missing trials. Sum over \(m\ge\delta k\).

With \(r_2\) double pivots, rank increments have conditional means summing to at least \((k-e)/2+3r_2/2\). The log count \(\log_2N(M)\) gains at least the fraction of old nonsingular minors extending nonsingularly, since \(\log_2(1+x)\ge x\) on \([0,1]\). Each extends for one bit, so this fraction has ordinary conditional mean \(1/2\). Azuma's inequality on centered rank increments and fractions, bounded by two, thus gives \(r_2\le C(s+e+\delta k)\) outside the stated tail since rank plus log count equals \(k+s\).

Fix \(J\) from \hyperref[eq:X2]{(X2)} independently of colors, \(E=D-J,\ h=90s\). The final basis has at most \(h\) indices beyond one per block, hence \(J[B,R]\) has rank at most \(h\) and \(D[B,R]\) at most \(2h\). Rank increases outside blocks or at repeated block visits occur at most \(h\) times. Indeed the corresponding columns of \(E\), subtracting an earlier same-block column when available, equal the corresponding differences in \(D\) and are independent. Dependence would express the latest column through earlier ones on its current square, precluding a symmetric rank increase. Rank is at least the block count minus \(h\), so at most \(2h+r_2\) blocks miss acceptance on first visit.

With probability at least half over colors at least a quarter of these first-accepted nonsingleton blocks start red. At their second visits the \(J\)-row on reds is the first coordinate's unit vector. Each nontrial extends that vector into the sum of the row spaces of \(E[:,R_{\rm final}]\) and \(J[B_{\rm final},R_{\rm final}]\), by the trial definition. These extensions are triangular on first coordinates ordered by second visits, hence number at most \(2h\). By \hyperref[eq:X7]{(X7)} the nonsingleton block count is \(O(h+r_2+e+\delta k)\), doubling the exceptional probability since violation forces failure for half the colors. Singleton blocks contribute zero cut rank, proving \hyperref[eq:X6]{(X6)}.

\Needspace{3.3\baselineskip}
\subsection{Switching at common segments}\label{unit:intersection:3}

The \(k\) marks are maximal shared edge segments. They are vertex-disjoint since both paths are simple. Index in \(Q\)-order with positions \(\pi_i\) in \(P\)-order. For the symmetric matrix
\[
M_{ij}=\mathbf1_{\pi_i<\pi_j}\ (i<j),\qquad
 M_{ii}=\mathbf1_{\text{opposite traversals at }i},
\tag{X8}\label{eq:X8}\]
take \(D,s\) as above. We claim
\[
\sum_{P,Q}w(P)w(Q)2^s\le C_d(n+1)^{C_d}.
\tag{X9}\label{eq:X9}\]
Form the circuit \(P L_1 Q L_2\) using labeled links with distinguished ends. Contract each mark retaining its physical ends. Of three pairings of its four arms, two cross the mark, the original and the switch. The third pairs arms at each physical end. Preserve all intervening arcs including their turns.

Switching precisely \(S\) gives \(1+\dim\ker M[S,S]\) circuits. Indeed binary labels constant per circuit are determined by one initial arc label and increments between successive arcs, zero at unchanged visits and equal to a common \(x_i\) at both changed visits to mark \(i\) by parity. Closure is automatic. The increment sum strictly between these visits must vanish for pairing entering arms with opposite visits' leaving arms, or equal \(x_i\) for pairing entering arms together and leaving arms together, precisely by matching labels. The latter is the switch for opposite directions. Other increments contribute once exactly for interlaced visits, encoded by \hyperref[eq:X8]{(X8)}, giving the claimed kernel. Thus third pairings throughout give \(1+a\) circuits by toggling the diagonal.

Each of the \(N(M)\) single circuits yields \(L_1 A L_2^{\pm1} B\) after restoring crossings. These walks retain combined weight and are nonbacktracking since mark boundaries join shared to unshared edges or links. From the output including sign recover marks as doubled edge components, each crossing an entire mark. Cut off crossings and links retaining intervening pieces even of length zero. Joining pieces at each physical end and across each link gives exactly the third pairing circuits. Original path colors on pieces alternate at joins, fixed at \(L_1\), hence admit at most \(2^a\) assignments. Each recovers the originals from link heads by crossing marks to like colors, and unlike-color crossings identify switches. Thus preimages weighted by \(2^{-a}\) sum to at most one. Summing output weights proves \hyperref[eq:X9]{(X9)} since lengths are below \(2n\) and each length costs at most \(n(1+1/d)\) by slot counts.

At most \(21b(D)\) gaps \(|\pi_i-\pi_{i+1}|\) exceed one. Change diagonal to rank at most \(3b(D)\) by \S 1 and order columns by position. For each large gap the adjacent row sum indicates the intervening interval with optional endpoints. Its discrete derivative with zero padding occupies two boundaries adjacent to the respective endpoints. Each boundary occurs at most four times as each adjacent position participates twice at most. Greedily retain a seventh with disjoint supports, hence independent.

\Needspace{3.3\baselineskip}
\subsection{Traversal along the first path}\label{unit:intersection:4}

Fix \(P\), positive length and first dart of \(Q\), drawing subsequent nonreverse slots uniformly among \(d\), killing missing slots and repeats. Survivors have mass \(d\,w(Q)\). At an internal vertex of \(P\) reached externally, record if departing along \(P\) (probability \(2/d\)), then choose direction by fair coin. Relative order with earlier marks is already determined before this bit, since continuation cannot overlap them on survival. Thus \hyperref[eq:X6]{(X6)} applies with three exceptions for starts on the first dart or at either endpoint. At common vertices internal to both paths, starting or ending a mark has probability at least \(\min(2/d,1-1/d)\) before killing. Each mark gives at most two successes. By \S 2, survival with \(h\) or more common vertices but \(k<c'h\) costs \(Ce^{-ch}\), using at least \(h-4\) trials.

Exclude endpoint visits temporarily. Between external ports at internal positions \(i,j\), padded to \(d-1\) per position, the kernel from recording through the segment to specified external departure is bounded by \(C_{i\alpha,j\beta}=\tfrac12 d^{-|i-j|}\mathbf1_{i\ne j}\) by slot counts. The spectrum of \(C\) lies in \([-(d-1)/(d+1),1]\) since on port constants it compresses convolution with multiplier \((d-1)\sum_{j\ge1}d^{-j}\cos(j\theta)=(d-1)(d\cos\theta-1)/(d^2-2d\cos\theta+1)\), and otherwise vanishes on their orthogonal complement.

From paid departure to next record before direction choice use kernel \(R\), allowing repeats and arbitrary lengths, zero on missing ports. It is substochastic by first occurrence and symmetric since reversing an \(m\)-edge excursion preserves intermediate external turns and weight \(d^{1-m}(2/d)\). For either strict positional half \(M=R_\pm\), row and column sums \(a,b\) satisfy \(a+b\le1\) by symmetry. Writing \(A,B\) for diagonal square roots respectively,
\[
\|MCM\|\le\|BCA\|\le\rho_d<1.
\tag{X10}\label{eq:X10}\]
Indeed \(M=AKB\) with \(K\) contractive by weighted Cauchy--Schwarz with weights \(M_{ij}\) on coordinates divided by the respective square roots, omitting zeros. For unit \(x\), \(y=Ax,\ r=\|BCy\|\), the spectral interval gives \(\|Cy-y\|^2\le d(\|y\|^2-\|Cy\|^2)\), while \(\|By\|^2\le1-\|y\|^2\). Thus \(r\le(1+\sqrt d)\sqrt{1-r^2}\).

Exit to next entry compares disjoint marks exactly. For \(r\) prescribed comparisons with \(u\) sign changes their probability is bounded by
\[
\sqrt{(d+1)n}\,\rho_d^{(r-u-1)/2}.
\tag{X11}\label{eq:X11}\]
Multiply \(CR_\pm\) from the subprobability at first recording against ones, pairing successive equal signs within runs by \hyperref[eq:X10]{(X10)}. Endpoint visits cost polynomial factors and bounded exponent loss. Specify times and incident darts of at most two visits and cut there. In each interval discard marks already underway or interrupted, specify remaining comparison ranges and apply \hyperref[eq:X11]{(X11)} from the first record. Bounds multiply by the Markov property, dropping terminal restrictions without conditioning.

With at most \(\eta k\) large gaps, signs change at most \(2\eta k\) times since unit steps cannot reverse. Thus at most \(2e^{kH(2\eta)}\) sequences occur by the binomial bound with binary entropy in nats. Choose \(\eta>0\) small so \(H(2\eta)+(1-2\eta)\log(\rho_d)/2<0\), giving polynomial times \(e^{-ck}\).

\Needspace{3.3\baselineskip}
\subsection{Conclusion}\label{unit:intersection:5}

Summing probability estimates over \(P\), lengths and first darts costs polynomially. For \(h\) common vertices restrict to \(k\ge c'h\) by \S 4. Cases \(s\ge\delta k\) cost polynomial times \(2^{-\delta k}\) by \hyperref[eq:X9]{(X9)}. Otherwise \hyperref[eq:X6]{(X6)} and \S 3 give at most \(C(\delta k+1)\) large gaps except with exponentially small probability. Choose \(\delta\) small and apply \S 4 for large \(k\). Summing geometric tails proves \hyperref[eq:X1]{(X1)}.

Independent live or bare continuations of Section~\ref{unit:algorithm:1} from prescribed states in induced subgraphs of one graph satisfy \hyperref[eq:X1]{(X1)} in expectation with survival indicators, counting future departures even including terminal sites. Indeed each path costs at most its weight by successive conditioning on single forward slots of mass \(1/d\).

For fixed radius \(R\) one can count \(Q\)-vertices within \(R\) of \(P\). Write \(N_j\) for counts at exact distance \(j\). For \(j>0\) at least \(N_j-N_{j-1}-2\) visits allow a predictable nonreverse slot toward layer \(j-1\), succeeding with probability \(1/d\) and at most \(N_{j-1}\) times. Thus \(N_j\ge h\) implies \(N_{j-1}\ge h/(8d)\) except for exponentially small mass times a polynomial by \S 2 on the first \(\lfloor h/2\rfloor\) trials for large \(h\). Induct and sum tails. Intersecting both radius-\(R\) neighborhoods costs at most \(\max_v|B_R(v)|\sum_{j\le2R}N_j\), covering erased sites at radius one.

%% file: a-integration.tex
\section{Integrating and compressing products}\label{sec:integration}

Use Section~\ref{sec:algorithm} \S\S 1--2, \(t\le n\), the original live masses even on restricting a dart, and unit tests \(f_M\) averaging \(\langle v,M_{t,\alpha_t}\cdots M_{1,\alpha_1}u\rangle\) over draws given the raw word. Here \(\alpha_j\) includes dart, raw letter, tuples and answers. Fix \(d\), the trial bound and \hyperref[eq:A2]{(A2)} constants before all inputs. For dyadic \(0<\eta\le1/2\), \S\S 4--5 give deterministic integration and compression with output size polynomial in \(n,1/\eta\) and explicit table size including support lists and answer strings. Bit time is polynomial also in supplied input size.

Combine \(b\ge1\) independent trials into one tuple retaining boundaries. If \(H\ge1\) bounds both sums of \(J\), each trial has \(\mathbb E e^{a|T|}\le1+H\), so the union bound gives majorant \((1+H)^{b-1}J\). Fixed-radius reads and copies preserve both bounds up to constants by bounded degree and left multiplication by the neighborhood matrix.

\Needspace{3.3\baselineskip}
\subsection{Scalar calculations}\label{unit:integration:1}

Read \(m\) independent letters of finite rational laws by a deterministic finite automaton emitting \(r_i\) from time, state and letter. For complex factors of modulus at most one computable to \(b\) bits in polynomial time in \(b\) and input size, we approximate
\[
\mathbb E\prod_i a_i(r_i)\prod_{i<j}b_{ij}(r_i,r_j)
\tag{I10}\label{eq:I10}\]
within \(\eta\) in polynomial bit time in explicit size, \(m,1/\eta\).

For prefix \(P\) let \(f_P\) multiply all factors touching the prefix as a function of remaining letters. Approximate its unnormalized mean per state by positive mixtures of actual prefixes with exact state probabilities as masses. Sum suffix \(L^2\) errors over states. Extension by \(z\) slices the function and multiplies by factors beginning at the new record, common given state and \(z\). Routing with weights \(p_z\) contracts this error by \(\sum_z p_z\|f(z,\cdot)\|_2\le\|f\|_2\).

After extending, normalize each nonempty mixture and write \(g\) for its mean. Choose \(M=\lceil4(m+1)^2/\eta^2\rceil\) members with repetitions, successively minimizing the squared norm of the cumulative sum of \(f_P-g\). A fresh draw increases it in expectation by at most one by centering and \(\|f_P\|_2\le1\). Restoring state masses to these averages costs \(1/\sqrt M\) per step, hence at most \(\eta/2\) overall. Keep these \(M\) candidates per state. For Gram comparisons use the following fact. Two candidates at one state have identical future records, so after removing internal factors their conjugated product uses only unary future factors, summed backwards over states and letters.

Round entries within \(h=\eta/(4(m+1)^2)\) and divide by \(1+h\), preserving contractivity at total cost at most \(2hm^2\). State probabilities and Gram entries use the product of all rational denominators raised to powers \(O((m+1)^2)\). Each retained copy has weight \(\Pr(\text{state})/M\), so only the latest conditioning divisor enters comparisons. Exact arithmetic has polynomial bit cost.

Include a fixed number of factors
\[
(1+\alpha)^N\mathbf1_{\{N\le J_0\}},
\tag{I11}\label{eq:I11}\]
for fixed rational \(\alpha\ge0\), polynomially bounded integer unary and pair sums \(N\) nonnegative on surviving words, and \(J_0=O(\log((n+2)/\eta))\). Fourier inversion on a cyclic group larger than both bounds, extending by zero outside \([0,J_0]\), gives polynomially many characters splitting over records and pairs, with absolute coefficient sum at most \((J_0+1)(1+\alpha)^{J_0}\) per factor. Thus inverse polynomial errors suffice in coefficients and expectations. Roots of unity use bounded-argument power series and \(\pi=4(\arctan(1/2)+\arctan(1/3))\).

Concatenate independent walks resetting darts, prescribing initial strings by deterministic letters with all tests retained. Emit departure site and type, arrival and attempted erasures (departure site and all real earlier neighbors). Unary tests reject missing or initially forbidden arrivals. Pair tests forbid later arrivals in earlier erased sets, exactly liveness since slots remain fixed. Erase just departures for bare paths. To check a specified report track presence bits for distinct queried sites, rejecting wrong earlier types and checking presence or absence before the step. This costs polynomially many states in the full answer alphabet. Each site issues at most once per live walk, so matching site and type counts between walks or against fixed words are pair or unary sums.

\Needspace{3.3\baselineskip}
\subsection{Continuation vectors}\label{unit:integration:2}

Write \(v(P)\) for the departure indicator vector and \(D(P)\) for the site and type pairs. Independent live words from any starts satisfy
\[
\mathbb E e^{c\langle v(P),v(P')\rangle}\le(n+2)^C
\tag{I12}\label{eq:I12}\]
by Section~\ref{sec:intersection}, since summing compatible orders gives each simple path mass at most \(d^{-|P|}\). Independent nonnegative vectors \(X,Y\) each satisfying \hyperref[eq:I12]{(I12)} with their own copies obey, for nonnegative \(K\) of bounded operator norm and \(c'\|K\|\le c\),
\[
\mathbb E e^{c'X^\top K Y}\le(n+2)^{C'}.
\tag{I13}\label{eq:I13}\]
Apply Cauchy--Schwarz to the moments \(\langle\mathbb E X^{\otimes k},K^{\otimes k}\mathbb E Y^{\otimes k}\rangle\) and then the exponential series, using \(\|\mathbb E X^{\otimes k}\|^2=\mathbb E\langle X,X'\rangle^k\).

At a cut fix the prefix end dart. Average the suffix adjoint applied to \(v\) over raw suffixes and draws with full survival to get \(b(P)\). Uniformly in test dimensions, for fixed \(0<\theta<1\) and \(0<\epsilon\le1/2\) there are fixed vectors satisfying
\[
\left\|b(P)-\sum_{S\subseteq D(P)}a_S\right\|_{L^2(P)}\le\epsilon,\qquad
 \sum_S\theta^{-|S|}\|a_S\|^2\le((n+2)/\epsilon)^{C_\theta}.
\tag{I14}\label{eq:I14}\]

Draw an internally live suffix \(Q\) and tuples independently of the prefix at this dart. Multiply each adjoint factor \(M_i(P)\) by the test against prefix erasures, adjoining the arrival and its neighbors to the tuple. This gives exact survival. Extend to arbitrary old records by preferring earlier suffix records when answering queries, testing old erasures separately. With \(0\) denoting empty records replace each resulting factor by
\[
M_i(0)+w^{1+|T_i|}(M_i(P)-M_i(0)).
\]
Call the integrated vector \(b_w\), with \(b_1=b\). On \([0,1]\) the factors are contractions. Within distance \(r\le a/2\) the change from the nearest real point has norm at most \(2r(1+m)(1+r)^m\le C_ar e^{am}\) for \(m=|T_i|\), and vanishes without a prefix hit. Independence and \hyperref[eq:A2]{(A2)} bound the draw average of the product of norms by \(\exp(C_ar v(Q)^\top Jv(P))\). Squaring after suffix averaging gives the integrated polynomial \(b_w\) polynomially bounded in prefix \(L^2\) by Jensen and \hyperref[eq:I13]{(I13)} for fixed small \(r\), since \(\|J\|\le H\).

Set \(\phi(z)=-h\log(1-\alpha z)\), \(\alpha=1-e^{-1/h}\). For small fixed \(h\), the disk of radius \((1+1/\alpha)/2>1\) maps into this tube since \(-h\log2\le\Re\phi\le1+h\log2\), \(|\Im\phi|\le h\pi/2\). Cauchy's estimate approximates \(b_1\) by truncating \(b_{\phi(z)}\) at degree \(O(\log((n+2)/\epsilon))\) and evaluating at one, within \(\epsilon\). Weights of \([w^j]b_w\) lie in \([0,1]\) since \(\phi^j\) has nonnegative coefficients summing to one.

For independent suffix copies let \(F,F'\) be queried sets, \(N\) the number of steps in the first copy querying \(F'\), and \(N'\) the reverse count. For some \(s>0\),
\[
\mathbb E e^{s(|F\cap F'|+N+N')}\le(n+2)^C .
\tag{I15}\label{eq:I15}\]
Indeed for \(0\le w_z\le H,\ uH\le a,\ u>0\), the distinct-site sum at departure \(x\) satisfies \(\mathbb E e^{u\sum_{z\in T}w_z}\le e^{u(Jw)_x}\) by \(e^y-1\le ye^y\). Summing hits in \(F'\) over first tuples dominates both \(N\) and \(|F\cap F'|\). Conditional on both walks and \(F'\) its exponential moment is bounded by \(\exp(u\langle J^\top v(Q),\mathbf1_{F'}\rangle)\). These weights are at most \(H\) by column sums. Counting repeats in the second copy gives \(\exp(u v(Q)^\top JJ^\top v(Q'))\). Apply \hyperref[eq:I13]{(I13)}, symmetry and H\"older.

Before averaging, expand the order \(j\) coefficient over \(S\subseteq D(P)\) by inclusion-exclusion. Its coefficient \(A_{j,S}\) is the alternating sum evaluating on subsets of \(S\) alone. Each product term selects differences querying at most \(j\) addresses altogether by the degree charge. Hence only \(|S|\le j\) supported in \(F\) contribute. Squaring integrated coefficients uses two copies with common \(S\) supported in \(F\cap F'\). On its subsets only the \(N\) steps can change in the first product, so for \(0<\rho<1\)
\[
\|A_{j,S}\|\le 2^{|S|+j}\sum_{l\le j}\binom Nl\le(4/\rho)^j(1+\rho)^N .
\]
There are at most \(\rho^{-j}(1+C_d\rho)^{|F\cap F'|}\) common sets. Multiplying both copies' bounds and applying \hyperref[eq:I15]{(I15)} for sufficiently small \(\rho\) gives \(\sum_S\theta^{-|S|}\|\mathbb E A_{j,S}\|^2\le(n+2)^C C_\theta^j\). The weighted triangle inequality over retained orders proves \hyperref[eq:I14]{(I14)}.

\Needspace{3.3\baselineskip}
\subsection{Computable spaces at cuts}\label{unit:integration:3}

On the live prefix space at one dart define \(V\) by columns \(\theta^{|S|/2}\mathbf1_{\{S\subseteq D(P)\}}\), choosing rational \(0<\theta<1\) with \(4\log(1+\theta)<c\). The kernel of \(K=VV^*\) against live mass is \((1+\theta)^{|D(P)\cap D(W)|}\). Its Hilbert--Schmidt norm is polynomial by \hyperref[eq:I12]{(I12)}. For \(0<\delta\le1/2\) set the kernel to zero for counts above \(J_0=C_0\lceil\log_2((n+2)/\delta)\rceil\), obtaining \(K_0\) bounded by \(B=(1+\theta)^{J_0}\). The discarded squared kernel is bounded by \(e^{-cJ_0/2}e^{c\langle v(P),v(W)\rangle}\), giving \(\|K-K_0\|_{\rm HS}\le\delta\) for large fixed \(C_0\).

Under the raw law let \(y_W=K_0(\cdot,W)\), zero for failure or wrong dart. Then \(\mathbb E y_Wy_W^*=K_0K_0^*=C_*\). Choose \(m\) columns scaled by \(1/\sqrt m\) to form \(Y\) with
\[
\|YY^*-K_0K_0^*\|_{\rm HS}\le\delta^2.
\tag{I16}\label{eq:I16}\]
At choice \(l\) minimize the squared Hilbert--Schmidt norm of \(\sum_{i<l}y_i y_i^*+y_Wy_W^*-lC_*\) by conditional expectations. Its variable terms are
\[
\|y_W\|^4+2\sum_{i<l}|\langle y_i,y_W\rangle|^2-2l\,\mathbb E_{W'}|\langle y_{W'},y_W\rangle|^2 .
\]
Given initial letters of \(W\), \S 1 applies with four clipped counts and at most four walks including the two inner-product variables. Minimize one letter at a time to absolute evaluation error \(1/(2(n+1))\) on the whole expression. Each choice exceeds its conditional average by at most \(1/(n+1)\). A fresh word increases expected squared discrepancy by at most \(\mathbb E\|y_W\|^4\le B^4\) by centering. Thus the average has squared error at most \((B^4+1)/m\). Take the next square \(m\ge(B^4+1)/\delta^4\).

Set \(A=Y^*Y+\delta^2 I,\ U=YA^{-1/2},\ R=I-UU^*\). Singular values give \(0\le R\le I,\ \|RYY^*R\|\le\delta^2\), hence \(\|RK_0\|^2\le2\delta^2\) by \hyperref[eq:I16]{(I16)}. Thus
\[
\|RV\|^2=\|RKR\|\le(1+\sqrt2)\delta.
\tag{I17}\label{eq:I17}\]
Compute \(Y^*Y\) by \S 1 with two counts. Expand \(A^{-1/2}\) by the binomial series in \(I-A/L_0\), \(L_0=2(B^2+1)\). Even with symmetric operator error \(\delta^2/2\) in \(A\), the argument has norm at most \(1-\kappa\), \(\kappa=\delta^2/(2L_0)\). Coefficients are bounded by one, giving geometric tails and perturbation factor \(\kappa^{-2}\) by telescoping powers. Inverse polynomial accuracy therefore uses polynomially many powers, inverse polynomial entry errors and bisection for the scalar root. Common denominators raised to the corresponding powers give polynomial bit cost.

\Needspace{3.3\baselineskip}
\subsection{Uniform integration}\label{unit:integration:4}

We construct rational cores \(C_{j,\alpha}\) with exterior dimensions one satisfying simultaneously for all unit tests
\[
\left|\int f_M\,d\mu_t-\sum_{\alpha_1,\ldots,\alpha_t}
 (C_{t,\alpha_t}\cdots C_{1,\alpha_1})
 \langle v,M_{t,\alpha_t}\cdots M_{1,\alpha_1}u\rangle\right|\le\eta .
\]
The empty product is one. For \(t>0\) take direct sums \(U_j\) from \S 3 over darts at interior cuts, \(U_0=I\) and \(U_t1=\mathbf1\). On live extensions set \((L_{j,\alpha}f)(Pi)=\Pr(\alpha\mid P,i)f(P)\), using draw probabilities with matching data and answers since \(\mu_j\) includes the raw probability. Then \(T_j=\sum_\alpha L_{j,\alpha}\otimes M_{j,\alpha}\) contracts between vector-valued prefix spaces by convexity and marginal domination. By conditional independence their product from \(u\), integrated against \(v\), gives the exact integral.

Insert \(U_jU_j^*\otimes I\) successively from the input end. Earlier factors contract, and the untouched suffix adjoint gives \(b(P)\) since extension masses divide by parent masses. Per dart the change is bounded by \(\epsilon+\sqrt{3\delta}((n+2)/\epsilon)^{C_\theta}\) by \hyperref[eq:I14]{(I14)} and \hyperref[eq:I17]{(I17)} tensored with identity. With \(D_*=1+(d+2)n\) bounding darts, choose \(\epsilon\le\eta/(4(t+1)D_*)\), then \(\delta\) making the second term at most \(\epsilon\), both inverse polynomial.

The resulting cores \(U_j^*L_{j,\alpha}U_{j-1}\) before inverse square roots use \S 1 with dart and report tests, draw probability and at most two clipped counts against selected words, one stopping a step earlier. Dimensions, alphabet sizes and factor norms are polynomial by \S 3, so inverse polynomial entry errors give rational cores with summed operator errors per layer \(\le\eta/(4t)\). The exact tensor sum contracts. Thus for arbitrary compatible contractions
\(\|\sum_\alpha C_{j,\alpha}\otimes M_{j,\alpha}\|\le1+\eta/(4t)\le1+1/(t+1)\).
Telescoping costs \((1+\eta/(4t))^t-1\le\eta/2\), proving the claim.

\Needspace{3.3\baselineskip}
\subsection{Compressing a known product}\label{unit:integration:5}

Given a rational unit test we return another on the same alphabet within \(\eta\) in \(L^2(\mu_t)\), independently bounding output widths and bit lengths. At cuts \(0,\ldots,t\) in order let \(x(P)\) be the draw-averaged prefix vector including earlier projections. For orthogonal projection \(Q\) put \(y=Qx,\ \Sigma=\int xx^\top d\mu_j\). Insert \(I-Q\) when
\[
\|Q\Sigma Q\|=\left\|\int yy^\top d\mu_j\right\|\le\gamma.
\tag{I18}\label{eq:I18}\]
Squared change pairs \(y\otimes y\) with the tensor-square continuation using independent trial copies on the same raw suffix, counting survival once. Per dart of restricted law \(\mu\), \hyperref[eq:I14]{(I14)} and Cauchy--Schwarz give at most
\[
\epsilon+((n+2)/\epsilon)^C
 \left(\iint K(P,W)|\langle y(P),y(W)\rangle|^2\,d\mu(P)d\mu(W)\right)^{1/2}.
\]
Indeed the integral equals \(\|(V^*\otimes I)(y\otimes y)\|^2\). It is at most \(\|K\|_{\rm HS}\sqrt\gamma\) since fourth powers are bounded by squares, integrating to \(\operatorname{tr}((\int yy^\top d\mu)^2)\le\gamma\) by trace at most one and \hyperref[eq:I18]{(I18)} under restriction. Choose \(\epsilon\le\eta^2/(8D_*(t+1)^2)\) then \(\gamma\le1/2\) making the second term at most \(\epsilon\), both inverse polynomial. Taking square roots after summing darts costs \(\eta/(2(t+1))\) per cut.

In dimension \(m\) compute \(\Sigma\) within \(\gamma/(32m)\) per entry by \S 4 with doubled trials on common prefixes and coordinate readouts. Multiply the tensor sums with earlier rational projections exactly, using common denominators per layer. Symmetrize and add \(\gamma I/32\) to obtain \(\Sigma\le D\le\Sigma+\gamma I/16\).

Start with remaining projection \(R=I\). For \(A=RDR\), choose \(k=O(\log(m+2))\) with \(m(3/4)^{2k}<1/4\). If \(\lambda=\|A\|\ge\gamma\), some column of \(A^k\) has Rayleigh quotient at least \(\gamma/2\) for \(A\). The squared-length weighted average is \(\operatorname{tr}(A^{2k+1})/\operatorname{tr}(A^{2k})\ge9\lambda/16\) since eigenvalues below \(3\lambda/4\) contribute under a quarter of the denominator. Search by rational comparisons. On failure take \(Q=R\). Otherwise divide the column by its maximum absolute entry, round to Euclidean error \(\gamma/1000\) on a dyadic grid and project by \(R\). Its norm before rounding was at least one, so the unit direction changes by at most \(2\gamma/1000\). Since \(\|D\|\le2\), this direction has quotient at least \(\gamma/6\) for \(\Sigma\). Retain it and repeat on its orthogonal complement in \(R\), at most \(6/\gamma\) times by trace. Recompute \(R=I-Z(Z^\top Z)^{-1}Z^\top\) from the unprojected rounded columns \(Z\), independent by construction. Their fixed grid and determinant bounds give polynomial bit lengths for exact projections independently of prior inversions.

Use orthonormal bases of retained spaces, returning zero if any is empty. Gram projection and normalization by square roots cost polynomial bit time by the same minor bounds and bisection. Round restricted matrices and endpoints to norm error \(h\le\eta/(4(t+2))\) by entry precision \(h/(1+6/\gamma)\), using dyadic scales within fixed factors. Divide by \(1+h\) to preserve contractions. Telescoping costs at most \(\eta/2\), with output precision independent of input size. For rational mixtures with \(\sum|c_i|\le1\), first form block sums using rational lower approximations to \(\sqrt{|c_i|}\) at both ends within \(\eta/(8(l+1))\) for \(l\) blocks, signing one end. Weight errors total at most \(\eta/4\). Apply the construction at tolerance \(\eta/2\).

%% file: a-angles.tex
\section{Angular derivatives}\label{sec:angles}

Use Section~\ref{unit:algorithm:1} with \(\lambda=\lambda_c\), uniform position \(i\) at fixed slot order (average \(\mathbb E_i\)), original masses and first failure time \(T\). Write \(p\) for occupancy (zero at failure), \(Y=\operatorname{artanh}\sqrt p\in[0,A_0]\), \(A_0=\operatorname{arsinh}\sqrt\lambda\), \(X=Y-y_*\), \(y_*=\operatorname{artanh}(1/\sqrt d)\). By \hyperref[eq:A1]{(A1)},
\[
Y=F(Y_i)=\operatorname{arsinh}\left(\sqrt\lambda\prod_i\operatorname{sech}Y_i\right),\qquad
 w_i=-d\partial_iF=d\sqrt{pp_i}.
\]

\Needspace{3.3\baselineskip}
\subsection{Variance budget}\label{unit:angles:1}

\textbf{Lemma 1.} For every row with \(D=1-\mathbb E_i w_i^2\), \(m=\mathbb E_i w_i\),
\[
\begin{gathered}D\ge c\mathbb E_i X_i^2,\qquad
 \mathbb E_i(w_i-1)^2+1-m\le CD,\\
 \operatorname{Var}_i w_i\le C\operatorname{Var}_i X_i\le C'(\mathbb E_i X_i^2-X^2).\end{gathered}
\]

Indeed \(D=[U+\lambda(1-d\sum_i p_i)]/(U+\lambda)\) where \(U=\prod_i u_i\), \(u_i=(1-p_i)^{-1}\). The numerator vanishes to second order at \(p_i=1/d\) with Hessian \(U(uu^\top+\operatorname{diag}(u_i^2))\ge I\) everywhere. Since \(|p_i-1/d|\ge c|X_i|\) by compactness, the first bound follows for arbitrary input angles. Smoothness, \(w_i=1\) at equilibrium and \(2(1-m)=D+\mathbb E_i(w_i-1)^2\) give the second.

Use Lipschitz continuity of \(\tanh\) for the first variance comparison. In uniform slot norm put \(z=(X_i)\), \(g=-d\nabla F(y_*\mathbf1+r z)\), \(a=\langle g,z\rangle\). Since \(\|g\|\le1\),
\[
\|z-ag\|^2\le\|z\|^2-a^2,\quad
 a^2\|g-\mathbf1\|^2\le C\|z\|^2(1-\|g\|^2)\le C(\|z\|^2-a^2).
\]
Thus \(\operatorname{Var}_i X_i\le\|z-a\mathbf1\|^2\le C(\|z\|^2-a^2)\). Integrate and use \(X=-\int_0^1 a\,dr\). \hfill\(\square\)

\Needspace{3.3\baselineskip}
\subsection{Products on arbitrary intervals}\label{unit:angles:2}

\textbf{Theorem 2.} Let \(W_{s,t}\) multiply the drawn weights over departures \(s,\ldots,t-1\), with empty product one, \(R_t=\max_{s\le t}W_{s,t}\), \(b_t\) indicate any failing slot. For stopping times \(U\le T\),
\[
\mathbb E[R_U^2+R_{T-1}^2+\sum_{t<T}R_t^2b_t]\le C,\qquad
 \Pr(\max_{t\le T}R_t\ge r)\le C/r^2.
\]

Indeed \(R'=\max(1,Rw_i)\). At \(R=r\ge1\), the drift of \((r-1)_+^2\) is at most \(-r^2D+2r(1-m)\) by dropping the positive-part restriction on the next square, hence at most \(-r^2D/2\) above a fixed threshold. Below it expansion at \(rm\le r\) bounds drift by \(C\operatorname{Var}_i w_i\), summable in expectation by telescoping Lemma 1 with \(X_T=-y_*\). Here the derivative of the test function is \(2\)-Lipschitz. Sum to \(U\), then to \(T\), using \(D\ge cb_t\), \(b_{T-1}=1\) and \(\mathbb E\sum b_t\le d\) by conditional failure probability. Stop at first crossing for the tail. \hfill\(\square\)

\Needspace{3.3\baselineskip}
\subsection{Sibling dependence}\label{unit:angles:3}

\textbf{Theorem 3.} Randomize orders independently and uniformly. After deleting current vertex \(v_t\), let \(B_t\) maximize the absolute log vacancy change at one slot upon deleting another after arbitrary other sibling deletions. Then \(\mathbb E\exp(c\sum_{t<T}B_t)\le C\).

Equivalently if \(Q(S)\) is the joint vacancy probability on slots \(S\) after deleting \(v_t\), then \(B_t\) maximizes \(\left|\log\frac{Q(S+a+b)Q(S)}{Q(S+a)Q(S+b)}\right|\) over \(S\) and distinct slots \(a,b\) outside it. Missing targets impose no condition. With the prescribed earlier set removed let \(u,z\) be the targets, both present since otherwise the change vanishes. Vacancy probabilities exceed a positive constant, so by total probability the change costs \(C|\Psi(u,z)|\), where \(\Psi\) is occupancy at \(z\) given \(u\) occupied minus that given it vacant. Telescope the extra neighbor deletions forced by occupation. Each deletion contributes \(-p_i\Psi(u_i,z)\) in its ordered child graph, by conditioning on target \(u_i\). Stop with one at \(z\), zero if absent. Thus each live descent of length \(k\) from \(u\) to \(z\) contributes
\[
(-1)^k\prod_{j=1}^k p_j=(-1)^k d^{-k}W_{0,k}\sqrt{p_k/p_0}.
\]
Live odds lie in \([\lambda(1+\lambda)^{-d-1},\lambda]\). Average orders, interpreting \(d^{-k}\) as path mass. Selecting \(u\) immediately after the prescribed set has probability at least \(1/(d!\,d)\). From \(z\) force failure back at \(v_t\) with probability \(1/d\). This is nonreverse since the descent starts at \(u\ne z\) and avoids \(v_t\). Thus \(B_t\le C\mathbb E_t[\mathbf1_{\{v_T=v_t\}}R_{T-1}]\) before ordering. The failed target identifies at most one departure. Theorem 2 bounds the expected remaining sum uniformly from every prefix. Ordering indices weakly increasingly in each power and conditioning successively bounds moment \(k\) by \(k!C^k\), proving the claim. Fixed orders likewise allow actual earlier sets with \(z\) later. \hfill\(\square\)

\Needspace{3.3\baselineskip}
\subsection{Scalar modulus}\label{unit:angles:4}

Pad to \(d\) with zeros. Parent activities in \([0,\lambda_c]\) only reduce absolute derivatives, so Lemma 1 gives squared output change at most mean squared input change by Cauchy--Schwarz, and gradient one-norm at most \(1-c\mathbb E_i X_i^2\). Along a segment of sup length \(b\), one coordinate averages squared deviation at least \(b^2/12\), giving increasing modulus \(b(1-c'b^2)\) for small \(c'>0\). Inverse squares thus increase by \(2c'\) or more. Matching ordered deletion trees above depth \(k\) give angle and occupancy errors \(O_d((1+k)^{-1/2})\) from arbitrary depth-\(k\) angles in \([0,A_0]\) after eliminating pins (delete vacant sites and occupied sites with all their neighbors). A root with \(d+1\) children costs one Lipschitz step. Removing edges with endpoints at distance at least \(k\) preserves agreement by induction since earlier neighbor lists and deletions coincide.

In this activity range live odds at a site of activity \(\lambda_v\) are between \(\lambda_v/(1+\lambda_c)^{d+1}\) and \(\lambda_v\) by the product recursion. At criticality \(x=\log((1-p)/q)=f(\mathbb E_i x_i)\), \(f(m)=-\log(q+e^{dm}/d)\). The decreasing homogeneous angle map fixes \(y_*\), so two iterations preserve sign in \(x\) and decrease magnitude by at least \(c|x|^3\) by the modulus, smooth equivalence near zero and compactness elsewhere. Thus \(u(x)=\max(-x,-f(x))\) satisfies \(u(f(x))\le u(x)\). It is convex, comparable to \(|x|\), and \(u^2\) uniformly strongly convex since \(-f'\ge1\) on the positive half and the derivatives of \(u^2\) match at zero. In particular \(\mathbb E_i u(x_i)^2-u(x)^2\ge c\operatorname{Var}_i x_i\).

%% file: a-walks.tex
\section{\texorpdfstring{Simple paths at weight \(1/d\)}{Simple paths at weight 1/d}}\label{sec:walks}

On a simple graph with \(n\ge1\) vertices of maximum degree at most \(d+1\), \(d\ge2\), let \(G_l(x,y)\) sum \(d^{-l}\) over simple paths of length \(l\) from \(x\) to \(y\). Put \(G_0=I,\ G_J=\sum_{l\in J}G_l,\ G=\sum_l G_l\), and \(D(x)=\sum_{C\ni x}d^{-|C|}\) over unoriented simple cycles. Then
\[
\max_x\sum_y G(x,y)^2+\|GD\|_\infty\le C_d.
\tag{T1}\label{eq:T1}\]

Use the bare walk of Section~\ref{unit:algorithm:1} with \(d+1\) ports including missing ones. Choose uniformly excluding the incoming port (possibly a dummy), none at a fresh start. Stop before the first missing or repeated arrival at time \(T\), with display \(P\), prefixes \(P_t=(X_0,\ldots,X_t)\) and arrival filtration \(\mathcal F_t\). A continuation of length \(l\) has probability at most \(d^{-l}\), so remaining visit probabilities from \(x\), including now, are bounded by \(G(x,\cdot)\), equal to \(dG(x,\cdot)/(d+1)\) off \(x\) for fresh starts.

Let \(b_r(x)\) be fresh failure probability by step \(r\), and \(a_{i,r}\) the weight from \(X_i\) to other sites of \(P_t\) by simple paths shorter than \(2r\), internally outside \(P_t\), excluding display edges. For dyadic scales \(r=1,2,4,\ldots\), uniformly in fixed starts and \(t\),
\[
\mathbb E\left[\mathbf1_{t<T}\exp\left(c_d\sum_{i\le t,r}(b_r(X_i)+a_{i,r})^2/r\right)\right]\le(n+2)^{C_d}.
\tag{T2}\label{eq:T2}\]
Erasures retain original masses. For nonnegative adapted charges with conditional expected remaining sum at most \(M>0\) including now, the total has exponential moment at most two at \(1/(2M)\). Order indices with ties and condition backwards to bound the \(k\)-th moment by \(k!M^k\).

\Needspace{3.3\baselineskip}
\subsection{Squared Green rows}\label{unit:walks:1}

Attach infinite \(d\)-ary trees at missing ports and ignore stopping. On square-summable port functions let \(J\) exchange paired ports, \(Uf(x,p)=f(x)/\sqrt{d+1}\), \(b=1/d,\ \rho=1+b\). Then \(C=\rho UU^*-bI\) averages over other ports and \(K_l=J(CJ)^{l-1}\) is the symmetric contraction from departure to arrival \(l\ge1\) edges later. Then
\[
K_{2l}\succeq-C_d\theta^{2l}I,\qquad 0<\theta<1.
\tag{T3}\label{eq:T3}\]
For \(H=U^*JU,\ Vx=(U^*Jx,U^*x)\), multiplication by \(J-zC\) verifies
\[
\sum_{l\ge1}K_l z^l=\frac{z(J-bzI)}{1-b^2z^2}
 +V^*\frac{\rho z^2}{(1-b^2z^2)(1-\rho Hz+bz^2)}
 \begin{pmatrix}1&-bz\\-bz&b^2z^2\end{pmatrix}V .
\]
For \(s\in\sigma(H)\) with \(|s|\le s_0\), \(2\sqrt b/\rho<s_0<1\), both roots of \(u^2-\rho su+b\) have modulus uniformly below one. Otherwise the roots \(\lambda,\nu=b/\lambda\) are real with \(|\lambda|>|\nu|\), uniformly separated. The middle matrix's pole term at \(1/\lambda\) is
\(\rho\lambda^{-2}(1,-\nu)^\top(1,-\nu)/[(1-\nu^2)(1-\nu/\lambda)(1-\lambda z)]\),
with positive semidefinite even coefficients. Remainders are uniformly bounded on a disk of fixed radius above one. Cauchy's estimate and the spectral theorem give \hyperref[eq:T3]{(T3)}.

Choose a fresh start \(a\) maximizing \(B=\sum_v h(v)^2\) for visit probabilities \(h\). Let \(b_P\) indicate allowed departure ports on \(P\), including missing ones, \(g=\mathbb E b_P\), and \(s\) indicate all ports at \(a\). Mean departures through failure are \((g-s/(d+1))/d\). Exchanging ports then applying \(dC\) gives \(CJg=g-s+dCf+CJs/(d+1)\), with \(f\) the failed arrival law. Hence \(CJg\ge g-s,\ \|CJg-g\|_1\le2(d+1)\). Both vectors are bounded by one, so \((1-b^2)\|(I-UU^*)Jg\|^2=\|g\|^2-\|CJg\|^2=O_d(1)\). Comparing \(Jg,CJg,g\) and using port sums \(dh(v)\) off \(a\) gives
\[
\|g-Jg\|^2+\|(I-UU^*)g\|^2\le C_d,\qquad d^2B/(d+1)\le\|g\|^2\le(d+1)B.
\tag{T4}\label{eq:T4}\]

Group positive \(h\) in dyadic \(S_R=\{R\le\max(1,-\log h)<2R\}\). On \(S_R\) set \(r=D_0R\), integer \(D_0\ge1\), and call \(v\) good if \(b_{8r}(v)\le r^{-4}\). Let \(W_R\) sum unrestricted fresh visit probabilities at times \(0,\ldots,4r\) on original vertices, symmetric by reversal. Then
\[
\sum_{v\text{ bad}}h(v)^2\le C_{d,D_0},\qquad \|W_R(v,\cdot)\|_2\le C_d\quad(v\text{ good}).
\tag{T5}\label{eq:T5}\]
By \hyperref[eq:T4]{(T4)}, except on vertices costing \(O_d(1)\) in squared mass, conditional departure given a visit dominates half the fresh law. Fresh failure implies actual failure by then, so counting the last \(8r\) launches gives \(\sum h(v)b_{8r}(v)\le16r\) there per scale. Bad sites thus cost at most \(16e^{1-R}r^5\), summable.

The row square counts expected meetings of independent walks. Their common prefix has a geometric tail. Apart from failures, any later meeting gives a cycle by taking the first point after divergence on one branch also on the other. Follow the prefix, one arm and the other reversed. This first repeats the divergence vertex by \(8r\). This walk and at most \(8r\) choices of meeting recover both prefixes, whose joint probability is no larger since the common prefix was paid twice. Hence failures and extra meetings cost at most \(C_dr^3 b_{8r}(v)\) including all time pairs.

Among good sites in \(P\cap S_R\) retain those whose \(W_R\)-row sum to these good sites is at most \(K=K_0\sqrt B\), forming \(F_R(P)\). Restrict \(b_P\) there to obtain \(b_{P,R}\), with mean \(\tilde g_R\). Then
\[
\sum_v h(v)\Pr(v\in P\setminus\bigcup_R F_R(P))\le C_{d,D_0}+C_dB/K_0.
\tag{T6}\label{eq:T6}\]
Indeed joint visits cost at most \((h(v)+h(w))G(v,w)\) by ordering. Symmetry and \(2ab\le a^2+b^2\) bound extra loss per scale by \(2K^{-1}\sum_v h(v)^2\sum_w W_R(v,w)G(v,w)\) over good sites. The inner sum is \(O_d(\sqrt B)\) by \hyperref[eq:T5]{(T5)} and maximality.

Set \(Q_R=r^{-1}\sum_{k=r}^{2r-1}K_{2k}\). Then
\[
\Phi=\sum_R\mathbb E\langle b_{P,R},Q_R b_{P,R}\rangle\ge c_dB-C_{d,D_0}.
\tag{T7}\label{eq:T7}\]
Iterating gives \(K_l g\ge Jg-\sum_{j<l,\,j\ge1}K_js\). Thus \(\sum_R\langle\tilde g_R,Q_R g\rangle\) is at least \(\|g\|^2\) minus \(O_d(\sum_R re^{1-R}+\sqrt B)\) by mass preservation and \hyperref[eq:T4]{(T4)}, and \(d+1\) times the loss \hyperref[eq:T6]{(T6)}. Restrict \(g\) to scales \(R/A\le R'\le AR\). Since \(e^{-2R}<h\le e^{1-R}\) on \(S_R\), row sums bound loss above this band by \(C_de^{1-(A-2)R}B\), column sums bound loss below by \(C_de^{1-R+2R/A}B\), only for \(R>A\). Choose \(K_0,A\) large to retain \(c_d B-C_{d,D_0}\).

Adding \(\delta_R I=C_d\theta^{2r}I\) makes each form positive semidefinite by \hyperref[eq:T3]{(T3)}. Cauchy--Schwarz and Jensen bound the restricted sum by
\(\big[(\Phi+(d+1)B\sup_R e^{2R}\delta_R) C_{d,A} B\big]^{1/2}\),
since bands overlap boundedly and \(\mathbb E\|b_{P,R}\|^2\le(d+1)e^{2R}\sum_{S_R}h^2\). Square for large \(B\) and choose \(D_0\) last to absorb the diagonal, giving \hyperref[eq:T7]{(T7)}.

For \(X_i\in S_{R_i}\) set \(r_i=D_0R_i\). Then
\[
\Phi\le C_d K\,\mathbb E\sum_{i<T:\ T-i\le4r_i}1/r_i.
\tag{T8}\label{eq:T8}\]
By symmetry take targets no later than launch \(i\), doubling the bound. Drop launch retention and allow all target ports. Targets remain in \(F_{R_i}(P_i)\) since shortening decreases row sums. This is known at launch. Summing departure ports costs at most \(d+1\) times averaging the actual unrestricted continuation. Visits to that set at \(i+2k\), \(r_i\le k<2r_i\), occur at or after failure. Conditional through \(T\), their expected count is at most \(C_dK\) by restarting at the first such set hit from \(T\) onward and using the retained row bound with dart comparison.

Call \(i\) a drop if some \(i<j<T\) within \(4r_i\) has \(R_j<R_i/8\). The target has \(h>e^{-R_i/4}\), giving at most \(Be^{R_i/2}\) choices. By column sums of \(W_R\), expected drops from \(S_R\) are at most \(C_de^{1-R}(4r+1)Be^{R/2}\). Divided by \(r\) this sums to \(O_d(1)\) above \(4\log(B+2)\). Smaller scales contribute at most four each in \hyperref[eq:T8]{(T8)}. From the first contributing index \(i\) without a drop, at most \(4r_i\) terms remain with \(r_j\ge r_i/8\). Thus \(B\le C+C\sqrt B\log(B+2)\), proving the row bound.

\Needspace{3.3\baselineskip}
\subsection{Cycle sums}\label{unit:walks:2}

Now put \(B=\max_x\sum_yG(x,y)^2\le C_d\). Splitting at the first \(h\ge1\) sites gives \(hG_{[h,\infty)}(x,y)\le G^2(x,y)\le B\). For dyadic \(r\ge4\) put \(J_r=[r/4,2r]\), \(A_r(v)^2=\sum_xG_{J_r}(v,x)^2\), \(E_r(v)\) its contribution from distinct path pairs, and \(H(v)=\sum_r E_r(v)/r\). Then
\[
\|G(D+H)\|_\infty\le C_d,
\tag{14}\label{eq:14}\]
\[
\sup_{\rm starts}\mathbb E\exp\left(c_d\sum_{v\in P}(D+H)(v)\right)\le C_d.
\tag{15}\label{eq:15}\]

\Needspace{3.3\baselineskip}
\subsubsection{Splicing and distinct pairs}\label{unit:walks:2.1}

Entrywise,
\[
GG_l\le GG_{[0,l]}\le B(l+1)G.
\tag{16}\label{eq:16}\]
Splice \(a\to v\to y\) at the first site \(z\) of the first path lying on the second. This gives a simple path with \(z\) among its last \(l+1\) sites. The discarded arms recover the input and cost at most \(\sum_v G(z,v)^2\le B\). For fixed \(v\) and unrestricted lengths sum instead over splice sites, again costing at most \(B\). Thus \(G(a,v)G(v,y)\le BG(a,y)\), giving comparison within factor \(dB\) at neighbors.

We have
\[
H(v)\le C_d\sum_{l\ge0}d^{-l}(G_lD)(v).
\tag{17}\label{eq:17}\]
Pay the common prefix of length \(l\) twice. The first meeting after divergence along one arm gives a simple cycle \(C\). Meeting and orientation cost \(2|C|\), remaining tails to a common endpoint at most \(B\). Since \(\sum_{4r\ge |C|}2|C|/r\le16\), this proves \hyperref[eq:17]{(17)}. By \hyperref[eq:16]{(16)}, with \(F=\|GD\|_\infty\),
\[
\|GH\|_\infty\le C_d\sum_l(l+1)d^{-l}F\le C'_d F.
\tag{18}\label{eq:18}\]

\Needspace{3.3\baselineskip}
\subsubsection{First failure}\label{unit:walks:2.2}

For fresh starts split \(D(X_i)=U_i+V_i\) by avoidance or use of the incoming edge, \(V_0=0\). The conditional mean of the next \(V\), zero on failure, is at most \((2U_i+V_i)/d\) by counting available cycle departures. Thus \(\mathbb E\sum V_i\le2\mathbb E\sum U_i/(d-1)\).

Cycles in \(U_i\) avoiding earlier sites can be followed to first failure at \(X_i\) with probability at least \(d/(d+1)\) times their weight. Such events are disjoint since the repeated target identifies \(i\). Otherwise follow a shortest arc to an earlier site, breaking ties deterministically. It produces first failure with its own weight. Distinct arcs per launch are disjoint events, leaving complementary lengths at least \(T-i\). Comparing fresh visits with \(G\) gives
\[
F\le C_d+C_d\sup_a\mathbb E_a\left[\mathbf1_{\rm repeat}\sum_{i<T}G_{[T-i,\infty)}(X_i,X_T)\right].
\tag{19}\label{eq:19}\]

\Needspace{3.3\baselineskip}
\subsubsection{A common target}\label{unit:walks:2.3}

Cutting at positions \(r/4,\ldots,3r/4\) gives \(G_{[r,2r)}(v,w)\le2A_r(v)A_r(w)/r\) by Cauchy--Schwarz. Fourfold overlap gives \(\sum_r A_r(w)^2\le4B\), and identical paths contribute \(A_r(v)^2-E_r(v)\le C_dd^{-r/4}\) by slot counting. Thus
\[
\sum_{i<T}G_{[T-i,\infty)}(X_i,w)\le C_d+C_d\left(\sum_{i<T}H(X_i)\right)^{1/2}.
\tag{20}\label{eq:20}\]
Lengths below four affect three indices. At each larger scale pair \(A_r(w)\) with \(2r^{-1}\sum_{T-i<2r} A_r(X_i)\). The diagonal costs \(O_d(d^{-r/8})\). Apply Cauchy--Schwarz over at most \(2r\) indices and then over scales at fixed \(w\).

Taking \(w=X_T\), \hyperref[eq:18]{(18)}--\hyperref[eq:20]{(20)} give \(F\le C_d(1+\sqrt F)\), proving \hyperref[eq:14]{(14)} and \hyperref[eq:T1]{(T1)}. Ordered moments give \hyperref[eq:15]{(15)}, also for fixed-radius neighborhood sums by adjacent comparison and bounded degree, with radius-dependent constants.

\Needspace{3.3\baselineskip}
\subsection{Boundary hits}\label{unit:walks:3}

For arbitrary \(S\), take \(G^S\) on its complement and let \(\Pi_b(x)\) sum simple paths first hitting \(S\) at \(b\), including trivial hits. By disjointness \(\sum_b\Pi_b(x)\le(d+1)/d\). Write \(K_{b,r}(x)\) for lengths in \([r,2r)\). For the stopped display \(Q\) from \(z\notin S\), killed also on hitting \(S\), we claim
\[
\sum_{x\notin S}G^S(z,x)\sum_b\Pi_b(x)^2\le C_d,
\tag{21}\label{eq:21}\]
\[
\mathbb E\sum_{b,r}r^{-1}\left(\sum_{x\in Q}K_{b,r}(x)\right)^2\le C_d.
\tag{22}\label{eq:22}\]

Start fresh at \(z\). Put \(w=X_T\), taking zero contributions for missing slots. Let \(p_{j,b}\) restrict \(\Pi_b(X_j)\) by the incoming port, unrestricted initially. Since \(\Pi_b(X_j)\le p_{j,b}+d^{-1}\Pi_b(X_{j-1})\), geometric convolution bounds their square sum by a constant times that of \(p\). Following each path until failure gives
\[
p_{j,b}^{(<2r)}\le C_d\mathbb E[\mathbf1_{T-j<2r}\Pi_b(w)\mid\mathcal F_j].
\tag{23}\label{eq:23}\]
Indeed distinct failure prefixes are disjoint, leaving at most \(\Pi_b(w)\) for continuations.

In \(p_{j,b}^2\) place the longer path at scale \(r\), doubling for order. Apply \hyperref[eq:23]{(23)} to the shorter. Scales one and two cost a constant since only four launches contribute per failure. Otherwise bound the longer path by \(2A_r(X_j)A_r(b)/r\). Sum in expectation as in \hyperref[eq:20]{(20)}, with \(A_r(w)\) replaced by \(\sum_b\Pi_b(w)A_r(b)\), still bounded in \(\ell^2(r)\). Apply \hyperref[eq:14]{(14)}, \(G^S\le G\) and fresh visitation comparison to obtain \hyperref[eq:21]{(21)}.

Splicing as in \hyperref[eq:16]{(16)} preserves first entrance, hence
\[
\sum_{y\notin S}G^S(x,y)K_{b,r}(y)\le2rB\Pi_b(x).
\tag{24}\label{eq:24}\]
Ordering visits and applying \hyperref[eq:24]{(24)} bounds each expected square in \hyperref[eq:22]{(22)} by \(4rB\sum_x G^S(z,x)K_{b,r}(x)\Pi_b(x)\), also from a dart. Sum using \hyperref[eq:21]{(21)}.

\Needspace{3.3\baselineskip}
\subsection{Exterior paths}\label{unit:walks:4}

For \(i<j\le t,\ r\ge2\) dyadic, let \(K^{(t)}_{ij,r}\) sum ears, simple paths between \(X_i,X_j\) of lengths in \([r,2r)\) internally outside \(P_t\). Set \(h_{i,r}(P_t)=\sum_{i<j\le t}K^{(t)}_{ij,r}\), \(Y(P_t)=\sum_{i,r}h_{i,r}(P_t)^2/r\). First returns give \(\sum_r h_{i,r}\le(d+1)/d\). Uniformly over starts,
\[
\mathbb E e^{c_d\sup_{t<T}Y(P_t)}\le C_d.
\tag{25}\label{eq:25}\]
Reversed ears avoid the incoming edge and produce first failure at earlier index \(I\), dummy for missing slots, so
\[
K^{(j)}_{ij,r}\le\Pr(I=i,\ r\le T-j<2r\mid\mathcal F_j).
\tag{26}\label{eq:26}\]
For \(f\ge0\) fixed at \(i\), expected future sum is at most \(\sqrt B\|f\|_2\) from any vertex. Ordering yields
\[
\mathbb E[(\sum_{i\le j<T} f(X_j))^2\mid\mathcal F_i]\le2B\|f\|_2^2.
\tag{27}\label{eq:27}\]

For \(f=G_{[r,2r)}(X_i,\cdot)\), either \(r\ge4,\ \|f\|_2^2\le2E_r(X_i)\), or \(\|f\|_2\le C_dd^{-r/2}\) by counting identical paths and enlarging constants at two. In the first case bound all prefix row sums by the sum in \hyperref[eq:27]{(27)} and apply \hyperref[eq:14]{(14)}. Otherwise ordering and decreasing ear entries bound the row square by \(2\sum_{i<j<T}K^{(j)}_{ij,r}\sum_{j\le k<T}f(X_k)\). The inner sum costs \(O_d(d^{-r/2})\) conditionally at \(j\). By \hyperref[eq:26]{(26)} expected total ear weight over \(i<j<T\) is at most \(r\), counting launches per failure. Summing with weights \(1/r\) gives
\[
\sup_{\rm starts}\mathbb E\sup_{t<T}Y(P_t)\le C_d.
\tag{28}\label{eq:28}\]
We also have
\[
\mathbb E[\sup_{t\le l<T}(Y(P_l)-Y(P_t))\mid\mathcal F_t]\le C_d.
\tag{29}\label{eq:29}\]
After a live step use \(S=P_t\) and suffix \(Q\) starting at \(X_{t+1}\). Ignoring \(S\) extends the suffix and adds ears, so \hyperref[eq:28]{(28)} controls new rows. Old entries decrease. New parts of old rows are bounded simultaneously by \(\sum_{x\in Q}K_{X_i,r}(x)\), whose squares are covered by \hyperref[eq:22]{(22)}. Half the mixed term is at most \(\sum_{i\le t,r}h_{i,r}(P_t)r^{-1}\sum_{t<j<T}K^{(j)}_{ij,r}\). Applying \hyperref[eq:26]{(26)} conditionally leaves only \(i=I\) and at most \(r\) launches per scale, costing at most \((d+1)/d\).

Upward jumps are bounded since rows are bounded and added entries sum to at most one by \hyperref[eq:26]{(26)}. Restart at each increase of \(2C_d\) above the previous restart value, initially zero. By \hyperref[eq:29]{(29)} conditional restart probability is at most half. Bounded overshoot proves \hyperref[eq:25]{(25)}.

\Needspace{3.3\baselineskip}
\subsection{Failure probabilities}\label{unit:walks:5}

Put \(J(x)=\sum_r b_r(x)^2/r\). For a uniform fresh start and fixed \(t\),
\[
\mathbb E[\mathbf1_{t<T}\exp(c_d\sum_{i\le t}J(X_i))]\le C_d.
\tag{30}\label{eq:30}\]

\Needspace{3.3\baselineskip}
\subsubsection{Static killing}\label{unit:walks:5.1}

Write \(m(x)=1-\deg(x)/(d+1)\), \(\lambda(x)=m(x)+D(x)\). Disjoint first returns in both orientations give \(D(x)\le(d+1)/(2d)\). Give original edges conductance \(1/(d+1)\) and edges to an added site \(\partial\) conductance \(\lambda(x)\). The walk dies with probability \(D(x)/(1+D(x))\), otherwise choosing a uniform port, with missing ports also fatal. For its probability \(h_l(x)\) of hitting \(\partial\) by step \(l\) and some integer \(M=M(d)\),
\[
b_r(x)\le C_d h_{Mr}(x).
\tag{31}\label{eq:31}\]

For unrestricted nonbacktracking walk \(Y\) on the completion in \S 1 with exit time \(\tau\), set \(W=\mathbf1_{\tau\le r}+\sum_{0\le j<\min(r,\tau)}D(Y_j)\). Then \(b_r(x)\le C_d\mathbb E\min(1,W)\). Charge \(W\ge1\) directly. Otherwise a first repeat closes a simple cycle from some \(j\). Retain only the past restriction that exit and cumulative charge one have not yet occurred. The cycle probability given this past is at most \(2D(Y_j)\). These charges sum to at most \((1+\max D)\min(1,W)\).

Lift simple random walk on the completion to a regular tree rooted above \(x\), matching children to neighbors other than the parent image. Distance has drift at least \(\gamma=(d-1)/(d+1)\) and grows by at most one per step. Thus after \(Mr\) steps with \(M\ge2/\gamma\) distance is \(\ge r\) with probability at least \(\gamma/2\). Conditionally the first \(r\) geodesic edges project to the law of \(Y\) by symmetry. The trace traverses all these edges, so exit forces killing and otherwise survival is at most \(\prod_{j<r}(1+D(Y_j))^{-1}\). Thus killing probability is at least \(c_d\min(1,W)\), proving \hyperref[eq:31]{(31)}.

\Needspace{3.3\baselineskip}
\subsubsection{Excursion energy}\label{unit:walks:5.2}

With \(f(\partial)=0\) we have
\[
\sum_x f(x)^2 J(x)\le C_d\mathcal E(f),\qquad
 \mathcal E(f)=\frac{\sum_{xy\in E}(f(x)-f(y))^2}{d+1}+\sum_x\lambda(x)f(x)^2.
\tag{32}\label{eq:32}\]
Every component has a missing port or a cycle. Start the conductance walk \(Z\) at \(\partial\), with first return \(\zeta\) and total conductances \(w_x\). Reversing one of two first-hit paths from \(x\) by detailed balance gives
\[
\sum_x w_x f(x)^2 h_l(x)^2=w_\partial\mathbb E_\partial
 \sum_{0<j<\zeta} f(Z_j)^2\mathbf1_{\{j\le l,\ \zeta-j\le l\}}.
\]
Since \(w_x=1+D(x)\ge1\) on original vertices and \(\sum_{2Mr\ge\zeta}\zeta/r\le4M\), \hyperref[eq:31]{(31)} reduces \hyperref[eq:32]{(32)} to bounding \(w_\partial\mathbb E_\partial\max_{j<\zeta}f(Z_j)^2\).

For \(g=1\) on \(A\), zero at \(\partial\), \(w_\partial\Pr_\partial(\text{hit }A\text{ before }\zeta)\le\mathcal E(g)\). Indeed the harmonic hitting probability minimizes energy by expanding the square, and its energy equals the current into \(\partial\), the stated probability times \(w_\partial\) by first-step decomposition. Take \(A_k=\{|f|\ge2^k\}\), \(g_k=\min(1,2^{1-k}(|f|-2^{k-1})_+)\), \(k\in\mathbb Z\). Edge increments of \(2^{k-1}g_k\) cover disjoint portions of the increment of \(|f|\), so \(\sum_k4^k\mathcal E(g_k)\le4\mathcal E(f)\). The squared maximum is at most \(4\sum_k4^k\mathbf1_{\{\text{hit }A_k\text{ before }\zeta\}}\), proving \hyperref[eq:32]{(32)}.

\Needspace{3.3\baselineskip}
\subsubsection{Occupation entropy}\label{unit:walks:5.3}

Let \(\rho_t\) be the reversal-invariant live subprobability in \hyperref[eq:30]{(30)}. For a probability \(\nu\) supported there put \(H_\nu=\sum\nu\log(\nu/\rho_t)\), \(f(v)^2=\sum_{i\le t}\nu(X_i=v)\), \(f\ge0\). Normalizing the exponential tilt gives \(\log\int e^F d\rho_t=\sup_\nu(\mathbb E_\nu F-H_\nu)\). Since missing probability dominates \(m\), the conditional expected remaining sum of \(m\) is at most one. Ordered moments, \hyperref[eq:15]{(15)}, H\"older and this formula imply
\[
\sum_x\lambda(x)f(x)^2\le C_d(1+H_\nu).
\tag{33}\label{eq:33}\]

Let \(W_v(p,q)\) count expected internal turns through \(v\) from port \(p\) to \(q\ne p\), with marginals \(l_v,r_v\) of mass \(a_v\). Chain rule against the full uniform slot experiment and log-sum over histories and times sharing an incoming port give \(H_\nu\ge\sum_{v,p\ne q}W_v(p,q)\log(dW_v(p,q)/l_v(p))\), also with \(r_v(q)\) by reversal. Entropy dominates squared distance of square roots for equal masses. Comparing \(l/d,r/d\) to \(W\) gives
\(\sum_{v,p\ne q}(\sqrt{l_v(p)}-\sqrt{r_v(q)})^2\le4dH_\nu\).
The bipartite port graph off the diagonal is connected since \(d+1\ge3\). Summing differences along its bounded paths controls squared deviations from the mean, hence from the quadratic mean \(\sqrt{a_v/(d+1)}\) within factor two. Across oriented edges \(uv\), \(r_u(v),l_v(u)\) differ only at endpoints, so total absolute difference is at most two, as is \(\sum_v(f(v)^2-a_v)\). Using \((\sqrt a-\sqrt b)^2\le|a-b|\) thus bounds edge energy by \(C_d(1+H_\nu)\). Equations \hyperref[eq:32]{(32)}--\hyperref[eq:33]{(33)} bound \(\mathbb E_\nu\sum_{i\le t}J(X_i)\) likewise. Apply the variational formula for \hyperref[eq:30]{(30)} with small \(c_d\).

\Needspace{3.3\baselineskip}
\subsection{Changing residual graphs}\label{unit:walks:6}

For fixed \(R\ge0\) let \(q_{i,r}\) maximize failure probability by step \(r\) in a fresh query outside an erased set \(S\), retaining slots into \(S\) as missing. All choices may depend on \(P_t\).

\begin{itemize}

\item Start at \(X_i\) excluding the predecessor, with optional initial exclusion at zero. Require \(S\) to contain all earlier sites, each erased vertex connected inside \(S\) within \(R\) steps to an earlier site.

\item Start at a neighbor \(x\notin P_t\) of \(X_i\) excluding \(X_i\). Require \(X_i\in S\), each erased vertex connected inside \(S\) within \(R\) steps to a path site.

\end{itemize}

Under the uniform start,
\[
\mathbb E[\mathbf1_{t<T}\exp(c_{d,R}\sum_{i\le t,r}q_{i,r}^2/r)]\le C_{d,R}.
\tag{34}\label{eq:34}\]
For \(F_{i,r}=b_r(X_i)+a_{i,r}\),
\[
\mathbb E[\mathbf1_{t<T}\exp(c_d\sum_{i\le t,r}F_{i,r}^2/r)]\le C_d.
\tag{35}\label{eq:35}\]
Indeed \(a_{i,r}\) sums ear weights through scale \(r\) in both directions, including nonconsecutive edges at scale one. At the later end each chord contributes its immediate repeat probability, giving exponential control by ordered moments. Their row sums are bounded, so squares obey the same estimate. Apply \hyperref[eq:25]{(25)} forward and by reversal under \(\rho_t\). Passing to cumulative sums costs a constant in squared norm with weights \(1/r\), since after dividing by \(\sqrt r\) it is convolution with \(2^{-k/2}\), \(k\ge0\), on dyadic indices. Combine with \hyperref[eq:30]{(30)} by H\"older.

For fixed dyadic \(L\ge R+2\),
\[
q_{i,r}\le C_{d,R}\sum_{k=0}^{t-i}d^{-k}F_{i+k,Lr}.
\tag{36}\label{eq:36}\]
For the first query, original missing steps and repeats cost at most \((1+1/d)b_r(X_i)\). Extend each first entrance into \(S\) by a prescribed simple route inside \(S\) to an earlier site, losing at most \(d^R\). Extensions follow \(k\) forward display edges then necessarily depart, giving an ear or nonconsecutive edge at first subsequent contact by nonreversal. Remaining continuations cost at most one since first entrance determines the extension, ensuring prefix-freeness.

For the second query prepend \(X_i\to x\) and extend entrances similarly. Prescribing these steps on disjoint failures costs at most \((d+1)d^R\). Prepending preserves original failures. On entrance paths the first display contact gives an ear or an original first return to \(X_i\) by \(Lr\). Keep full failure events even for earlier contacts. Thus \(k=0\) suffices.

Translations in \(i\) contract the weighted norm and dilation \(r\mapsto Lr\) costs \(\sqrt L\). Summing the geometric coefficients proves \hyperref[eq:34]{(34)} from \hyperref[eq:35]{(35)}. Dilation allows fixed multiples or closed cutoffs. Any fixed vertex or dart start increases path mass relative to \(\rho_t\) by at most \(n(d+1)/d\), since each live slot path has mass at most \(d^{-t}\) even summing orders. This proves \hyperref[eq:T2]{(T2)}. Taking suprema over live prefixes costs another factor \(n\) in \hyperref[eq:30]{(30)}, \hyperref[eq:34]{(34)}, \hyperref[eq:35]{(35)} by summing lengths.

%% file: a-scale.tex
\section{Simultaneous control of the two path weights}\label{sec:scale}

Use the directed walk of Section~\ref{unit:algorithm:1} and notation of Section~\ref{sec:angles}. Expectations retain original masses and average both uniform order and position unless subscript \(i\) fixes the order. All remaining-sum bounds include the current row and hold from every live prefix before ordering.

\Needspace{3.3\baselineskip}
\subsection{Sibling coefficient}\label{unit:scale:1}

The log increments of \(A,A^\vee\) are \(S_i=x+\sum_{j<i}x_j\), \(T_i=\sum_{j\ge i}x_j\), also defining bounded final increments on failure. By \hyperref[eq:A1]{(A1)}, \(x+dm=\log(dp)\) for \(m=d^{-1}\sum x_j\), independent of order. With \(a_k=\mathbb E x_{k+1}\), counting later positions and summing by parts gives
\[
2g:=2\mathbb E\sum_{j<i}x_j-(d-1)m
 =-\frac1d\sum_{k=0}^{d-2}(k+1)(d-1-k)(a_{k+1}-a_k).
\tag{1}\label{eq:1}\]
Each difference averages the log vacancy change at \(u\) on deleting \(z\), after deleting the current vertex and a uniform \(k\)-set \(S\) outside the uniform ordered slot pair \(u,z\).

\Needspace{3.3\baselineskip}
\subsection{Local derivative}\label{unit:scale:2}

Let \(J_R\) indicate possible failure within \(R\) moves. Then \(\mathbb E\sum J_R\le C_R=R(d!d)^R\) since each such window contains failure with probability at least \((d!d)^{-R}\). When \(J_R=0\), comparison with the full critical tree gives \(|X_i|+|x_i|\le\delta_R=C_d/\sqrt R\) by Section~\ref{unit:angles:4}. Set \(l_i=1\) there. Otherwise define \(l_i\) by the formula \(w_i=d\sqrt{pp_i}\) with child messages truncated \(M\ge R\) levels below each child, static orders below the first row, vacancy one on failure and \(q\) at live cutoff leaves. Recompute the parent from these children. The result satisfies \(|l_i-w_i|\le\zeta_M=C_d/\sqrt M\) by the same modulus.

\textbf{Lemma 1.} For interval products \(L_{s,t}\) of \(l\), choosing \(R\) then \(M\) sufficiently large gives, for arbitrary \(\eta>0\),
\[
\mathbb E\sup_{s\le t\le T}(W_{s,t}-L_{s,t})_+\le\eta.
\tag{2}\label{eq:2}\]
Both \(\sup W\) and \(\sup L\) have uniformly bounded moments below two. Indeed \(\mathbb E_i l_i^2\le1\), \(1-\mathbb E_i l_i\le C(1-\mathbb E_i l_i^2)\) by Section~\ref{sec:angles} Lemma 1. The expected total slot variance is \(O(1+C_R\zeta_M^2)\) by comparison with \(w\). Taking \(C_R\zeta_M^2\le1\), the maximal drift proof of Section~\ref{sec:angles} Theorem 2 applies unchanged.

Let \(\phi_a\) compose \(u\) of Section~\ref{unit:angles:4} with the square continued by its tangent beyond \(a\). Its size and Lipschitz constant are \(O(a)\). Jensen gives nonnegative drift everywhere, at least \(c\operatorname{Var}_i x_i\) when untruncated by strong convexity. Taking \(a=C\delta_R\) and telescoping gives \(\mathbb E\sum(1-J_R)\operatorname{Var}_i w_i\le C\delta_R\) by local Lipschitz continuity. On live intervals \(\log(W/L)\) is bounded above by the sum of martingale differences \((1-J_R)(w_i-\mathbb E_i w_i)\) plus \(C\zeta_M\sum J_R\), since \(\log w\le w-1\) and live factors are bounded below. Doob's inequality bounds the expected positive maximum by \(C(\sqrt{\delta_R}+C_R\zeta_M)\). Failure kills both products. Multiply \(\sup W\) by this positive maximum capped at one to dominate the error in \hyperref[eq:2]{(2)}, then use H\"older. \hfill\(\square\)

\Needspace{3.3\baselineskip}
\subsection{Labeled absorption}\label{unit:scale:3}

Multiply continuing letter probabilities by \(l_i\). Absorb the deficit \(a=1-\mathbb E l_i\). If exactly one slot fails and its target was erased, label absorption by the first erasing departure, counting the departed vertex itself as erased. Leave other absorptions unlabeled. Let \(h,H\) be eventual absorption probabilities labeled respectively by earlier departures and this departure, setting \(h=0\) on failure. Splitting off immediately labeled mass \(a_{\rm old}\) gives
\[
h+H\le1,\qquad\mathbb E[l_i h_i]=h+H-a_{\rm old},\qquad 0\le a_{\rm old}\le a.
\tag{3}\label{eq:3}\]

Set \(B=4M+20\), choose radius \(N\) with \(D_N=\lfloor N/3\rfloor>2B+4\). At far rows (\(J_N=0\)) the forward residual ball to depth \(D_N\) is a full tree. A missing slot or extra edge would realize failure within \(2D_N+1\) moves by ordering continuations first and following any resulting cycle to repetition.

At far launch \(t\) from \(v\) to \(u\), mark the prelaunch depth-\(B\) branches rooted at all other neighbors, including erased roots. First live entry \(\sigma_t\) into their union is through depth \(B\). Outside departures could erase only outer sites, so forcing the inward route to the root then \(v\) gives failure at a site first erased by this launch, with conditional probability at least \((d!d)^{-B-1}\). Such extensions identify a unique launch. Hence summing entry indicators in expectation costs \(C_{B,d}\), also weighted by \(L_{t+1,\sigma_t}\) since the extension preserves this weight and Lemma 1 bounds its path maximum.

For fixed \(u\), child values \(h(u,S)\) for different earlier sets differ by at most the common weighted entry probability. Couple by identical letters until entry. Changed root status and records are invisible to the \(M+2\) forward steps read by the rule since \(v\) is erased. At entry the remaining probabilities differ by at most one. Thus \(E_h=\mathbb E_u\max_{S,S'}|h(u,S)-h(u,S')|\) has expected sum at most \(C_{B,d}\). Also \(E_h\) is at most the square root of nominal entry probability by stopping the supermartingale \(L_{t+1,j}^2\) at entry or failure and applying Cauchy--Schwarz.

\Needspace{3.3\baselineskip}
\subsection{Strict comparison}\label{unit:scale:4}

\textbf{Lemma 2.} Given \((1+\sqrt3)/3<\rho<1\) and \(\epsilon>0\), choose \(R,M,N\) successively large. On far rows there are predictable \(e\ge0\) with
\[
2|g|\le\rho H+e,\qquad \sup_{\rm prefixes}\mathbb E\sum_{\rm far}e\le\epsilon.
\tag{4}\label{eq:4}\]

By Bayes' rule the change in \hyperref[eq:1]{(1)} is \(\log(1+p_u\Psi(u,z)/(1-p_z))\), bounded absolutely by \((1+o_N(1))|\Psi|/(d-1)\) since both occupations before and after sibling deletion approach \(1/d\). Let \(j\) denote first live arrival time at \(z\), infinite if absent. By Section~\ref{unit:angles:3}, from the specified child
\[
|\Psi|\le\mathbb E[\mathbf1_{\{j<T\}} W_{t+1,j}\sqrt{p_j/p_u}].
\tag{5}\label{eq:5}\]
Replacing \(W\) by \(L\) costs at most \(C_d\eta\) in expected total. Indeed each prescribed launch has probability at least \(1/(d!d)\), and forcing one more step from \(z\) back to \(v\) uniquely identifies the launch by failure. Apply \hyperref[eq:2]{(2)} to the resulting interval.

Clean arrivals enter the \(z\) tree first and immediately follow the inward route. Otherwise the simple path from entry must leave the regular ball, taking at least \(h=D_N-B-2\) steps. Its conditional probability is \(O_d(1/N)\) since splitting at the first \(h\) cuts gives \(hG_{[h,\infty)}(y,z)\le\sum_xG(y,x)G(x,z)\le C_d\) by Section~\ref{sec:walks} \hyperref[eq:T1]{(T1)}. Thus total unclean probability costs \(O_{B,d}(1/N)\) by \S 3. Force the same final failure and apply H\"older with the \(3/2\)-moment of \(\sup L\) to get weighted cost \(O_{B,d}(N^{-1/3})\). Use these conditional error bounds in \(e\).

For \(z\) later than \(u\), the clean mass \(C_{uz}=\mathbb E[\mathbf1_{\rm clean} L_{t+1,j}]\) from the child is independent of \(S\) by \S 3, since even during approach other roots remain invisible. For \(z\) earlier, stop one step sooner at its neighbor. The mass is exactly \(d C_{uz}\). Until reaching depth \(m_0=R+M+2\) from \(z\), weights coincide, though outer erasures may change them from one. Thereafter \(m_0+M+2<B\), and inward-route erasures lie behind the incoming edge. Only the obstruction (\(v\) or \(z\)) is visible. Regular side branches give vacancy \(q\), independently of order, so inward weights depend only on distance to obstruction, equaling one above \(R\) by the definition of \(J_R\). Distances run from \(m_0+1\) or \(m_0\) down to two. The extra distance \(m_0+1\) contributes weight one. Products coincide and the omitted slot has probability \(1/d\).

Both endpoints have one missing slot labeled by the launch, truncated occupancy \(p_e=\lambda_c q^{d-1}/(1+\lambda_c q^{d-1})\), absorption \(1-qr\) for \(r=\sqrt{dp_e}\), and true occupancy \(p_e+o_M(1)\). With \(\bar C\) the ordered pair average, coefficients in \hyperref[eq:1]{(1)} sum absolutely to \((d^2-1)/6\). First entries for different roots are disjoint and each relative order has probability half. Thus
\[
2|g|\le\frac{(d^2-1)(r+o(1))}{6(d-1)}\bar C+e,\qquad
 H\ge(1-qr)(d-1)\frac{1+d}{2}\bar C.
\]
The limiting ratio \((\sqrt{d^2-d+1}+d-1)/(3(d-1))<\rho\) proves \hyperref[eq:4]{(4)}, taking \(N\) large after fixing \(B\). \hfill\(\square\)

\Needspace{3.3\baselineskip}
\subsection{Local balancing}\label{unit:scale:5}

\textbf{Theorem 3.} For fixed \(d\) there are positive rational fixed-radius factors \(b_i^*\), bounded above and away from zero, equal to one on far rows and failed moves, such that with \(D_t^*\) their product over departures before \(t\), for some \(p_0>2\)
\[
\mathbb E\max_{t\le T}\{(D_t^* A_t)^{p_0}+(A_t^\vee/D_t^*)^{p_0}\}\le C_d.
\tag{6}\label{eq:6}\]

Correct \(S_i,T_i\) by the increments of \(c_\pm(x)=\frac14\log(dp)\pm x/2\) respectively, obtaining \(U_i^\pm\) with sum \(\log w_i\) on live moves. At nonfar live moves approximate
\[
\log b_i^*\simeq(U_i^--U_i^+)/2
 =\tfrac12(\sum_{j>i}x_j-\sum_{j<i}x_j)
\]
within fixed \(\xi\le1\). Fixed-depth truncation by \S 2 and rational rounding suffice, reading one extra layer to detect past erasures. For either sign put \(Z=\exp(p_1(U_i^\pm\pm\log b_i^*))\), zero on failure, with \(p_1>2\) close to two.

Take \(\rho<\alpha<1\) as in Lemma 2, \(0<\beta<1-\alpha\), \(F(h)=1-\alpha h-\beta h^2\), \(f_0=F(1)\). For large \(K\) then small \(\delta\), put \(\phi=\phi_\delta\), \(Q=F(h)-K\phi(x)\in[f_0/2,1]\). We show for arbitrarily small \(\epsilon'>0\) with predictable nonnegative errors
\[
\mathbb E[ZQ_i]\le Q+e'_t,\qquad
 \sup_{\rm prefixes}\mathbb E\sum_{t<T}e'_t\le\epsilon'.
\tag{7}\label{eq:7}\]

Write \(D=1-\mathbb E w_i\). By Section~\ref{sec:angles} Lemma 1, \(X^2+\mathbb E[X_i^2+(w_i-1)^2]\le CD\). Thus \(\mathbb E[w_i\phi(x_i)]\ge\mathbb E\phi(x_i)-C\delta D\) by subtracting \(\phi(x)\) against \(w_i-1\) and using Cauchy--Schwarz. Augment the \(l\)-law with values one and zero of masses \(a_{\rm old},a-a_{\rm old}\). Its mean is \(h+H\) by \hyperref[eq:3]{(3)}. Expanding the quadratic about \(h\) gives
\[
\mathbb E[l_iF(h_i)]\le F(h)-\alpha H-\beta\mathbb E[l_i(h_i-h)^2]-f_0a.
\]
On \(J_R=1\) replacing \(l_i\) on the left by \(w_i\) and \(a\) by \(D\) costs \(2\zeta_M\). Otherwise \(l_i=1\) and for large \(R\) the square is untruncated. With \(v=\mathbb E(x_i-m)^2\), \(B_h=\mathbb E(h_i-h)^2\),
\[
\mathbb E\phi(x_i)\ge\phi(x)+cv,\qquad
 \mathbb E F(h_i)\le F(h)-\alpha H-\beta B_h.
\tag{8}\label{eq:8}\]
Inserting \(w_i\) in the latter costs at most \(-f_0D+C\sqrt{vB_h}\) since \(\operatorname{Var}w_i\le Cv\). Absorb the cross term by \(\beta B_h/2+C'v\). Choosing \(Kc>C'\), \(CK\delta<f_0/2\) therefore gives on nonfar rows
\[
\mathbb E[w_iQ_i]\le Q-\tfrac12(f_0D+\beta\mathbb E[l_i(h_i-h)^2])+2\zeta_M J_R.
\]

This reserve allows \(p_1=2+2s\) with fixed small \(s>0\). Indeed \(Z=w_i^{1+s}+O(\xi)\), and \(b(w)=w^{1+s}-w\) satisfies \(|b-s(w-1)|\le Cs(w-1)^2\), \(|b|\le Cs\sqrt w\,|w-1|\) by Taylor near one and boundedness of \(\sqrt w\log w\) elsewhere on \([0,d]\). Thus \(|\mathbb E b|\le CsD\). Pairing with \(Q_i-Q\) by Cauchy--Schwarz costs
\(Cs(K\delta D+\sqrt{D\,\mathbb E w_i(h_i-h)^2})\). Since \(w_i\le d l_i+\zeta_M J_R\), the reserve absorbs this up to \(C\zeta_M J_R\).

On far rows, uniformly for \(2\le p_1\le 2+\tau<3\),
\[
\begin{aligned}
 \mathbb E Z&\le 1\pm p_1g-cm^2+Cv,\qquad |\mathbb E Z-1|\le C(|g|+m^2+v),\\
 Z&=1\pm p_1(i-(d+1)/2)m+R_i,\qquad \|R_i\|_2\le C(\sqrt v+m^2).
 \end{aligned}
\tag{9}\label{eq:9}\]
Indeed for constant children \(m\), \(x=-m-(d-1)m^2/2+O(|m|^3)\). Since \(c_\pm'(0)=(3-d)/4,-(d+1)/4\) respectively and \(x^2=m^2+O(|m|^3)\), the mean corrected increment is \((d+1)(x+m)/4+O(|m|^3)\) with linear part before averaging \(\pm(i-(d+1)/2)m\). The index variance \((d^2-1)/12\) gives quadratic mean exponential coefficient \(p_1(d^2-1)(p_1-3)/24<0\). Deviations \(x_j-m\) preserve the parent. Their linear contribution at zero averages to \(\pm p_1g\) by \hyperref[eq:1]{(1)}, with bounded Hessians costing \(O(v+|m|\sqrt v)\), absorbed by \(Cv\) and a fraction of the quadratic loss. Lipschitz continuity gives the remainder bound.

Pair \(Z-1\) with \(F(h_i)-F(h)\). Since position is independent of selected \(u\), subtracting \(F(h(u,\varnothing))\) against the centered index costs \(C|m|E_h\) for the remaining pairing. The remainder costs \(C(\sqrt v+m^2)\sqrt{B_h}\le\beta B_h+C'(v+m^4)\). Thus \hyperref[eq:8]{(8)}--\hyperref[eq:9]{(9)} yield
\[
\mathbb E[ZF(h_i)]\le F(h)-\alpha H+p_1|g|-c'm^2+C'v+C\delta_N E_h .
\tag{10}\label{eq:10}\]
Subtracting \(\phi(m)\) against \(Z-1\) similarly gives \(\mathbb E[Z\phi(x_i)]\ge\phi(x)+cv-C\delta(|g|+m^2+v)\) since \(\|Z-1\|_2\le C(|m|+\sqrt v)\). Choose \(K\) large for both variance costs, then \(\delta,\tau\) small preserving the quadratic losses and \((2+\tau+CK\delta)\rho/2<\alpha\). By \hyperref[eq:4]{(4)} the far error is \(C(e+\delta_N E_h)\).

Fix \(s\) sufficiently small with \(2s\le\tau\), then \(2<p_0<p_2<p_1\). Obtain \hyperref[eq:7]{(7)} by Lemma 2 taking \(R\) large for \hyperref[eq:8]{(8)}, \(M\) large for \(\zeta_M C_R\), then \(N\) large for \(\delta_N C_{B,d}\), finally \(\xi C_N\) small. Require \(4p_2\epsilon'<f_0(p_1-p_2)\). As in Section~\ref{unit:angles:3}, \(\mathbb E(\sum e_j^\prime)^k\le k!(\epsilon^\prime)^k\). Hence \(\mathbb E\exp(2p_2\sum e'_j/[f_0(p_1-p_2)])\le2\). By \hyperref[eq:7]{(7)} and \(Q+e_t^\prime\le Q\exp(2e_t^\prime/f_0)\),
\(Q_t\prod_{j<t}Z_j\exp(-2\sum_{j<t}e'_j/f_0)\)
is a nonnegative supermartingale. At any stopping time through \(T\), H\"older with exponent \(p_1/p_2\) removes the exponential using this bound, giving bounded \(p_2\)-moments of both live factors since corrections telescope and are bounded. Stop at first live crossing and integrate the inverse-\(p_2\) tail at power \(p_0\). The failed step costs a constant. \hfill\(\square\)

\Needspace{3.3\baselineskip}
\subsection{Order-independent damping}\label{unit:scale:6}

For fixed integers \(r\ge N,b\ge1\), let \(J_s^b\) indicate possible bare failure within \(r+1\) moves. Use rational upper cycle sums \(D(v)\le D^+(v)\le\min(1,D(v)+1/(n+1))\) on the initial induced graph from Section~\ref{unit:algorithm:3}. Put
\[
R_t=\sum_{s<t}(D^+(v_s)+J_s^b),\quad
 g_s=(1-D^+(v_s)/2)^b2^{-bJ_s^b},\quad U_t=\prod_{s<t}g_s .
\tag{11}\label{eq:11}\]
This is a contact product known before ordering by fixed-radius past reads. Each marked window has bare failure probability at least \(d^{-r-1}\), giving a uniform conditional remaining-count bound as in \S 2 and hence an exponential moment. Together with Section~\ref{sec:walks} \hyperref[eq:15]{(15)} and rounding costing at most one, this gives a positive exponential moment for \(R_T\), also on live prefixes of bare paths. Thus \(\mathbb E\max_{t\le T}U_t^{-a}\le C\) for some \(a>0\), since \(bR_t/2\le-\log U_t\le bR_t\). Also \(J_N\le J_s^b\). A failure on an erased unvisited neighbor extends by one nonreverse step to its already visited eraser. Hence \(|\log D_t^*|\le CR_t\). For \(b\ge2C\), \hyperref[eq:6]{(6)} yields
\[
\mathbb E\max_{t\le T}\{(U_t A_t)^{p_0}+(U_t A_t^\vee)^{p_0}\}\le C .
\tag{12}\label{eq:12}\]
Increasing \(b\) absorbs any fixed exponential of \(R_t\) multiplying a positive power of \(U_t\).

%% file: a-clocks.tex
\section{Exterior covariances along a stopped path}\label{sec:clocks}

\Needspace{3.3\baselineskip}
\subsection{Geometry and statements}\label{unit:clocks:1}

Fix \(d\ge2,\ \lambda_c=d^d/(d-1)^{d+1}\) and maximum degree \(d+1\). Use the bare law (Section~\ref{sec:algorithm}) through first failed arrival \(T\), with \(\mathcal F_j\) known on arrival at \(v_j\). Write \(G_l\) for the matrix counting simple paths of length \(l\) with weight \(d^{-l}\), \(G=\sum_{l\ge0}G_l\), \(D(x)=\sum_{C\ni x}d^{-|C|}\) over unoriented simple cycles. By Section~\ref{sec:walks} \hyperref[eq:T1]{(T1)},
\[
\sup_x\sum_y G(x,y)^2\le C,\qquad
 \sup_x(GD)(x)\le C.
\tag{C1}\label{eq:C1}\]
Consequently independent stopped walks have bounded intersection moments. For ordered distinct common sites use the two visit orders, bounding each path probability by successive Green entries. Their product sums to \(C^k\) by Cauchy--Schwarz and iterated \hyperref[eq:C1]{(C1)}, with at most \((k!)^2\) orders. Splitting paths gives \(hG_{\ge h}\le G^2\le C\) entrywise. Also \(GG_{\le h}\le C(h+1)G\). Splice at the first common vertex along the first path, paying \hyperref[eq:C1]{(C1)} for both tails to the middle vertex and allowing \(h+1\) splice positions. Neighboring start rows compare within constants with cutoff increased by one, by prepending the edge or summing out the prefix to the new start.

A graph superscript restricts paths to that graph. Delete a prefix \(P\), leaving exterior \(H\) with roots \(X=N(P)\setminus P\), \(B_i=N_H[i]\). On induced \(K\subseteq H\) with fields \(a\in[0,\lambda_c]\), allowing a small fixed increase at roots, put \(N(x,y)=\operatorname{Cov}(\sigma_x,\sigma_y)/(a_xa_y)=\partial_{a_x}\partial_{a_y}\log Z_K(a)\) for distinct sites, extending by continuity at zero fields and using zero for absent sites. We prove
\[
\sum_{i\in X,x\in B_i}\sup\sum_{j\ne i,y\in B_j\setminus\{x\}}|N(x,y)|^2\le CZ,
 \qquad \mathbb E e^{cZ}\le(2n+2)^C
\]
with one model per row, \(Z\ge1\). For every matching \(\mathcal M\) of roots use critical fields except for changes, deletions and feasible occupied pins at roots, separately per pair. Uniformly,
\[
\sum_{ij\in\mathcal M}\sup |N(i,j)|
 \le C\left(Z+\sum_{ij\in\mathcal M}G^H(i,j)\right).
\tag{C2}\label{eq:C2}\]
In the exterior deleting through \(v_j\), let \(B_j^*\) maximize \(|N|\) for distinct surviving children under these choices (empty maximum zero). For any \(A>0\), there exist fixed \(r,C_A\) giving, with \(J_j^b(r)\) indicating possible failure within \(r\) moves,
\[
\mathbb E\max_{u\le T}
 \exp\left(A\sum_{j<u}B_j^*
 -C_A\sum_{j<u}\left(D(v_j)+J_j^b(r)\right)\right)\le C_A .
\tag{C3}\label{eq:C3}\]

For nonnegative arrival costs zero from failure onward set \(\|Y\|_*=\sup_{\mathcal F_h}\mathbb E[\sum_{j\ge h}Y_j\mid\mathcal F_h]\). Ordering indices and conditioning successively gives moments \(k!\|Y\|_*^k\) as upper bounds. Thus polynomially many uniformly bounded norms give one charge \(Z\) bounding their sums by exponential union bound. We have \(\|f(v_j)\|_*\le C\|f\|_G=C\sup_x(Gf)(x)\), also on fixed neighborhoods by neighbor comparison. For fresh unrestricted failure probability \(b_h\) by step \(h\),
\[
\begin{aligned}
 \sum_{i\in X,x}G_{\le w}(i,x)b_h(x)&\le C(w+1)(h+1) Z,\\
 \sum_{i\in X,x}G^H_{\le w}(i,x)
 \sum_{y\in X\setminus\{i\}}G^H_{\le h}(x,y)
 &\le C(w+h+2)^2 Z.
 \end{aligned}
\tag{C4}\label{eq:C4}\]
These hold also for one current child in changing exteriors in cost norm without \(Z\). Indeed \(b_h\le CG_{\le h}(m+D)\) by first missing step or completed cycle, with missing fraction \(m\) satisfying \(Gm\le C\) by counting that step. Splice twice. For the second splice at cost \(C(h+1)\), append incident pivot edges and launch from the later pivot (current pivot for changing exteriors). Each extension determines both roots up to reversal and gives first failure within \(w+h+2\) steps. Its conditional probability forecast summed over launches has norm at most this horizon by counting departures before failure. Likewise total \(G^H(i,j)\) for distinct roots at any fixed assigned pivot index difference costs \(CZ\), since the first repeat identifies at most one launch at that difference. Initial forbidden directions cost a constant by unrestricted first return. Horizons cap at \(n+1\).

\Needspace{3.3\baselineskip}
\subsection{Occupied-site clocks and angular products}\label{unit:clocks:2}

Give occupied observed sites independent rate-one clocks. An announcement fixes occupation there and vacancy at neighbors. Silence through \(t\) multiplies available observed activities by \(e^{-t}\). Observed \(z\) announces at its available occupancy \(p_t(z)\), zero when unavailable. Posterior means are martingales with jumps \(\operatorname{Cov}_t(f,\sigma_z)/p_t(z)\) by conditioning. Drift equals between-jump derivative plus rate-weighted jumps since multiple announcements in \(dt\) have probability \(O_n(dt^2)\).

Successive vacancy conditions give \(p/(1-p)=a\prod_i(1-p_i)\) with children after deleting parent and earlier neighbors, missing entries zero. Thus \(p\asymp a\) for bounded activities. In angles \(y=\operatorname{artanh}\sqrt p\), \(\partial_{y_i}y=-\sqrt{pp_i}\). On noninitial rows with uniform \(d\) slots, under all-site discount, some \(p_*>2,h>0\) give
\[
\mathbb E_i\left(e^{h\min(t,1)}d\sqrt{p p_i}\right)^{p_*}\le1.
\tag{C5}\label{eq:C5}\]
\textbf{Deficit \((\mathrm{C5}^{+})\).} Put \(w_i=d\sqrt{pp_i}\), \(S_b=\mathbb E_i w_i^b\), \(L=\sum_i(p_i-1/d)^2\). For arbitrary children in \([0,1]^d\) and untilted parent \(a\le\lambda_c\), \(1-S_2\ge c_0 L,\ c_0=1/(4d^2\lambda_c)\). By monotonicity take \(a=\lambda_c\). With \(U=\prod(1-p_i)^{-1}\), the deficit times \(U+\lambda_c\) equals \(U+\lambda_c(1-d\sum p_i)\), zero with zero gradient at uniform critical inputs, Hessian \(U D(I+\mathbf1\mathbf1^\top)D\succeq I\), \(D_{ii}=(1-p_i)^{-1}\) diagonal. This suffices for \(U\le(2d^2-1)\lambda_c\), otherwise deficit exceeds \(1/2\). Extend continuously. For \(2\le b\le3\), \(\partial_b S_b\) at critical activity is bounded, smooth near equality with vanishing value and gradient, hence \(O(L)\). Thus \(1-S_b\ge c_0 L/2\) up to \(p_*\), also controlling squared angular distance on compact angle intervals by secant slopes. Full rows require the untilted parent since \(S_2>1\) at uniform critical inputs for \(a>\lambda_c\). Missing children permit a small parent increase by strict slack, covering roots. Discount decreases \(w_i\) by the required exponential factor by log differentiation.

Use one ordered descent per source for all lengths and targets. Its inflated product of \hyperref[eq:C5]{(C5)} weights to power \(p_*\) is a supermartingale after the bounded initial step, zero on failure. Thus prefix-free bare mass \(b\) costs \(Cb^\beta,\ \beta=1-1/p_*\), by H\"older. Maximal products have every smaller moment by first crossing. Let \(M_l\) sum inflated products against nominal \(d^{-l}\). Cauchy--Schwarz gives \(|M_l f|^2\le CG_l(|f|^2)\), hence bounded \(2,\infty\) operator norms even mixing histories per row. All lengths together give bounded Euclidean rows, since their squared norm costs two independent maximal products times intersection size in expectation. Apply H\"older and \S 1.

Differentiating log odds in target log activity gives covariance as initial variance times the sum over descents of \((-1)^l\prod_{j=1}^l p_j\). For \(N\) remove endpoints by comparability. Interior probabilities multiply to at most the interior angular derivative product. Positive angular mass visiting a fixed neighborhood of \(X\) sums to \(O(1)\). Along a bounded nonreversing route to a root each slot carries fraction \(\ge1/(2d)\) or the row loses fraction \(1/(8d)\) by \(2(1-S_1)\ge\mathbb E(1-w_i)^2\). Noninitial root rows miss a slot. These bounded-step losses telescope with bounded multiplicity. For initially reversing routes assign visits back along the descent while coincident, with bounded multiplicity and no mass increase. Applying this to penultimate sites proves bounded absolute \(N\) sums into that neighborhood and conversely by symmetry.

For bounded local functions there with bounded support multiplicity, announcement jumps restricted there have bounded column sums. Tilt by \(e^{bf}\). Jump equals \(1-p_z\) times the log odds derivative at \(z\) in \(b\) at zero. Outside the support the flip ratio is unchanged, so descend with common orders until first entrance, where derivative is a bounded conditional mean difference. Sum by the visit bound. For rows expand in vacancy events and impose vacancies successively. Each changes \(p_z\) by covariance divided by vacancy, hence after division by original \(p_z\) costs \(C|N(x,z)|\) outside the support, with common intermediate model for all targets. This proves bounded absolute jump row sums as well. For a centered unit Euclidean combination the posterior mean thus has bounded jumps and squared jump rate \(\le Ce^{-t}\) by the operator norm and rate bound. Its exponential at either sign of a fixed small parameter has relative drift \(\le Ce^{-t}\) by Taylor, so all fixed moments are bounded at full revelation.

\Needspace{3.3\baselineskip}
\subsection{Dyadic rows}\label{unit:clocks:3}

For dyadic \(s\ge1\) put \(q_s(x)=s^{-1}\sup\|\sum_{s\le l<2s}M_l(x,\cdot)\|_2^2\) over all \S 2 queries on the original graph, common across lengths. For arbitrary large \(A\) choose \(M\) so
\[
V_s(x)=q_s(x)\mathbf1_{\{q_s(x)\ge M s^{-A}\}},
 \qquad V=\sum_s V_s,\qquad \|V\|_G\le C_A.
\tag{C6}\label{eq:C6}\]
Moreover \(V\) is approximable by cycles, meaning bounded above by \(C_\epsilon\sum_{\operatorname{dist}(x,y)\le R_\epsilon}D(y)\) plus nonnegative error of \(G\)-norm \(\le\epsilon\), for every \(\epsilon>0\).

For \(s\ge4\), \(I=[s/2,2s)\), \(P_s=G_I/s,\ u_s(x)=\|G_I(x,\cdot)\|_2^2/s,\ \eta=p_*-2\), any \(B\ge1\),
\[
q_s\le C B^2 u_s+C B^{-\eta}P_s q_{s/4}.
\tag{C7}\label{eq:C7}\]
Average over suffix lengths in \([s/4,s/2)\). For prefix products \(\le B\), incoming weights are bounded by \(B G_I\) at each fixed suffix length, so apply the suffix operator bound for induced mixtures. Otherwise enlarge to the full rectangle of prefix and suffix lengths by positivity. Under nominal prefix measure the squared product integrates to \(\le Cs B^{-\eta}\) by \hyperref[eq:C5]{(C5)}, the squared suffix row sum norm to \(\le(s/4)G_I q_{s/4}\) since each history uses one suffix descent. Cauchy--Schwarz and division by \(s(s/4)^2\) give \hyperref[eq:C7]{(C7)}.

Identical paths contribute \(O(d^{-s/2})\) to \(u_s\). The rest satisfies
\[
\sum_{s\ge4}u_s^\ne
 \le C\sum_{k\ge0}d^{-k}G_k D.
\tag{C8}\label{eq:C8}\]
After common prefix length \(k\) the first reunion along one path gives a cycle of length \(h\le4s\), with \(2h\) oriented splits, tails costing \hyperref[eq:C1]{(C1)}. Sum \(1/s\) dyadically at cost \(O(1/h)\). The right side has bounded potential and is approximable by cycles since \(GG_k\le C(k+1)G\).

Choose \(B\) large so \(CB^{-\eta}\) absorbs \(4^A\|P_s\|_\infty\) and the constant in \(GP_s\le CG\) with factor \(1/4\), then \(M\) killing scales one and two and absorbing identical terms below \(Ms^{-A}/4\). Insert \(q_{s/4}\le V_{s/4}+M(s/4)^{-A}\) and absorb on large sites. Thus \(V_s\le2CB^2u_s^\ne+2CB^{-\eta}P_s V_{s/4}\). Sum after applying \(G\) for \hyperref[eq:C6]{(C6)}. Each fixed scale is approximable by induction. With \(M\) fixed repeat for arbitrarily large \(B\) above a sufficiently large scale. The second term then sums to arbitrarily small potential and \hyperref[eq:C8]{(C8)} handles the first.

\Needspace{3.3\baselineskip}
\subsection{Changing basis}\label{unit:clocks:4}

Use all-site clocks on a fixed model with positive initial fields \(\Lambda=\operatorname{diag}(a_x)\). For posterior covariance \(C_t\) and diagonal available occupancies \(P_t\) set \(Y_t=\Lambda^{-1}C_t\Lambda^{-1},\ R_t=\Lambda^{-1}C_tP_t^{-1/2}\), inverse zero on unavailable sites. Mean jumps give drift \(-R_tR_t^\top\) for \(Y_t\) by subtracting the mean outer product from posterior second moments. Split \(R_t=R_t^s+R_t^l\) at lengths \(\le t^{-\alpha}\) versus longer, \(0<t\le\delta\le1,\ 0<\alpha<1/2\). Solve \(B'_t=B_t A_t,\ B_0=I,\ A_t=R_t^s P_t^{-1/2}\Lambda\). Since \(A_tY_t=R_t^s R_t^\top\), differentiating \(B_tY_t B_t^\top\) cancels mixed terms, giving
\[
Y_0=\mathbb E[B_\delta Y_\delta B_\delta^\top]
 +\int_0^\delta\mathbb E\left[
 (B_t R_t^l)(B_t R_t^l)^\top-(B_t R_t^s)(B_t R_t^s)^\top\right]\,dt .
\tag{C9}\label{eq:C9}\]
For length \(m\) ending at \(z\), \(W=d^{-m}\prod_{0<j<m}d p_j\), \S 2 gives bounds up to constants
\[
\begin{array}{c|ccc}
 &R_t&A_t&Y_t\\ \hline
 m>0&\sqrt{a_z}\,W&a_z W&W\\
 m=0&a_z^{-1/2}&1&a_z^{-1}.
 \end{array}
\tag{C10}\label{eq:C10}\]
Off-diagonal products always have a positive piece entering the common endpoint, canceling any negative powers. Use \(CW\) per piece henceforth. Omitting outer steps gives \S 2 fixed-length bounds with operator decay \(Ce^{-ctm}\). For \(s\le m<2s\) the summed row norm at \(x\) is bounded by
\[
C e^{-cts}\sqrt{s V_s'(x)}\quad\hbox{on large rows},
 \qquad C_J e^{-cts}s^{-J}\quad\hbox{otherwise}.
\tag{C11}\label{eq:C11}\]
Indeed for \(s\ge4\) set \(V_s'(x)=\sum_{y\sim x}(V_{s/2}(y)+V_s(y))\), large when positive. Apply \hyperref[eq:C6]{(C6)} on interior edges and bounded adjacency for the last step. Positive \(V_s'\ge Ms^{-A}\) absorbs subthreshold terms up to constants. Take \(A>2J+2\), counting smaller scales as small. Thus \(V'=\sum V_s'\) retains bounded potential and cycle approximation.

Expand \(B_t\) into ordered prefixes \(A_{t_1}\cdots A_{t_k}\) integrated over \(0<t_1<\cdots<t_k<t\). Its positive majorant \(\widetilde B_t\) satisfies
\[
\|\widetilde B_t\|_{2\to2}+\|\widetilde B_t\|_{\infty\to\infty}\le C,\qquad
 (\widetilde B_t f)^2\le T(f^2),\qquad G T\le C G .
\tag{C12}\label{eq:C12}\]
Exponentiate the integrable operator bound \(Ct^{-\alpha}\). Squared action of each piece is dominated by \(Q_t=Ct^{-\alpha}G_{\le t^{-\alpha}}\) by Cauchy--Schwarz over lengths. Thus take \(T\) equal to \(e^\delta\) times the ordered series of \(Q\) through \(\delta\) by integral Cauchy--Schwarz. Since \(GQ_t\le Ct^{-2\alpha}G\), truncating counts and excluding small times loses arbitrarily little potential, so finite range approximation shows \(T\) preserves cycle approximation. For any selection \(R_t^{l,+}\) of long blocks on large starting rows, even using positive majorants,
\[
\int_0^\delta\|(B_t R_t^{l,+})(v,\cdot)\|_2^2\,dt
 \le C (T V')(v).
\tag{C13}\label{eq:C13}\]
Apply \hyperref[eq:C12]{(C12)} columnwise then \hyperref[eq:C11]{(C11)}. The integrated dyadic kernel \(\sqrt{rs}/(r+s)\) has bounded row sums.

\Needspace{3.3\baselineskip}
\subsection{Squared rows}\label{unit:clocks:5}

For a fixed neighborhood \(\mathcal B\) of \(X\),
\[
\int_0^\delta \mathbb E\|(B_tR_t^l)^\top f\|_2^2\,dt\le C\|f\|_2^2,
 \qquad \operatorname{supp}f\subseteq\mathcal B .
\tag{C14}\label{eq:C14}\]
First replace \(B_tR_t^l\) by off-diagonal \(R_t^o\). The off-diagonal part of \(\int_0^\delta\mathbb E R_tR_t^\top dt=Y_0-\mathbb E Y_\delta\) restricted to \(\mathcal B\) has bounded operator norm by \S 2. Removing cross terms with the diagonal preserves this since \(R_t^o(v,z)R_t(z,z)=Y_t(v,z)(1-p_t(z))\). Diagonals of \(R_t^o(R_t^o)^\top\) are bounded by \S 2 all-length rows after omitting endpoint steps. Now \(\|R_t^o-R_t^l\|\le Ct^{-\alpha},\ \|R_t^l\|\le C/t,\ \|B_t-I\|\le Ct^{1-\alpha}\) by length summation and ordered integration. Thus the difference is square integrable in operator norm. Restricting only the source of the long product in \hyperref[eq:C9]{(C9)} to large rows therefore costs \(C(TV')(v)\) in squared row norm by duality and \hyperref[eq:C13]{(C13)}--\hyperref[eq:C14]{(C14)}.

For remaining off-diagonal entries let \(D_r(v,x)\) sum positive bounds including integrations, grouped by least dyadic \(r\ge\max(1+k+L,b)\), where \(k,L\) are total prefix count and length, \(b\) the larger dyadic main scale (zero length counts as one, terminal term uses \(Y_\delta\) and trivial arm). With \(p'=1/\beta<2\),
\[
D_r(v,x)\le C_{J_0} r^{-J_0},\qquad
 D_r(v,x)^{p'}\le C_{J_0} r^{D_0}G^H_{\le10r}(v,x).
\tag{C15}\label{eq:C15}\]
For fixed lengths and times the \(p_*\)-moment of interior products against nominal weights costs \(C^{k+2}\) by \hyperref[eq:C5]{(C5)} dropping endpoint matching. Matched nominal mass costs \(C^{k+2}(1+r)^2\prod_{\rm prefix}(1+l_j)G_{\le10r}^H(v,x)\) by reversing one arm and splicing successively. Apply H\"older, sum main lengths at cost \(O(r^2)\), and use
\[
\sum_{k\ge0}\int_{0<t_1<\cdots<t_k<\delta}
 C^k\prod_j\left(\sum_{l\le t_j^{-\alpha}}(1+l)^D\right)\,d\mathbf t
 \le \exp\left(C'\int_0^\delta u^{-\alpha(D+1)}du\right).
\tag{C16}\label{eq:C16}\]
Here symmetry of the time integrand yields the factorial. Taking \(D=1\) gives \(D_0=6\).

Choose \(J_0(2-p')>D_0+10\), then \(1/\alpha>J_0+8\). For \(1+k+L>r/2\) use \(J_0+5\) moments in \hyperref[eq:C16]{(C16)}, since \(1+L\le\prod(1+l_j)\), absorbing count powers in \(C^{k+1}\). Otherwise \(b\asymp r\). Terminal time gives exponential decay, two short pieces require \(t\le b^{-1/\alpha}\). For two long pieces either \(bt\ge\sqrt b\) or both scales exceed \(b^{\alpha/2}/2\), so use the small source maximum in \hyperref[eq:C11]{(C11)} against opposite row sum with \(J\alpha/2>J_0+8\). This covers quadratic length costs and proves \hyperref[eq:C15]{(C15)}.

Using \((\sum D_r)^2\le C\sum r D_r^{p'}D_r^{2-p'}\) gives \(C\sum r^{-8}G_{\le10r}^H(v,x)\). Sum by neighbor comparison and \hyperref[eq:C4]{(C4)} with \(w=0\). Large-source costs sum to a charge by \hyperref[eq:C12]{(C12)} and \S 1, proving the squared assertion with independent row choices. Before deleting the current pivot, its squared row to other roots likewise has bounded cost norm since each such path extends to first failure in one step.

\Needspace{3.3\baselineskip}
\subsection{Prescribed products}\label{unit:clocks:6}

In an all-site experiment on \(H\) with positive activities at most critical (small increase allowed at deficient sites), take \(S\ge2,\ R_0=\lceil200\log_d(2S)\rceil\). Prescribe at most \(S\) pivots with pairwise distance at least \(\min(|i-j|,8R_0)\) in list order. Their \(8R_0\)-balls are trees. Inside them degree and activity are \(d+1,\lambda_c\) except on a bounded set \(F\) disjoint from pivots. Divide into \(g\) consecutive path segments. For each pivot \(v\) delete its predecessor \(u_v\) (any neighbor at segment starts) from the available graph \(H_t\), writing \(p_v(t)\) for its resulting occupancy, zero when unavailable. Suppose \(\sum_v|p_v(0)-1/d|\le C_0\). For prescribed times \(0\le t_v\le t_0\) constant per segment, with fixed sufficiently small \(t_0\),
\[
\mathbb E\prod_v (d p_v(t_v))^2
 \le C^{g+1}\exp\left(-c\sum_v t_v\right).
\tag{C17}\label{eq:C17}\]
Squared angular products \(\prod d^2 p_v(t_v)p_w(t_w)\) over successive segment edges satisfy the same bound since half endpoint exponents cost a constant per segment by comparability.

\Needspace{3.3\baselineskip}
\subsubsection{Local drift}\label{unit:clocks:6.1}

At time \(s\) keep \(m\) pivots active where \(s<t_v\), freezing others at their times. Kill the product if a required pivot becomes unavailable before observation. In \(K_v=H_s-u_v\) write \(p_z^v\) for occupancy, \(U_v(z)=\operatorname{Cov}_{K_v}(\sigma_v,\sigma_z)/(p_v(s)p_z^v)\), zero off graph. Between jumps the log derivative of \(p_v\) is \(-\sum_z p_z^v U_v(z)\) by activity differentiation. With \(a=2\), an announcement at \(z\) multiplies the product by \(J_z=\prod_v(1+U_v(z))^a\) by conditioning, except \(J_z=0\) within distance one of active pivots, including excluded predecessors. Using only active pivots, relative drift is
\[
\mathcal L_s=
 \sum_z p_s(z)\left(J_z-1-a\sum_v U_v(z)\right)
 +a\sum_{v,z}(p_s(z)-p_z^v)U_v(z).
\tag{C18}\label{eq:C18}\]
By \S 2 normalized path bounds and vacancy conditioning at \(u_v\),
\[
\|U_v\|_2+\|p_s-p^v\|_2\le C.
\tag{C19}\label{eq:C19}\]
Indeed off-diagonal \(U_v\) costs \(C|N|\), and diagonal is bounded. For lengths \(\ge r,\ r\le4R_0\), nominal mass to one target costs \(Cd^{-r/2}\) by splitting at \(r\) using tree uniqueness and \hyperref[eq:C1]{(C1)}. Thus the weighted contribution is \(O(d^{-\beta r/2})\) by first-hit H\"older. At fixed length \(l\ge r\) endpointwise Cauchy--Schwarz followed by \hyperref[eq:C5]{(C5)} bounds row norm by \(Ce^{-csl}d^{-r/4}\), summing for \(l\ge R_0,\ s\ge S^{-6}\) to \(CS^{-20}\).

At shorter lengths \(h\) each target receives at most \(Cd^{-\beta h}\) per pivot from at most \(2h+1\) pivots by separation. Thus \(A_z=\sum_v|U_v(z)|\) satisfies
\[
\sup_z A_z\le C,\qquad
 \sum_z A_z^2\le C m\quad(s\ge S^{-6}).
\tag{C20}\label{eq:C20}\]
The supremum holds even earlier, so \(J_z\le C\). Indeed short-length squared norms cost \(Cm(2h+1)d^{(1-2\beta)h}\) by overlap. Summing norms gives for \(T_z=\sum_{v:\operatorname{dist}(v,z)>R}|U_v(z)|,\ 1\le R<R_0,\ s\ge S^{-6}\),
\[
\Big(\sum_z T_z^2\Big)^{1/2}
 \le C\sqrt m\,(e^{-cR}+S^{-10}).
\tag{C21}\label{eq:C21}\]
Hence truncating \(U\) beyond \(R\) changes \hyperref[eq:C18]{(C18)} by at most
\[
C m(e^{-cR}+S^{-10}).
\tag{C22}\label{eq:C22}\]
The nonlinear remainder changes by \(CA_zT_z\) except at \(O(m)\) killing sites costing \(CT_z\), by differentiation. Apply Cauchy--Schwarz, using \hyperref[eq:C19]{(C19)} and single-pivot \hyperref[eq:C21]{(C21)} for the second sum. Earlier \(|\mathcal L_s|\le C(m^2+m)\) by \hyperref[eq:C19]{(C19)}.

\Needspace{3.3\baselineskip}
\subsubsection{Regular-tree sign}\label{unit:clocks:6.2}

Assign truncated contributions to nearest active pivot, breaking ties by list order. For a doubly infinite geodesic on the regular tree at fixed-point messages \(1/d\), the common assigned value for large fixed \(R\) satisfies
\[
b_R\le -c_*<0.
\tag{C23}\label{eq:C23}\]
Take a rooted \(d\)-ary tree depth \(2n\) with critical activities except leaves at \(1/(d-1)\). Along the first \(n\) vertices of a downward ray use squared angular product, omitting predecessor deletion at root. Initially one, it has expectation \(\le e^{-c(n-1)s}\) for small positive \(s\), by symmetry averaging rays then iterating \hyperref[eq:C5]{(C5)} with unavailable slots zero. Thus initial drift is \(\le-c(n-1)\). At zero \hyperref[eq:C22]{(C22)} costs \(Cne^{-cR}\) since unique-path estimates apply at all lengths, including half endpoint exponents. For fixed \(R\) truncated drift per vertex tends to \(b_R\) as endpoints recede, by the local comparison below. This proves \hyperref[eq:C23]{(C23)}.

Outside \(2R+2\) positions from segment ends, no other segment enters the relevant \(2R\)-ball. Assigned drift depends continuously on the radius \(2R+2\) marginal since predecessor deletion conditions on vacancy and local denominators stay bounded below in regular balls. If a fixed larger ball of radius \(D\) misses defects and announcements through radius \(D+1\), the marginal is uniformly close to the reference for large \(D\), then small \(t_0\), assuming \(R_0>D\). Indeed condition outside that ball. At zero the homogeneous angle recursion contracts error \(b\) from the fixed point to \(b-cb^3\) or less by integrating \hyperref[eq:C5]{(C5)}'s squared deficit. Extreme inward messages therefore converge within \(O(k^{-1/2})\) after \(k\) levels by reciprocal squares, trapping arbitrary boundary messages by monotonicity. Inner laws depend continuously on these finitely many inputs. For fixed \(D\) continuity over finitely many boundary constraints gives uniformity at small times, preserved by mixing.

Choose \(R,D\) large and \(t_0\) small to absorb truncation and comparison errors into half the negative drift. Only \(O(g+|F|)\) endpoint or defect exceptions remain besides \(M_s\) active pivots near past announcements within \(D+1\). Thus
\[
\mathcal L_s\le -c m+C(g+1)+C M_s+
 C S^2\mathbf1_{s<S^{-6}} .
\tag{C24}\label{eq:C24}\]
Bounded smaller \(S\) cost constants directly.

\Needspace{3.3\baselineskip}
\subsubsection{Past announcements}\label{unit:clocks:6.3}

Multiply by \(e^{P_s}\), \(P_s=C_1\sum_{(r,z):r\le s}\sum_{v:\operatorname{dist}(z,v)\le D+1}(t_v-s)_+\) over announcements. Then \(P'_s\le-C_1M_s\). Jumps cost \(O_{C_1}(t_0)\) and \(J_z\le C\), so extra relative jump drift \(\sum_z p_s(z)J_z(e^{\Delta_zP_s}-1)\le C't_0m\). Choose \(C_1\) large then shrink \(t_0\). Gronwall gives \hyperref[eq:C17]{(C17)} since both endpoint compensators vanish, initial product is at most \(e^{2dC_0}\), \(\int m=\sum t_v\), and early error integrates to \(O(1)\).

\Needspace{3.3\baselineskip}
\subsubsection{Initial test}\label{unit:clocks:6.4}

Write \(H^0\) for exterior before root changes of \hyperref[eq:C2]{(C2)}, \(E\) its roots, \(i\in E\). Assume separation in \(H^0\) and for each pivot, with sufficiently large fixed \(B,B'\),
\[
b_L(v)\le S^{-B'},\qquad
 \sum_{z\in E\setminus\{i\}}G_{\le L}^{H^0}(v,z)\le S^{-B'},
 \qquad L\ge S^B.
\tag{C25}\label{eq:C25}\]
Then \S 6 applies after omitting boundedly many pivots. Indeed defects in original radius \(8R_0+4\) give failures within \(16R_0+10\) steps, forbidden by \hyperref[eq:C25]{(C25)}, and no other root lies that close in \(H^0\). Only defects around \(i\) remain. Omit pivots within three steps of it. Through \(L/2\) cavity levels nominal obstruction probability is at most
\[
C\left(S^{-B'}+G^{H^0}(v,i)\right).
\tag{C26}\label{eq:C26}\]
Exclude the predecessor slot initially and stop on reaching any root before changing fields. A side deletion or return to excluded predecessor extends one step to a repeat, a pinned neighbor deletion to its pin, and entering the removed prefix requires reaching a root. Complete the tree to depth \(\lfloor L/2\rfloor\). Homogeneous error costs \(O(L^{-1/2})\), restoring obstructions costs the square root of \hyperref[eq:C26]{(C26)} up to constants since squared angular changes are bounded by mean child squares by \hyperref[eq:C5]{(C5)}. These sum boundedly since \(G^{H^0}(v,i)\le Cd^{-\operatorname{dist}(v,i)}+CS^{-20}\) by tree uniqueness and splitting at \(R_0\), with \(2h+1\) pivots within \(h<R_0\).

\Needspace{3.3\baselineskip}
\subsection{Erasing excursions}\label{unit:clocks:7}

Use unchanged exterior \(H\), start \(i\in X\), size bound \(S\). Fix \(A\beta>4\), then \(R=\lceil C_0\log(2S)\rceil\ge8R_0+4,\ N=\lceil S^D\rceil\) with \(C_0,D,D'\) successively large. Require
\[
b_{2N}(x)\le S^{-D'},\qquad
 \sum_{y\in X\setminus\{i\}}G^H_{\le N}(x,y)\le S^{-D'}.
\tag{C27}\label{eq:C27}\]
Regular paths pass throughout, are simple and have original distance at least \(\min(h,R)\) at separation \(h\). Failed tests \hyperref[eq:C27]{(C27)} at ends of simple paths of length \(\le S\) cost polynomial times \hyperref[eq:C4]{(C4)} by thresholding. First repeats or first distance failures of nonbacktracking paths from \(x\) cost \(C(S+1)^2d^R b_{S+R}(x)\) nominally. Append a shortest route to the witness, nonreversing since otherwise the preceding site already violated separation.

At passing \(x\), for simple paths in the original graph,
\[
\begin{aligned}
 G(x,y)&\le S^{-A}\quad\text{if }\operatorname{dist}(x,y)\ge R-2,\\
 \sum_{\pi:x\to y,\ \pi\ne\pi_0}d^{-|\pi|}&\le S^{-A}\quad
 \text{if a specified simple }\pi_0\text{ has length }\le R+1 .
 \end{aligned}
\tag{C28}\label{eq:C28}\]
Distinct pairs from \(x\) of lengths \(\le N\) to common endpoints cost \(CN b_{2N}(x)\) in total. As in \hyperref[eq:C8]{(C8)}, traversing the common prefix and divergence cycle gives first failure, with \(2N\) splits and bounded tails. For the first bound add \(Cd^{-R}\) for identical pairs and take square roots. For the second divide by \(d^{-R-1}\). Tails cost \(C/N\).

On regular descent prefixes replace each interior occupancy by its clocked marginal excluding only the predecessor. Each extra deletion lies on or adjacent to the earlier path. Unless far in \hyperref[eq:C28]{(C28)}, separation supplies a route of length \(\le R+1\) via the excluded predecessor, hence absent. Thus each deletion changes log occupancy by \(CS^{-A\beta}\) at most by \hyperref[eq:C28]{(C28)}, first-hit H\"older and vacancy conditioning with occupation comparability. The \(O(S^2)\) changes cost a constant factor, also on retained subintervals.

Use \(k\) prefix pieces of lengths \(l_j\), total \(L\), at fixed ordered times up to \(t\le\delta\le t_0\), then main length \(r\le m<2r\) at \(t\) (also allow \(m=0,r=1\)). Take \(S=2+k+L+2r\). Sum positive \hyperref[eq:C10]{(C10)} weights restarting each piece, allowing restrictions. At every visit test regularity both within the piece and on the entire path reduced by canceling consecutive opposite edges. Write \(F^g,F^b\) for passing and failing sums, \(I(r,L)=\{h\ge0:\operatorname{dist}(h,[r,2r])\le L+1\}\). Then
\[
\begin{aligned}
 (\mathbb E F^g(i,z)^2)^{1/2}
 &\le C^{k+1} e^{-ctr}\prod_{j=1}^k(l_j+1)^{C_3}
 \sum_{h\in I(r,L)}G^H_h(i,z),\\
 \mathbb E\sum_z F^b(i,z)
 &\le C^{k+1} e^{-ctr}\prod_{j=1}^k(l_j+1)^{C_3} Z_i(S).
 \end{aligned}
\tag{C29}\label{eq:C29}\]
Here \(\sum_i Z_i(S)\le CS^{C_4}Z\), or \(\|Z_i(S)\|_*\le CS^{C_4}\) at current children. By \hyperref[eq:C11]{(C11)} and fixed-length prefix row bounds maximum entries cost
\[
C^{k+1} e^{-ctr}\begin{cases}
 C_J r^{-J}&\text{on the small part},\\
 r&\text{in general}.
 \end{cases}
\tag{C30}\label{eq:C30}\]

Indeed each simple piece cancels an initial run then only appends, since otherwise it backtracks. Later cancellation removes a suffix, leaving one interval at most. Record prefix intervals and the canceled main run of length \(\le L\), costing \(\prod(l_j+1)^3\) choices since \(1+L\le\prod(1+l_j)\). Given reduced length \(h\) this fixes \(m\), with \(|h-m|\le L\). No canceled pair straddles retained edges, so intervening portions are closed at specified vertices even for empty reduction. Cut at interval ends paying constants. On retained interiors make the preceding replacement, removing dependence on erased histories. Apply \hyperref[eq:C17]{(C17)} using \hyperref[eq:C25]{(C25)} from \hyperref[eq:C27]{(C27)} and reduced separation, with original predecessors and one time per interval. This costs \(C^{k+1}d^{-h}e^{-ct m_{\rm ret}}\) in second norm for \(m_{\rm ret}\) retained main edges, absorbing lost endpoints. Sum closed portions backwards pointwise, dropping compatibility. Each fixed return entry costs the product of fixed-length operator norms, mixing histories proportionally to incoming weights at each site. This retains \(e^{-ct(m-m_{\rm ret})}\) up to \(C^{k+1}\). Triangle inequality gives the first line.

Stop at first violation and sum continuations by fixed-length row bounds retaining decay. For a failed site test or reduced violation apply the preceding argument just before the last edge, charged nominally up to constants. Immediate cancellation restores a tested prefix. If only the current piece violates regularity, cut at its start \(x\). Apply separate second norms to prior reduction and current piece before violation by Cauchy--Schwarz since they may overlap. This charges \(S^C\sum_xG_{\le S}(i,x)b_{S+R}(x)\). Thus take \(Z_i(S)\) equal to a polynomial times the sum of the two \hyperref[eq:C4]{(C4)} source costs at horizons \(S,2N\), covering thresholds, \(d^R\), choices of length, stopping position and witness. All exponents are independent of \(J,\alpha\).

\Needspace{3.3\baselineskip}
\subsection{Matching}\label{unit:clocks:8}

For good arms in \hyperref[eq:C9]{(C9)} use Cauchy--Schwarz and \hyperref[eq:C29]{(C29)}. Time integration gives \(C/(1+r+s)\) for scales \(r,s\), also at terminal time by exponential decay. Each \(h\) allows \(O(1+L)\) scales, and \(1+h+h'\le C(1+L+L')(1+r+s)\). Summing prefixes by \hyperref[eq:C16]{(C16)} leaves
\[
\sum_{z,h,h'}\frac{G^H_h(i,z)G^H_{h'}(j,z)}{1+h+h'}
 \le C G^H(i,j).
\tag{C31}\label{eq:C31}\]
Splice at first meeting along the first arm. Tails cost \hyperref[eq:C1]{(C1)} and the denominator pays splice positions.

Remove large-large long products first at cost \(C[(TV')(i)+(TV')(j)]\) by \hyperref[eq:C13]{(C13)}, summable over the matching. For remaining bad arms at \(r\le s\) multiply \hyperref[eq:C29]{(C29)} row sum by opposite maximum \hyperref[eq:C30]{(C30)}, summing prefixes with one spare \(1+k+L\) moment by \hyperref[eq:C16]{(C16)}. Before integration the matching costs
\[
C s^{D_2}e^{-cst} Z,
\tag{C32}\label{eq:C32}\]
with \(D_2=C_4+2\) since \(S\le Cs(1+k+L)\), likewise in changing cost norm without \(Z\). Choose \(1/\alpha>D_2+4\) also ensuring all prefix moments. Terminal time, short-short (\(t\le s^{-1/\alpha}\)) and \(st\ge\sqrt s\) are summable. Otherwise both long scales exceed \(s^{\alpha/2}/2\). An opposite small row gains \(C_J(s^{\alpha/2}/2)^{-J}\). If only the small arm is bad, apply Cauchy--Schwarz over clocks, time, endpoints and pairs. Its integrated square costs \hyperref[eq:C32]{(C32)} without decay times that gain by maximum times row sum. The large side uses \hyperref[eq:C13]{(C13)}. Conditional Cauchy--Schwarz works identically in cost norm. Choose \(J\alpha/2>D_2+8\), giving summable tails even after square roots. All choices allow separate pair laws, proving \hyperref[eq:C2]{(C2)}.

\Needspace{3.3\baselineskip}
\subsection{Siblings}\label{unit:clocks:9}

For siblings \(G^H(i,i')\le d^2D(v_j)\) by adjoining pivot edges. Large-large costs are approximable by cycles by \hyperref[eq:C12]{(C12)} and neighbor comparison. In bad terms truncate main scales then prefix counts and lengths with arbitrarily small cost norm error by \S 8 and its spare moment. Remaining bounded walks joining siblings force bounded cycles through the pivot by loop erasure, so cost \(C_\epsilon D(v_j)\) by fixed-length bounds. Summing boundedly many pairs gives
\[
B_j^*\le C_\epsilon\sum_{\operatorname{dist}(v_j,y)\le R}D(y)+X_j,
 \qquad\|X\|_*\le\epsilon .
\tag{C33}\label{eq:C33}\]
For fixed \(R,A\), some \(r,C\) give
\[
\mathbb E\max_{u\le T}\exp\left(
 A\sum_{j<u}\sum_{\operatorname{dist}(v_j,y)\le R}D(y)
 -C\sum_{j<u}(D(v_j)+J_j^b(r))\right)\le C .
\tag{C34}\label{eq:C34}\]
Let \(Y_l\) count cycle weight at live \(v_l\) from lengths \(>M\), zero otherwise, \(\mu_{l,h}=\mathbb E[Y_{l+h}\mid\mathcal F_l]\). Then
\[
\sum_{j<u}\sum_{\operatorname{dist}(v_j,y)\le R}D(y)
 \le C_R+C_R\sum_{l<u}
 \left(J_l^b(R+M)+\sum_{h=0}^R\mu_{l,h}\right).
\tag{C35}\label{eq:C35}\]
Indeed for \(j>R\) follow a shortest route to \(y\) backwards along the display while coincident to \(v_l\). Remaining \(h\le R\) steps are nonreversing. A prefix hit or a cycle through \(y\) of length \(\le M\) permits failure by \(R+M\), traversing the cycle nonreversingly. Otherwise \(D(y)\le d^h\mu_{l,h}\). Multiplicities depend only on \(d,R\).

Now \(Y_l\le C/M\) by removing one cycle edge and \S 1. For \(h>0\), choose \(\theta\ge2AC_R\sum_{h=1}^Rh\) positive, then \(2\theta Y_l\le1\) by increasing \(M\). Factors \(e^{\theta\mu_{l,h}-2\theta Y_{l+h}}\) have conditional mean at most one since \(e^{-x}\le1-x/2\) on \([0,1]\). Products within residues modulo \(h\) are supermartingales, with square-root maxima of expectation at most two by first crossing. Apply H\"older across residues and \(h\), using \(\sum_{l<u}Y_{l+h}\le\sum_{l<u}D(v_l)+Ch\) including \(h=0\). This proves \hyperref[eq:C34]{(C34)}. Cauchy--Schwarz with \hyperref[eq:C33]{(C33)} and \S 1 at \(2A\epsilon<1/2\) gives \hyperref[eq:C3]{(C3)}.

\Needspace{3.3\baselineskip}
\subsection{Observations on separated neighborhoods}\label{unit:clocks:10}

Set \(c=1/(1-1/d)\), \(F(u)=\mathbb E_H\prod_{i\in X}[1+u_i(c(1-\sigma_i)-1)]\) at critical activity, \(z=\nabla\log F,\ T_D=\partial_D F/F\). This reweights by scalars \(b_i=1+(c-1)u_i\) and fields \(a_i=\lambda_c(1-u_i)/b_i\). On the entire cube the score is bounded coordinatewise since inserting \(i\) by activity differentiation costs closed-neighborhood vacancy probability. By multiaffinity the log Hessian has diagonal \(-z_i^2\), other entries \(a_i'a_j'N(i,j)\), thus bounded operator norm by \S 2.

Take \(u_i\in[0,1-a]\cup\{1\}\) for fixed \(a>0\). Retain \(X_g\) at distance greater than three from every other root in \(H\), losing \(O(Z)\) by \hyperref[eq:C4]{(C4)}. Their blocks \(B_i\) are disjoint without intervening edges. Simultaneous insertion at nonadjacent sites gives under changed fields, keeping zero sites vacant,
\[
T_D(u)=\mathbb E\prod_{i\in D} f_i,\qquad
 f_i=\frac{c-1}{b_i}+a_i'(u_i)\mathbf1_{\sigma_{B_i}=0},
 \quad D\subseteq X_g .
\tag{C36}\label{eq:C36}\]

\Needspace{3.3\baselineskip}
\subsubsection{R\'enyi cost}\label{unit:clocks:10.1}

Observe blocks until \(0<\alpha\le1\). Joint record law \(\nu\) and product of block marginals \(\pi\) are equivalent since feasible block announcements coexist with vacant exterior. For fixed \(c_0,C>0\),
\[
\mathbb E_\nu (d\nu/d\pi)^{c_0}\le e^{C\alpha Z}.
\tag{C37}\label{eq:C37}\]
Let \(m_i,\bar m_i\) denote posterior block pattern distributions given full and local records, \(d_i=m_i-\bar m_i,\ S=\sum\|d_i\|^2\). Announcement rates \(p,\bar p\) have common availability by separation, positive rates uniformly bounded below, and \(\|p-\bar p\|^2\le CS\). Jump matrices satisfy
\[
\||J|\|_{\infty\to\infty}+\||J|\|_{1\to1}\le C,\quad
 \|J-\bar J\|_{\rm HS}^2\le C(Z+S),\quad
 \|\bar J\|_{\rm op}\le C .
\tag{C38}\label{eq:C38}\]
Indeed use \S 2 for \(J\), block diagonality for \(\bar J\). Same-block conditioning on occupation is Lipschitz by rate bounds. Other blocks use \S 2 vacancy expansion and telescoping. Each intermediate model depends on source but is common to all targets, so \S 5 gives squared cost \(CZ\), with boundedly many expansions per block.

Under \(\nu\), \(d\) has drift \(-\bar J(p-\bar p)\) by compensation. For \(D=J-\bar J\) the jumps of \(S\) are \(2\langle d,D_y\rangle+\|D_y\|^2\), bounded by column sums. Drift and squared jump rate cost \(C(Z+S)\) by \hyperref[eq:C38]{(C38)} and \(\|D^\top d\|^2\le CS\). Log likelihood \(\ell\) jumps by \(\log(p_y/\bar p_y)\) with between-jump slope \(-\sum(p_y-\bar p_y)\) by conditional survival, hence bounded jumps and drift and squared rate \(\le CS\) by Taylor. With \(\gamma=e^{-Kt},c_0=e^{-K}\), relative drift of \(e^{\gamma S+c_0\ell}\) is at most \(-K\gamma S+C\gamma(Z+S)\) by quadratic jump remainder. Take \(K\) large and integrate from initial one.

\Needspace{3.3\baselineskip}
\subsubsection{All orders}\label{unit:clocks:10.2}

For every \(\epsilon>0\) some \(r>0\) gives
\[
\sum_{D\subseteq X_g} r^{|D|}|T_D(u)|^2
 \le 2\exp\{\epsilon(Z+\|z(u)\|^2)\}.
\tag{C39}\label{eq:C39}\]
Replace vacancy in \hyperref[eq:C36]{(C36)} by \(\prod_{v\in B_i}(1-\mathbf1_{\{v\ {\rm announced}\}}/(1-e^{-\alpha}))\), obtaining bounded \(\widehat f_i\), conditionally independent unbiased given spins. Under \(\pi\), \(g_i=\widehat f_i-z_i\) are independent centered. For even \(p\ge(1+c_0)/c_0\), binomial expansion yields \(\|A+\sqrt r g_i B\|_p^2\le |A|^2+C_{p,\alpha}r|B|^2\). Shift \(A\) by \(\sqrt r z_iB\) and bound the cross term by \(2r|z_iA|^2+|B|^2/2\). For small \(r\) the resulting coefficient on \(|B|^2\) is at most one. Iterating by Minkowski in \(L^{p/2}\) bounds \(\|\sum_D a_D r^{|D|/2}\prod_{i\in D}\widehat f_i\|_p^2\) by \(e^{2r\|z\|^2}\sum|a_D|^2\). Since \(\mathbb E_\pi(d\nu/d\pi)^{1+c_0}\le e^{C\alpha Z}\) by \hyperref[eq:C37]{(C37)}, H\"older for the polynomial's mean under \(\nu\) and duality in \(a_D\) give \hyperref[eq:C39]{(C39)} with prefactor one choosing \(\alpha\) then \(r\) small.

For omitted indices \(J\) differentiate by corner differences. New \(F\)-ratios cost \(C^{|J|}\) and squared scores at most \(2\|z\|^2+C|J|\) by Hessian control. Apply \hyperref[eq:C39]{(C39)} with exponent \(\epsilon/4\) at each corner. Summing over \(J\) adds \((1+Cr)^{CZ}\), absorbed by reducing \(r\). Restricting throughout to differentiated coordinates permits arbitrary fixed remaining labels in the stated range, proving Section~\ref{sec:interpolation} \hyperref[eq:I5]{(I5)}.

\Needspace{3.3\baselineskip}
\subsection{Single star}\label{unit:clocks:11}

Let \(h(v)\) maximize absolute covariance of distinct neighbors after deleting \(v\) and any subset of other neighbors, all surviving fields critical, with empty maximum zero. Then
\[
G h\le C\mathbf1.
\tag{C40}\label{eq:C40}\]
Indeed repeat \S 8 for pivot \(v\) using \(G\)-norm in place of cost norm. The first \hyperref[eq:C4]{(C4)} bound already holds therein. The second and \hyperref[eq:C31]{(C31)} follow by splicing and adjoining pivot edges as in \S 9. Deterministic large costs have bounded potential and conditional Cauchy--Schwarz is replaced by Cauchy--Schwarz on each Green row. Sum boundedly many pairs and restore activity factors.

%% file: a-forest.tex
\section{Edges outside the breadth-first forest}\label{sec:forest}

For sparse \hyperref[eq:S2]{(S2)} (Section~\ref{sec:sparse}) take any live bare prefix \(P_t=(v_0,\ldots,v_t)\). In \(H=G-V(P_t)\) grow a breadth-first forest from \(X=N(P_t)\setminus P_t\), assigning each root to an incident pivot. Ignore unrooted components. Write \(r(x)=\operatorname{dist}_G(x,P_t)-1\), \(r_{xy}=\min(r(x),r(y))\). Chords are nonforest edges. A charge \(Z\ge1\) satisfies \(\mathbb E_{\rm bare}e^{cZ}\le(2n+2)^C\), permitting polynomially many maxima.

\Needspace{3.3\baselineskip}
\subsection{Forecasts and reversal}\label{unit:forest:1}

If events attached to live departures \(j\) occur at most \(m\) times per trajectory, their probabilities conditional on the respective histories sum to at most \(CmZ\). Their remaining conditional sum has expectation at most \(m\) by the tower property, so apply clocks \S 1 (Section~\ref{sec:clocks}). For first failure \(T\) and repeated index \(I\) (undefined on missing slots), \(I=j+a\) and \(T=j+a+1\) each allow \(m=1\) for fixed \(a\ge0\), while \(j<T\le j+h\) allows \(m=h\). These estimates apply simultaneously in reverse. Each prescribed prefix and its reversal from an unrestricted start have unconditioned mass comparable to \(d^{-t}\). Sum exponential moments over starts and horizons, using fresh continuations for forecasts.

For a chord \(xy\) assigned at both ends to one pivot, start there, follow the arm to \(x\), cross and ascend to first repeat. If step \(m\) repeats relative index \(a\), completing the reversed stem gives \(m+a=r(x)+r(y)+3\). Adjacent depths differ by at most one, so the crossing has two possible central positions. Thus forecasts of \(I=j+a\) weighted by \(d^{-a}\) pay \(\sum d^{-2r_{xy}}\le CZ\). A forbidden initial slot costs \(O(1)\) by counting \(O(d^r)\) descendants per depth.

\Needspace{3.3\baselineskip}
\subsection{Nearby chords}\label{unit:forest:2}

\textbf{Proposition 2.} Simultaneously over prefixes, forests, assignments and integers \(h\ge1\), using endpoint-set distance,
\[
W_h=\sum_{e:\exists f\ne e,\ \operatorname{dist}_H(e,f)\le h}d^{-2r_e}\le ChZ.
\tag{Fr1}\label{eq:Fr1}\]
Here \(e,f\) are chords.

\Needspace{3.3\baselineskip}
\subsubsection{Witnesses and short ears}\label{unit:forest:2.1}

For distinct assigned pivots the arms and chord \(e\) form a simple ear between \(i<j\), length \(N=2r_e+3\) or \(2r_e+4\). Choose a nearest other chord \(f\). A shortest connector uses only tree edges, else an intervening chord is nearer. Its highest vertex \(w\) lies on the ear within \(h+1\) of \(e\). Continue from \(w\) down the connector, across \(f\), then up to pivot \(k\). This nonbacktracking walk avoids both ear edges initially by the branch choice and has length at most \(N/2+C_0h\) since depths change by at most one per step. Reverse the prefix if needed so, with \(\ell=j-i\),
\[
k-i\le\ell/2.
\tag{Fr2}\label{eq:Fr2}\]
The ear from \(j\) forecasts first failure at \(i\) with mass \(d^{-N}\) and bounded multiplicity by its central crossing. Thus \(r_e\le C_1h\) costs \(ChZ\) by \S 1, for fixed \(C_1\gg C_0+3\). Only \(h\le n\) need be tested.

\Needspace{3.3\baselineskip}
\subsubsection{Transfer to the middle pivot}\label{unit:forest:2.2}

Fix \(\epsilon=1/20\). Consider
\[
(1/2-\epsilon)\ell\le k-i\le\ell/2,\qquad \ell\le100N.
\tag{Fr3}\label{eq:Fr3}\]
For a simple interval \(J=(v_i,\ldots,v_j)\) let \(F_\ell(J)\) sum \(d^{-N}\) over completions to simple cycles satisfying \hyperref[eq:Fr3]{(Fr3)} and, at the completion midpoint \(b\) rounded down,
\[
\operatorname{dist}_G(b,J)\ge N/2-3,\qquad
 \operatorname{dist}_G(b,v_k)\le N/2+C_2h\quad\text{for some such }k.
\tag{Fr4}\label{eq:Fr4}\]
Ears in \hyperref[eq:Fr3]{(Fr3)} qualify by depth and the walk from \(w\). Cap at \(M_\ell=C_d d^{-\ell/200}\), retaining their contribution up to constants since \(r_e\ge\ell/200-2\) and a fixed pivot supplies \(O(d^r)\) ears per depth.

Center intervals at index \(\lfloor\ell/2\rfloor\) from zero. We have
\[
\sum_{\ell,i} F_\ell(P[i,i+\ell])
 \le CZ+C\sum_{c\le t}\sum_{\ell,J\ {\rm centered\ at}\ v_c} d^{-\ell}F_\ell(J).
\tag{Fr5}\label{eq:Fr5}\]
Indeed nonnegative rewards \(Y_s\le M\) read within \(\ell\) steps from \(s\), with conditional means bounded by \(p_s\), satisfy
\(\mathbb E\exp(\sum_s(Y_s-(e-1)p_s)/((\ell+1)M))\le1\).
Iterate \(e^x\le1+(e-1)x\) on \([0,1]\) within residue classes modulo \(\ell+1\), then use H\"older. From each center bound the conditional mean of \(F_\ell\) by summing it over simple right halves with nominal weights, assigning zero to failed intervals or those beyond the horizon. This sum is at most \(CM_\ell\). Read it as a reward on the left half in reverse. Its conditional mean is bounded by the centered sum in \hyperref[eq:Fr5]{(Fr5)} for this length. Apply the inequality twice with \(M=CM_\ell\), maximizing normalized errors over lengths, horizons, \(h\) and orientations by \S 1. Sum using \(\sum_\ell(\ell+1)M_\ell<\infty\).

Uncap on the right. For a fixed oriented cycle through \(v_c\) and parity of \(\ell\), the complementary midpoint stays fixed. Comparing \hyperref[eq:Fr4]{(Fr4)} for nested intervals \(\ell<\ell'\), the longer interval's witness is within \(\epsilon\ell'+1\) of center along the cycle. Thus \((\ell'-\ell)/2\le Ch+(\epsilon\ell'-\ell/2)_+\), giving \(O(h)\) lengths. The cycle weights along pivots sum to \(CZ\) by walks \S 2 (Section~\ref{sec:walks}).

\Needspace{3.3\baselineskip}
\subsubsection{Remaining forecasts}\label{unit:forest:2.3}

Write \(\ell=j-i\). Call \(j\) successful if \(T=j+N\) repeats \(i<j\), \(N>2C_1h\), and within \(C_0h+3\) of the attempted midpoint a nonbacktracking walk in \(G\) leaves by neither segment edge and reaches some \(v_k\) within \(N/2+C_0h\) steps, with
\[
k-i\le(1/2-\epsilon)\ell
 \quad\text{or}\quad(k-i\le\ell/2,\ \ell>100N).
\tag{Fr6}\label{eq:Fr6}\]
Count successes having no later success \(j'\) with \(D=(j'-j)/2>Ah\). There are at most \(2Ah+1\) per trajectory, so their forecasts pay \(ChZ\). Every remaining ear predicts success. If unpaid, take such \(j'\) on the prescribed ear continuation, with common repeat \(i\), \(N'=N-2D\), \(\ell'=\ell+2D\).

The midpoint shifts by \(D\). Choose \(A>C_0+6\) so the new witness \(w'\) lies strictly beyond \(e\) on the return arm at positive depth \(N'/2+O(h)\). Its alternate walk ends within \(q=(k'-j)_+\) of the original prefix. Avoiding parent and ear child forces a different chord \(g\) after \(a\ge0\) descending steps, since that branch misses prefix and ear. The depth there is \(N'/2+a+O(h)\). The remaining length must cover this minus \(q\), so \(a\le\min(q,N')/2+O(h)\). In \hyperref[eq:Fr6]{(Fr6)} applied at \(j'\), either \(q\le(1-2\epsilon)D\) or \(q>0,\ \ell<2D,\ N'<\ell'/100<D/25\). Hence
\[
a\le(1/2-\epsilon)D+O(h).
\tag{Fr7}\label{eq:Fr7}\]
Now \(r_g=r_e-D+a+O(h)\), and the chords are within \(D+a+O(h)\le3D\). Given oriented \(g,D,a\), ascend \(a\) steps to \(w'\), leaving \(O(d^{D+O(h)})\) descendant choices for \(e\). Thus for fixed half-integer \(D>Ah\) both orientations cost at most
\(\sum_a Cd^{-D+2a+O(h)}W_{\lceil3D\rceil}\le Cd^{-\epsilon D}W_{\lceil3D\rceil}\)
by \hyperref[eq:Fr7]{(Fr7)} and increasing \(A\). Absorb into \(\sup_h W_h/h\) since \(\sum_{D>A}Cd^{-\epsilon D}(3D+1)<1/2\) for large \(A\). This proves \hyperref[eq:Fr1]{(Fr1)}.

\Needspace{3.3\baselineskip}
\subsection{The whole component}\label{unit:forest:3}

Use depth \(r_j=\operatorname{dist}_G(\cdot,P_j)\), minimized on edges, and tree \(T_j\) of descending parents with spine \(P_j\) directed toward \(v_0\). Define \(W_h(j)\) as in \hyperref[eq:Fr1]{(Fr1)} for chords outside \(T_j\), distances in \(G\). Then for \(A=1\)
\[
W_h(t)\le C(h+1)^A Z\qquad(h\ge0).
\tag{Fr8}\label{eq:Fr8}\]
Depths \(r\le h+2\) cost \(CZ\) each by \S 1. Distinct owners (first pivots reached by parents) give failures at lags \(2r+1,2r+2\). Equal owners give these same lengths after restoring the stem, so \S 1 even pays all such depths together. Deeper connectors avoid the spine and \hyperref[eq:Fr1]{(Fr1)} applies with depths shifted by one.

\textbf{Lemma 3.} For distinct pairs \((e,r)\) contributing to some \(W_h(j)\), \(j\le t,\ r=r_j(e)\), even choosing trees separately,
\[
\sum_{(e,r)}d^{-2r}\le C'(h+1)^A Z.
\tag{Fr9}\label{eq:Fr9}\]
Fix one witnessing tree per pair. Transport old chords injectively to final chords for each tree. Keep common chords. For a new tree edge \(e=x\to y\) formerly a chord, follow old parents from \(x\) to the first new chord \(e^*\). Intervening edges reverse since each new parent is already specified. Old spine parents are unchanged, so decreasing old depth ensures termination. Following new parents from the old child of \(e^*\) until leaving the old tree recovers \(e\). After \(a\) inspections, \(\operatorname{dist}(e,e^*)\le a,\ r_t(e^*)\le r+1-a\).

If neighboring witness \(f\) travels \(b\le5(h+a+2)\), the images are within \(6(h+a+2)\). At fixed \(a\), counting \(O(d^a)\) possible \(e\) per image and summing geometrically over \(r\) costs \(Cd^{-a}W_{6(h+a+2)}(t)\). Otherwise fix \(b\). Images are within \(2b\), \(e\) within \(h+b+1\) of \(f^*\), and \(r\ge r_t(f^*)+b-h-2\). Similarly pay \(Cd^{3h-b}W_{2b}(t)\le Cd^{-2b/5}W_{2b}(t)\). Sum over \(a\) or \(b\) by \hyperref[eq:Fr8]{(Fr8)}.

Call \(e\) obstructed if another chord meets either arm to its owner, endpoints included. Then
\[
\sum_{(e,r):\,e\ {\rm obstructed\ in\ some}\ T_j,\ r_j(e)=r}d^{-2r}\le CZ.
\tag{Fr10}\label{eq:Fr10}\]
A witness \(k\) steps up has depth \(r-k+O(1)\) and allows \(O(d^k)\) original edges. Apply \hyperref[eq:Fr9]{(Fr9)} to witnesses and sum \(Cd^{-k}(1+k)^AZ\), also allowing any fixed extra radius.

\Needspace{3.3\baselineskip}
\subsection{Signed connections}\label{unit:forest:4}

\textbf{Proposition 4.} For exterior chords \(E^\circ\) joining different trees, simultaneously over live prefixes, with \(a=-1/d\) and a charge \(Z'\),
\[
\left|\sum_{xy\in E^\circ}a^{r(x)+r(y)+1}\right|\le CZ'.
\tag{Fr11}\label{eq:Fr11}\]
In the full tree convention sum \(w_j(xy)=a^{r_j(x)+r_j(y)+1}\) over chords to get \(S_j\). It is parent-independent since each off-spine vertex subtracts \(a^{2r_j(x)}\). Descendant counting gives \(|S_0|\le C\). Let \(H_j=\sum_u B_j(u)\) sum chords between owners \(v_j\) and earlier pivots, grouped by first ear step \(u\) from \(v_j\). Each route uses just one chord, so disjoint first failures give \(\sum_u|B_j(u)|\le1,\ H_0=0\).

On a live step to \(u\), retain valid parents and break ties predictably. Let \(D\) be where depth drops, necessarily by one. By adjacency \(D\) contains all old descendants of its vertices. Exactly \(D\) acquires owner \(u\), since inside it the old spine is farther and outside it old parents persist. For affected chords touching \(D\), let \(E_j\) sum absolute weights of those obstructed or having equal owners. Then
\[
H_{j+1}=-d B_j(u)+O(E_j),\qquad
 S_{j+1}-S_j=-(d+1)B_j(u)+O(E_j).
\tag{Fr12}\label{eq:Fr12}\]
Indeed changes of parent at \(x\) exchange old chord \(xy\) for old parent edge \(xz\), with \(z\notin D\), \(y\in D\) one old level higher, except \(x=u\) where \(y=v_j\). These swaps are bijective since \(z\) retains its parent. Outside the errors, a persistent affected chord has one arm through \(u,v_j\). Any intervening parent change requires another incident chord, and two such arms imply equal owners. For a swap the same reasoning applies to the arm from \(y\), above \(x\), or the chord itself starts \(v_ju\). Thus precisely these affected terms enter \(B_j(u)\) and then \(H_{j+1}\), multiplying weight by \(-d\) (swaps change exponent \(2r_j(x)\) to \(2r_j(x)-1\)). Error weights grow at most \(d^2\)-fold.

Each edge-depth pair is affected at most twice by decreasing endpoint depth sum. Thus \hyperref[eq:Fr10]{(Fr10)} and \S 1 pay \(\sum_j E_j\le CZ'\). For equal owners the restored length identifies depth and crossing up to bounded multiplicity across prefixes. Initial exceptions cost a constant by counting distances from \(v_0\). Also \(E_j\le C\) since affected edges of depth \(r\) lie within \(r+1\) of \(u\).

At failure set \(E_j=1,H_{j+1}=0\), then pad with zeros. Averaging the first identity over slots gives, for \(e_j=\mathbb E_j E_j\),
\[
|H_j+\mathbb E_jH_{j+1}|\le Ce_j,\qquad
 \operatorname{Var}_j H_{j+1}\le\mathbb E_jH_{j+1}^2-H_j^2+Ce_j.
\tag{Fr13}\label{eq:Fr13}\]
Since \(\mathbb E_j e^{-E_j}\le e^{-ce_j}\), iteration and H\"older charge \(\sum e_j\). For \(Y=H_{j+1},H_{j+1}^2\), boundedness gives conditional log moments of \(\pm\theta(Y-\mathbb E_jY)\) at most \(C\theta^2\operatorname{Var}_jH_{j+1}\) for \(0<\theta<1\). Exponential supermartingales therefore bound centered partial sums by \(C_\theta Z'+C\theta\sum_j\operatorname{Var}_jH_{j+1}\). Telescope squares in \hyperref[eq:Fr13]{(Fr13)} and absorb for small \(\theta\), charging total variance. Summing the first inequality now charges \(|\sum_{j\le t}H_j|\) since interior terms occur twice. Apply \hyperref[eq:Fr12]{(Fr12)}, giving \(S_{j+1}-S_j=(d+1)H_{j+1}/d+O(E_j)\). Remove depth-zero and same-tree chords by \S 3, then multiply by \(d^2\) for exterior depths. Fixed-distance exclusions cost \(C_L Z\) by \hyperref[eq:Fr1]{(Fr1)}, and each omitted root costs \(O(1)\) by descendant counting.

%% file: a-observations.tex
\section{Fourth moments after conditioning}\label{sec:observations}

On \(H\) of maximum degree \(d+1\), take hard-core law \(\pi\) at activities in \([0,\lambda_c]\), \(p_i=\pi\sigma_i\), observed set \(D\), and \(w\ge0,\ \|Gw\|_\infty\le C_0\) with \(G\) as in Section~\ref{sec:clocks}. In any breadth-first tree from \(v\) let \(L_v^0\) sum \(d^{-2l}\) over first visits to \(D\) at depth \(l\), including zero. Let \(e(v)\) sum \(d^{-m-a}\) over nonbacktracking walks from \(v\) stopped at first repeat \(m\) of index \(a\). For \(c,C,\eta>0\) depending only on \(d,C_0\),
\[
\log\mathbb E_\pi e^{c\sum_i w_i|\pi[\sigma_i\mid\sigma_D]-p_i|^4}
 \le C\sum_i w_i(e(i)+(L_i^0)^{1+\eta}).
\tag{O1}\label{eq:O1}\]
Conditional Jensen allows randomized partial observations of \(\sigma_D\). In any ambient graph of this degree bound the larger repeat sum is bounded by \(2\sum_a d^{-a}G_a D_{\rm cyc}\) by splitting off the cycle. Its Green potential is bounded by \hyperref[eq:C1]{(C1)} and \(GG_a\le C(1+a)G\).

\Needspace{3.3\baselineskip}
\subsection{Paths to observations}\label{unit:observations:1}

For dyadic \(k\ge1\), let \(M_k(z)\) count simple paths from \(v\) to \(z\in D\) with weight \(d^{-l}\) and \([k,2k)\) visits to \(D\) including endpoints. For \(b>2,\ \nu=1+1/b\) set \(N_k(f)=(k^{-1}\sum_D|f|^{1+b})^{1/(1+b)}\), \(K_v=\sum_k N_k(M_k)^\nu,\ J_v=\sup_{z\in D}G(v,z)^\nu\) (empty supremum zero). Then
\[
K_v^2+J_v^2\le C_b(e(v)+(L_v^0)^\nu).
\tag{O2}\label{eq:O2}\]
Tree routes contribute at most \(C(L_v^0)^{(1+b)/2}\) to the sum of endpoint powers \(1+b\), by counting \(O(d^s)\) descendants \(s\) steps after first hit and norm monotonicity. Sum \(k^{-1/b}\) or take maxima.

For nontree masses \(R(z)\), with length cutoffs,
\[
\sup_z R(z)^2\le Ce(v),\qquad \sum_zR_{\le m}(z)^2\le Cme(v)\quad(m\ge1).
\tag{O3}\label{eq:O3}\]
In diagonal pairs replace the second path by its tree route, without loss or duplication. Follow the first path to its first meeting \(x\) after divergence. Return backwards along the second to divergence. Disjoint interiors give first repeat with exactly the joint prefix weight through \(x\). The cut \(x\) and tails recover the pair. For fixed \(z\) these cost \(\sum_xG(x,z)^2\le C\). With cutoff \(m\), each of at most \(2m\) cuts costs \(\sum_z G(x,z)^2\le C\).

On dyadic lengths \([\ell,2\ell)\), average cuts in \([\ell/4,\ell/2]\). Split remaining scale-\(k\) masses \(U+V\) by tree versus nontree prefix. By \hyperref[eq:O3]{(O3)},
\(V(z)\le C\ell^{-1}\sum_xR_{\le\ell}(x)G(x,z)\le C\sqrt{e(v)/\ell}\).
Stopping at each visit index gives \(\sum V\le Ck\). One tree prefix per vertex and reversed tails give \(U(z)\le C\ell d^{-\ell/4}\). Use also \(\sup U\le C\sqrt{e(v)},\ \sum U^2\le C\ell e(v)\) from \hyperref[eq:O3]{(O3)}. Thus
\[
N_k(V)^{1+b}\le C(e(v)/\ell)^{b/2},\qquad
 N_k(U)^{1+b}\le C(\ell^2/k)e(v)^{b/2}d^{-\ell/4}
\]
using \(b-2\) factors \(\sqrt{e(v)}\) for \(U\). For \(\ell<8\) use \(U\) alone with enlarged constants. Sum norms over \(\ell\ge k/2\) using \(\ell^2d^{-\ell/4}\le C_b\ell^{1-b/2}\). Taking power \(\nu\) costs \(C\sqrt{e(v)/k}\), summable dyadically. For \(J_v\) use \hyperref[eq:O3]{(O3)} and \(e(v)\le C\).

\Needspace{3.3\baselineskip}
\subsection{Tilted influences}\label{unit:observations:2}

Observe first rings of independent unit clocks on occupied sites in \(D\). Fix announcing sites and neighbors, multiplying remaining activities by \(e^{-t\mathbf1_D+h_i}\), including an optional tilt \(|h_i|\le h_0 w_i\). Write occupancies \(p_z(t,h)\) (zero on unavailable sites), covariance \(C_{t,h}\), and occupation jumps \(u_i^z=C_{t,h}(i,z)/p_z(t,h)\), zero when impossible. For suitable \(b>2,h_0>0\), \(W=\operatorname{diag}\sqrt w\), and deterministic continuous \(q_i\),
\[
\begin{aligned}
 \sup_z\sum_i w_i|u_i^z|+\|WC_{t,h}W\|_{\rm op}&\le C,\quad |u_i^z|^2\le CJ_i\ (z\in D),\\
 \sum_{z\in D}p_z(t,h)|u_i^z|^2&\le q_i(t),\qquad \int_0^\infty q_i\le CK_i .
 \end{aligned}
\tag{O4}\label{eq:O4}\]

On one ordered descent for all targets clocks \S 2 (Section~\ref{sec:clocks}) write \(P_0,\ldots,P_l\) for successive occupancies, \(W_\gamma=\prod_{j=1}^l d\sqrt{P_{j-1}P_j}\), zero on failure. Cap only the parent activity in each factor at \(\lambda_c e^{-t\mathbf1_D}\), holding children fixed. By \hyperref[eq:C5]{(C5)} the capped \(a\)-powers for some \(a>2\) average at most one off the initial row, gaining \(e^{-c\min(t,1)}\) at \(D\). For \(h_0C_0\le1\) children lie in \([0,e\lambda_c/(1+e\lambda_c)]\), where the same deficit and Taylor argument apply. The initial row costs a constant. Stopping at thresholds bounds the maximal capped product in every moment below \(a\). Uncapping costs \(e^{h_0\sum_\gamma w/2}\). Since \(Gw\) is bounded, restart gives the bare path sum of \(w\) a small exponential moment. H\"older thus bounds the actual maximal product in some moment \(p_*>2\) for small \(h_0\), also omitting the first step by conditioning. Choose \(p_*\) near two and \(b=p_* /(p_*-2)\).

Covariance contributions equal \(P_0(1-P_0)(-1)^l\prod_{j=1}^l P_j\). Starting at \(z\), division by \(P_0\) leaves at most \(\sqrt{P_1P_l}\prod_{j=1}^{l-1}\sqrt{P_jP_{j+1}}\) for \(l>0\). Integrate the maximal product omitting the first step times the path sum of \(w\) by H\"older. This proves the column bound, hence the operator bound by Schur with \(\sqrt w\). Starting at \(i\), \(P_l\asymp p_z(t,h)\) by activity comparability, so division permits omitting the last angular factor at constant cost. Stop at each possible predecessor of \(z\). H\"older against nominal mass \(G(i,z)\) gives the square bound since \(2(1-1/p_*)=\nu\). Diagonal jumps are bounded by one.

Dividing covariance instead by \(\sqrt{p_z(t,h)}\) permits the full product against nominal mass. For positive lengths stopped on visit \(j\) to \(D\),
\(\sum_\gamma d^{-l} W_\gamma^{p_*}\le Ce^{-cj\min(t,1)-ct}\).
Indeed prefix-free stopping retains at least \(j-2\) capped departure gains before H\"older. Independently the final factor costs \(Ce^{-t/2}\) after the preceding maximal product. Take geometric means. By endpoint Cauchy--Schwarz and H\"older the squared row on scale \(k\) costs at most
\[
\begin{aligned} C\sum_z M_k(z)\sum_{\gamma:i\to z} d^{-l}W_\gamma^2
 &\le C\left(\sum_\gamma d^{-l}W_\gamma^{p_*}\right)^{2/p_*}
 \left(\sum_z M_k(z)^{1+b}\right)^{1/b}
 \\ &\le CkN_k(M_k)^\nu e^{-ck\min(t,1)-ct}.\end{aligned}
\]
Here \(M_k\) starts at \(i\) and scale one covers the diagonal \(O(e^{-t})\). Take \(q_i\) as the square of the sum of square roots of these bounds. Integration gives kernel \(O(\sqrt{kk'}/(k+k'))\) with bounded dyadic row sums.

\Needspace{3.3\baselineskip}
\subsection{Optimizing the likelihood}\label{unit:observations:3}

On positive coordinates set \(B_i=A\int_t^\infty q_i\), \(\phi_i(x)=\theta w_i(x^4/4+B_ix^2/2)\), \(X_i=\sigma_i-p_i\). With untilted posterior expectation and Fenchel conjugates put
\[
L_t(h)=e^{-\sum_i\phi_i^*(h_i)}\mathbb E_t e^{\langle h,X\rangle},
 \qquad V_t=\max_{|h_i|\le h_0w_i}L_t(h).
\]
Fix large \(A\), then small \(\theta\). By \hyperref[eq:O2]{(O2)},\hyperref[eq:O4]{(O4)}, \(B_i\le CA\). On the inverse image of the box, \(\phi_i'\) has slope at most \(w_i(3\theta^{1/3}h_0^{2/3}+\theta B_i)\). Thus its inverse gives strong convexity \(2C/w_i\) for \(\phi_i^*\) even at \(B_i=0\), with endpoint derivatives beyond \([-1,1]\). By \hyperref[eq:O4]{(O4)} the log moment Hessian is bounded by \(CW^{-2}\). Hence the optimizer is unique, interior, \(h_i=\phi_i'(x_i)\) for \(x_i=\mathbb E_{t,h}X_i\), and \(V_0=1\).

After announcement \(z\), \(\nabla\log L_t^+(h)=u=u^z\). Above its tangent the log moment gains at most half the conjugate excess by \hyperref[eq:O4]{(O4)}. Maximizing the linear gain minus half this excess by conjugacy gives
\[
\begin{aligned}\log(V_t^+/L_t^+(h))&\le\tfrac12\sum_i[\phi_i(x_i+2u_i)-\phi_i(x_i)-2h_i u_i]
 \\ &\le C\theta\sum_i w_i[(x_i^2+B_i)u_i^2+u_i^4]\le1.\end{aligned}
\]
Here we used \hyperref[eq:O4]{(O4)}. Differentiate between jumps at the unique optimizer. The fixed-field moment is a martingale, cancelling fixed-field jumps at rates \(p_z(t,0)\). The penalty contributes relative drift \(-A\theta\sum_i w_i q_i x_i^2/2\) by conjugacy. For reoptimization use \(p_z(t,0)L_t^+(h)=p_z(t,h)V_t\) by tilting, and \(e^s-1\le2s\) for the log gain. By \hyperref[eq:O4]{(O4)} this adds at most \(C\theta\sum_i w_i q_i(x_i^2+B_i+J_i)\). Choose \(A>2C\). Integrating the remainder costs \(C\sum_i w_i(K_i^2+J_i^2)\). Gr\"onwall bounds \(\log\mathbb E V_t\) accordingly. Jensen gives \(V_t\ge e^{\sum_i\phi_i(\mathbb E_tX_i)}\) since the conjugating field lies in the box. The full record reveals \(\sigma_D\) plus independent clock noise. Fatou and \hyperref[eq:O2]{(O2)} give \hyperref[eq:O1]{(O1)} with \(\eta=1/b\).

%% file: a-arms.tex
\section{Products on exterior arms}\label{sec:arms}

We prove \hyperref[eq:S9]{(S9)} with \hyperref[eq:S3]{(S3)} in the notation of sparse comparison (Section~\ref{sec:sparse}) \S\S 1,3, for fixed \(A=A^\prime,\delta>0\) and sufficiently large \(L\). Write \(p^0=\pi\sigma,\ p=\pi[\sigma\mid\omega]\), retaining fixed spins. The estimates hold separately under each reference law, without charging inactive roots. As in \hyperref[eq:S2]{(S2)} we may enlarge the common bare path charge. Distances are in \(H\). Write \(u\preceq x\) for forest ancestry, \(v^-\) for parent.

\Needspace{3.3\baselineskip}
\subsection{Discounting a second chord}\label{unit:arms:1}

For fixed small \(b>0\) set \(t(u)=d^{-b\operatorname{dist}(u,D)}\). Extend \(\alpha_x\) to all original incidences, still excluding both endpoints of their chord \(e\). For small \(\kappa>0\),
\[
\sum_{x\in W} d^{-2r(x)}
 \left[\exp\!\left(A\alpha_x+\kappa\sum_{u\preceq x}t(u)\right)-1\right]\le CZ.
\tag{Ar1}\label{eq:Ar1}\]
On \(s+1\) consecutive arm vertices the exponent costs \(C_\rho+\rho s\) for arbitrarily small \(\rho>0\). Indeed choose \(\kappa\) small and distance cutoff \(R\) large. At most \((2R+2)(1+s/(L-2R))\) vertices are near surviving chords since one chord covers at most \(2R+2\) depths and points near distinct survivors are separated by more than \(L-2R\). Increase \(L\). Telescope the exponential minus one from the root, multiplying each increment at \(u\) by the remaining exponential. With \(s=r(x)-r(u)\) and \(l\) distance from \(u\) to the nearest other chord the summand costs \(C_L e^{\rho s-cl}\), using \(e^z-1\le Cz\) for bounded \(z\). Indeed even when \(e\) supplies the nearest crowded endpoint, \(l\le\operatorname{dist}(u,D)+L+1\). Both weights vanish if there is no other chord.

For fixed \(s,l\) the nominal sum is at most \(C\min(1,d^{-s+3l})W_{s+l+2}\). Indeed count from \(e\) or from the other chord \(f\), which allows \(Cd^{s+l}\) choices with \(r(x)\ge r_f+s-l\). In the latter count \(u\) lies within \(l\) of \(f\) and has at most \(d^s\) descendants at offset \(s\). Split at \(l=s/6\) and apply \hyperref[eq:S2]{(S2)}, using \(d^{-s+3l}\le d^{-s/2}\) below the split and \(12\rho<c\) above. Also with \(U_0=4\),
\[
\sum_{x\in W}d^{-2r(x)}(1+r(x))^{1-U_0}\le CZ.
\tag{Ar2}\label{eq:Ar2}\]
Forest forecasts (Section~\ref{sec:forest}) \S 1 cover common-pivot chords. Others give first failures from the later pivot in \(2r(x)+O(1)\) steps by following both arms across the chord, with bounded multiplicity at fixed depth. Sum the discounted fixed-lag forecasts.

\Needspace{3.3\baselineskip}
\subsection{Static errors}\label{unit:arms:2}

Set \(B_0(v)=|p^0(v)/(1-p^0(v^-))-1/d|\), using \(|p^0(i)-b_i^0|\) at active roots and one at exceptions. Omitting trees rooted in \(U\), for \(M>0,\ 0<\xi<\log d,\ J>4\),
\[
\sum_v d^{-2r(v)}e^{\xi r(v)}(1+r(v))^M B_0(v)^J\le CZ.
\tag{Ar3}\label{eq:Ar3}\]
The nonroot ratio is exactly the occupancy after deleting the parent by hard-core exclusion. At active roots exclude the latest incident pivot and restore critical activity. Rescaling odds back is uniformly Lipschitz and takes \(1/d\) to \(b_i^0\) in occupancy by multiplying \(1/(d-1)\) by \((1-u_i)/(1+u_i/(d-1))\). Stop the ordered directed recursion at missing or deleted slots and subsequent visits to \(X\). For \(B_0\ge t>0\), obstruction probability within \(R=\lceil Ct^{-2}\rceil\) uniform steps is at least \(ct^2\). Indeed replacing obstructions by fixed-point messages leaves error \(O(R^{-1/2})\) by Section~\ref{unit:angles:4}. Restoring them costs squared angle error bounded by their probability times a constant by iterating the mean-square inequality.

Prepend the arm from that pivot, weight \(d^{-a-1}\) at depth \(a\). Stop also at any earlier return to the prepended arm. Such returns, visits to past pivots or missing slots already fail, including returns to the excluded parent. For a deleted sibling, step to its earlier deleter, losing at most \(d\), since the deleter was visited before the current head. From a fresh root append the edge to its latest pivot, reversing the simple route if this pivot is later to force failure. Extra pivot edges at the starting root go backwards. Distinct first stopped prefixes in the forward cases have disjoint continuations, each with conditional failure probability at least \(1/d\) within one more move. Reversal preserves nominal mass since no pivot is internal. Orientation and \(a\) recover the query, and ordered descent follows the route uniquely. Thus failure forecasts within \(a+R+4\) steps bound the sum of obstruction probabilities weighted by \(d^{-a}\) by \(C(a+R+4)Z\). Roots at the initial pivot and exceptional roots cost \(O(1)\) each by descendant counts. Since the weighted count at threshold \(t\) costs at most \(Ct^{-2}(a+R+4)Z\), sum \(Cd^{-a}e^{\xi a}(1+a)^M t^{J-2}(a+R+4)Z\) over depths and dyadic \(t\le1\).

\Needspace{3.3\baselineskip}
\subsection{Posterior errors}\label{unit:arms:3}

Put \(\Delta=|p-p^0|,\ B_1(v)=\Delta(v)+\Delta(v^-)\), omitting absent parents. For fixed \(M>0\), including all trees,
\[
\sum_v w_v B_1(v)^4\le CB_\omega,\qquad
 w_v=d^{-2r(v)}\min\{(1+r(v))^M,d^{4b\operatorname{dist}(v,D)}\}.
\tag{Ar4}\label{eq:Ar4}\]
Take \(B_\omega=Z+\sum_v w_v\Delta(v)^4\), since child weights are \(O(w_v)\). Apply Section~\ref{sec:observations} \hyperref[eq:O1]{(O1)}. For \(1/d<\theta<1\), ancestry gives \(w\le C\sum_a\theta^a G_a^H\mathbf1_X\). Root visits allow immediate exit via a pivot with constant probability, so \(G^H\mathbf1_X\le C\) by disjoint first exits. The splice bound (Section~\ref{sec:clocks}) \(G^HG_a^H\le C(1+a)G^H\) fixes the exponent \(\eta\) independently of \(b,L\).

Let \(\Omega_v=(3/2)^{r(v)}d^{-2r(v)}\), dominating \(w_v/C\), and \(T=\sum_v\Omega_v e(v)\). Routes stepping first to the parent cost at most \((3/2)d^{-2}(1+d^{-1})T\le3T/4\). Rotate cycles repeating the start to start at the parent, recovering the child as penultimate vertex. Otherwise drop that step, lowering both indices \(m,a\) by one in \(d^{-m-a}\) and thus saving \(d^{-2}\) for at most \(d\) children.

Prepend the pivot arm to remaining routes, paying forbidden initial trees directly by descendant counts. There is no immediate reversal. Stop at first repeat, repeating index \(I\) from departure. Relative to bare prefix mass the cost at depth \(r\) is at most \(d(3/(2d))^r d^{-(I-r-1)_+}\). Indeed the stopped prefix and \(r\) determine \(v\). Early closure at a strict ancestor gives \(I\le r\) and prefix-free completions of conditional mass at most one. Otherwise the repeated index within the original route is \(I-r-1\). The arm restored to the bare mass costs a ratio \(d^{r+1}\Omega_v=d(3/(2d))^r\). Summing in \(r\) costs \(C(3/4)^I\). The forest forecasts for each fixed repeat offset give \(T\le CZ\).

Put \(h_z=\mathbf1_W(z)d^{-\operatorname{dist}(z,D)}\), \(L_u=\sum_{z\succeq u}d^{-2(r(z)-r(u))}h_z\le C\). By \hyperref[eq:S2]{(S2)}, \(\sum_{i\in X}L_i\le CZ\), since distance \(l\) to \(D\) implies another chord within \(l+L+2\). First-hit weights satisfy
\[
L_v^0\le C\min\left(d^{-\operatorname{dist}(v,D)},
 \sum_{u\preceq v}d^{r(u)-r(v)}L_u\right).
\]
Count at most \(Cd^m\) targets at distance \(m\), or first reach \(W\) at \(z\) via highest ancestor \(u\), bounding squared suffix mass by \(Ch_z\). The prefix is forced in the forest, and its ascending part costs \(d^{-2k}\le d^{-k}\) at length \(k\). Take \(b=\eta/8\). Unreachable vertices contribute zero. The first bound to power \(4b\) cancels the weight inflation. For \(\zeta=1+\eta-4b>1\), Jensen on the ancestor sum and descendant counting give \(\sum w_v(L_v^0)^{1+\eta}\le C\sum d^{-2r(u)}L_u^\zeta\). Since
\(d^{-2}\sum_{v^-=u}L_v^\zeta\ge d^{\zeta-1}(L_u-h_u)^\zeta\ge d^{\zeta-1}L_u^\zeta-Ch_u\),
multiplying by \(d^{-2r(u)}\) and summing counts each nonroot once on the left. Since \(d^{\zeta-1}>1\), this bounds the desired sum by \(C\sum_{i\in X}L_i\). This proves \hyperref[eq:S3]{(S3)}.

\Needspace{3.3\baselineskip}
\subsection{Squared products}\label{unit:arms:4}

On active trees, counting broken products as zero,
\[
\sum_{x\succeq v,\ r(x)=r(v)+s}\left(\prod_{e'\in[v,x]}k(e')\right)^2\le Ce^{-cs}.
\tag{Ar5}\label{eq:Ar5}\]
Remove surviving chords. With forward occupancies \(a_w\), \(p_w=a_w(1-p_{w^-})\), hence the product equals \(\prod_{zw}\sqrt{a_z a_w}\) up to bounded endpoint ratios by telescoping \(k(zw)=a_w\sqrt{V(p_z)/V(p_w)}\) along the segment, using \(\prod a_w/\prod\sqrt{a_z a_w}=\sqrt{a_x/a_v}\). Occupancies stay uniformly interior by bounded degree and positive activities. Each angular row has squared sum at most \(1/d\) by \hyperref[eq:C5]{(C5)}, giving \(Cd^{-s}\). Restoring chords changes each log factor at distance \(R\) or more from their endpoints by \(O(R^{-1/2})\) by angles \S 4. The remaining log changes are uniformly bounded. By \S 1 choose \(R,L\) to lose at most \(C+s(\log d)/4\) in log product.

On usable arms from \(i\), reset \(a(v)=p(v)/(1-p(v^-))\). Telescoping and iterating the occupancy recursion give
\[
\begin{aligned}
 g_x&=\sqrt{V(p_i)/V(p_x)}\prod_{i\prec v\preceq x}a(v),\qquad |a(v)-1/d|\le C(B_0+B_1)(v),\\
 |p_x-p_0|&\le Cd^{-r(x)}+C\sum_{i\prec v\preceq x}d^{r(v)-r(x)}(B_0+B_1)(v).
 \end{aligned}
\tag{Ar6}\label{eq:Ar6}\]
At depth \(r=r(x)\) test every arm vertex against
\[
(B_0+B_1)(v)\le\epsilon_0((1+r)^{-U_0}+t(v)).
\tag{Ar7}\label{eq:Ar7}\]
On success the absolute log error relative to \(c_i^2d^{-2r}\) for \(g_x^2\), and both endpoint errors, are bounded by \(C((1+r)^{1-U_0}+\epsilon_0\sum t)\). Taking \(C\epsilon_0\le\kappa\), \hyperref[eq:Ar1]{(Ar1)}--\hyperref[eq:Ar2]{(Ar2)} pay \hyperref[eq:S9]{(S9)} since \(e^{u+z}-1\le C(u+e^z-1)\) for bounded \(u\ge0,\ z\ge0\). Broken active arms meet the one-neighborhood of \(D\), paid by \hyperref[eq:Ar1]{(Ar1)}. Deleted chords have another chord within \(L+2\) or minimum depth zero, covered by \hyperref[eq:S2]{(S2)},\hyperref[eq:Ar2]{(Ar2)}. Exceptions cost boundedly per tree.

At first violation \(v\), write \(a=r(v),s=r-a\). The passing prefix has squared product through \(v\) at most \(Cd^{-2a}\exp(\kappa\sum_{u\preceq v}t(u))\), because the entering edge costs boundedly even at failure. By \hyperref[eq:Ar5]{(Ar5)}--\hyperref[eq:Ar6]{(Ar6)} the total actual and nominal squares over descendants, including the exponential in \hyperref[eq:S9]{(S9)}, cost \(Cd^{-2a}e^{-(c-\rho)s}\) times the maximal prefix exponential of \hyperref[eq:Ar1]{(Ar1)}. This multiplier is bounded if every ancestor \(u\) has distance \(l\) to another chord at least \(k/6,\ k=a-r(u)\), by geometric summation. Otherwise take the first violating ancestor. The multiplier costs \(Ce^{\rho k}\), and possible \(v\)'s have total nominal weight at most \(Cd^{-k+3l}W_{s+k+l+2}\) by \S 1 counting from that chord. This counts each eligible \(v\) at least once, after which \hyperref[eq:Ar5]{(Ar5)} sums all suffixes with the given offset. Sum by \hyperref[eq:S2]{(S2)} for sufficiently small \(\rho\).

In the bounded case the violation indicator costs at most a fixed polynomial in \(1+s\) times
\((1+a)^{U_0 J}B_0(v)^J+d^{2a}w_v B_1(v)^4\)
with \(M=4U_0\) in \hyperref[eq:Ar4]{(Ar4)}, since \(1+r\le(1+a)(1+s)\). Apply \hyperref[eq:Ar3]{(Ar3)}--\hyperref[eq:Ar4]{(Ar4)} and sum against \(d^{-2a} e^{-(c-\rho)s}\).

%% file: a-positive.tex
\section{Positive comparison}\label{sec:positive}

Let \(\mu\) be any induced hard-core law with activities in \([0,\lambda_c]\), spins extended by zero. Use ambient \(G_l,G,D\) of Section~\ref{sec:walks}, \(L,\mathcal E\) of Section~\ref{sec:transport}, \(m=1-\deg/\Delta\). Functions also denote diagonal matrices.

\Needspace{3.3\baselineskip}
\subsection{Discounted walks}\label{unit:positive:1}

Put \(e=2\sum_l d^{-l}G_lD,\ e'=e+dG_1e,\ a=(1+e)^{-1}\). By \hyperref[eq:T1]{(T1)} and \(GG_{\le l}\le C(l+1)G\) (Section~\ref{unit:clocks:1}), \(Ge'\le C\). Across neighbors \(e(y)\le(d^2+4)e(x)\). Indeed prepend \(xy\) to paths avoiding \(x\), otherwise split there and discard prefixes of total \(d^{-2l}\)-weight at most \(2\sum_l d^{-l}\).

For \(0\le\tau\le1\), set \(r_{xy}=d^{-1}\sqrt{a_xa_y}\). Let \(U^\tau\) sum all nonreversing walks including trivial ones with edge weights \(s_{xy}=r_{xy}\exp(-(\tau_x+\tau_y)/2)\). Then
\[
0\le U^\tau\le U^0\le CG,\quad U^0(x,x)\le1+e(x),\quad
 (U^\tau)^{-1}\asymp L+m+e'+\tau .
\tag{F1}\label{eq:F1}\]
The inequalities are entrywise, the comparison in quadratic forms. In induced \(J\) let \(F_J(x)\) sum first returns with weight \(d^{-l}\prod_{i<l}a_{x_i}\). We prove \(F_J(x)\le a_x e_J(x)\le1-a_x\), restricting only paths and cycles in \(e_J\). Keep the first step, then each interior vertex's last departure. At retained \(u\) deleted excursions avoid earlier retained vertices, leaving a smaller graph \(J'\). Dropping junction restrictions, induction bounds their factor by \(a_u/(1-F_{J'}(u))\le1\). Simple cycles thus cost at most \(2a_xD_J(x)\). The route \(x,u,x\) requires an excursion, costing at \(u\) at most \(a_uF_{J-x}(u)/(1-F_{J-x}(u))\le e_{J-x}(u)\). This suffices since splitting the first step gives \(e_J(x)\ge2D_J(x)+d^{-2}\sum_{u\sim_J x}e_{J-x}(u)\). Last departures including endpoint excursions similarly leave a simple path, giving \(\sqrt{a_xa_y}U^0(x,y)\le G(x,y)\).

For \(u=U^\tau f\), totals from \(y\) excluding predecessor \(x\) satisfy \(u_{xy}=u_y-s_{xy}u_{yx}\). Eliminating them from \(u_x=f_x+\sum_y s_{xy}u_{xy}\) gives inverse form edge coefficients \(s/(1-s^2)\asymp1\) on squared differences and residual diagonal \(m_x+\sum_{y\sim x}(1/\Delta-s/(1+s))\). Each summand compares to \(e_x+e_y+\tau_x+\tau_y\). Use \(\tau_y f_x^2\le2\tau_y f_y^2+2(f_x-f_y)^2\). Isolates have \(m=1\).

Discount each visited vertex in \(G^\tau\) by \(\exp(-\tau_x)\), additionally by \(a_x\) in \(W=W^\tau\). For \(f\ge0\),
\[
f^\top G^\tau f\le Cf^\top U^\tau f.
\tag{F2}\label{eq:F2}\]
Telescoping \(1-a=ea\), splitting paths and paying at most \(\exp(1)\) for double discount gives \(G^\tau\le W+CW e G^\tau\). Substitute its transpose once. Since \(W\le U^\tau\) and \(\|\sqrt e G^\tau\sqrt e\|\le C\) by Schur with \(Ge\le C\), corrections cost \(C\|\sqrt e U^\tau f\|^2\), sufficient by \hyperref[eq:F1]{(F1)}.

\Needspace{3.3\baselineskip}
\subsection{Simple extensions}\label{unit:positive:2}

For real \(h\) we prove
\[
\log E_\mu e^{h^\top(\sigma-E_\mu\sigma)}
 \le C(\|\tau\|_2^2+|h|^\top U^\tau|h|).
\tag{F3}\label{eq:F3}\]
Compare ordered deletion recursions under log activity changes bounded by \(b\le1\), possibly varying per update. At directed rows with missing slots zero, absolute changes \(z,z_i\) in the parent and child angles \(\operatorname{artanh}\sqrt p\) satisfy
\[
z+cz^3\le Cb_v+Q,\qquad Q=(d^{-1}\sum_i z_i^q)^{1/q},\quad 1<q<2.
\tag{F4}\label{eq:F4}\]
Hold the parent untilted. Along the straight child angle segment apply H\"older with \(q\) dual to \(p_*>2\) in Section~\ref{unit:clocks:2} \hyperref[eq:C5]{(C5)}, using its uniform deficit for arbitrary children. On the compact angle interval for activities through \(\exp(1)\lambda_c\), probability distance to \(1/d\) dominates angle distance to neutrality by the secant slope. Integrated squared distance in angles is at least \(\sum_i z_i^2/12\ge Q^2/12\), giving change at most \(Q-cQ^3\). Changing the parent costs \(b_v/2\) by differentiation, proving \hyperref[eq:F4]{(F4)} by boundedness.

Solve \hyperref[eq:F4]{(F4)} with equality on all simple extensions of each dart \(a\), both endpoints visited, failed inputs zero. Values are bounded by a constant supersolution and dominate deletion-tree changes by monotonicity. Forgetting earlier exclusions gives initial values \(u+cu^3\le Cb_{\rm head}+(Nu^q)^{1/q}\) for substochastic nonreversing transition \(N\). Put \(f_v=b_v+\max_{a\to v}u_a\) (empty maximum zero), \(M=b^\top f\). Then
\[
\mathcal E(f)+\sum mf^2+\sum f^4\le CM.
\tag{F5}\label{eq:F5}\]
Convexity gives \(u^q-Nu^q+c'u^{q+2}\le Cb_{\rm head}u^{q-1}\). Multiply by \(u^{2-q}\), sum and use \(s^{2-q}t^q\le(1-q/2)s^2+(q/2)t^2-c_q(s-t)^2\) by Taylor and homogeneity. Row and column deficits control incident squares at deficient vertices. At full vertices allowed transitions form a connected bipartite graph (complete minus matching), controlling all incident differences. Compare adjacent maxima through their common dart and use \(\sum b^2\le M\).

On extension trees choose dual weights attaining \(Q\), zero on failures, \(d^{-1}\sum w_i^{p_*}\le1\). Since local values are bounded by \(f_v\), for \(B=C(b+\tau f)\) they satisfy \(u\le e^{-\tau_v}(B_v+d^{-1}\sum_i w_i u_i)\). Under nominal choices the successive products \(W_j\) of weights have supermartingale \(p_*\)-powers. First crossing gives \(\Pr(\max W_j>t)\le t^{-p_*}\), hence \(E\max W_j^2\le C\). Iteration and Cauchy--Schwarz give
\[
u_a^2\le CE\Big(\sum_{j\ {\rm live}}B(X_j)e^{-\sum_{l\le j}\tau_{X_l}}\Big)^2
 \le C G^\tau(B\,G^\tau B)(\mathrm{head}(a))
\]
by ordering visits and separating simple portions. Thus with \(D_b=b^\top U^\tau b\), symmetry, \(Ge'\le C\) and \hyperref[eq:F2]{(F2)} give \(\sum e'f^2\le C(D_b+B^\top U^\tau B)\le C(D_b+\|\tau\|_2\sqrt M)\), using \(\|\sqrt\tau U^\tau\sqrt\tau\|\le C\) and \hyperref[eq:F5]{(F5)}. By \hyperref[eq:F1]{(F1)},
\(M^2\le D_b f^\top(U^\tau)^{-1}f\le CD_b(M+D_b+\|\tau\|_2\sqrt M)\), hence \(M\le C(D_b+\|\tau\|_2^2)\).

Tilt by \(th^\top\sigma\) for \(0\le t\le1,\ b=|h|\le1\). Bounded initial derivatives give mean changes at most \(C(b_v+\sum_{y\sim v}f_y)\). Pairing with \(b\) costs \(CM\) by Cauchy--Schwarz on edge differences and \hyperref[eq:F5]{(F5)}. Integrate this slope. Dropping coordinates with \(b_v>1\) costs at most \(\|h\|^2\le D_b\), proving \hyperref[eq:F3]{(F3)}.

\Needspace{3.3\baselineskip}
\subsection{A common potential}\label{unit:positive:3}

Use rows \(K'_i=\sqrt{w_i}K_i\) as in Section~\ref{sec:transport} \hyperref[eq:Q6]{(Q6)}, now allowing arbitrary lengths including zero and bounded shifts of origins. Set \(T=|K'|\). Then
\[
\|Tu\|^2\le C(\mathcal E(u)+\sqrt\Theta\|u^2\|_2),\qquad\|T\|\le C.
\tag{F6}\label{eq:F6}\]
Apply \hyperref[eq:Q5]{(Q5)} to \(a|u|\), then \hyperref[eq:Q2]{(Q2)} to its maximal function. Fixed shifts in \hyperref[eq:Q2]{(Q2)} cost bounded edge differences by summing along the shifts. The error costs \(Ca^2\mathcal E(u)\) by bounded weights per origin. Divide by \(a^2\) and minimize \(a^{-2}\Theta+a^2\sum u^4\). For the norm use \hyperref[eq:Q5]{(Q5)} at exponent two.

For trace-one \(B\succeq0\) take \(u_x=\sqrt{B_{xx}}\). Since \(|B_{xy}|\le u_xu_y\), \hyperref[eq:F6]{(F6)} gives
\(\operatorname{Tr}(BT^\top T)\le\|Tu\|^2\le C\max_\eta\operatorname{Tr}(B(L+\eta))\)
over \(\eta\ge0,\ \|\eta\|_2^2\le\Theta\). Bilinear minimax on these compact convex sets gives one \(\eta\) with \(T^\top T\preceq C(L+\eta)\). Capping at \(\tau=\min(1,\eta)\) preserves this up to constants. Split off coordinates with \(\eta>1\), controlling their energy and squared image by their squared norm via \hyperref[eq:F6]{(F6)}.

Put \(X=K'(\sigma-E_\mu\sigma),\ J=TU^\tau T^\top\). Then \(\|J\|\le C\) by \hyperref[eq:F1]{(F1)}. Apply \hyperref[eq:F3]{(F3)} using \(|(K')^\top s|\le T^\top|s|\), then entropy duality optimized in \(s\), to obtain for any \(\nu\ll\mu\)
\[
\log E_\mu e^{s^\top X}\le C(\Theta+|s|^\top J|s|),\quad
 \|E_\nu X\|^2\le C(\Theta+\mathrm{KL}(\nu\Vert\mu)).
\tag{F7}\label{eq:F7}\]

\Needspace{3.3\baselineskip}
\subsection{Products of squares}\label{unit:positive:4}

For \(g\sim N(0,J)\) and any tuple, repetitions allowed,
\[
E_\mu\prod_{a=1}^k X_{i_a}^2\le e^{C\Theta+Ck}E\prod_{a=1}^k g_{i_a}^2.
\tag{F8}\label{eq:F8}\]
Set \(A=(J_{i_ai_b})\ge0\) entrywise. A zero diagonal entry forces a zero row of \(T\). Otherwise minimize \(\frac12u^\top Au-\sum\log u_a\) over positive vectors. The diagonal ensures coercivity, hence \(u_a(Au)_a=1\). Bound each square by \(Cu_a^{-2}e^{u_a|X_{i_a}|}\), sum over signs and apply \hyperref[eq:F7]{(F7)}. The quadratic cost is at most \(u^\top Au=k\) even after collecting repetitions.

Tilting the Gaussian tuple by \(u\) gives entropy \(k/2\), means \(1/u_a\) and variances \(A_{aa}\le u_a^{-2}\). For standard normal \(Z\), \(E\log|1+hZ|\ge-C\) uniformly for \(0\le h\le1\) by bounded density near zero for \(h>0\). Jensen under the tilt thus bounds the Gaussian product expectation below by \(e^{-Ck}\prod u_a^{-2}\), proving \hyperref[eq:F8]{(F8)}. Expanding the exponential and using \(2ce^C\|J\|\le1/2\) gives
\[
\log E_\mu e^{c\|X\|^2}\le C\Theta-\tfrac12\log\det(I-2ce^C J)
 \le C(\Theta+\operatorname{Tr}J).
\tag{F9}\label{eq:F9}\]

\Needspace{3.3\baselineskip}
\subsection{Nonlinear oscillations}\label{unit:positive:5}

For any real \(B\) with feasible flip bounds \(h_x\ge0\), without a lower activity bound,
\[
\log E_\mu e^{B-E_\mu B}\le C\min\{\|\tau\|^2+h^\top U^\tau h,\ \sum_x h_x^{4/3}\}.
\tag{F10}\label{eq:F10}\]
Suppose \(h\le1\), \(\nu\propto e^B\mu\). Under any feasible conditioning, tilted odds at \(x\) equal activity times tilted neighbor vacancy probability given \(x\) vacant, times the conditional mean of \(e^{B(1)-B(0)}\) given all these vacancies. Factoring vacancies in order therefore gives \hyperref[eq:F4]{(F4)} with \(b=h\) on directed rows. Forced sites agree. Otherwise occupancies are comparable to activity since odds are bounded by \(\exp(1)\lambda_c\) and all vacancy factors bounded below. Hence Bernoulli divergence is bounded by squared angle change times \(C\), by the chi-square bound and \(|p-p^\prime|\le C\sqrt{p^\prime}|\Delta\operatorname{artanh}\sqrt p|\).

Take independent exponential reveals at rates \(\rho_x=h_x/v_x\le1,\ v=U^\tau h\), zero off the source support. Then \(\rho\preceq(U^\tau)^{-1}\). On components meeting the support, the difference on \(g\) equals \(\sum_{xy\in E}s_{xy}v_xv_y(g_x/v_x-g_y/v_y)^2/(1-s_{xy}^2)\) by the inverse formula. After positive-rate reveals \(B\) is constant on each fiber by flip connectivity. On the unrevealed graph \(J_t\) including forced sites, bound angle changes by \(a_t(x)=C(h_x+\sum_{y\sim_{J_t}x}u^{J_t}_{x\to y})\), zero outside. Averaging the entropy chain rule over reveal times gives
\[
\log E_\mu e^{B-E_\mu B}=\mathrm{KL}(\mu\Vert\nu)
 \le C\int_0^\infty\sum_x\rho_x E a_t(x)^2\,dt .
\]
Through time one use the full graph, costing \(C(f^\top\rho f+\mathcal E(f))\le C(D_h+\|\tau\|^2)\) by \S 2. Later the undiscounted iteration of \S 2 retaining the predecessor bounds \(a_t(x)^2\) by \(C\sum_\pi d^{-k}h_{x_k}\sum_{j\le k}h_{x_j}\) over simple paths \(\pi=(x,\ldots,x_k)\) in \(J_t\). Survival contributes \(e^{-t\sum_{y\in\pi}\rho_y}\). Split at \(j\), discount both halves at half rate, reverse the first and allow intersections. With \(S=G^{t\rho/2}\) the integrand is at most \(C\sum_y(S\rho)_yh_y(Sh)_y\le Ct^{-2}\sum_{y:\rho_y>0}h_y^2/\rho_y=Ct^{-2}D_h\). Indeed \(S\rho\le C/t\) by telescoping bare path discounts using \(ue^{-u}\le1-e^{-u}\), hence \(\|\sqrt\rho S\sqrt\rho\|\le C/t\) by Schur.

Integrate and choose \(\tau=h^{2/3}\) for the second bound by \hyperref[eq:F1]{(F1)}. Setting spins with \(h_x>1\) to zero in \(B\) preserves other bounds and costs at most \(2\sum_{h_x>1}h_x\), absorbed by either estimate.

%% file: a-transport.tex
\section{Transported spin averages}\label{sec:transport}

Use the bare law and simple-path kernels of Section~\ref{sec:walks}. For \(P=(x_0,\ldots,x_t)\), put \(A=P\cup N(P)\). A path cost \(Z(P)\ge1\) satisfies, for fixed \(c,C>0\) uniformly over horizons and vertex or incoming dart starts,
\[
E_{\rm bare}[\mathbf1_{\rm live}\exp(cZ(P))]\le(2n+2)^C.
\tag{Q1}\label{eq:Q1}\]
Mass is unnormalized. H\"older allows fixed finite sums.

\Needspace{3.3\baselineskip}
\subsection{Trace inequality}\label{unit:transport:1}

Let \(P_0\) be symmetric random walk holding at missing ports, \(L=I-P_0,\ \mathcal E(f)=f^\top Lf\). For \(s>0\) set \(R_s=(L+sI)^{-1}=\sum_j(1+s)^{-j-1}P_0^j\), \(H_s=\{x\in A:R_s\mathbf1_A(x)>K\}\), \(t_x=\sup\{s:x\in H_s\}\) (empty supremum zero) and \(\Theta=\int|H_s|ds=\sum_A t_x\). Thus \(H_s=\{x\in A:t_x>s\}\), \(t_x\le1/K\).

For large \(K=K(d)\), \(1+\Theta\) is a path cost. Fix dyadic \(r\ge1,\ 1/(2r)<s\le1/r\). Kill the padded walk before each step with probability \(s/(1+s)\). Expected visits to \(S\) including time zero equal \((1+s)R_s\mathbf1_S\). Let \(D_s=\{v\in A:\Pr_v(\text{at least }M\text{ visits to }A)>1/2\}\). Restarting at visits \(1,M+1,\ldots\) to \(A\setminus D_s\) bounds expected visits there by \(2M\) everywhere. For \(K\ge4M\), symmetry gives \(2M|H_s\setminus D_s|\le\sum_{D_s}R_s\mathbf1_{H_s\setminus D_s}\le2M|D_s|\).

Lift to the \(\Delta\)-regular tree of reduced port words, holding ports self-reversing. Without killing, a specified depth-\(k\) vertex has hitting probability \(d^{-k}\) by gambler's ruin and expected visits after arrival \(d/(d-1)\). Assign \(v\in A\) to itself on \(P\), otherwise to a neighboring \(x_i\). Prepend \(x_iv\) if needed, canceling immediate reversal. This injectively converts words to routes from \(x_i\). Visiting any word with given route prefix of length \(k\ge1\) costs at most \(d^{1-k}\), since undoing the change leaves a common prefix of length at least \(k-1\).

Routes following \(P\) then taking at most one further step have bounded expected visits by geometric summation. Any other route reaching \(A\) through time \(8r\) has length at most \(8r+1\). A failure prefix costs in total \(C b_{16r}(x_i)\) by the prefix bound and \hyperref[eq:T2]{(T2)} notation. Otherwise after leaving \(P\) at \(x_h\) the first recontact costs at most \(Cd^{-|i-h|}a_{h,16r}\). If none occurs append a fixed edge back to \(P\). The preceding vertex was off \(P\), so this gives the same witness or first failure, injectively at factor \(d\). Survival beyond \(8r\) costs at most \(e^{-2}\). Hence for \(M\) sufficiently large each start in \(D_s\) has \(\sum_h d^{-|i-h|}(b_{16r}(x_h)+a_{h,16r})\ge c\). Squaring, summing with bounded ownership and using the summable convolution gives \(|H_s|\le C\sum_h(b_{16r}(x_h)+a_{h,16r})^2\). Integrating and shifting four scales proves the claim by \hyperref[eq:T2]{(T2)}.

For dyadic \(R\ge1,\ s=1/R\), suppose \(0\le w_R\le CsR_s\mathbf1_{A_R}\) with bounded overlaps separately for \(A_R\subset A\) and the weight supports. Then \(w=\sum_R w_R\) is bounded by stochasticity and
\[
\sum w f^2\le C(\Theta+\mathcal E(f)+\sum f^4).
\tag{Q2}\label{eq:Q2}\]
This includes \(w=\mathbf1_A\) since \(R_1\ge I/2\). Use the majorants restricted to the supports. By definition and the maximum principle \(R_u\mathbf1_{\{x\in A:t_x\le u\}}\le K\). The part from \(t_x>s\) has squared norm \(O(\Theta)\). Indeed in each scale's square assign pairs to the larger \(u=t_x\). Other sources with \(t_y\le u\) give density at most \(CKu\) by \(sR_s=(s/u)uR_u+(1-s/u)sR_s uR_u\). Each assigned source has bounded mass, so bounded overlaps suffice. Pair with \(f^2\) by Young.

Among \(t_x\le s\), remove \(t_x>u\), losing mass \(O(|H_u|)\). Remaining density \(W_u\) satisfies \(R_uW_u\le CK\). Scales \(s<2u\) contribute \(CKs/u\) each by the maximum principle. For \(s\ge2u\) sum using \(R_usR_s\le2R_u\) and bounded source overlap. Schur with \(\sqrt{W_u}\) bounds \(\|\sqrt{W_u}R_u\sqrt{W_u}\|\), giving \(\sum W_u g^2\le C(\mathcal E(g)+u\|g\|^2)\). Take \(u=4^k,\ g_k=\min(2^k,(|f|-2^k)_+)\). Sum over integers using disjoint edge increments, \(\sum g_k^2\asymp f^2,\ \sum4^k g_k^2\le Cf^4\) and removed cost \(C\sum4^k|H_{4^k}|\le C\Theta\).

\Needspace{3.3\baselineskip}
\subsection{Transport of sources}\label{unit:transport:2}

Uniform nonreversing averages \(N_j\) on padded ports starting with all slots satisfy \(G_j\le(\Delta/d)N_j,\ N_0=I\) and
\[
\sum_{j\le BR}N_j\le C_B R_{1/R}.
\tag{Q3}\label{eq:Q3}\]
On the lifted tree the first hitting time \(T_j\) of sphere \(j\) has mean at most \(\Delta j/(d-1)\) by radial drift stopped first at bounded times. The sphere is uniform given \(T_j\). Retain these distinct times in the resolvent, using \(E(1+1/R)^{-T_j-1}\ge c_B\) by Jensen.

Put \(\mathcal S h=\sum_l(1+l)^{-4}G_lh\). For \(h\ge0\),
\(G_j\mathcal S h\le C(1+j)^5\mathcal S h,\ G\mathcal S h\le CGh\).
Indeed splice two paths at their first common point along the first. The retained path is simple. Given it and the splice, discarded portions to the junction cost one bubble \hyperref[eq:T1]{(T1)} over all lengths. For lengths \(j,l\) and retained length \(k\), use \(j+1\) possible positions and \(1+k\le(1+j)(1+l)\) for the first estimate. For the second count \(l+1\) positions from the end and sum \((1+l)^{-3}\).

Before sampling \(P\) apply \(\mathcal S\) to any fixed sum of nonnegative charges with bounded \(Gh\), including \(e\) of positive comparison (Section~\ref{sec:positive}) \S 1 and \(1/n\), capping at one to obtain \(V_0\). Thus \(1/n\le V_0\le1,\ GV_0\le C,\ h\le CV_0\). For every such \(h\), \(1+\sum_A h\) is a path cost by ordered moments since \(G(h+dG_1h)\le C\) bounds expected remaining sums on \(P\) after each prefix.

Allow path-dependent \(W\ge0\) before sampling spins. Set \(V=\min(1,V_0+\mathcal S W)\), so \(\|\mathcal S W\|_1\le C\|W\|_1\) by reversal. Both functions \(V_0,V\) satisfy \(G_jV\le C(1+j)^5V\) (bounded row mass handles capping), hence neighbor ratios bounded by \(C_{\rm nb}\). Set \(a=\log_d C_{\rm nb}\), choose \(c_0\) small with \(H=1/(10c_0)>12a\). Put \(r_x=\lceil\log_d(1/V(x))\rceil\), and round \(c_0\log_d(1/V(x))\) down dyadically with minimum one to obtain \(R(x)\). For \(x\in A_R=\{x\in A:R(x)=R\}\), \(V(x)>d^{-2R/c_0}\), and \(V(x)\le d^{-R/c_0}\) if \(R>1\). Allow
\[
0\le w_R(z)\le \frac{C}{R}\mathbf1_{\{V(z)\le d^{-HR}\}}
 \sum_{x\in A_R}\sum_{j\le BR}G_j(x,z).
\tag{Q4}\label{eq:Q4}\]
Within \(5R+C\) of the support, \(\log_d(1/V)\) lies between \((H-5a)R-O(1)\) and \((2/c_0+(B+5)a)R+O(1)\). Thus scale overlap is bounded. The coefficient 5 can increase before choosing \(c_0\), independently of \(B\). Hence \hyperref[eq:Q3]{(Q3)} gives \hyperref[eq:Q2]{(Q2)}, and retaining only \(t_x\le1/R\) gives \(w_R\le C_B/R\) by the maximum principle. Fixed shifts preserve both bounds via \(P_0R_s\le(1+s)R_s\).

\Needspace{3.3\baselineskip}
\subsection{Uniformity in length}\label{unit:transport:3}

For \(f\ge0,\ Mf=\sup_{k\ge0}P_0^kf,\ 1<p<\infty\),
\[
\sup_jG_jf\le CMf+E_f,\quad
 \|E_f\|_2^2+\mathcal E(Mf)\le C\mathcal E(f),\quad
 \|Mf\|_p\le C_p\|f\|_p.
\tag{Q5}\label{eq:Q5}\]
Where \(Mf>f\), \(P_0Mf\ge Mf\), so \(\langle Mf-f,LMf\rangle\le0\). For a stationary walk apply Doob to the reverse martingale \(P_0^jf(X_j)=E[f(X_0)\mid X_j,X_{j+1},\ldots]\). Conditioning back on \(X_0\) bounds even powers, repeating for \(P_0f\) bounds odd.

Removing immediate reversals gives \(N_j=Q_j(P_0)\), \(Q_0=1,Q_1=z,dQ_{j+1}=\Delta zQ_j-Q_{j-1}\). Round \(\Delta j/(d-1)\) to the nearest integer \(m_j\) of parity \(j\). Then \(\sum_j|Q_j(z)-z^{m_j}|^2\le C(1-z)\) on \([-1,1]\). By parity take \(z\ge0\). Away from one both roots have modulus at most \(\rho<1\), giving \(O((j+1)\rho^{j-1})\) even at coincidence by divided differences. Near one the dominant root is \(1-\Delta h/(d-1)+O(h^2)\), \(h=1-z\), with coefficient \(1+O(h)\), the other coefficient \(O(h)\). Expanding logarithms gives error \(O((h+jh^2)e^{-cjh})\), with squared sum \(O(h)\). Apply the spectral theorem to \(E_f=(\Delta/d)(\sum_j|(N_j-P_0^{m_j})f|^2)^{1/2}\).

\Needspace{3.3\baselineskip}
\subsection{Quadratic moments}\label{unit:transport:4}

For \(\mu\) of positive comparison (Section~\ref{sec:positive}) put \(\delta\sigma=\sigma-E_\mu\sigma\). Before sampling spins take nonnegative row weights \(w_i\), \(|K(i,y)|\le CG_{l_i}(z'_i,y)\) with \(z'_i\) the weight origin \(z_i\) or a neighbor. For a path cost independent of \(W\) and the rows,
\[
\log E_\mu\exp(c\sum_i w_i|(K\delta\sigma)_i|^2)\le C(Z(P)+\|W\|_1)
\tag{Q6}\label{eq:Q6}\]
in either case below.

\begin{enumerate}

\item Origins in \(A\), bounded weight per origin \(z\), \(r_z-O(1)\le l_i\le C(1+r_z)\).

\item Total weight per origin and scale satisfying \hyperref[eq:Q4]{(Q4)}, \(2R/c_0-O(1)\le l_i\le CR\).

\end{enumerate}

By \hyperref[eq:F9]{(F9)} and \hyperref[eq:F1]{(F1)} it suffices to bound \(\Theta\) plus the weighted sum at \(z=z'_i,\ l=l_i\) of
\[
(G_lUG_l)_{zz}\le C(e(z)+d^{-l}+(1+l)^{12}V_0(z)^2),\qquad U=U^0.
\tag{Q7}\label{eq:Q7}\]
Attenuate simple paths by the factors of \(U_l\), the length-\(l\) term. Telescoping gives lost mass \(\le C\sum_{j\le l}(G_je)(z)\le C(1+l)^6V_0(z)\). By positivity of the form and bounded entries, it suffices to add its square to \((U_lUU_l)_{zz}\), up to constants.

Cancel immediate reversals successively at both joints of words of lengths \(l,m,l\). Let \(p,q,s\) count canceled pairs across joints \(12,23,13\), respectively. Surviving lengths \(l-p-s,m-p-q,l-q-s\) are determined by these counts and total reduced length. Restoring runs in reverse order costs \(Cd^{-j}\) per run of \(j\) pairs by \(Cd^j\) choices. Nonempty reductions thus cost \(C(U(z,z)-1)\le Ce(z)\). Empty ones require \(p=q,\ s=l-p\), costing \(C\sum_p d^{-l-p}\). This proves \hyperref[eq:Q7]{(Q7)}.

By neighbor comparison use weight origins. Case 1 costs \(CV(z)\) per unit weight. In case 2 each source \(x\) gives bounded mass and \(d^{-l}\le CV(x)\). The squared term costs \(C_B(1+R)^{17}d^{-HR}V(x)\) by \hyperref[eq:Q4]{(Q4)} on one factor and \(G_jV\) on the other. Where \(V>2V_0\), \(e\le C\mathcal S W\), with bounded total weight per site. Else \(R\asymp R_0(z)\), the scale using \(V_0\), by \S 2. Thus \(e\) costs per source at most \(Ch(x)\) with fixed \(h(x)=\sum_z e(z)G_{\le C_B R_0(z)}(x,z)/R_0(z)\). Splicing gives \(Gh\le CGe\) counting positions from the end. Take \(Z=1+\Theta+\sum_A(V_0+h)\), since \(\sum_A V\le\sum_A V_0+C\|W\|_1\).

%% file: a-sparse.tex
\section{Hessian comparison after sparse observations}\label{sec:sparse}

\Needspace{3.3\baselineskip}
\subsection{Uniform comparison}\label{unit:sparse:1}

Use the exterior \(H\), roots \(X\), pivot assignments \(k(i)\), breadth-first forest and chord endpoints \(W\) of Section~\ref{sec:forest}. Observe spins \(\omega\) on the endpoints \(D\) of chords within distance \(L\) of another chord, for large fixed \(L\). In the critical exterior law \(\pi\) include root factors \(\ell_{u_i}=1+u_i X_i\), where \(X_i=(1-\sigma_i)/q-1,\ q=1-1/d,\ p_0=1/(d+1)\). Take disjoint ordinary sets \(Y,U\), with \(u_i\in[0,1-a]\) on \(Y\), \(a>0\) fixed, and \(u_i=1\) on \(U\). Require \(\operatorname{dist}_H(Y,D)\ge2\). Exceptional labels elsewhere lie in \([0,1]\). Let \(J\) remain after removing observed, forced and zero-activity sites. Set \(F=F_\omega(y)=\pi[\prod_{i\in Y}\ell_{y_i}/\ell_{u_i}\mid\omega]\), \(f=f_\omega=\log F,\ f(u)=0,\ \mu_i=\partial_i f(u)=\pi[X_i/\ell_{u_i}\mid\omega]\).

With depth \(r\) and \(V(p)=p(1-p)\), sum original oriented chords from tree \(i\) to tree \(j\), even if deleted, defining
\[
N_{ij}=\frac{\sum_{xy:i\leftrightarrow j}(-1/d)^{r(x)+r(y)+1}}{d^2V(p_0)}\quad(i\ne j),\qquad N_{ii}=0.
\tag{S1}\label{eq:S1}\]
Write \(K\) for the absolute-term version and \(k_i^*\) for its row sums. Add \(|X\setminus(Y\cup U)|\) to a common bare charge \hyperref[eq:Q1]{(Q1)} (Section~\ref{sec:transport}) to form \(Z\ge1\). By forest \hyperref[eq:Fr1]{(Fr1)},\hyperref[eq:Fr11]{(Fr11)}, with \(r_e\) the smaller endpoint depth,
\[
W_h=\sum_{e:\exists f'\ne e,\ \operatorname{dist}_H(e,f')\le h}d^{-2r_e}\le ChZ\quad(h\ge1),\qquad
 |\sum_{i,j\in X}N_{ij}|\le CZ.
\tag{S2}\label{eq:S2}\]
Restriction to \(Y\) in the signed bound costs \(C|X\setminus Y|\) by \hyperref[eq:S6]{(S6)}, used only for \(U=\varnothing\). Section~\ref{sec:arms} supplies \(B_\omega\ge Z\) satisfying \hyperref[eq:S9]{(S9)} and, separately under each real law,
\[
\pi e^{cB_\omega}\le e^{CZ}.
\tag{S3}\label{eq:S3}\]
Put \(A=A_\omega=B_\omega+\sum_Y|\mu_i|^2\). Uniformly on \(\max_Y\operatorname{dist}(y_i,[0,1])<\tau\) for fixed \(\tau>0\), there are common bounds \(E=E^\top\ge0\) entrywise and \(s_i\), with \(b_i=\sum_{j\in Y\setminus\{i\}}(K_{ij}+E_{ij})\), such that on \(Y\)
\[
F\ne0,\quad |\partial_{ij}f-N_{ij}|\le E_{ij},\quad |\partial_i f|\le s_i,\quad
 b_i+s_i\le C,\quad \sum E_{ij}+\sum_i(b_i^2+s_i^2)\le CA.
\tag{S4}\label{eq:S4}\]
Integrating twice on segments gives, for \(h=y-u\) and bilinear pairings,
\[
f(y)=\mu^\top h+\tfrac12h^\top Nh+R_\omega(y),\quad
 |R_\omega|+\|h\|_\infty\|\nabla R_\omega\|_1\le CA\|h\|_\infty^2.
\tag{S5}\label{eq:S5}\]

\Needspace{3.3\baselineskip}
\subsection{Counting and continuation}\label{unit:sparse:2}

On all roots, for fixed \(\eta>0\),
\[
\max k_i^*\le C,\quad \sum_i(k_i^*)^2+\sum_{ij}e^{-\eta|k(i)-k(j)|}K_{ij}\le C_\eta Z.
\tag{S6}\label{eq:S6}\]
At \(r_e=r\) the row sums \(v_r\) have maximum \(Cd^{-r}\) by descendant counting and total \(C(1+r)^2Z\) by clocks \hyperref[eq:C4]{(C4)} (Section~\ref{sec:clocks}), since each chord gives a distinct simple route of length \(2r+O(1)\). Sum \(\|v_r\|_2\le C(1+r)d^{-r/2}\sqrt Z\), giving also \(\|\sum_{r\ge m}v_r\|_2^2\le C(1+m)^2d^{-m}Z\). The lag bound follows by summing the fixed-lag estimate after \hyperref[eq:C4]{(C4)}. Roots near a chord within fixed distance cost a short failure. Follow its bounded arms and chord from the later assigned pivot until repetition, including cycles from one pivot. Each such prefix has bounded multiplicity and failure probability bounded below, so forest \S 1 (Section~\ref{sec:forest}) applies, allowing constant initial exceptions.

Let \(P_l\) count length-\(l\) nonbacktracking walks weighted \(d^{-l}\) in \(H-D\) or any induced subgraph. For \(1<b<\infty\),
\[
\|P_l\|_{b\to b}\le C_b e^{-c_b l}.
\tag{S7}\label{eq:S7}\]
Forest pieces have Euclidean norm \(C(l+1)d^{-l/2}\) by splitting at the highest ancestor, since descent of length \(j\) has row sums \(\le1\) and column sums \(\le d^{-j}\). A block of length \(M<L\) uses at most one distinct chord. From first to last traversal at prescribed positions the matrix is a discounted partial permutation. Chords form a matching, repetitions must keep direction and intervening forest routes are unique. Summing positions gives norm \(O((1+M)^4d^{-M/2})<1/2\) for fixed large \(M\). Drop join restrictions between blocks and interpolate with bounded row and column sums.

Simple length-\(l\) paths from one site ending at roots number at most \(Cd^{0.7l}\). With \(j\le1+l/L\) forced crossings there are at most \(l/2\) downward steps since depth ends at zero and changes by at most one. Each has at most \(d\) choices. Up and down lengths of forest segments have at most \(\binom{l+2j+2}{2j+2}\) choices, summing to \(O(d^{0.2l})\) by the binomial bound for large \(L\).

Order neighbors independently of labels. Splitting off a vertex gives partition multiplier \(1+\lambda\prod_h(1-p_h)\) by telescoping vacancies, with child occupancies computed deleting parent and earlier siblings. Write \(p=\tanh^2 z,\ z=\operatorname{arsinh}(\sqrt\lambda\prod_h\operatorname{sech}z_h)\). At test roots \(\lambda=\lambda_c(1-y_i)/(1+y_i/(d-1))\), so choose square roots within \(O(\sqrt\tau)\) of nearest-real-label values. In a fixed neighborhood of the real input box the map is holomorphic and child derivatives on noninitial rows \(-\tanh z\tanh z_h\) have squared sum \(\le(1+\epsilon)/d\) by \hyperref[eq:C5]{(C5)}. Integrate on input segments and iterate. Descent paths are simple, hence by Cauchy--Schwarz and the root count, depth \(l\) sources cost \(C\sqrt\tau((1+\epsilon)d^{-0.3})^{l/2}\), allowing a constant initial factor. For small \(\epsilon,\tau\) summation closes induction on subproblem size. Thus multipliers \(\cosh^2 z\) stay away from zero, as do vacant factors \(1+y_i/(d-1)\), proving nonvanishing and existence of the normalized log by convexity.

Stop instead at first changed root with bounded terminal differences, comparing through nearest real labels and keeping zero rows. The same tail gives at unchanged positive sites, when all paths to changes have length at least \(m\),
\[
|\Delta\log p|+|\Delta\log V(p)|\le Ce^{-cm}.
\tag{S8}\label{eq:S8}\]
Indeed cancel the activity in \(p=\lambda(1-p)\prod_h(1-p_h)\) and use Lipschitz vacancy logs. At changed roots \(|p(y)|\le Cp(u)\) by the reference lower bound. Varying one label changes \(F\) by a bounded ratio both ways since its affine factor \(1+y_i/(d-1)+\lambda_c(1-y_i)\prod_h(1-p_h)\) stays close to a real value at least one. This bounds scores too.

\Needspace{3.3\baselineskip}
\subsection{Arms}\label{unit:sparse:3}

Use reference marginals \(p_v\) in \(J\) and \(k(vw)=\sqrt{p_vp_w/((1-p_v)(1-p_w))}\). For each chord incidence \(x\) let \(\Gamma_x\) be its forest arm from \(i=i(x)\). It is usable if \(i\in Y\) and arm and chord \(e(x)\) survive. Set \(g_x=\prod_{\Gamma_x}k\) on usable arms, zero otherwise, \(a_B(\Gamma)=\sum_{v\in\Gamma}e^{-\delta\operatorname{dist}_H(v,B)}\), and \(\alpha_x=a_{W_*\setminus e(x)}(\Gamma_x)\), removing both current endpoints from the surviving endpoints \(W_*\). Empty targets give zero. With \(b_i^0=(1-u_i)/d,\ c_i^2=V(b_i^0)/V(p_0)\), Section~\ref{sec:arms} gives for any fixed \(A',\delta>0\) before choosing \(L\),
\[
\begin{aligned}
 &\sum_{\rm usable}\big[|g_x^2-c_i^2d^{-2r(x)}|+g_x^2(e^{A'\alpha_x}-1)
 +d^{-2r(x)}(|p_x-p_0|+|p_i-b_i^0|)\big]\\
 &\qquad+\sum_{\substack{\rm unusable\\i(x)\notin U}}d^{-2r(x)}\le CB_\omega .
\end{aligned}
\tag{S9}\label{eq:S9}\]

\Needspace{3.3\baselineskip}
\subsection{Ordered paths}\label{unit:sparse:4}

Fix common orders for all targets from \(i\). Differentiating the recursion in log activity at \(j\) gives covariance as the sum over available paths \(\Gamma=(v_0=i,\ldots,v_m=j)\) of \((-1)^m V(p_i)\prod_{h=1}^m p_h^{\rm ord}\), using ordered arrival occupancies. Indeed each child derivative carries \(-V(p)/(1-p_h)\), telescoping until \(j\), also at complex labels. With only the predecessor deleted, reference arrivals become \(p_h^*=p_{v_h}/(1-p_{v_{h-1}})\) by exclusion, hence
\[
V(p_i)\prod_h p_h^*=\sqrt{V(p_i)V(p_j)}\prod_{\Gamma}k.
\tag{S10}\label{eq:S10}\]
At reference labels with one crossing \(e\) between trees, \(\sum_h|\log(p_h^{\rm ord}/p_h^*)|\le Ca_{W_*\setminus e}(\Gamma)\). With \(k_*\ge2\) crossings the sum on the two end forest segments is at most
\[
C(1+k_*+a_{W_*}(\Gamma)).
\tag{S11}\label{eq:S11}\]
Indeed for additional deletions \(D_h\) of earlier vertices and siblings, take simple first hits in \(J-v_{h-1}\). With \(b=p_*/(p_*-1)<2\) from \hyperref[eq:C5]{(C5)},
\[
|\log(p_h^{\rm ord}/p_h^*)|\le C_\epsilon
 \left(\sum_{\gamma:v_h\to D_h}((1+\epsilon)/d)^{|\gamma|}\right)^{1/b}.
\tag{S12}\label{eq:S12}\]
Interpolate first-hit angles to zero. At length \(l\), angular products multiplied by \(d^l\) have bounded \(p_*\)-moment against nominal mass by \hyperref[eq:C5]{(C5)}. Log conversion cancels the first derivative's \(\sqrt p\) factor. H\"older gives the \(1/b\) power of nominal mass, then H\"older over lengths with geometric slack gives \hyperref[eq:S12]{(S12)}, also for separate route groups.

For routes touching \(B\), take \(a(v)=e^{-\kappa\operatorname{dist}_H(v,B)}\), \(T=N_J[\Gamma]\). Since twice the length dominates both endpoint distances added, slight extra inflation to \(P'=\sum_l(1+\epsilon')^lP_l\) pays both \(a\) factors for small \(\kappa\). Thus by H\"older and \hyperref[eq:S7]{(S7)} the total is bounded by
\[
C\sum_{\Gamma}(a\,P'(a\mathbf1_T))^{1/b}
 \le C\left(\sum_\Gamma a^{2/(2b-1)}\right)^{1-1/(2b)}\|a\mathbf1_T\|_2^{1/b}
 \le Ca_B(\Gamma)
\]
for small \(\delta\) by bounded degree. With one crossing, adding \(e\) preserves acyclicity, so every detour avoiding the predecessor touches \(W_*\setminus e\), even for deletion via another chord. Otherwise use \(B=W_*\). Remaining forest detours can only connect the final segment to earlier segments or their neighbors. Each segment pair has at most one forest connector. At offsets \(u,v\) from its attachments the mass is \(O(((1+\epsilon)/d)^{u+v-1})\), summable in \(v\) before and \(u\) after taking the power. This proves \hyperref[eq:S11]{(S11)}.

\Needspace{3.3\baselineskip}
\subsection{Varying other labels}\label{unit:sparse:5}

At \(y_i=u_i,y_j=u_j\), the mixed derivative is covariance times both score differences \(\kappa_i=-d/((1-u_i)(d-1+u_i))\) and \(\kappa_j\). We claim
\[
E'_{ij}=\sup_{y_i=u_i,y_j=u_j}|\partial_{ij}f-N_{ij}|,\quad
 \sum_{i\ne j}E'_{ij}\le CB_\omega,\quad \max_i\sum_{j\ne i}E'_{ij}\le C.
\tag{S13}\label{eq:S13}\]
A single crossing \(e=xy\) fixes both arms. Any route to a changed root meets another chord. By \hyperref[eq:S8]{(S8)} and \S 4 the error against reference \hyperref[eq:S10]{(S10)} is at most \(Cg_xg_y(e^{C'(\alpha_x+\alpha_y)}-1)\). Sibling deletion killing this path requires another chord between its vertices, hence \(\alpha_x+\alpha_y\ge1\). Missing arms cost their nominal weights. For \(a\asymp b>0\) and \(u,v\ge0\), \(|uv-ab|\le C(|u^2-a^2|+|v^2-b^2|)\) since \(uv/(ab)\) lies between the normalized squares. Apply with targets \(c_i d^{-r(x)},c_j d^{-r(y)}\), comparable by adjacent depths, to products with and without exponentials. Thus \hyperref[eq:S9]{(S9)} with \(A'\ge2C'\) pays both errors. Remaining endpoint factors are uniformly Lipschitz on active arms. Replace root variances by \(V(b_i^0)\) and \(k(xy)\) by \(1/d\) using \hyperref[eq:S9]{(S9)}. Since \(\kappa_i V(b_i^0)=-1/d\), retaining parity gives \hyperref[eq:S1]{(S1)}.

For multiple crossings let \(M_t(x,y)\) sum ordered reference arrival products from first tail \(x\) to last head \(y\), length \(t\) including both crossings. Then
\[
\|M_t\|_{2\to2}\le Ce^{-c_*t}.
\tag{S14}\label{eq:S14}\]
Both outside arms are determined, so each row uses one initial history. Products telescope to angular products times the square root of final over initial occupancy, bounded since \(x\) lies on an active arm. By \hyperref[eq:C5]{(C5)} and H\"older \(M_t f_1\le C(P_t f_1^b)^{1/b}\) for \(f_1\ge0\). Apply \hyperref[eq:S7]{(S7)} at \(2/b>1\).

Each forest segment visits each depth at most twice. Thus \hyperref[eq:S8]{(S8)} summed by depth and the changed-root bound cost a constant factor per segment, altogether \(Ce^{Ct/L}\) since \(k_*\le1+t/L\). Use \hyperref[eq:S10]{(S10)}--\hyperref[eq:S11]{(S11)} on end arms, whose own chords cost a constant by depth. In the middle \(a_{W_*}\le C_R(1+t/L)+(t+1)e^{-\delta R}\), since each length-\(L/2\) interval approaches at most one chord within \(R\) for \(L>4R+4\), visiting boundedly many nearby sites. Choose \(R\), then \(L\) large. All factors outside \(M_t\) thus cost at most \(Ce^{c_*t/2}h_t(x)h_t(y)\), where \(h_t=g e^{C_1\alpha}\) restricted to usable incidences having another chord within \(t\). By \hyperref[eq:S2]{(S2)},\hyperref[eq:S9]{(S9)} with \(A'\ge2C_1\), \(\|h_t\|_2^2\le C(B_\omega+tZ)\). Hence \(\sum_t e^{c_*t/2}h_t^\top M_t h_t\le CB_\omega\), even with separate pair suprema. All required losses are fixed before the final increase of \(L\).

For rows, Cauchy--Schwarz with \hyperref[eq:C5]{(C5)} and \S 2's root count bounds reference length-\(l\) mass by \(Cd^{-0.15l}\), absorbing complex losses \(Ce^{Cl/L}\). Add \hyperref[eq:S6]{(S6)} for \hyperref[eq:S13]{(S13)}. Thus the lag-discounted absolute mixed derivatives at \(u\) sum to \(O_\eta(B_\omega)\) even for arbitrary \(U\).

\Needspace{3.3\baselineskip}
\subsection{Restoring endpoints}\label{unit:sparse:6}

Separate affinity makes \(F^2\partial_{ij}f\) independent of both labels. By \S 2, \(|\partial_{ij}f|\le C(K_{ij}+E'_{ij})\). Their majorant row sums \(b_i'\) are bounded with squared sum \(O(B_\omega)\) by \hyperref[eq:S6]{(S6)},\hyperref[eq:S13]{(S13)}. Integrate first in all other labels, then vary \(i\) by affinity to get \(s_i=C(|\mu_i|+b_i')\). Restoring \(i,j\) changes \(f\) by \(O(s_i+s_j)\), so take \(E_{ij}=E'_{ij}+C(s_i+s_j)(K_{ij}+E'_{ij})\) off diagonal and \(E_{ii}=s_i^2\) by affinity. The extra sum is \(O(A)\) by Cauchy--Schwarz, proving \hyperref[eq:S4]{(S4)}.

\Needspace{3.3\baselineskip}
\subsection{Markov emissions}\label{unit:sparse:7}

Take \(u_i=p_0\). A stationary finite-state chain with uniform geometric total-variation mixing emits bounded real vectors \(Y^0\in[0,1]^Y,R^1,\ldots,R^b\) of means \(u,r^1,\ldots,r^b\), \(b\) fixed, via time-dependent functions of state at \(k(i)\). Assume, increasing \(A\) as in chain \S 4.3 (Section~\ref{sec:chain}) via interpolation \hyperref[eq:I8]{(I8)}--\hyperref[eq:I9]{(I9)} (Section~\ref{sec:interpolation}),
\[
|\mu^\top r^a|+|(r^a)^\top Nr^{a'}|\le CA.
\tag{S15}\label{eq:S15}\]
For small complex \(v\), \(Y(v)=Y^0+\sum v_aR^a\) satisfies with a common \(T_*\ge0\) and chain expectation \(\mathbb E_*\)
\[
|f(Y(v))-f(Y^0)|\le\|v\|_\infty T_*,\quad
 \log\mathbb E_*e^{c'T_*}\le CA,\quad
 \log\mathbb E_*e^{hf(Y^0)}\le C_hA\quad(h\in\mathbb R).
\tag{S16}\label{eq:S16}\]
Indeed for \(D,D'\) among \(Y^0-u,R^a\), tests \(\mu^\top D,D^\top ND'\) have means \(O(A)\) by \hyperref[eq:S15]{(S15)}, mixing and \hyperref[eq:S6]{(S6)}. Time-\(l\) oscillations \(C_l=C\sum_{k(i)=l}(|\mu_i|+k_i^*)\) have squared sum \(O(A)\). Couple futures from different states maximally at fixed block endpoints, coalescing with uniformly positive probability per block by mixing. Exposure increments are bounded by \(C\sum_{j\ge0}e^{-cj}C_{l+j}\), still with squared sum \(O(A)\). Convexity on each increment interval \([-a,a]\) bounds its conditional moment by \(\cosh(ha)\le e^{h^2a^2/2}\), giving centered log moments \(\le Ch^2A\). Take \(T_*\) a large multiple of \(A\) plus the absolute tests. H\"older and \hyperref[eq:S5]{(S5)}, including its gradient bound, give \hyperref[eq:S16]{(S16)}.

Jensen and \(\mathbb E_*f(Y^0)\ge-CA\) bound the normalized tilt by \(F(Y^0)\) in second moment by \(e^{CA}\). Thus \hyperref[eq:S16]{(S16)}'s \(T_*\) bound persists under tilt by Cauchy--Schwarz. Concavity at power \(\|v\|_\infty/c'\le1\) gives
\[
\mathbb E_*|F(Y(v))|\le e^{C\|v\|_\infty A}\mathbb E_*F(Y^0).
\tag{S17}\label{eq:S17}\]

%% file: a-heat.tex
\section{Heat-bath identities on finite trees}\label{sec:heat}

Take a finite rooted tree of maximum degree \(d+1\), activities zero or in \([c,\lambda_c]\), with arbitrary fixed exterior spins, possibly repeated. Remove forced vacancies. With predecessor vacant, descendant occupancies \(p_v\) satisfy \(p_v/q_v=\lambda_v\prod_i q_i\) over children, \(q_v=1-p_v\). Thus \(c'\le p_v\le\beta=\lambda_c/(1+\lambda_c)<1\) at available vertices. Write \(\bar v\) for the parent, missing parent vacant, \(D_v=\sigma_v-E[\sigma_v\mid\sigma_{-v}]\). For \(b>2\) sufficiently close to two as in the angular deficit (Section~\ref{sec:clocks}) \hyperref[eq:C5]{(C5)}, uniformly at every assignment,
\[
\sigma_o-E\sigma_o=\sum_z c_zD_z,\quad c_z\text{ omits }\sigma_z,\qquad
 \sum_{|z|=k}d^{-k}|d^kc_z|^b\le C.
\tag{H1}\label{eq:H1}\]
Bounded linear combinations including neighbors satisfy this with depths from \(o\).

\Needspace{3.3\baselineskip}
\subsection{Transport to one level}\label{unit:heat:1}

Observe only level \(B_l=(\sigma_s)_{|s|=l}\), marginalizing lower descendants. With \(Y_s=\sigma_s-p_s(1-\sigma_{\bar s})\) we first prove
\[
E[\sigma_o-p_o\mid B_l]=E[\sum_{|s|=l}a_sY_s\mid B_l],\quad
 a_s=a_s(B_l\setminus\{\sigma_s\}),\quad \sum_{|s|=l}d^{-l}|d^la_s|^b\le C.
\tag{H2}\label{eq:H2}\]
At remaining height \(h=l-|v|\), let \(p_v^*\) be posterior descendant occupancy, \(H_v=(1-p_v^*)/q_v\), so \(EH_v=1\), \(H_s=(1-\sigma_s)/q_s\). Splitting at \(v\), the density of observations relative to independent child observation laws for \(h>0\) is
\[
H_v^{-1}=q_v+p_v\prod_i H_i .
\tag{H3}\label{eq:H3}\]
Thus attainable message intervals contain one and map into one another. We have
\[
\sup|H_v-1|\le C(1+h)^{-1/2},\qquad V_v=E(H_v-1)^2\le Ce^{-ch}.
\tag{H4}\label{eq:H4}\]
After one bounded update, use angular contraction (Section~\ref{sec:angles}) \S 4 in \(Y(p)=\operatorname{artanh}\sqrt p\). Indeed \hyperref[eq:C5]{(C5)} bounds the absolute derivative sum by \(1-c\sum_i(Y(p_i)-Y(1/d))^2\) off the root. Along the straight child-angle segment each squared deviation averages at least one twelfth the squared change. Thus the maximum error iterates \(a\mapsto a(1-ca^2)\), giving \(O(h^{-1/2})\) by reciprocal squares. The root costs a constant. By \hyperref[eq:H3]{(H3)},
\(V_v/p_v=p_v E_\otimes[H_v(\prod_i H_i-1)^2]\le(1+o(1))p_v(\prod_i(1+V_i)-1)\)
as \(h\) grows. This is at most \((1+o(1))d^{-1}\max_i V_i/p_i\) off the root by the first estimate and \hyperref[eq:C5]{(C5)}.

For centered \(F(H_v)\), split the product-centered \(F(H_v)/H_v\) into tests centered in one child with siblings fixed. Transfer each child's representation at destination \(s\) by multiplying its coefficient by
\[
H_v^{(s)}=H_v|_{\sigma_s=1}.
\tag{H5}\label{eq:H5}\]
Indeed conditioning off \(s\) after marginalizing lower levels gives \(E[a_sY_sg]=q_s E[\sigma_sa_s\Delta_sg]\) for every shell test \(g\) and coefficient omitting \(s\), where \(\Delta_s g=g(1)-g(0)\). Hence \hyperref[eq:H5]{(H5)} cancels \hyperref[eq:H3]{(H3)} at precisely the occupied argument. At height zero use the two-value difference of \(F\) times \(Y_s\).

With \(w^0_{vi}=\sqrt{p_vp_i}\) one can obtain coefficients bounded by
\[
C_\epsilon d^{\epsilon h}\operatorname{Lip}F\prod_{vi\in[v,s]}w^0_{vi}.
\tag{H6}\label{eq:H6}\]
Use Doob differences revealing successive children. Because \(|\partial_iH_v|=p_vH_v^2\prod_{j\ne i}H_j\), each test inherits the corresponding partial Lipschitz bound \(p_v(1+C/\sqrt h)\operatorname{Lip}F\) by \hyperref[eq:H3]{(H3)},\hyperref[eq:H4]{(H4)} and \(\|F\|_\infty\le C\operatorname{Lip}F/\sqrt h\). Including \hyperref[eq:H5]{(H5)} costs \(e^{C\sqrt h}\) overall. Replacing parent probabilities by weights telescopes endpoint square roots. A product-centered test starts with one splitting, replacing \(\operatorname{Lip}F\) by its maximum partial Lipschitz constant up to a fixed factor.

\Needspace{3.3\baselineskip}
\subsection{Removing the loss}\label{unit:heat:2}

Stop with \hyperref[eq:H6]{(H6)} at fixed large \(h_0\). Above it let \(\Phi_v=(H_v-1)/(Y(p_v^*)-Y(p_v))\) by continuity. Integrate the absolute angular derivatives \(\sqrt{p_vp_i}\) on the straight child-angle segment from baseline to posterior to obtain \(w_{vi}\). Put \(p_vH_vL_i=w_{vi}\Phi_v/\Phi_i\). All three functions are uniformly Lipschitz and bounded away from zero in modulus by \hyperref[eq:H4]{(H4)}. Multiply the angle identity \(\Delta Y(p_v)=-\sum_iw_{vi}\Delta Y(p_i)\) by \(\Phi_v\) and use \(H_v-1=-p_vH_v(\prod_iH_i-1)\). Together with Jensen and \hyperref[eq:C5]{(C5)} this gives
\[
\prod_i H_i-1=\sum_i(H_i-1)L_i,\qquad \sum_iw_{vi}^b\le d^{1-b}
\tag{H7}\label{eq:H7}\]
with a constant loss at the root.

Write \(F=F(1)+(H_v-1)U_v\), initially \(F=p_o^*-p_o,\ U_o=-q_o\). Pass \((H_i-1)U_i\) centered in child \(i\), where \(U_i=-p_vL_iU_v\). Centering preserves this divided difference. In \(F/H_v\) the product-centered remainder is \(F(1)/H_v+\sum_i E_i[(H_i-1)U_i]\). Its partial Lipschitz constants are at most \(Ce^{-ch}\|U_v\|_{\rm Lip}\) by \hyperref[eq:H4]{(H4)}, since \(|F(1)|\le\sqrt{V_v}\sup|U_v|\) and each sibling variation gains \(\sqrt{V_i}\). The norm includes the supremum.

At the common assignment put \(B_v=\prod_{ai\in[o,v]}w_{ai}\). For \(s\) below \(v\),
\[
\big(\prod_{a<v}H_a^{(s)}\big)\|U_v\|_{\rm Lip}\le CB_v,
\tag{H8}\label{eq:H8}\]
where \(a<v\) denotes strict ancestry. Indeed \(|U_v|=q_o|\Phi_o/\Phi_v|\prod_{ai\in[o,v]}(w_{ai}/H_a)\). Recomputing from any admissible \(H_v\), including the forced filling at \(s\), changes ancestor log messages at distance \(j\) by at most \(\beta^j|\Delta\log H_v|\) since \(\partial\log H_a/\partial\log H_i=-p_a^*\). Consequently the forced product of \(H_a\)'s cancels the denominator up to \(\exp(C\sum_{j\ge0}\beta^j)\). The same series bounds the variation of the log weights and the Lipschitz constant of \(\log|U_v|\), proving \hyperref[eq:H8]{(H8)}.

Apply \hyperref[eq:H6]{(H6)} to each remainder and to the last main test. On a route to \(s\), the vertex \(v\) at depth \(j\le(l-h_0)_+\) contributes at most \(C_\epsilon B_v d^{\epsilon h}e^{-ch}\prod_{vi\in[v,s]}w^0_{vi}\) by \hyperref[eq:H6]{(H6)},\hyperref[eq:H8]{(H8)}, absorbing the bounded final height. By \hyperref[eq:H7]{(H7)},\hyperref[eq:C5]{(C5)} its level \(\ell^b\) norm is at most \(C_\epsilon d^{-(1-1/b)l}d^{\epsilon h}e^{-ch}\). Summing with \(\epsilon\log d<c\) proves \hyperref[eq:H2]{(H2)}. For Section~\ref{sec:overlap} \hyperref[eq:D5]{(D5)}, suppose both products on length-\(k\) subpaths cost \(C_\eta d^{-(1-\eta)k}\) for every \(\eta>0\), and \(B_v\le Pd^{-j}\) through depth \(a\). Then \(|a_s|\le C_\eta Pd^{-l}d^{\eta(l-a)}\) by using this prefix through \(\min(a,j)\), then the rough bound for any further integrated weights. Choose the baseline suffix loss \(\xi\) with \((\epsilon+\xi)\log d<c\) to sum against \(e^{-ch}\). Taking \(a=0,P=1\) gives the rough bound.

\Needspace{3.3\baselineskip}
\subsection{Single-site differences}\label{unit:heat:3}

First allow \(C_\epsilon d^{b\epsilon k}\) in \hyperref[eq:H1]{(H1)}. Apply \hyperref[eq:H2]{(H2)} in blocks of \(L\) levels. The remainder centered given the shell expands in interior \(D_z\)'s by sending its signed probability masses along deletions to the empty set. Each flip pair is \(D_z\) times the indicator fixing the other spins, normalized by occupied configuration probability times conditional vacancy, uniformly positive for fixed \(L\). Continue each shell innovation on its subtree multiplied by parent vacancy. Earlier transfers omit this subtree. Only the last used block incurs the fixed interior expansion cost. Each complete transfer block costs \(Cd^{-(1-1/b)L}\) in \(\ell^b\), absorbing \(C\) in \(d^{\epsilon L}\) for large \(L\). Under the uniform rough hypothesis within blocks this also gives \(C_\epsilon d^{-(1-\epsilon)k}\) individually by using loss \(\epsilon/2\) per block.

Put \(M_l=E[\sigma_o\mid B_l]\). Given \(B_{l+1}\) apply \hyperref[eq:H2]{(H2)} through level \(l\), with \(p_s=\lambda_s/(1+\lambda_s)\) or zero if forced. Since \(B_l\) separates upper spins from lower ones, conditioning \(Y_s\) on both shells replaces \(\sigma_{\bar s}\) by \(E[\sigma_{\bar s}\mid B_l]\). Adding and subtracting the actual single-site conditional mean gives
\[
M_l-M_{l+1}=\sum_{|s|=l}a_s[D_s-p_s(\sigma_{\bar s}-E[\sigma_{\bar s}\mid B_l])].
\tag{H9}\label{eq:H9}\]
Here \(a_s\) uses both shells but omits \(\sigma_s\). Given \(B_l\), each centered ancestor equals \(\sigma_v-p_v^*(1-\sigma_{\bar v})\) minus \(p_v^*\) times its centered parent. Thus depth \(a<l\) receives at most \(\beta^{l-a}\) times descendant absolute sums of \(a_s\), of resulting norm \(C\beta^{l-a}d^{-(1-1/b)a}\) by H\"older. The descendant sets are disjoint, of size at most \(Cd^{l-a}\). Expand each innovation on its own subtree with \(B_l\) fixed, multiplying by parent vacancy as before. At depth \(a\le k<l\) the weak estimate gives \(C_\epsilon d^{-(1-1/b)k}\beta^{l-a}d^{\epsilon(k-a)}\), summable for \(\beta d^\epsilon<1\). Both shell levels omit this tested spin. Adding the direct term for \(l=k\) and telescoping from \(M_0=\sigma_o\) to \(M_l=p_o\) beyond the height proves \hyperref[eq:H1]{(H1)}, with neighbors reduced by the same innovation identity.

For a bounded linear root and neighbor observable \(Y_i\) with exterior prediction \(M_i\) on a tree of depth at most \(s\), under \(\nu\propto e^g\mu\),
\[
|E_\nu(Y_i-M_i)|^2\le C(1+s)\sum_{u\ {\rm interior}}d^{-\mathrm{depth}_i(u)}E_\nu|\Delta_u g|^2.
\tag{H10}\label{eq:H10}\]
Indeed conditional occupancy changes by at most \(|\Delta_u g|\), zero for forced spins. Use Cauchy--Schwarz and \(\sum_{|u|=k}d^k|c_u|^2\le C\) by \hyperref[eq:H1]{(H1)}.

\Needspace{3.3\baselineskip}
\subsection{Boundary changes}\label{unit:heat:4}

Set activities to zero at parents of occupied pins. Interpolate linearly between the old and new square roots of these effective activities. The direct angular derivative is bounded by the formula \(\operatorname{arsinh}(\sqrt{\lambda_v}\prod_i\sqrt{q_i})\). Through \(k-1\) levels \hyperref[eq:C5]{(C5)} and H\"older bound the prediction change by
\[
C(d^{-k}\#\{\text{changed depth-}k\text{ occurrences}\})^{1-1/b}.
\tag{H11}\label{eq:H11}\]
Neighbors cost a constant by conditioning two independent directed Bernoulli spins against simultaneous occupation.

Assume remaining leaf distances at every vertex differ by factors at most \(K\) before permanent removals. Let each label occur at most \(\Delta\) times. At one common assignment the prediction \(M\) has flip bounds
\[
|\Delta_z M|\le\sum_{\gamma\to z}T_\gamma,\qquad
 \sum_{|\gamma|=k}d^{-k}(d^kT_\gamma)^b\le C.
\tag{H12}\label{eq:H12}\]
Take a constant times the angular product omitting \(2K+O(1)\) final steps. Earlier vertices have no adjacent pins, hence disconnect or have uniformly positive probabilities. Each changed occurrence affects ancestor angles by \(C\beta^j\) at distance \(j\) above its parent, so log products vary by at most \(C\Delta/(1-\beta)\). Apply \hyperref[eq:C5]{(C5)} allowing bounded final completions. On full critical branches without removals,
\[
\sup_{|\gamma|=s}T_\gamma\le Cd^{-s}e^{C\sqrt s}\le C_\epsilon d^{-(1-\epsilon)s}.
\tag{H13}\label{eq:H13}\]
Indeed with \(j\) steps left, \(j/K-O(1)\) complete levels give factors \(d^{-1}(1+O(j^{-1/2}))\) by \hyperref[eq:H4]{(H4)}, allowing bounded initial exceptions.

%% file: a-large.tex
\section{Conditional predictions on regular branches}\label{sec:large}

\Needspace{3.3\baselineskip}
\subsection{Setup}\label{unit:large:1}

Use transport \hyperref[eq:Q4]{(Q4)} (Section~\ref{sec:transport}) for \(t_x\le1/R\), bounded splits into darts \(i=(a,z)\) and shifts, so \(\sum_{i:z_i=z}w_i\le C/R\). Put \(A=P\cup N(P),\ Z=1+\Theta+\sum_A V_0+Z_{\rm alt}\), including levels \hyperref[eq:N1]{(N1)} (Section~\ref{sec:levels})'s first path cost. Thus \(Z\) is a bare path cost and \(\sum_A V\le Z+C\|W\|_1\) by smoothing.

Under hard-core \(\mu\) with activities in \(\{0\}\cup[\lambda_-,\lambda_c]\), \(\lambda_->0\), assume full ambient tree balls through \(6R+O(1)\), bounded scale overlap through \(3R+O(1)\), and critical forward branches to common depth \(R-O(1)\le s(R)\le3R+O(1)\). Write \(F_i=p-p_i^{\rm out},\ p=1/d,\ q=1-p\), using occupancy given predecessor vacancy and leaves. With a missing predecessor allow positive changed head activity, restored for prediction. Require vacant-predecessor occupancy without shell (same restoration) within \(Ce^{-\kappa R}\) of \(p\), also for descendants through \(R/4\) using their own predecessors. Fix rows and depths before sampling. For \(\eta>0\) independent of transport length constant \(B\), as are local assumptions,
\[
\log E_\mu\exp(c\sum_{R,i}w_iF_i^2\mathbf1_{|F_i|\ge e^{-\eta R}})\le C_B(Z+\|W\|_1).
\tag{L1}\label{eq:L1}\]
Depth averages follow by Jensen. Bounded scales cost \(C_B\sum_A V\) since each source contributes \(O_B(1)\) by \hyperref[eq:Q4]{(Q4)} and \(V>d^{-2R/c_0}\).

Set \(Y_i=p(1-\sigma_a)-\sigma_z\), taking absent spins zero. For missing predecessor and multiplier \(\alpha\) at \(z\), replace \(p\) by \(\phi_\alpha(p)=\alpha p/(1-p+\alpha p)\). Conditioning on the entire shell \(B_s,\ s\ge2\),
\[
M_i=E[Y_i\mid B_s]=m_iF_i,\qquad c\le m_i\le C,\quad |EY_i|\le Ce^{-\kappa R}.
\tag{L2}\label{eq:L2}\]
Vacancy of \(a\) separates branches so the multiplier is its conditional vacancy \(\ge(1+\lambda_c)^{-1}\), or a divided difference of \(\phi_\alpha\) with derivative in \([\alpha,1/\alpha]\) by odds scaling. Likewise without shell.

At remaining depths \(h\ge3R/4-O(1)\), heat \hyperref[eq:H13]{(H13)} (Section~\ref{sec:heat}) bounds each of \(d^h\) leaf oscillations by \(C_\epsilon d^{-(1-\epsilon)h}\). Hence positive comparison \hyperref[eq:F10]{(F10)} (Section~\ref{sec:positive}) bounds centered exponential moments at \(\pm e^{cR}\) for small \(\epsilon,c\), since the \(4/3\)-powers sum to \(O(d^{-(1-4\epsilon)h/3})\). Jensen gives \(E|F-EF|\le Ce^{-cR}\). Yet \(Em\,|EF|\le|EY|+CE|F-EF|\), hence
\[
E|F|+E|\log((1-p^{\rm out})/q)|\le Ce^{-c_2R}.
\tag{L3}\label{eq:L3}\]

\Needspace{3.3\baselineskip}
\subsection{Incidence}\label{unit:large:2}

Let \(L_{iy}=d^{-s}\) on forward leaves and zero elsewhere, \(D_R=\{y:a_y=\sum_iw_i L_{iy}>e^{-\omega R}\}\), \(I_R=\{i:\sum_{D_R}L_{iy}>e^{-\omega R}\}\), for small \(\omega>0\). Then
\[
|D_R|\le C_B(1+R)^Ce^{2\omega R}Z,\quad |I_R|\le C_B(1+R)^Ce^{3\omega R}Z.
\tag{L4}\label{eq:L4}\]
Split proportionally to \hyperref[eq:Q4]{(Q4)}. Assign backbone owners \(x_j\) within one step. Each owner's contribution \(a_{jy}\le C_Bd^{-s}\) by bounded source count and mass. For \(H=O_B(R)\) twice maximal owner-to-leaf route length, pairs \(|j-k|\le H\) contribute \(\le C_BRd^{-s}a_y\le a_y^2/2\) on \(D_R\). Others satisfy \(\sum_y a_{jy}a_{ky}\le C_B R^C G_{\le H}(x_j,x_k)\). Concatenate attachments, transport, shifts and leaf routes, reversing the second. Short factors and roles cost constants. Splicing two simple paths at the first common site along the first gives a simple route with \(O(H)\) splice choices and discarded pair mass \(\le\sup_x\sum_yG(x,y)^2\) by clocks \hyperref[eq:C1]{(C1)} (Section~\ref{sec:clocks}). Iterate boundedly often. The retained route is shorter than the backbone segment, so \hyperref[eq:N1]{(N1)} summed through \(H\) proves the first bound. Reversal gives bounded column sums of \(L\), proving the second.

\Needspace{3.3\baselineskip}
\subsection{Light rows}\label{unit:large:3}

Outside \(I_R\) zero out inputs in \(D_R\), changing predictions by \(O(e^{-\omega R/2})\) by \hyperref[eq:H13]{(H13)} for small \(\epsilon\). Sample independently with rates \(w_i\le1\), then delete rows touching any remaining column whose selected unweighted \(L\)-sum exceeds \(e^{-\omega R/2}\). The surviving set \(S\) includes each row with probability \(\ge w_i/2\). Given selection, other column counts have mean \(\le d^se^{-\omega R}\), so by Chernoff deletion probability is \(\le d^s\exp(-cd^se^{-\omega R/2})\).

Modified signed sums on \(J\subset S\) have oscillation bounds \(h_y=C_\epsilon d^{\epsilon s}\mathbf1_{y\notin D_R}\sum_J L_{iy}\), so \(\sum h^{4/3}\le\|h\|_1\|h\|_\infty^{1/3}\le Ce^{-\omega R/10}|J|\). For \(\eta<\min(c_2/2,\omega/100)\), joint exceedances force a centered sum above \(|J|e^{-\eta R}/2\) by \hyperref[eq:L3]{(L3)}. Apply \hyperref[eq:F10]{(F10)} at \(e^{\omega R/10}\), paying \(Ce^{\omega R/30}|J|\) in log moment and summing signs. With \(b=\omega/25\),
\[
\Pr_\mu(|F_i|\ge e^{-\eta R}\ \forall i\in J)\le e^{-e^{bR}|J|}.
\tag{L5}\label{eq:L5}\]
Product expansion for exceedances \(N(S)\) gives \(\log E_\mu e^{2uN(S)}\le a|S|,\ a=4u e^{-e^{bR}/2}\) for \(0\le u\le e^{bR}/4\). Weighted counts are at most \(2E_SN(S)\). Jensen and initial selection give \(E_S e^{a|S|}\le e^{2a\sum w_i}\), hence
\[
\log E_\mu e^{u\sum_{i\notin I_R}w_i\mathbf1_{|F_i|\ge e^{-\eta R}}}
 \le Cu e^{-e^{bR}/3}\sum_i w_i.
\tag{L6}\label{eq:L6}\]
This costs \(C_Bu\sum_{A_R}V\). Use \(F_i^2\le1\) and H\"older across scales with weights proportional to \((1+R)^{-2}\).

\Needspace{3.3\baselineskip}
\subsection{Scalar tests}\label{unit:large:4}

Combine all \(I_R\), writing \(m_i'=\sqrt{w_i}M_i,\ f_i=\sqrt{w_i}F_i\). For real \(v\),
\[
\log E_\mu e^{g}\le C_B(Z+\|v\|_2^2),\qquad g=v\cdot m'.
\tag{L7}\label{eq:L7}\]
Tilt by \(e^g\) to \(\nu\) of relative entropy \(k\). By shifted \hyperref[eq:F7]{(F7)} on centered spins and \hyperref[eq:L2]{(L2)},\hyperref[eq:L4]{(L4)} with \(3\omega<\kappa\), \(\sum w_i|E_\nu Y_i|^2\le C_B(Z+k)\). At each configuration \hyperref[eq:H12]{(H12)} and H\"older on \(O(d^s)\) shell sites yield \(\sum_y|\Delta_y M_i|^2\le Cd^{-s}\) for legal flips. Thus
\(\sum_{I_R}w_i(\sum_y|\Delta_y M_i||u_y|)^2\le C\|u\|_2^2/R\)
by Cauchy--Schwarz and shell reversal. By duality \(\sum_y|\Delta_y g_R|^2\le C\|v_R\|_2^2/R\) per scale. Overlap involves boundedly many comparable scales by \hyperref[eq:Q4]{(Q4)}, so \(\sum_R R\sum_{y\text{ in balls at }R}|\Delta_y g|^2\le C\|v\|_2^2\). Reversal over \(O(R)\) interior levels gives \(\sum_i w_i d^{-\mathrm{depth}_i(y)}\le C\) there. Summing \hyperref[eq:H10]{(H10)} bounds \(\sum w_i|E_\nu(Y_i-M_i)|^2\le C\|v\|_2^2\). Now \(E_\nu g-k\le C_B\|v\|_2(\sqrt Z+\sqrt k+\|v\|_2)-k\), proving \hyperref[eq:L7]{(L7)}.

\Needspace{3.3\baselineskip}
\subsection{Prediction net}\label{unit:large:5}

Also for cuts \hyperref[eq:P20]{(P20)} (Section~\ref{sec:cuts}), use \(O(1)\) groups per integer \(R\), common \(s\asymp R\) per group, \(O(e^{\delta R}Z)\) rows by \hyperref[eq:L4]{(L4)} for \(\omega<\delta/4\), bounded dart multiplicities and weights \(\le1\). Require \S 1's forward trees, ambient tree radius \(2s-O(1)\) and bias through \(c_b s\) for fixed \(0<c_b\le1/4\) (here \(1/16\)), so \hyperref[eq:L3]{(L3)} persists. For small \(\delta>0\) we construct a fixed net with
\[
\log|\mathcal N|+\log E_\mu e^{c\,\mathrm{dist}(f,\mathcal N)^2}\le CZ.
\tag{L8}\label{eq:L8}\]
Bounded scales use \(\{0\}\).

\Needspace{3.3\baselineskip}
\subsubsection{Port operator}\label{unit:large:5.1}

Let \(Q\) average nonbacktracking successors with self-reversing padding as in transport, a doubly stochastic contraction. For \(d^{-1/2}<\rho<\rho_1<d^{-9/20}\) some orthogonal projection satisfies
\[
Q\Pi=\Pi Q\Pi,\quad\|((I-\Pi)Q(I-\Pi))^j\|\le C\rho^j,\quad \Pi_{ee}\le Ce^{-\gamma R}
\tag{L9}\label{eq:L9}\]
with last bound at darts whose ends have full radius-\(s\) tree balls. For orthonormal eigenpairs \(P_0h=\lambda h\), head and tail lifts span mutually orthogonal blocks since opposite-end inner products are \(\Delta\langle h,P_0k\rangle\). Complement action is reversal times \(-1/d\) by zero sums. On lifts \(Q\) sends head to \((\Delta\lambda h_{\rm head}-h_{\rm tail})/d\), tail to head. Thus for \(|\lambda|\le b_1\) slightly above \(b_*=2\sqrt d/\Delta\), roots of \(d\zeta^2-\Delta\lambda\zeta+1=0\) have modulus \(\le\rho'<\rho\), giving powers \(O((j+1)(\rho')^{j-1})\) by recurrence. Otherwise project orthogonally onto the larger-modulus eigenline \(\zeta h_{\rm head}-h_{\rm tail}/d\), of norm \(\ge\sqrt\Delta(|\zeta|-1/d)\). Remaining compression has smaller eigenvalue or vanishes at \(\lambda=\pm1\). At either end \(x\), \(\sum_{|\lambda|>b_1}h(x)^2\le b_1^{-2s}(P_0^{2s})_{xx}\le(b_*/b_1)^{2s}\), since returns stay inside and regular-tree norm is bounded by row sums weighted by \(d^{-\mathrm{depth}/2}\).

\Needspace{3.3\baselineskip}
\subsubsection{Evolution}\label{unit:large:5.2}

Take \(\ell=\lfloor\alpha R\rfloor\le c_b s\). On distinct darts \(U_0\) reached in \(\ell\) forward steps place \(z_0=\log((1-p^{\rm out})/q)\) at remaining depth \(s-\ell\), zero elsewhere. Iterate \(z_{j+1}=\varphi(Qz_j)\), \(\varphi(t)=-\log(q+d^{-1}e^{dt})\). Child vacancies give \(F_i=q(e^{z_\ell(i)}-1)\). Through step \(\ell\), supports lie among darts \(U_1\) within \(2\ell+2\) of starting heads where \hyperref[eq:L9]{(L9)} applies. Thus \(|U_j|\le Cd^{(1+j)\ell}e^{\delta R}Z\) for \(j=0,1\). By \hyperref[eq:H4]{(H4)} and scalar comparison from extreme shells including neutral zero, all entries are \(O(R^{-1/2})\). Write \(\varphi(t)=-t+N(t)\) there, extending \(N\) constantly outside with Lipschitz constant \(C/\sqrt R\).

Cover \(\Pi z_j\) to tolerance \(a=e^{-\xi R}\sqrt Z\) via the unit ball image of \(C\sqrt{|U_1|}\Pi\mathbf1_{U_1}\). Log size is at most \(C|U_1|^2e^{-\gamma R}/a^2\) by \hyperref[eq:L9]{(L9)}. Indeed discard singular values \(\le a/2\), pack radius-\(a/4\) balls in twice the remaining ellipsoid and compare volumes, costing at most \(C\sum \sigma_j^2/a^2\) in log size. For \(4\alpha\log d<\gamma/2,\ 2\delta+3\xi<\gamma/2\) all lists together cost \(O(e^{-\xi R}Z)\).

Given approximants \(y_j\) in the projection range start \(\widehat z_0=y_0\), iterating \(\widehat z_{j+1}=y_{j+1}+(I-\Pi)(-Q\widehat z_j+N(Q\widehat z_j))\). Then
\[
\|z_\ell-\widehat z_\ell\|_2\le C(\rho_1^\ell\|z_0\|_2+a).
\tag{L10}\label{eq:L10}\]
Indeed \hyperref[eq:L9]{(L9)} bounds complementary errors by \(D_j\le C\rho^j\|z_0\|_2+CR^{-1/2}\sum_{k<j}\rho^{j-1-k}(D_k+a)\). Induct using \(\sum_{k<j}\rho^{j-1-k}\rho_1^k\le\rho_1^j/(\rho_1-\rho)\). Convert to \(f\) by a Lipschitz extension from the exact range and bounded multiplicity.

\Needspace{3.3\baselineskip}
\subsubsection{Error moments}\label{unit:large:5.3}

For \(T=\rho_1^{2\ell}\|z_0\|_2^2\), \(ET\le C|U_0|e^{-c_2R}\) by \hyperref[eq:L3]{(L3)}. Oscillation bounds have maximum \(C_\epsilon\rho_1^{2\ell}d^{\epsilon R}\) by \hyperref[eq:H13]{(H13)} and reversal at common depth over distinct darts, and sum at most this times \(|U_0|\). Thus \(\sum h^{4/3}\le Cd^{-\ell/5+4\epsilon R/3}e^{\delta R}Z\). Choose \(\alpha\log d<c_2/2\), then \(\epsilon,\delta,\xi\) small enough that both bounds for \(ET,\sum h^{4/3}\) are \(O(e^{-2\xi R}Z)\). Hence \hyperref[eq:F10]{(F10)} gives \(\log E e^{e^{\xi R}T}\le CZ\). Apply H\"older with weights proportional to \(e^{-\xi R}\) to \hyperref[eq:L10]{(L10)} squared and multiply nets, proving \hyperref[eq:L8]{(L8)}.

\Needspace{3.3\baselineskip}
\subsubsection{Conclusion}\label{unit:large:5.4}

For nearest \(u\), \hyperref[eq:L2]{(L2)} gives \(u\cdot m'-\beta\|u\|^2\ge c\|f\|^2-C\|f-u\|^2\) for small \(\beta>0\) by Young. For \(t>0\) with \(C_{\rm L7}t\le\beta\), \hyperref[eq:L7]{(L7)} bounds the exponential moment of \(t\) times the maximum by \(|\mathcal N|e^{C_{\rm L7}Z}\). Cauchy--Schwarz with \hyperref[eq:L8]{(L8)} therefore pays the square on these rows. Combine with \hyperref[eq:L6]{(L6)} for \hyperref[eq:L1]{(L1)}. Choose \(\omega,\eta\) last, still before \(B\).

%% file: a-overlap.tex
\section{The diagonal term}\label{sec:overlap}

For \hyperref[eq:P13]{(P13)} of Section~\ref{sec:cuts} use coefficients from Section~\ref{sec:batches}, full critical cuts in \hyperref[eq:P2]{(P2)} and forward cuts with vacant predecessor in \hyperref[eq:P3]{(P3)}. At \(x\), \(r=r_x\le n_i\le r/\delta,\ R=R(x)\asymp r\) by \hyperref[eq:P11]{(P11)}. Skip bounded scales with zero coefficients. Unreduced lengths and test scales are \(\le C_*r\). Each real leaf word \(\gamma\) is geodesic of length \(k=|\gamma|\ge r/2-C\) by \hyperref[eq:P1]{(P1)}.

\Needspace{3.3\baselineskip}
\subsection{Nominal weights}\label{unit:overlap:1}

We claim
\[
\sup_\gamma\sum_{l\le C_*r} G_l(x,z(\gamma))\le Cd^{-c_2r},\qquad
 \sum_\gamma d^{-k}\sum_{l\le C_*r}G_l(x,z(\gamma))\le C V(x).
\tag{D1}\label{eq:D1}\]
Square the mass at \(l\ge k\). Equal routes cost \(Cd^{-l}\). For distinct simple routes retain the common prefix once, then the cycle from divergence to the first intersection along the first route with the remainder of the second. This is a first failure by \(2l\). Specifying prefix length and arc split leaves two bounded-mass tails, costing \(C(1+l)^2b_{2l}(x)\). Apply \hyperref[eq:P4]{(P4)} and sum square roots.

Attenuate both paths as in positive comparison (Section~\ref{sec:positive}) \hyperref[eq:F1]{(F1)} with \(\tau=0\). Edge losses telescope to \(C(1+r)\sum_{j\le C_*r}G_j e(x)\le C(1+r)^CV(x)\) per family by \hyperref[eq:P4]{(P4)} and bounded continuation mass per length. Opposite endpoint masses are exponentially small by the first bound or leaf multiplicity, so replacement costs \(CV(x)\).

Reverse the second path, concatenate and cancel reversals. Empty reductions cost the squared leaf mass \(O(V_i)\le C V(x)\). Nonempty reduced walks cost \(U(x,x)-1\le e(x)\) before reinsertion. For \(j\) canceled pairs a possible split is a cut prefix with a leaf \(j\) steps below. Later eligible splits extend the first in that cut, hence lie within \(O(j)\) steps by balance, with no extension for \(j=0\). Reinsertion costs \(Cd^j d^{-2j}\) per split, proving \hyperref[eq:D1]{(D1)}.

\Needspace{3.3\baselineskip}
\subsection{Lists of tests}\label{unit:overlap:2}

At scale \(s\) test \(F=p-p_v^*,\ p=1/d\), the forward prediction on \(a\to v\) given predecessor vacancy and sample spins on a separating shell. Require a balanced critical branch, including formal vacant leaves, bounded multiplicity, lengths in \([c_3s,C_3s]\) and \(|s_{av}-p|\le Cd^{-c_3s}\). Set \(B(F)=\mathbf1_{|F|>(1+s)^{-2}}\), allowing arbitrary \([0,1]\) tests at bounded scales. For fixed nonnegative weights at one scale with \(\max_v\sum_{j:v_j=v}w_j\le Cd^{-\omega s}\), \(\omega>0\), some \(\epsilon,\xi>0\) work for every fixed \(L>0\),
\[
\log E_\mu\exp(Ld^{\epsilon s}\sum_j w_j B(F_j))\le C_Ld^{-\xi s}\sum_j w_j.
\tag{D2}\label{eq:D2}\]
Indeed Section~\ref{sec:heat} \hyperref[eq:H13]{(H13)} gives flip bounds \(a_j(z)=C_\zeta\sum_{\gamma:v_j\to z}d^{-(1-\zeta)|\gamma|}\) over leaves. Bounded multiplicity gives \(\sum_z a_j(z)^{4/3}\le Cd^{-cs}\) for \(\zeta<1/4\). Apply \hyperref[eq:F10]{(F10)} at \(\pm d^{c's}\), \(4c'/3<c\), giving \(E\exp(d^{c's}|F_j-EF_j|)\le C\). Thus \(E|F_j-EF_j|\le Cd^{-c's}\). Since \(E[(1-\sigma_a)F_j]=(1-E\sigma_a)(p-s_{av})\) by separation and vacancy is bounded below, \(E|F_j|\le Cd^{-c''s}\).

Majorize by \(\min(1,(1+s)^2|F_j|)\). For the weighted sum its flip bound \(h=(1+s)^2\sum w_j a_j\) has \(\|h\|_1\le A_s\sum w_j,\ \|h\|_\infty\le A_s d^{-\omega s}\), \(A_s=C_\zeta(1+s)^3 d^{C_3\zeta s}\), by counting forward words and reversing from a fixed spin. Use \(\sum h^{4/3}\le\|h\|_\infty^{1/3}\|h\|_1\) in \hyperref[eq:F10]{(F10)}, taking \(4\epsilon+4C_3\zeta<\omega,\ \epsilon<c''\).

\Needspace{3.3\baselineskip}
\subsection{Pointwise bounds}\label{unit:overlap:3}

Write \(\mathcal B_\epsilon(\mathcal T)=1+\sum_s d^{\epsilon s}\sum_{F\in\mathcal T_s}B(F)\). Lists are fixed before sampling, even for vanishing coefficients. Each has polynomially many entries per scale near its route. Hence bounded products with sufficiently smaller exponents cost \(C_\epsilon\mathcal B_\epsilon\) of the union by slack at the largest failed scale.

\Needspace{3.3\baselineskip}
\subsubsection{The boundary route}\label{unit:overlap:3.1}

Bound \(\Gamma_{iz}\) by summing sensitivities \(L_\gamma\) changing one copy at a time. By \hyperref[eq:H13]{(H13)}, \(L_\gamma\le C_\zeta d^{-(1-\zeta)k}\), allowing bounded initial steps for neighbor observables or changed activity. Outside words of bare mass \(C(1+r)^Cd^{7\kappa r}V(x)\), for any small \(\kappa>0\),
\[
L_\gamma\le C_\epsilon d^{-k}\mathcal B_\epsilon(\mathcal T_\gamma).
\tag{D3}\label{eq:D3}\]
In \hyperref[eq:P2]{(P2)} exclude visits to \(V>d^{-\kappa r}\), costing \(Cd^{\kappa r}\sum_{j\le C_*r}G_j V(x)\) by bounded cut continuation mass. Otherwise neighbor comparison and \hyperref[eq:P4]{(P4)}, \hyperref[eq:P7]{(P7)} with \(J=\lfloor d^{\kappa r/7}\rfloor\) give child biases \(O(d^{-\kappa r/14})\). In \hyperref[eq:P3]{(P3)} exclude noninitial interior prefixes with \(b^+(J_0)>d^{-\kappa r}\), \(J_0=\lceil d^{\kappa r}\rceil+10\). By \hyperref[eq:P6]{(P6)} this costs \(Cd^{\kappa r}\sum_{1\le j\le C_*r}b_x^+(J_0+j)\), as claimed. Remaining children have \(b^+(J_0-1)\le d^{1-\kappa r}\), giving bias \(O(d^{-\kappa r/2})\).

At noninitial vertices of large remaining length \(s\) test all child predictions at scale \(s\). Heights are comparable by balance. Changing copies perturbs them by \(O(e^{-cs})\) by \hyperref[eq:H13]{(H13)}. Passing rows therefore have angular weight \(\le d^{-1}(1+C(1+s)^{-2})\) by smoothness at \(p\). Normalized products stay bounded. At first failure use \hyperref[eq:H13]{(H13)} on the remaining \(s\) steps, paying \(C_\epsilon d^{\epsilon s}\).

\Needspace{3.3\baselineskip}
\subsubsection{A coefficient within a batch}\label{unit:overlap:3.2}

For a site \(z\) at distance \(m\) from the batch root let \(j\) count initial steps backward along the spine. Root and neighbor coefficients in \hyperref[eq:H1]{(H1)} admit bounds
\[
C_\epsilon d^{-m+\epsilon j}\mathcal B_\epsilon(\mathcal U_z),\qquad
 C_\zeta d^{-(1-\zeta)m}.
\tag{D4}\label{eq:D4}\]
They include the last projection and regular subtrees with parent vacant. All forward tests, including retained branches through \(3R\), have bias \(O(d^{-R/2})\) by Section~\ref{unit:batches:1} applied at their original batch.

\textbf{Subpath bound.} In the shell expansion of \hyperref[eq:H9]{(H9)} and each marginalized weak block, baseline and integrated angular products on \(k\) consecutive steps cost \(C_\tau d^{-(1-\tau)k}\) for every \(\tau>0\). Indeed a fixed regular descendant depth \(D(\tau)\) makes these factors at most \(d^{-1+\tau}\) by scalar comparison. Only \(O(D+1)\) positions can lack it. Retained side heights are \(T-t\ge R\) at attachment offset \(t\). Along the spine only the initial pin or modified site, batch root and observation level require exceptions. After turning only one common shell matters. Marginalization changes only block end inputs, uniformly in block height.

Consequently the \hyperref[eq:H2]{(H2)} shell coefficient at level \(l\) costs \(C_\tau d^{-(1-\tau)l}\) by Section~\ref{unit:heat:2}. Fix \(\tau_0>0\) with \(\beta d^{2\tau_0}<1,\ \beta=\lambda_c/(1+\lambda_c)\). Choose one weak block height \(L\) absorbing \(C_{\tau_0/2}\) in \(d^{\tau_0 L/2}\) and the \hyperref[eq:H2]{(H2)} level constant in \(d^{\tau_0 L}\). Multiplying along unique block ancestors gives \(Cd^{-(1-\tau_0)k}\) for weak descent to a specified destination, since the bounded right inverse occurs only once.

\textbf{Tested product.} For \(l\ge m\) let a level-\(l\) site \(y\) share the first \(a\le m\) edges toward \(z\). Then
\[
|a_y|\le C_\epsilon d^{-l+\epsilon(j+l-a)}\mathcal B_\epsilon(\mathcal U_z).
\tag{D5}\label{eq:D5}\]
Indeed any initial \(u\le a\) steps of the main product \hyperref[eq:H7]{(H7)} cost \(C_\epsilon d^{-u+\epsilon j}\mathcal B_\epsilon\). Use the subpath bound backward and bounded factors at root and turn. On regular shared branches at depth \(t\), \(s=l-t\) large, test all child predictions at heights \(s-1,s\). These are exactly posterior and baseline for \hyperref[eq:H9]{(H9)}, conditioning on \(B_l\) and \(B_{l+1}\) respectively, including a coincident exterior shell. Thus the summable estimate of \hyperref[eq:D3]{(D3)} holds along the angular interpolation until first failure. Then use the subpath bound on at most \(s\) steps. Even over all \(l,a\), \(m-s\le t<m\), giving \(O(s)\) tests. The subpath estimate of Section~\ref{unit:heat:2} now gives \hyperref[eq:D5]{(D5)}, absorbing suffix losses in the exponentially decaying remainders.

Take \(l=a=m\) for the direct term. For returns \(a\le m<l\), sum \hyperref[eq:D5]{(D5)} over \(Cd^{l-a}\) descendants and multiply by \(\beta^{l-a}Cd^{-(1-\tau_0)(m-a)}\) from \hyperref[eq:H9]{(H9)} and weak descent. After extracting the first bound in \hyperref[eq:D4]{(D4)} this leaves \(C(\beta d^{\epsilon+\tau_0})^{l-a}\), summable since each difference has at most \(l-a\) choices. The rough shell estimate similarly gives the second bound for small \(\zeta\), with unchanged weak construction. Neighbor reduction in Section~\ref{unit:heat:3} shifts distances by at most one.

\Needspace{3.3\baselineskip}
\subsubsection{The full occurrence}\label{unit:overlap:3.3}

At fixed lengths and depths, include \(a\) preceding continuation steps. The coefficient before combining words of length \(n_0=a+m\) admits bounds
\[
C_\epsilon d^{-n_0+\epsilon j}\mathcal B_\epsilon(\mathcal W),\qquad C_\zeta d^{-(1-\zeta)n_0}.
\tag{D6}\label{eq:D6}\]
Beyond prefix mass \(d^{-a}\), test the child predictions of \hyperref[eq:J7]{(J7)} at scale \(R\), \(O_B(R)\) tests. Passing gives \(g_w=O(R^{-2})\), hence incoming messages of total size \(O(1+a/R^2)\) by contraction. Thus \hyperref[eq:J7]{(J7)}--\hyperref[eq:J8]{(J8)} bound normalized products including completed differences. Failure costs \(Ce^{C_B\sqrt R}\le C_\epsilon d^{\epsilon R}\), and independently products cost \(C_\zeta d^{\zeta a}\).

For \hyperref[eq:J11]{(J11)} at ancestor depth \(h\), test the common first \(h\) transfers likewise. Remaining transfers summed over endpoints cost \(C_\tau d^{\tau(l-h)}\) by \hyperref[eq:J8]{(J8)} and unit nominal mass. Multiply the common normalized product by \(Cd^{-h}(\beta d^\tau)^{l-h}\) and \hyperref[eq:D4]{(D4)} at distance \(m-h\), using the full batch for \(h=0\). Sum geometrically. All \(h\) share one continuation and the final \(s+O(1)\) test positions per scale in \hyperref[eq:D4]{(D4)}.

\Needspace{3.3\baselineskip}
\subsection{Summation}\label{unit:overlap:4}

Pair each occurrence with a real leaf at its endpoint, including averaging probabilities and weight
\[
d^{-k-n_0+\epsilon_0 j},\qquad 0<\epsilon_0 C_*<1/4.
\tag{D7}\label{eq:D7}\]
Fix parameters and batch. Reduction to length \(l=n_0-2j\) allows \(Cd^j\) insertions and determines \(m\) given \(j\). Summing \(d^{-(1-\epsilon_0)j}\) gives \(Cd^{-k-l}\), hence \(CV(x)\) per row by \hyperref[eq:D1]{(D1)}. On excluded leaves the rough bounds lose \(C_\zeta d^{2C_*\zeta r}\), absorbed with their mass by the endpoint bound in \hyperref[eq:D1]{(D1)} for \(7\kappa+2C_*\zeta<c_2\).

Otherwise \hyperref[eq:D3]{(D3)}, \hyperref[eq:D6]{(D6)} with exponents below \(\min(\epsilon_0,\epsilon/3)\) cost \hyperref[eq:D7]{(D7)} times \(C_\epsilon\mathcal B_\epsilon\) of the union. Each test inherits its pair weight, totaling \(C(1+s)^C\sum_A V\) per scale. Each root has weight \(O(d^{-\omega s})\) for some \(\omega>0\). Indeed fixing \(r,k,a,m,j\), batch and nearby route position costs polynomially in \(r\). The bare sum over words passing a specified vertex there is bounded by splitting and reversing the prefix, splitting also at the designated joint. Source multiplicities are bounded. For occurrence tests lose \(d^{\epsilon_0j}\) and sum opposite leaves at cost \(Cd^{-r/2}\) by bounded multiplicity. For cut tests keep the cut word and sum opposite routes at cost \(Cd^{-c_2r}\) by insertion and \hyperref[eq:D1]{(D1)}. Now average parameters. Sum over \(r\ge s/C_*\).

Take \(\epsilon\) below half the exponent in \hyperref[eq:D2]{(D2)}. H\"older with weights proportional to \((1+s)^{-2}\) absorbs reciprocal weights in this exponential slack. Thus \hyperref[eq:D2]{(D2)} bounds the log moment by \(C\sum_A V\) since \(d^{-\xi s}\) absorbs polynomial counts. The triangle inequality before combining words and Section~\ref{unit:transport:2} give \hyperref[eq:P13]{(P13)}.

%% file: a-batches.tex
\section{Transport through several regular balls}\label{sec:batches}

We prove \hyperref[eq:P12]{(P12)} of Section~\ref{sec:cuts} for both laws, writing \(\mu\) for either. On each traversed dart let \(s_{az}=E_\mu\sigma_z/(1-E_\mu\sigma_a)\), \(Y_{az}=s_{az}(1-\sigma_a)-\sigma_z\). This is centered and vanishes at an occupied predecessor. In \hyperref[eq:P3]{(P3)} the initial predecessor is absent and vacant. Use the actual initial activity. Reserve \(B\) below for the length constant. Retained rows have \(R=R(x),\ r=r_x,\ t_x\le1/R\) and, for \(R>1\), \(d^{-2R/c_0}<V(x)\le d^{-R/c_0}\) by Section~\ref{sec:transport}. At bounded \(R\) take \(L_i=Y_i\), all coefficients zero, costing \(C\sum_A V\).

\Needspace{3.3\baselineskip}
\subsection{Choices and checks}\label{unit:batches:1}

Fix \(0<c_0\le1/6000\) small enough for \hyperref[eq:Q4]{(Q4)}, with \(H=1/(10c_0)>40+12\log_d C_{\rm nb}\) for neighbor comparison of \(V\). For \(K\ge2\) to be fixed in \S 4.3 choose \(K\) independent block lengths uniformly among even integers in \([5R/c_0,10R/c_0]\). Split blocks into batches of \(R\) steps, shortening the last as needed. Total length is at most \(BR\), \(B=11K/c_0+10\). Choose uniformly among all \(d\) forward slots without renormalizing after checks.

Each batch of length \(l\) uses a forward tree to independent uniform depth \(T\in[2R,3R]\). After \(l\) steps retain the spine, unused side branches and their shells, dropping descendants of the endpoint. Read the initial predecessor as a fixed pin. Finish with one further forward ball of depth \(R\).

Before each batch including that ball require an unobstructed prefix as in \hyperref[eq:P6]{(P6)}, and at its endpoint \(v\), using the initial convention at \(x\),
\[
V(v)\le d^{-3HR/2},\qquad b^+_{\operatorname{par}(v),v}(\lceil d^R\rceil+20R+20)\le d^{-1000R}.
\tag{J1}\label{eq:J1}\]
Require a full injective forward tree through \(3R\), avoiding changes, missing sites and the retained tree including pins except at its root. On failure stop with the current multiplied \(Y\). Uniformly in lengths and depths,
\[
\Pr(\text{some check fails})\le C_B V(x)^{4/5}.
\tag{J2}\label{eq:J2}\]
Indeed \hyperref[eq:P4]{(P4)}, \hyperref[eq:P6]{(P6)} and Markov bound prefix and threshold failures summed through \(BR\) by \(C_B(1+R)^C(d^{3HR/2}+d^{1006R})V(x)\). The exponents times \(c_0\) are strictly below \(1/5\). Now \hyperref[eq:P4]{(P4)} ensures the ambient ball and any prescribed forbidden forward visit within \(4R+O(1)\) contradicts \hyperref[eq:J1]{(J1)}. From a first intersection with retained branches follow their unique route to the spine, nonreversing by first intersection. Counting the initial pin in the history gives a repeat within \(6R+2\) further steps. At prefix length \(j\) this costs at most \(d^{6R+2}b_x^+(j+6R+2)\), summable by \hyperref[eq:P6]{(P6)}.

At forward depth \(u\le3R+O(1)\), \hyperref[eq:P6]{(P6)} gives obstruction probability \(\le d^{u-1000R}\) through \(d^R+4\), hence bias \(O(d^{-R/2})=O(e^{-\kappa R})\) by \hyperref[eq:P7]{(P7)}, restoring the initial activity if needed. At depths through \(R+1\), neighbor comparison gives \(V\le d^{-HR}\), hence ambient balls through \(6R+O(1)\). This verifies the local conditions of Section~\ref{sec:large} \hyperref[eq:L1]{(L1)}, including descendant biases, independently of \(K\).

\Needspace{3.3\baselineskip}
\subsection{The exact recursion}\label{unit:batches:2}

Let \(\pi\) be the law on the joined interior of a successful batch and its retained tree conditional on the exterior. All interior incidences are accounted for by disjointness. At \(a\to z\) abbreviate \(s=s_{az},s_w=s_{zw},q_w=1-s_w\) for forward children. Write \(p_w^*,p_a^*\) for branch occupancies given vacancy at \(z\), allowing pins. Put \(m=(1-s)\lambda_z\prod_w q_w,\ e_z=s-m\) and
\(A_v=m(1-p_a^*)q_v^{-1}\int_0^1\prod_{w\ne v}(1+t(s_w-p_w^*)/q_w)\,dt\).
Then
\[
\pi Y_{az}=-\sum_v A_v\pi Y_{zv}+e_z\pi(1-\sigma_a-\sigma_z).
\tag{J3}\label{eq:J3}\]
Indeed dividing by \(\pi(1-\sigma_z)\) gives \(s_v-p_v^*\) for the child innovations and \(1-p_a^*\) for the last expectation. Insert posterior odds \(\lambda_z(1-p_a^*)\prod_w(1-p_w^*)\) and integrate the product derivative. This includes an occupied incoming pin.

For the cycle charge,
\[
|e_z|\le C D(z)^\nu,\qquad \nu=1-1/p_*>1/2.
\tag{J4}\label{eq:J4}\]
Factor \(s/(1-s)\) as \(\lambda_z\) times successive child vacancy probabilities with \(z,a\) removed. Relative to \(q_w\) each additional deletion removes a sibling, including \(a\) when present. Stop the ordered recursion from \(w\) at that deletion, interpolating bounded terminal angles to zero. The normalized angular products have bounded stopped \(p_*\)-moment by Section~\ref{sec:clocks} \hyperref[eq:C5]{(C5)}. Each stopped simple path closes a cycle through \(z\) on adding two edges, giving nominal mass \(\le2d^2D(z)\). H\"older and telescoping give \hyperref[eq:J4]{(J4)}.

Write \(a_u=\prod(-A_v)\) along the route to \(u\). Iterating \hyperref[eq:J3]{(J3)},
\[
Y_{\rm start}=\sum_{|u|=l}a_uY_u+(Y_{\rm start}-\pi Y_{\rm start})
 -\sum_{|u|=l}a_u(Y_u-\pi Y_u)+\mathcal E,
\tag{J5}\label{eq:J5}\]
where \(\mathcal E\) sums residuals in \hyperref[eq:J3]{(J3)} multiplied by \(a_z\). Expand centered differences by \S 5. Continue the first sum with nominal multiplier \(\prod(-dA_v)\). Each \(A_v\) reads only incoming and unchosen branch shells, retained outside every subsequent interior. At even block ends split the normalized product
\[
W=\prod dA_v=1+(W-1),\qquad J_h=\prod_{i<h}(W_i-1).
\tag{J6}\label{eq:J6}\]
Keep \(J_hY\) as terminal and continue with \(J_{h+1}\). On the last ball apply Section~\ref{sec:heat} \hyperref[eq:H1]{(H1)} fixing the predecessor, leaving \(J_{K+1}(1-\sigma_a)(s_{az}-p_z^*)=O(|J_{K+1}|/\sqrt R)\) by \S 1 and scalar comparison. Average all terminals, failures and residuals to define \(L_i\).

\Needspace{3.3\baselineskip}
\subsection{Products on the nominal routes}\label{unit:batches:3}

Put \(p=1/d,q=1-p\). At batch offset \(t\), compute \(g_w=(p-p_w^*)/q\) on critical forward words of depth \(T-t-1\) below \(w\), reading endpoint spins even on repeats, padding as in \hyperref[eq:Q3]{(Q3)}. Set \(\mathcal F(z)=(1-\prod(1+z_i))/(d-1+\prod(1+z_i))\), \(b=\mathcal F(g)\). Carry \(a\) from zero across batches. Choosing \(v\) gives
\[
a'_v=\mathcal F(a,(g_w)_{w\ne v}),\quad b'_v=g_v,\quad
 T_v^0=(1+a)\int_0^1\prod_{w\ne v}(1+t g_w)\,dt.
\tag{J7}\label{eq:J7}\]
Retain the old endpoint \(b'_v\) before resetting depth. Scalar comparison gives \(g,b=O(R^{-1/2})\), likewise \(a\) since \(\partial_1\mathcal F(0)=-1/d\). On success actual and reference side inputs coincide. After a bounded first step, even at an occupied pin or changed root, the single-input angular derivative is bounded by \(\rho=\lambda_c/(1+\lambda_c)<1\), so normalized incoming predictions differ by \(O(\rho^j)\) at global step \(j\). By \S 1 and \(q\lambda_c q^d=p\), \(dA_v/T_v^0=1+O(\rho^j+e^{-\kappa R})\), allowing zero initially. Multiplying from \(j\) gives
\[
|\prod dA_v-\prod T_v^0|\le C_B(\rho^j+Re^{-\kappa R})\prod T_v^0.
\tag{J8}\label{eq:J8}\]
Thus partial products including preceding differences cost \(C_{\epsilon,B}d^{\epsilon k}\) at total length \(k\), since \(T_v^0=1+O(R^{-1/2})\).

For fixed \(m>0\) let \(H_m=1+m(\alpha a+\beta b)\), \(\alpha=(1+p)^{-1},\ \beta=(1-p)\alpha/2-(d-1)/4\). At fixed spins and depths,
\[
E_v[(T_v^0)^mH_m(a'_v,b'_v)]\le(1+C_m/R)H_m(a,b).
\tag{J9}\label{eq:J9}\]
Indeed \(b=-p\sum g_w+O(\sum g_w^2)\). The linear parts of the averaged power increment and two updates are \(m(a-(d-1)b/2),-pa+(1-p)b,-b\), canceling with this correction up to \(O_m(a^2+\sum g_w^2)\). Since \(1/2\le H_m\le2\), the corrected power divided by accumulated growth is a nonnegative supermartingale within each batch. Optional stopping and boundedly many depth changes bound conditional moments of future products between stopping times. For actual products on success apply \hyperref[eq:J8]{(J8)}, bound differences by one plus the product and drop success indicators after comparison.

\Needspace{3.3\baselineskip}
\subsection{Three terminal estimates}\label{unit:batches:4}

\Needspace{3.3\baselineskip}
\subsubsection{Failures and residuals}\label{unit:batches:4.1}

By \hyperref[eq:J2]{(J2)}, \hyperref[eq:J4]{(J4)}, \hyperref[eq:J8]{(J8)} the averaged absolute cost per row, including bounded changes on failure, is at most
\(C_{\epsilon,B}d^{\epsilon r}(V(x)^{4/5}+\sum_{j\le BR}G_j D^\nu(x))\le C_B\sqrt{V(x)}\)
by Jensen on simple prefixes and \hyperref[eq:P4]{(P4)}, taking \(\epsilon<\min(3/10,\nu-1/2)\).

\Needspace{3.3\baselineskip}
\subsubsection{The term with factor one}\label{unit:batches:4.2}

Require admission at block start. Extend to all simple continuations of its length \(M\) from that dart, forgetting earlier history. Only failed routes change. Use zero for removed spins. Since \(Y_{az}=-\delta\sigma_z-s_{az}\delta\sigma_a\) in centered spins, averaging gives two kernels from the starting head dominated by \(G_M,G_{M-1}\), independent of history and depths. Cauchy--Schwarz removes \(J_h\) by its second moment, leaving averaged squared observations. Apply \hyperref[eq:Q6]{(Q6)} initially since \(M-1\ge r_x-O(1)\). Later starts have index probabilities \(O_B(1/R)\) by convolution with an independent even length. Keeping simple prefixes and \(V\le d^{-HR}\) gives exactly the envelope \hyperref[eq:Q4]{(Q4)}, so \hyperref[eq:Q6]{(Q6)} applies since \(M-1\ge2R/c_0-O(1)\). Jensen allows common length averages per scale.

\Needspace{3.3\baselineskip}
\subsubsection{The final forward projection}\label{unit:batches:4.3}

Choose \(\eta\) from \hyperref[eq:L1]{(L1)} reduced below \(\min(\kappa,-5\log(\rho)/c_0)\), independently of \(K\). Set \(h=e^{-\eta R}/q,\ z^\#=|z|\mathbf1_{|z|\ge h}\), \(C_j=(b_j^\#)^2+\sum_w(g_{j,w}^\#)^2\), counting also the old endpoint \((b^\#)^2\) at each batch end. For fixed spins, lengths and depths let \(E\) average slots and \(S=\sum C_j\) through admitted batches before failure. Then
\[
E[\mathbf1_{\rm success}|J_{K+1}|^2]\le C_B((Rh)^{2(K-1)}+ES).
\tag{J10}\label{eq:J10}\]
Indeed \(|a_j|\le Ch+v_j\) with \(v_0=0,\ v_{j+1}=\rho'v_j+C\sum_w g_{j,w}^\#\) by \hyperref[eq:J7]{(J7)}, \(\rho'<1\). Geometric convolution gives \(\sum v_j^2\le CS\). Within batches put \(H_j=H_1(a_j,b_j)\), \(I_j=T_j^0 H_{j+1}-H_j\). Conditioning before the child choice, the expansion in \hyperref[eq:J9]{(J9)} and Lipschitz continuity give \(|E_j I_j|\le C(h^2+v_j^2+C_j)\), \(E_j(|I_j|-Ch)_+^2\le C(v_j^2+C_j)\).

Let \(W_j^0\) be the partial product of reference factors since the current block start. Stop on first exceeding two. Telescope \(W_j^0 H_j\) through that step using increments \(W_j^0I_j\). Pre-step multipliers are predictable and bounded by two since admission precedes every choice. Center the clipped part of \(I_j\) at \(\pm Ch\) and its remainder separately. The former costs \(O_B(Rh)\). The latter has expected squared maximum of partial sums \(O_B(ES)\) by Doob. Drift costs \(O_B(Rh+S)\), with \(S^2\le C_B S\) since \(C_j=O(1/R)\). Endpoint corrections at both sides of boundedly many junctions cost \(O_B(h+\sqrt S)\) since overshoot is bounded. Thus simultaneously \(|W_j^0-1|\le C_BRh+D_*\), \(ED_*^2\le C_B ES\).

Crossing costs \(O_B(ES)\) in probability and contribution by the conditional moments in \S 3. Otherwise all differences are bounded and after block one are \(O_B(Rh+D_*)\) by \hyperref[eq:J8]{(J8)}. Use this in all remaining factors if \(D_*\le Rh\), once otherwise. This proves \hyperref[eq:J10]{(J10)}.

The last averaged prediction squared costs \(C/R\) times \hyperref[eq:J10]{(J10)} by Jensen. Fix \(K\) with \((K-1)\eta>(\log d)/c_0\), giving \((Rh)^{2(K-1)}\le C V(x)\). For \(ES/R\) keep only simple prefixes and the local conditions in \S 1 independent of depth. At offset \(t\) depths \(T-t,T-t-1\) are dominated by three times uniform on \([R,3R]\), including \(T-l\) at endpoints. Truncated squares equal the integrands of \hyperref[eq:L1]{(L1)} divided by \(q^2\). Summing offsets gives \hyperref[eq:Q4]{(Q4)} through \(BR+1\), counting junctions twice and children by one extra step costing \(d\). Apply Jensen with common depths per scale and then \hyperref[eq:L1]{(L1)}. H\"older combines these boundedly many estimates into the log moment for \(L_i\) in \hyperref[eq:P12]{(P12)}.

\Needspace{3.3\baselineskip}
\subsection{Single-site coefficients}\label{unit:batches:5}

Apply \hyperref[eq:H1]{(H1)} to the starting difference in \hyperref[eq:J5]{(J5)}, including its random neighbor. For endpoints put \(Z_w=p_w^*(1-\sigma_{\operatorname{par}(w)})-\sigma_w\). With \(\delta_\pi\) denoting centering, \(\delta_\pi Y_u=Z_u-(s_{\operatorname{par}(u),u}-p_u^*)\delta_\pi\sigma_{\operatorname{par}(u)}\). Iterate \(\delta_\pi\sigma_w=-Z_w-p_w^*\delta_\pi\sigma_{\operatorname{par}(w)}\) to the centered batch root. Coefficients at depth \(j\) satisfy
\[
|d_w|\le C\rho^{l-j}\sum_{|u|=l,\ u\text{ below }w}|a_u|,\quad
 \sum_{|w|=j}|d_w|^b\le C\rho^{b(l-j)}d^{-(b-1)j}.
\tag{J11}\label{eq:J11}\]
Indeed \(p_w^*\le\rho\) and H\"older over \(d^{l-j}\) descendants uses \(\sum|a_u|^b\le C d^{-(b-1)l}\) from \hyperref[eq:J8]{(J8)}--\hyperref[eq:J9]{(J9)}.

Use \hyperref[eq:H1]{(H1)} on the batch for its root, and below \(w\) with vacant parent for \(Z_w\), multiplying by parent vacancy so local differences equal graph differences when used. All coefficients omit the tested spin on feasible flips. Use the fixed weak construction of Section~\ref{unit:overlap:3.2}. Disjointness at depth \(j\) and \hyperref[eq:J11]{(J11)} give level-\(m\) norm \(\le C\rho^{l-j}d^{-(1-1/b)m}\). Sum geometrically.

For fixed parameters a prefix of length \(a\) contributes \(d^{-a}\) times a multiplier of bounded nominal \(b\)-moment. Thus unreduced words have norm \(\le C_B d^{-(1-1/b)(a+m)}\), also at final projection. Cancel \(j\) backward steps and their reverses, leaving a simple path of length \(k=a+m-2j\) by disjointness. At fixed \(a,m,j\) reinsertion has at most \(Cd^j\) choices, giving norm \(C_Bd^{-(1-1/b)(k+j)}\) by H\"older. Sum in \(j\) since \(m\) is determined, then over boundedly many batches. Convex averaging preserves omission and this level bound. All lengths are \(O_B(r)\), proving \hyperref[eq:P12]{(P12)}.

%% file: a-cuts.tex
\section{Predictions on separate balanced cuts}\label{sec:cuts}

Use \(P,A=P\cup N(P),t_x,\Theta,V_0,V,r_x\) of Section~\ref{sec:transport} \S\S 1--2. Costs \(Z=Z(P)\) satisfy \hyperref[eq:Q1]{(Q1)} with original live path masses. A cut at \(x\) is a tree of distinct interior vertices, all remaining incidences ending at boundary leaves, including formal vacancies for missing slots. A forward cut omits the edge to the exterior predecessor at the root. Real routes are geodesic in the ambient graph. Each boundary label occurs at most \(\Delta\) times and never inside. Balance bounds the ratio of longest to shortest remaining leaf distance at each interior vertex. Fixing boundary spins (and the forward predecessor vacant) separates the interior from all further data by factorization of the Gibbs weight.

\Needspace{3.3\baselineskip}
\subsection{Statements}\label{unit:cuts:1}

Under the original critical law \(\mu\) take edges \(i=(a,x)\) of bounded multiplicity per head \(x=x_i\in A\). Put \(s_{ax}=\mu\sigma_x/(1-\mu\sigma_a)\), \(Y_i=s_{ax}(1-\sigma_a)-\sigma_x\), \(V_0(x)\le V_i\le1\), \(n_i=\lceil\log_d(1/V_i)\rceil\). Take balanced full cuts with real boundary \(B_i\) and, over all leaf occurrences,
\[
\max|\gamma|\le n_i+C,\qquad\sum_\gamma d^{-2|\gamma|}\le CV_i.
\tag{P1}\label{eq:P1}\]
For \(M_i=E_\mu[Y_i\mid\sigma_{B_i}]\), \(F_i=s_{ax}-\mu[\sigma_x\mid\sigma_a=0,\sigma_{B_i\setminus\{a\}}]\),
\[
\log E_\mu e^{c\sum_i(M_i^2+F_i^2)}\le C(Z+\sum_i V_i).
\tag{P2}\label{eq:P2}\]
Indeed \(M_i=\mu[\sigma_a=0\mid\sigma_{B_i}]F_i\) with multiplier at least \(1/(1+\lambda_c)\) by deleting \(a\), unless \(a\in B_i\), when \(d^{-2}\le CV_i\). Allow bounded conventions for bounded \(n_i\), including empty cuts at zero. Only the forward part determines \(F_i\). For a balanced forward shortening satisfying \hyperref[eq:P1]{(P1)} of \S 2's balanced tree with cap \(\ge n_i\), reattach its predecessor branch truncated at \(n_i\). This costs \(O(V_0(x)+d^{-n_i})\), introduces no conflicting labels and preserves balance up to constants since minimum depth is \(n_i/2-O(1)\).

On \(H=G-P\) take Gibbs law \(\pi\) critical except for activities in \(\{0\}\cup[\lambda_-,\lambda_c]\) on \(X=N(P)\setminus P\), \(\lambda_->0\). In a breadth-first forest from \(X\) let \(S\) comprise endpoints of nonforest edges within fixed distance of a different nonforest edge, ignoring components missing \(X\). Then
\[
\log E_\pi e^{c\sum_{i\in X}|E_\pi[\sigma_i\mid\sigma_S]-\pi\sigma_i|^2}\le CZ.
\tag{P3}\label{eq:P3}\]
For \(Y_i=\pi\sigma_i-\sigma_i\) use cuts excluding \(S\) from the interiors. Separation gives \(E_\pi[Y_i\mid\sigma_S]=E_\pi[M_i\mid\sigma_S]\) with \(M_i=E_\pi[Y_i\mid\sigma_{B_i}]\), so conditional Jensen suffices. Common costs and constants depend only on degree and stated bounds. Choose all data before sampling spins.

\Needspace{3.3\baselineskip}
\subsection{Geometry and directional hypotheses}\label{unit:cuts:2}

Fresh bare failure probabilities satisfy \(b_j\le C\sum_{l<j}G_l(D+m)\) by splitting at the start of the first simple cycle or at a missing slot, with \(m\) the missing fraction. Disjoint first failures give \(Gm\le C\). By Section~\ref{sec:walks} \hyperref[eq:T1]{(T1)}, (16), \(GD\le C,\ GG_l\le C(1+l)G\). Thus include \(\sum_{j\ge1}(1+j)^{-6}b_j,D,m,e,1/n\) in \(V_0\), giving
\[
b_j\le C(1+j)^6 V_0,\qquad G_jV\le C(1+j)^5V
\tag{P4}\label{eq:P4}\]
also for \(V=V_0\). When \(V_0(x)\le d^{-h}\), large \(h\), the radius-\(\lfloor h/5\rfloor\) ball is a full tree through its strict interior. A missing slot or extra breadth-first edge gives a failing word of length \(\le2h/5+1\) along a stem and possibly a cycle.

For each simple cycle of length \(g\) take each directed arc of length \(1\le h\le H_0=\lfloor g/2\rfloor\) preceded by any stem from \(x\) of length \(l\ge b=8(H_0-h)\), concatenation nonreversing. Mark the prefix at \(j=l+h-\lfloor(l-b)/4\rfloor\). Stop at first mark, missing slot or cap \(n'\ge1\). Inductively an interior vertex has a unique geodesic, so only its parent is closer. An equal-depth neighbor gives an odd cycle after the geodesics last diverge, marking the interior vertex or an ancestor. Two geodesics to a child likewise mark it via an even cycle. Thus interiors are distinct with no extra edges and leaf multiplicities bounded by possible predecessors.

Cap and missing leaves cost \(C(d^{-n'}+\sum_l d^{-l}G_lm(x))\) in squared mass. Since \(d^{-2j}\le d^{1-3l/2-g-2(H_0-h)}\), summing arcs geometrically and cycles by \(D\) costs \(C\sum_l d^{-l/2}(G_lD(x)+b_l(x)\|D\|_\infty)\), counting repeated stems by continuing after failure. Together this is \(O(d^{-n'}+V_0(x))\) by \hyperref[eq:P4]{(P4)}. Logarithmic caps require only logarithmic witness lengths since \(j\ge3l/4+h,\ b\le l\).

Insert additional stops before balancing. At each old interior \(v\) of shortest remaining distance \(\rho(v)\) mark descendants \(4\rho(v)\) below and stop at first marks. Their squared cost relative to a closest old leaf is \(O(d^{-2\rho(v)})\), summable along ancestors. At surviving \(v\), earlier caps impose common remaining limit \(a\). Descendants cannot mark closer than \(\rho(v)\), so the new minimum is \(\min(a,\rho(v))\), maximum at most \(\min(a,4\rho(v))\). Uniform truncation preserves balance.

\Needspace{3.3\baselineskip}
\subsubsection{Exterior stops}\label{unit:cuts:2.1}

Start at \(x\in X\) with incident pivot as predecessor in history. Let \(b_x^+(J)\) count probability of failure or revisiting \(P\cup X\) after starting by step \(J\), set to one for multiple attachments. On \(X\) alone put
\[
W(x)=\sum_{J\ge1}(1+J)^{-6} b_x^+(J)+
 \sum_{\gamma:x\to S\ \mathrm{simple\ first\ hit\ in}\ H}d^{-2|\gamma|}.
\tag{P5}\label{eq:P5}\]
Then \(\|W\|_1\le CZ\). Prepend the attachment and append one on hitting another root. Up to bounded factors and multiplicity this yields failure by \(J+2\) at the pivot, charged after weighting by \(CV_0\), or a nonnatural simple route between pivots costing \(C(1+J)^3Z\) by Section~\ref{sec:levels} \hyperref[eq:N1]{(N1)}, including double attachments at length two. Pure forest paths, including empty hits, cost \(\sum_{z\in S}d^{-2r_F(z)}\le CZ\) by Section~\ref{sec:forest} \hyperref[eq:Fr1]{(Fr1)} at forest depths \(r_F\). Otherwise the first nonforest edge determines the preceding forest path given orientation. A remaining length \(k\) costs \(Cd^{-k}\) by branching. That edge is crowded or within \(k\) of another nonforest edge incident to the endpoint, so \hyperref[eq:Fr1]{(Fr1)} charges initial segments by \(C(1+k)Z\).

Take \(V_i=V(x)\) with this \(W\), \(n_i=r_x\). Zero activities give zero rows. Multiple attachments and starts in \(S\) have \(V\ge c\). Else stop \S 2's forward cut at \(n_i\) and first subsequent hits of \(S\cup X\) before balancing. Added mass is bounded by \hyperref[eq:P5]{(P5)}'s second term plus \(\sum_{l\ge1}d^{-l}b_x^+(l)\), hence \(O(V(x))\). Only the initial edge meets \(P\) from the interior, which is critical except possibly at its positive root.

\Needspace{3.3\baselineskip}
\subsubsection{Directed branches}\label{unit:cuts:2.2}

In \hyperref[eq:P2]{(P2)} count only failures including predecessor repeats, so \(b_x^+(J)\le Cb_{J+1}(x)\) by appending the return to \(x\) on hitting the predecessor. Restart on later darts with just their endpoints in history, taking probability one at heads in \(P\cup X\) in \hyperref[eq:P3]{(P3)}. Forgetting history only removes obstructions, so for real nonreverse prefixes of length \(j\) unobstructed before their ends \(z\),
\[
\sum_\gamma d^{-j} b_{\operatorname{par}(z),z}^+(J)\le b_x^+(J+j)\le C(1+J+j)^6 V(x)
\tag{P6}\label{eq:P6}\]
using \hyperref[eq:P4]{(P4)} with \(V_0\) in \hyperref[eq:P2]{(P2)}, \hyperref[eq:P5]{(P5)} otherwise. For occupancy at a critical head with predecessor vacant, restoring critical activity at the exterior start with absent predecessor,
\[
|s_{az}-p|\le C(J^{-1/2}+\sqrt{b_{az}^+(J+4)}),\qquad p=1/d.
\tag{P7}\label{eq:P7}\]
Use the initial probability at the start. Compare ordered deletion with a full critical tree matching surviving messages at depth \(J\). The latter costs \(C/\sqrt J\) by Section~\ref{sec:heat} \hyperref[eq:H4]{(H4)}. By Section~\ref{sec:clocks} \hyperref[eq:C5]{(C5)} the squared angular discrepancy at common updates is at most the average child square. Thus bounded first discrepancies cost their nominal mass in squared error. Missing, altered and repeated sites are obstructions. Earlier sibling deletions permit one prescribed nonreverse step to the earlier parent forcing repetition, costing at most \(d\) by prefix-freeness.

Taking \(J=\lfloor d^{n_i/12}\rfloor\) gives exponential bias decay in \(n_i\) by \hyperref[eq:P6]{(P6)}. Since \hyperref[eq:P1]{(P1)} gives complete forward levels through \(n_i/2-O(1)\), \hyperref[eq:H4]{(H4)} gives
\[
|M_i|\le C(1+n_i)^{-1/2}.
\tag{P8}\label{eq:P8}\]
Changing initial activity rescales both prior and posterior odds by the same bounded positive factor, uniformly Lipschitz on probabilities.

\Needspace{3.3\baselineskip}
\subsection{Common gradients and quadratic reduction}\label{unit:cuts:3}

Discard bounded \(n_i\), then retain in each dyadic group \(R\le n_i<2R\) only \(t_{x_i}\le1/R\). By \hyperref[eq:P8]{(P8)} discarded squares cost \(C(\sum_i V_i+\Theta)\). At any common assignment set \(\Gamma_{iy}=|\Delta_yM_i|\) for the flip difference, zero on infeasible flips. Then
\[
\|\Gamma_R\|_{2\to2}\le C/\sqrt R,\qquad
 \sup_y\sum_{i\in R}\sum_{k\le C_1R}G_k(x_i,y)\le C_{C_1}.
\tag{P9}\label{eq:P9}\]
The column bound follows from \hyperref[eq:Q3]{(Q3)} since \(R_{1/R}\mathbf1_{A'}\le K\) everywhere by the maximum principle for \(A'=\{x\in A:t_x\le1/R\}\). For padded nonreverse averages and \(s>1\),
\[
\sum_{x\in A'}(\max_{c_1R\le j\le C_1R}N_j|f|(x))^s\le C_{s,c_1,C_1}R^{-1}\|f\|_s^s.
\tag{P10}\label{eq:P10}\]
Indeed \(M f=\sup_j N_j|f|\) is bounded on \(\ell^s\). For padded dart transition \(Q\), the stationary chain with transition \(Q^*\) gives \(\|\sup_j(Q^*)^jQ^j|h|\|_s\le C_s\|h\|_s\) by reverse martingale maximal inequality on conditional means \(Q^j|h|(E_j)\) given the future from \(j\), conditioning back on \(E_0\). Lift to heads and average the initial incoming port. The two length-\(j\) branches forward from the earlier dart differ at first step with probability \(1-1/d\). Conditional on this, reversing one yields a uniform length-\(2j\) word since every meeting admits \(d-1\) incoming ports, including holding ports in this count. This dominates even averages. Prepending one step dominates odd averages up to constants. Dropping a splice exclusion gives \(N_j|f|\le C N_l M f\) for \(l\le c_1R/2\) in \hyperref[eq:P10]{(P10)}. Jensen, averaging over \(l\), reversal and \hyperref[eq:Q3]{(Q3)} on \(A'\) prove \hyperref[eq:P10]{(P10)}.

At depth \(k=n_i-j\) nominal leaf mass is \(\le C d^k V_i\le C d^{-j}\), \(j\ge-O(1)\). For \(2<b'<b\) in \hyperref[eq:H12]{(H12)}, restrict the level \(L^b\) bound to leaves in \(L^{b'}\), then apply H\"older against \(|f|\). This gives \(C d^{-j(1/b'-1/b)}(N_k |f|^{q'}(x_i))^{1/q'}\) with \(q'=b'/(b'-1)<2\). Sum geometrically using the maximum over \(k\asymp R\), then \hyperref[eq:P10]{(P10)} at \(s=2/q'\). This proves \hyperref[eq:P9]{(P9)}, also for regular balls of depths comparable to \(R\).

\Needspace{3.3\baselineskip}
\subsubsection{Comparable depths}\label{unit:cuts:3.1}

Take \(W(z)=\sum_{i:x_i=z}V_i\) in \hyperref[eq:P2]{(P2)}, \hyperref[eq:P5]{(P5)} otherwise. Thus \(\sum_A V\le CB\) for \(B=Z+\|W\|_1\). On retained rows with
\[
\delta n_i\le r_{x_i}\le n_i
\tag{P11}\label{eq:P11}\]
the upper bound is automatic and \(t_{x_i}\le1/R(x_i)\) for small \(c_0\) in Section~\ref{sec:transport}. For these full original or forward exterior cuts Section~\ref{sec:batches} gives, with \(D_z=\sigma_z-E[\sigma_z\mid\sigma_{-z}]\),
\[
\begin{aligned}
 Y_i&=L_i+\sum_{\gamma:x_i\to z} c_{i\gamma}D_z,\quad \log E e^{c\sum_i L_i^2}\le CB,\\
 &\sup_{i,k}\sum_{|\gamma|=k}d^{-k}|d^k c_{i\gamma}|^b\le C,\quad |\gamma|\le C r_{x_i}.
 \end{aligned}
\tag{P12}\label{eq:P12}\]
Paths are simple, \(b>2\), coefficients omit their terminal spin. For these coefficients Section~\ref{sec:overlap} gives
\[
\log E e^{c\sum_{i,\gamma}|c_{i\gamma}|\Gamma_{i,z(\gamma)}}\le CB.
\tag{P13}\label{eq:P13}\]

\Needspace{3.3\baselineskip}
\subsubsection{Proof given \hyperref[eq:P12]{(P12)}--\hyperref[eq:P13]{(P13)}}\label{unit:cuts:3.2}

Tilt by \(e^g\), \(g=t\sum_i M_i^2\). The resulting law \(\nu\) has relative entropy \(k\le tD_*\), \(D_*=E_\nu\sum_i M_i^2\). For \(\bar r_z=1+r_z\),
\[
E_\nu\sum_z\bar r_z|\Delta_z g|^2\le Ct^2 D_*.
\tag{P14}\label{eq:P14}\]
Orient feasible flips from higher \(g\), where tilted mass dominates the opposite endpoint up to fixed activity factors. The decrease is \(\le2t\sum_i |M_i|\Gamma_{iz}\) there. At a common assignment the block of \(\sqrt{\bar r}\,\Gamma_R^\top\) on \(S\le\bar r_z<2S\) has norm \(C\sqrt{S/R}\) by \hyperref[eq:P9]{(P9)}, vanishing for \(S>C'R\) by neighbor comparison along boundary routes. These bounds have summable dyadic row and column sums, proving \hyperref[eq:P14]{(P14)} by Schur.

For any coefficients satisfying \hyperref[eq:P12]{(P12)}'s level and length bounds and \(0\le f_z\le1\),
\[
\sum_i(\sum_\gamma |C_{i\gamma}|f_{z(\gamma)})^2\le C(\sum_A V+\sum_z\bar r_z f_z^2).
\tag{P15}\label{eq:P15}\]
At length \(l\le Cr_x\), nominal mass ending at \(r_z<\epsilon r_x\) is \(\le d^{\epsilon r_x}G_l V(x)\le C(1+r_x)^5d^{-(1-\epsilon)r_x}\). H\"older and summing lengths cost \(O(\sqrt{V(x)})\) per row if \(2(1-\epsilon)(1-1/b)>1\). Elsewhere \(\bar r_z\asymp R\) by \hyperref[eq:P11]{(P11)} and neighbor comparison. Cauchy--Schwarz within and across levels bounds the row square by \(CR\sum_{l\le CR}G_l(\mathbf1_{\bar r\asymp R}f^2)(x)\). Sum by \hyperref[eq:P9]{(P9)} and bounded scale overlap.

Subtract Section~\ref{sec:heat} \hyperref[eq:H1]{(H1)}'s interior expansion of \(Y_i-M_i\) from \hyperref[eq:P12]{(P12)}, multiply by \(M_i\), sum in \(E_\nu\). Interior coefficients meet \hyperref[eq:P15]{(P15)} by \hyperref[eq:P11]{(P11)}, reducing \(b>2\) if needed. Entropy duality bounds the \(L_i\) contribution by \(C\sqrt{D_*(B+k)}\). For conditional occupancies \(p^\nu,p^\circ\) after and before tilting,
\[
E_\nu[M_iD_z\mid\sigma_{-z}]=(p^\nu-p^\circ)E_\nu[M_i\mid\sigma_{-z}]
 +p^\nu(1-p^\nu)\Delta_z M_i .
\]
The last term vanishes inside and costs \(C(B+k)\) otherwise by \hyperref[eq:P13]{(P13)}. The first uses \(|p^\nu-p^\circ|\le f_z=\min(1,|\Delta_zg|)\) by log odds. Since \(f_z\) and coefficients omit \(\sigma_z\), bring \(|M_i|\) back inside expectation and apply Cauchy--Schwarz, \hyperref[eq:P15]{(P15)}, \hyperref[eq:P14]{(P14)} to get \(C\sqrt{D_*(B+t^2D_*)}\). Absorption for small \(t\) gives \(\log E e^g\le tD_*\le CB\). This proves \hyperref[eq:P2]{(P2)} on comparable rows and, by \S 1, all of \hyperref[eq:P3]{(P3)} since \(n_i=r_{x_i}\), \(B\le CZ\), independently of \S 4.

\Needspace{3.3\baselineskip}
\subsection{Sparse rows}\label{unit:cuts:4}

Only \hyperref[eq:P2]{(P2)} remains. We need linear tests across unrelated depths.

\Needspace{3.3\baselineskip}
\subsubsection{A one-sided angular inequality}\label{unit:cuts:4.1}

For the angular \(d\)-slot update \(F\) at activity \(0\le\lambda\le\lambda_c\), let \(\Psi(u)=e^{Ku}-1\). On \([0,\operatorname{arsinh}\sqrt{\lambda_c}]^d\), for suitable \(b>2,c,K>0\), each \(y\) admits weights \(\alpha_i\ge0\) satisfying simultaneously for every \(y'\)
\[
d^{b-1}\sum_i\alpha_i^b\le1,\quad
 \Psi(a)+c\Psi(a)^3\le\sum_i\alpha_i\Psi(|y_i-y_i'|),\quad a=|F(y)-F(y')|.
\tag{P16}\label{eq:P16}\]
By monotonicity retain only changes favoring the output displacement, writing \(y_t=y\pm tx,\ x_i\ge0,\ m=\max x_i\). Put \(a_i=|\partial_i F(y)|,\ D=\|y-y_*\mathbf1\|^2+1-\lambda/\lambda_c\) with \(y_*\) the critical fixed angle. By interpolation of \hyperref[eq:C5]{(C5)}'s square deficit and higher power, \(d^{b-1}\sum a_i^b\le1-c_0D\) for intermediate \(b\). Indeed reducing activity by factor \(r\) scales squared derivatives by \(r(1+u)/(1+ru)\) at critical odds \(u\le\lambda_c\). Away from small \(D\), take \(\alpha_i=a_i+\epsilon\) retaining the power bound. For small \(m\) the derivatives stay below \(\alpha_i-\epsilon/2\), so Jensen with spare mass at zero leaves slack \(K\epsilon m/2\).

Near equality set \(\beta_i=a_i/\sum a_j,\ B=(d^{b-1}\sum\beta_i^b)^{-1/b},\ \alpha_i=B\beta_i\), all uniformly positive. Write \(M=\beta\cdot x\asymp m,\ V_*=\sum\beta_i(x_i-M)^2\). Along the segment for small \(m\),
\[
\|\beta_t-\beta\|\le C(\sqrt{V_*}+m\sqrt D),\qquad
 |B_t-B|\le C(\sqrt{DV_*}+V_*+mD).
\]
Indeed split off common displacement \(M\), whose directional derivative of \(\beta\) vanishes on uniform tuples. The remainder has norm \(O(\sqrt{V_*})\). Use stationarity of \(B\) at uniform probabilities and \(\|\beta-\mathbf1/d\|\le C\sqrt D\). Since \(\sum a_{t,i}\le B_t-c_1D_t\), \(\int_0^1D_t\,dt\ge c(D+m^2)\) by completing squares, and \((\beta_t-\beta)\cdot x=(\beta_t-\beta)\cdot(x-M\mathbf1)\), integration gives
\[
a\le BM-c_2m(D+m^2)+C(V_*+m\sqrt{DV_*}+m^2D)\le BM-c_3m^3+C_3V_*.
\]
Use Young and small \(m\). Give \(X\) masses \(\alpha_i\) at \(x_i\), remainder at zero. Then \(EX=BM,\ \operatorname{Var}X\ge BV_*\). For fixed large \(K_1\) then small \(m\), \(K_1^{-1}\log E e^{K_1X}\ge BM+K_1BV_*/4\ge BM+C_3V_*\) by Taylor at the mean with remainder \(O(K_1^3m\operatorname{Var}X)\). Convexity preserves this bound for \(K\ge K_1\), yielding slack \(Kc_3m^3\). Above the small cutoff integrated deficit gives \(a\le(1-c_4)m\), so uniform positivity gives strict uniform slack for large \(K\). Now \(\Psi(a)^3\le C_K m^3\), proving \hyperref[eq:P16]{(P16)}.

\Needspace{3.3\baselineskip}
\subsubsection{Random pins}\label{unit:cuts:4.2}

At each assignment further condition on random pins agreeing with it, with pin probabilities bounded by \(H_z\le1\) supported on \(A\cup N(A)\). The resulting projections satisfy deterministic bounds uniform over assignments and pin laws,
\[
E_{\rm pin}|M_i-M_i^{\rm pin}|\le b_i^*,\qquad
 \sum_i(b_i^*)^2\le C(\Theta+\|H\|_2^2).
\tag{P17}\label{eq:P17}\]
Remove pinned sites and neighbors of occupied pins, restoring queried occupied pins separately. Absorb fixed boundary constraints into activities. For each directed message take the expectation of \(\Psi\) of its absolute angular change, zero angle on removal. Charge removals at \(z\) by \(h_z=C\sum_{w\in N[z]}H_w\). Otherwise \hyperref[eq:P16]{(P16)} uses fixed original weights, so expectation, Jensen on the cubic and H\"older bound these changes by the common dart solution
\(u+cu^3=h_{\rm head}+(Nu^q)^{1/q}\), \(q=b/(b-1)<2\), \(N\) the substochastic nonreverse transition. Iterate from zero below a constant supersolution and compare by height.

For \(f(z)\) the largest incident dart value, zero if isolated, the energy argument of positive comparison (Section~\ref{sec:positive}) \hyperref[eq:F5]{(F5)} gives \(\mathcal E(f)+\sum f^4\le C\sum h f\). Indeed multiply \(u^q-Nu^q+c'u^{q+2}\le Chu^{q-1}\) by \(u^{2-q}\). Young deficits control squared transition differences, row and column losses control deficient vertices, and allowed transitions connect all incident darts at full vertices. Apply \hyperref[eq:Q2]{(Q2)} on \(A\), extending two layers by edge differences. Since \(\|h\|_2\le C\|H\|_2\) and \(h\) is supported there, absorption bounds the local squared norm of \(f\) by \(C(\Theta+\|H\|_2^2)\). The two directed messages across the queried edge give uniformly Lipschitz means by excluding simultaneous occupancy with normalization bounded below. Thus \(C\sum_{\operatorname{dist}(z,x_i)\le2}(H_z+f(z))\) suffices for \(b_i^*\), proving \hyperref[eq:P17]{(P17)}.

\Needspace{3.3\baselineskip}
\subsubsection{Linear tests}\label{unit:cuts:4.3}

On retained rows, including regular balls of comparable depths within each group,
\[
\log E_\mu e^{\sum_i v_iM_i}\le C(\Theta+\|v\|_2^2).
\tag{P18}\label{eq:P18}\]
Start with \(Y\) by shifted \hyperref[eq:F7]{(F7)} at length zero. In decreasing scales interpolate the exponent
\(\sum_{S<R}v_S^\top Y_S+(1-t)v_R^\top Y_R+g\), \(g=\sum_{S>R}v_S^\top M_S+t v_R^\top M_R\), \(0\le t\le1\). For each linear coefficient \(a_z\) of \(\sigma_z\) outside \(g\), independently pin the favored value when present with probability \(1-e^{-|a_z|}\). No-pin likelihood cancels the linear tilt up to constants, leaving the pinned law tilted by \(g\). The common envelope \(H_z=\min(1,\sum_{i:z\in\operatorname{supp}Y_i}|v_i|)\) has squared norm \(O(\|v\|^2)\).

In the log normalizer derivative, the tilted mean of \(v_R^\top(M_R-Y_R)\), replacing \(M_R\) by \(M_R^{\rm pin}\) costs in total \(\sum|v_i|b_i^*\le C(\Theta+\|v\|^2)\). Conditional on pins apply \hyperref[eq:H10]{(H10)} and \hyperref[eq:P9]{(P9)}'s column bound. The remaining derivative costs \(C\sqrt R\|v_R\|\sup\|\Delta g\|_2\le C\sum_{S\ge R}\sqrt{R/S}\|v_R\|\|v_S\|\) by \hyperref[eq:P9]{(P9)}, since pins restrict flips. Sum geometrically. Replacing \(s_{ax}\) by \(p\) adds \(C\sum|s_{ax}-p|^2\) by Young.

\Needspace{3.3\baselineskip}
\subsubsection{Transfer from regular balls}\label{unit:cuts:4.4}

For retained rows \(J_R\) failing \hyperref[eq:P11]{(P11)}, \(N_R=|J_R|\), choose \(2\delta\log d<b_0\). Since \(V(x_i)>d^{-2\delta R}\),
\[
\sum_R e^{-b_0 R}N_R\le CB.
\tag{P19}\label{eq:P19}\]
For projections \(M_i^0\) on regular balls of radius \(s=\lfloor R/10\rfloor\),
\[
\log E_\mu e^{c\sum_i(M_i^0)^2}\le CB.
\tag{P20}\label{eq:P20}\]
Apply large predictions (Section~\ref{sec:large}) \S 5 at scale and depth \(s\), unit weights, cost \(B\). By \(V_0(x_i)\le Cd^{-R}\), \hyperref[eq:P4]{(P4)} gives full balls through \(2s-O(1)\). At descendants through \(j\le s/4\), \hyperref[eq:P6]{(P6)}--\hyperref[eq:P7]{(P7)} with \(J=\lfloor d^{R/12}\rfloor\) give exponentially small bias, since obstruction probability costs \(Cd^j(1+J+j)^6d^{-R}\). Choose \(11b_0\) below the bias and cardinality exponents in \(s\) and the rate \(c_1\) below, all independent of \(\delta\), then choose \(\delta\). Thus \hyperref[eq:P19]{(P19)} supplies cardinality and squared bias costs. Use \hyperref[eq:P18]{(P18)} for neutral \hyperref[eq:L7]{(L7)}, then \hyperref[eq:L2]{(L2)} and return to \(s_{ax}\).

Put \(Q_i=M_i-M_i^0,\ D_R=\sum_{J_R}Q_i^2\). Subtract \hyperref[eq:H1]{(H1)} expansions to get \(Q_i=\sum_z c_{iz}D_z^{\rm hb}\) with heat-bath differences and omission. For \(\Gamma^Q_{iz}=|\Delta_z Q_i|\),
\[
\|\Gamma_R^Q\|\le C/\sqrt R,\qquad\|\,|c|_R\|\le C\sqrt R,\qquad
 \sum_{i\in J_R,z}|c_{iz}|\Gamma^Q_{iz}\le CN_Re^{-c_1R}.
\]
Use \hyperref[eq:P9]{(P9)} twice for gradients and its column bound after Cauchy--Schwarz over \(O(R)\) levels for coefficients. Both \hyperref[eq:H1]{(H1)} and \hyperref[eq:H12]{(H12)} give squared row mass \(O(d^{-k})\) per level by H\"older and bounded label multiplicity. Gradients start at \(s-O(1)\), proving the last bound.

Tilt by \(g=\sum_{S\ge R}t_SD_S,\ 0\le t_S\le t\), write \(A_S=E_gD_S\). The conditional identity after \hyperref[eq:P15]{(P15)} and these bounds give \(A_R\le CN_Re^{-c_1R}+C\sqrt{RA_R}(E_g\|\Delta g\|^2)^{1/2}\). Orient by full \(g\) as in \hyperref[eq:P14]{(P14)}, obtaining \((E_g\|\Delta g\|^2)^{1/2}\le Ct\sum_{S\ge R}\sqrt{A_S/S}\). Geometric Cauchy--Schwarz and absorption give
\(A_R\le CN_Re^{-c_1R}+C_2t^2\sum_{S>R}\sqrt{R/S}A_S\).
Raise coefficients from zero to small \(t\) in descending scales, decreasing earlier \(t_S\) at rate \(C_2t^2\sqrt{R/S}\) per unit increase of \(t_R\). Total decreases are \(O(t^3)\), leaving at least \(t/2\). The log normalizer derivative is \(\le CN_Re^{-c_1R}\). Integrate, sum by \hyperref[eq:P19]{(P19)}, and combine with \hyperref[eq:P20]{(P20)}, \S 3 and \S 1 by Cauchy--Schwarz to prove \hyperref[eq:P2]{(P2)}.

\Needspace{3.3\baselineskip}
\subsection{Pivot conditioning}\label{unit:cuts:5}

For \(I=\sigma_P\) and bounded multiplicity edges \(i=(a,x)\) from pivots to \(X\),
\[
\log E_\mu e^{c\sum_i |E_\mu[Y_i\mid I]|^2}\le CZ.
\tag{P21}\label{eq:P21}\]
Exclude multiple attachments at cost \(CZ\). Take \(V_i=\min(1,V_0(x)+\sum_{l\ge1}d^{-l}b_x^+(l))\) using \hyperref[eq:P5]{(P5)}, hence \(\sum V_i\le CZ\). In full cuts capped at \(n_i\) stop forward branches additionally on revisiting \(P\cup X\) before balancing, giving \hyperref[eq:P1]{(P1)} as in \S 2.1. No forward interior contains a pivot. Separation gives \(E[Y_i\mid I]=E[(1-\sigma_a)F_i\mid I]\), so apply Jensen and \hyperref[eq:P2]{(P2)}.

For \(p_0=1/(d+1)\), \(\mathcal Y=\sum_{a\in P}\sum_{x\in N[a]}(\mu\sigma_x-p_0)^2\),
\[
\log E_\mu e^{c\sum_{i:\sigma_a=0}|E_\mu[\sigma_x\mid I]-1/d|^2}\le C(Z+\mathcal Y).
\tag{P22}\label{eq:P22}\]
Indeed \(p_0/(1-p_0)=1/d\), so the vacancy lower bound and bounded multiplicity give \(\sum_i|s_{ax}-1/d|^2\le C\mathcal Y\). Apply \hyperref[eq:P21]{(P21)}.

%% file: a-scores.tex
\section{Independent labels at hard pins}\label{sec:scores}

On the exterior \(H\) with roots \(X\) of Section~\ref{sec:clocks}, set \(q=1-1/d\),
\(f(u)=\log\mathbb E_H\prod_{i\in X}[1+u_i((1-\sigma_i)/q-1)]\),
\(z=\nabla f,\ H_2=\nabla z\).
For independent \(Y_i\in[0,1]\) of means \(\bar u_i\), we have with the path charge of clocks
\[
\mathbb E e^{c\|z(Y)\|^2}\le e^{C(Z+\|z(\bar u)\|^2)}.
\tag{B9}\label{eq:B9}\]

Both norms may omit the same deterministic coordinates, keeping their labels fixed throughout.

\Needspace{3.3\baselineskip}
\subsection{Derivatives}\label{unit:scores:1}

The tilt multiplies the partition function by site factors \(b_i=1+u_i/(d-1)\) and changes activities to \(a_i=\lambda_c(1-u_i)/b_i\). Thus \(|z_i|\le C\) since activity scores are closed-neighborhood vacancy probabilities. The Hessian has diagonal \(-z_i^2\) by multiaffinity and off-diagonal \(a_i'a_j'N(i,j)\). By clocks \S\S 2,5, \(\|H_2\|_{\rm op}\le C,\ \sum_jr_j^2\le CZ\) for \(r_j=\sup_u\|(H_{2,ij})_{i\ne j}\|\), including zero activities by continuity. Differentiating the multiaffine ratio gives
\(z(u+be_j)-z(u)=bH_2e_j/(1+bz_j)\)
with denominator bounded below by integrating the score.

\Needspace{3.3\baselineskip}
\subsection{Comparing squared scores}\label{unit:scores:2}

Write \(v=u+P(u)h\) with increment \((1-u_i)h_{i,+}-u_i h_{i,-}\), \(h\) in the unit cube. Sum over \(\rho=\pm1\) the maxima of
\(G_u=\rho(f(v)-f(u))-A\|h\|^2/2\)
to obtain \(S\). Since \(\|P\|_{\rm op}\le1\), for large \(A\) strong concavity gives unique optimizers \(h^\rho\). Taylor bounds with penalties \(A\pm C\) yield
\(S\asymp\sum_i(u_i^2+(1-u_i)^2)z_i^2\)
by optimizing positive linear coefficients, and \(\|h^\rho\|\le C\|z\|\). Hence
\(Q_j=r_j+|z_j(u)|+\sum_\rho|z_j(v^\rho)|\le C,\ \sum Q_j^2\le C(Z+S)\).
Changing coordinate \(j\) gives
\[
|\Delta S|+|\partial_jS|\le CQ_j,\qquad
 |\Delta\partial_jS|\le CQ_j^2.
\tag{B10}\label{eq:B10}\]
Indeed at fixed optimizer \S 1 bounds changes of \(G,\nabla_hG=\rho P^\top z(v)-Ah,z\) by \(O(Q_j)\), that of \(z_j\) by \(O(Q_j^2)\). Strong concavity and the two maximizing inequalities give \((A-C)\|\Delta h\|^2\le\langle\Delta\nabla_hG,\Delta h\rangle\), also bounding reoptimization gain by the right side. During reoptimization \(|z_j|=O(Q_j)\) by Lipschitz continuity, hence \(\|\nabla z_j\|\le r_j+z_j^2=O(Q_j)\). Thus its further change is quadratic. Apply the envelope formula
\(\partial_jS=\sum_\rho\rho[(1-h^\rho_{j,+}-h^\rho_{j,-})z_j(v^\rho)-z_j(u)]\),
one-sided by uniqueness.

\Needspace{3.3\baselineskip}
\subsection{Independent redraws}\label{unit:scores:3}

Along \(u=\bar u+t(Y-\bar u)\), differentiate \(\mathbb E e^{aS}\) at fixed \(0<a\le1\). Against the centered \(Y_j-\bar u_j\) subtract \(\partial_jS\,e^{aS}\) after independent redraw of \(Y_j\). By \hyperref[eq:B10]{(B10)} the difference costs \(CQ_j^2 e^{aS}\), hence the derivative is at most \(Ca\mathbb E[(Z+S)e^{aS}]\). Taking \(a=e^{-Ct}\) cancels the \(S\) term. Integrating and using \(S\asymp\|z\|^2\) proves \hyperref[eq:B9]{(B9)}.

%% file: a-chain.tex
\section{Integrating the chain}\label{sec:chain}

Use sparse comparison (Section~\ref{sec:sparse}) notation with departed pivots \(P=(v_1,\ldots,v_t)\), \(H=G-P,\ X=N(P)\setminus P\). Fix its forest. Of the ordinary roots of Section~\ref{unit:interpolation:2} retain \(Y\) at distance at least \(m+2\) from all original chord endpoints with original degrees \(d+1\) throughout their exterior radius-\(m\) balls. Thus each has one unselected attachment and a full forward tree through depth \(m\), with critical interior after restoring its activity, free of observation constraints. Another root or repeated route requires a chord.

Let \(b_*\) count exceptional departures and further omitted roots plus two. The terminal is omitted. Omitted incidences, missing slots, pivot chords and ends number \(O(b_*)\), and \(b_*\le C_m(1+R_t)\). Indeed nearby chords give short repeats or routes between pivots as in \hyperref[eq:S6]{(S6)}, defects give a missing step, and second attachments extend to pivots. Orient from the later pivot, with bounded multiplicity in each fixed ball.

Use \(Z'=Z+b_*\) in \hyperref[eq:S2]{(S2)}--\hyperref[eq:S6]{(S6)}, \(p=1/d,\ q=1-p,\ u_i=p_0=1/(d+1)\). With permitted omitted fields put \(f=\log F_\omega,\ \mu=\nabla f(u),\ H_{ij}=\partial_{ij}f,\ A=B_\omega+\|\mu\|^2\). Under observation law \(\nu\) at \(u\), \hyperref[eq:S3]{(S3)} gives \(\log E_\nu e^{cB_\omega}\le CZ'\) using \hyperref[eq:S9]{(S9)}, independently of the mean score. Fix spacing before \(m\). All little-oh estimates are uniform as \(m\to\infty\), holding any indicated window \(R\) fixed.

\Needspace{3.3\baselineskip}
\subsection{The real cube}\label{unit:chain:1}

On \([0,1]^Y\), with \hyperref[eq:S4]{(S4)}--\hyperref[eq:S13]{(S13)} bounds,
\[
\begin{aligned}
 \max_i(s_i+b_i)&=o_m(1),\\
 \sum_i b_i^2+\sum_{ij}\sup_y|H_{ij}(y)-H_{ij}(u)|
 +\sum_i\sup_y|\partial_i f(y)-\mu_i|^2&=o_m(1)A .
 \end{aligned}
\tag{R1}\label{eq:R1}\]
Restored occupancy is \(p+O(m^{-1/2})\) by angular contraction (Section~\ref{sec:angles}) \S 4. Scaling odds by \((1-u_i)/(1+u_i/(d-1))\) takes \(p\) to \(p_0\), where the score \((1-E\sigma_i)/(d-1+u_i)-E\sigma_i/(1-u_i)\) vanishes. Thus \(\max|\mu_i|=o_m(1)\).

In \(b'_i=\sum_{j\ne i}(K_{ij}+E'_{ij})\) the nominal rows \(k^{(r)}\) at first chord depth \(r\ge m\) satisfy \(\|k^{(r)}\|_\infty\|k^{(r)}\|_1\le Cd^{-r}(1+r)^2Z'\) by \hyperref[eq:S6]{(S6)}. Sum square roots. Both nominal and path rows vanish uniformly by the geometric tail and \hyperref[eq:S13]{(S13)} since paths have length at least \(m\). Error rows total \(O(B_\omega)\), hence \(\|b'\|^2=o_m(1)A\). Now \(b_i\le Cb'_i,\ s_i=C(|\mu_i|+b'_i)\), so integrating the Hessian bounds gradient changes by \(b_i+s_i^2\) with squared sum \(o_m(1)A\). This controls diagonal variation by Cauchy--Schwarz since \(H_{ii}=-(\partial_i f)^2\).

Hold endpoints \(i,j\) at \(u\). Compare surviving path terms before nominal replacement. From a single-crossing path through \(e=xy\), reaching a changed root requires another chord and a final forest segment of length \(\ge m\), since retaining only \(e\) leaves just these two roots in the component. Thus distances from \(v\) are at least \(\operatorname{dist}_H(v,W_*\setminus e)+m\). By \hyperref[eq:S8]{(S8)} log factors including initial variance change in sum by \(Ce^{-cm}(\alpha_x+\alpha_y)\). Variation therefore costs \(Ce^{-cm}g_xg_y(e^{C'(\alpha_x+\alpha_y)}-1)\), summing to \(O(e^{-cm}B_\omega)\) by \hyperref[eq:S9]{(S9)} and the two-square comparison of \hyperref[eq:S13]{(S13)} with and without the exponential.

For multiple crossings \hyperref[eq:S14]{(S14)} pays \(o_m(1)B_\omega\) at middle lengths \(l\ge m/2\). Otherwise middle sites have distance \(\ge m-l\) from changed roots. Each end arm uses the previous estimate allowing its own chord, whose distance sum is bounded by depth differences. Thus log change costs \(Ce^{-cm}(1+l+\alpha_x+\alpha_y)\). Use \(|e^a-1|\le |a|e^{|a|}\), increasing the fixed exponential coefficient in \hyperref[eq:S9]{(S9)} before spacing. By \hyperref[eq:S14]{(S14)} this sums to at most \(Ce^{-cm}\sum_l(1+l)e^{-c'l}(B_\omega+lZ')\).

Resetting endpoints from \(y\) to \(y'\) at neutrality gives \(H_{ij}(y)=(F(y')/F(y))^2H_{ij}(y')\) by multiaffinity. The log ratio costs \(s_i+s_j\), hence total variation \(O(\|s\|\|b'\|)=o_m(1)A\). Integrating \hyperref[eq:R1]{(R1)} gives
\[
f(y)=\mu^\top(y-u)+\tfrac12(y-u)^\top H(u)(y-u)+o_m(1)A.
\tag{R2}\label{eq:R2}\]

\Needspace{3.3\baselineskip}
\subsection{Stationary chain}\label{unit:chain:2}

Let stationary \(I\) have transitions to one of probabilities \(p,0\) from zero, one respectively. Thus mean \(p_0\) and covariance \(p_0(1-p_0)(-p)^{|j-k|}\) by regression. For deterministic \(0\le c_k\le1\) set \(Y_i=p_0+c_{k(i)}(I_{k(i)}-p_0)\), \(D=F''(u)=H(u)+\mu\mu^\top\). Then
\[
\log E_I F(Y)=\tfrac12\sum_{i\ne j}D_{ij}\operatorname{Cov}(Y_i,Y_j)+o_m(1)A.
\tag{R3}\label{eq:R3}\]
The linear part \(L=\sum h_j(I_j-p_0)\) has \(\max|h_j|=o_m(1),\ \sum h_j^2\le CA\) by bounded multiplicity. Tilting by \(e^{sL},0\le s\le1\), preserves Markov contraction by some \(\rho<1\). Indeed future partition sums after one versus zero have ratio at most \(1/q\) by retaining the zero child, so tilted odds are \(\le pe^{\max|h_j|}/q^2\). Splitting at the larger gap isolates a centered singleton, bounding centered triple moments by \(C\rho^{\mathrm{span}/2}\) via total variation. Absolute field triples at fixed gaps sum to \(\le\max|h_j|\sum h_j^2\). Summing gaps and integrating the third log derivative gives \(\log E e^L=E L^2/2+o_m(1)A\).

Quadratic part \(Q\) has squared differences summing to \(O(\sum(b_i+s_i^2)^2)=o_m(1)A\). By \hyperref[eq:S16]{(S16)} coupling, \(\log E e^{s(Q-EQ)}\le s^2\delta_m A,\ \delta_m=o_m(1)\), and \(W=e^L/E e^L\) satisfies \(\log E W^2\le CA\). Interpolation and H\"older bound \(\log E W e^{\pm(Q-EQ)}\) by \([C\epsilon+(1+1/\epsilon)\delta_m]A\) for \(0<\epsilon<1\). The moments have product at least one. Letting \(\epsilon\) decrease sufficiently slowly gives \hyperref[eq:R3]{(R3)} since \(D_{ii}=0\).

\Needspace{3.3\baselineskip}
\subsection{Windows}\label{unit:chain:3}

Let \(B_k\) indicate all ones on \([k-R+1,k]\) in independent Bernoulli-\(s\) bits including earlier indices. Take \(c_k=1-B_{k-1}\), \(J=E_I F((I_{k(i)})_i)\). Then
\[
|\log E_{B,I} F(Y)-(1-s^R)\log J|\le(C/R+o_{m,R}(1))A.
\tag{R4}\label{eq:R4}\]
Indeed \(0\le1-s^R-E c_k c_{k+h}\le h(1-s)s^R\le h/(R+1)\) by counting window starts. For \(p<\rho<1\), \hyperref[eq:S4]{(S4)},\hyperref[eq:S6]{(S6)} and summable time rows give \(\sum\rho^{|k(i)-k(j)|}|D_{ij}|\le CA\). Since \(hp^h\le C\rho^h\), this proves the mean estimate for \hyperref[eq:R3]{(R3)}. Its leading term has bit differences totaling \(O_R(A)\) since each pair touches at most \(2R\) bits, with maximum \(o_{m,R}(1)\) by \(O(R)\) pairs per bit per lag, geometric discount and \hyperref[eq:R1]{(R1)}. Independent bounded differences thus cost \(o_{m,R}(1)A\) in taking the log average.

\Needspace{3.3\baselineskip}
\subsection{Normalizations}\label{unit:chain:4}

Use omitted factors \(\ell_\epsilon\) with labels zero or fixed small positive. Put \(Z_0=Z'+\mathcal Y\) with original neighborhood cost of the bias estimate (Section~\ref{sec:static}) \hyperref[eq:V9]{(V9)}. Then
\[
\begin{aligned}
 N=E_\nu J,\quad d\nu_{\rm a}&=J\,d\nu/N,\quad |\log N|\le CZ_0,\\
 \log E_\nu e^{cA}+\log E_{\nu_{\rm a}} e^{cA}&\le CZ_0,\quad N^{-1}\le\Phi e^{C(b_*+1+R_t^0)} .
 \end{aligned}
\tag{R5}\label{eq:R5}\]
Here \(R_t^0\) is fixed short-failure and cycle cost, \(\Phi\ge1,\ E_{\rm bare}(\Phi^{16}+e^{\kappa Z})\le(2n+2)^C\) including priorities and marks. Bare charge \(Z\), these probes and \(c,\kappa>0\) are independent of omitted choices, \(R\) and sufficiently large \(m\).

\Needspace{3.3\baselineskip}
\subsubsection{Auxiliary graph}\label{unit:chain:4.1}

Restore just the pivot path and retained attachments, with pivot activity \(\lambda_c q^{d+1-\deg_{\rm aux}}\), retained sites critical. Its partition \(Z_{\rm a}=Z(G)e^{O(b_*)}\) by emptying affected pivots and comparing changed factors. Each attachment indicator equals \(q^{I_j}\ell_{I_j}\). Moving powers to pivots gives activity \(p/q^2\) times \(q\) per missing path neighbor, precisely stationary weights relative to all zeros by replacing incident transitions. Thus for neutral exterior partition \(Z_{\rm e}\),
\(Z_{\rm a}=q^{-t}Z_{\rm e}N/c_*,\ c_*=(1-d^{-2})^{-1}\)
by the all-zero probability. Observation marginal is \(\nu_{\rm a}\). Conditional exterior law \(\pi_I\) deletes retained roots attached to occupied pivots and leaves \(Y_I\) active.

Use all-slot \hyperref[eq:I1]{(I1)} with preliminary damping \(U^0\) fixed for \hyperref[eq:I4]{(I4)} at power 16, \hyperref[eq:I6]{(I6)} at neutrality and \S 4.4 probes. Bounded omitted factors give \(H^0(0,0)/U^0=e^{O(b_*)}q^{-t}Z_{\rm e}/Z(G)=e^{O(b_*)}/N\). Take \(\Phi=1+H^0(0,0)\), including \(\log\Phi,\ 1+R_t^0\) in \(Z\), since \(-\log U^0\le C(1+R_t^0)\). Also
\[
\|E_\nu\mu\|^2\le C(Z'+\log^+N).
\tag{R6}\label{eq:R6}\]
Indeed for basic ordinary scores \(z^0\) before omissions, \hyperref[eq:I6]{(I6)} adds \(\log^+[(H^0(0,0))^h e^{c\|z^0\|^2}]\) to \(Z\), giving this bound by scalar comparison. Changing one root activity changes mean root occupancies by bounded total variation in \(\ell^1\), integrating derivatives \(\operatorname{Cov}(\sigma_i,\sigma_j)/\lambda_j\) by normalized rows (Section~\ref{sec:clocks}) after \hyperref[eq:C5]{(C5)}, continuously to zero. Thus squared change costs \(O(b_*)\), also for affine scores.

\Needspace{3.3\baselineskip}
\subsubsection{Occupied pivots}\label{unit:chain:4.2}

For \(D_I=\sum_{i\in Y_I}|\pi_I\sigma_i-p|^2\),
\[
\log E_{\rm a}e^{cD_I}\le CZ_0.
\tag{R7}\label{eq:R7}\]
Empty pivots affected by changes. The image \(I'\) is feasible originally with pushforward mass bounded by \(e^{Cb_*}\) times original by partition comparison and \(2^{O(b_*)}\) preimages. All \(Y_I\) remain active, and conditional exterior fields change at \(O(b_*)\) roots. Apply the preceding row bound and cut estimate (Section~\ref{sec:cuts}) \hyperref[eq:P22]{(P22)}.

At \(y_i^I=I_{k(i)}\) put \(M=\sum_{i\in Y_I}|\partial_i f(y^I)|^2+\sum_{i\ne j\in Y_I}p^{|k(i)-k(j)|}|H_{ij}(y^I)|,\ \bar M=E_{\rm a}[M\mid\omega]\). Then
\[
\log E_{\nu_{\rm a}} e^{c\bar M}\le CZ_0.
\tag{R8}\label{eq:R8}\]
At fixed \(I\), common factors cancel in \(F(y)/F(y^I)\) varying only active labels. Hence scores are \((p-\pi_I[\sigma_i\mid\omega])/q\), giving log moment \(C(Z'+D_I)\) by \hyperref[eq:P3]{(P3)}.

Keep forest and observations. Use active arms (Section~\ref{sec:arms}) \hyperref[eq:S9]{(S9)} only on surviving arms from \(Y_I\), deleting inactive roots. Their error \(B^I=C(Z'+\sum_v w_vB_1(v)^4)\) sums over active trees only and satisfies \(\log E_{\pi_I} e^{cB^I}\le CZ'\). Indeed \hyperref[eq:Ar1]{(Ar1)}--\hyperref[eq:Ar4]{(Ar4)} retain geometric upper bounds, visits to inactive roots still witnessing pivot contacts, and \hyperref[eq:Ar5]{(Ar5)}--\hyperref[eq:Ar7]{(Ar7)} require positivity only along active arms before observation. Single crossings cost \(Cg_xg_y e^{C'(\alpha_x+\alpha_y)}\) by \hyperref[eq:S10]{(S10)}--\hyperref[eq:S12]{(S12)}. Comparable depths and two squares leave the original discounted nominal sum bounded by \hyperref[eq:S6]{(S6)}, plus \(O(B^I)\). In \hyperref[eq:S14]{(S14)} restricted endpoint vectors have squared norms \(O(B^I+lZ')\) by \hyperref[eq:S9]{(S9)},\hyperref[eq:S2]{(S2)}, so multiple crossings cost \(O(B^I)\) by exponential decay. Combine by H\"older, reduce the exponent to fit \hyperref[eq:R7]{(R7)}, then average and apply conditional Jensen.

Given \(\omega\), any two pivots are vacant with probability at least \((1+\lambda_c)^{-2}\). Hence \hyperref[eq:R1]{(R1)} bounds neutral squared score plus discounted absolute Hessian sum by \(C\bar M+o_m(1)A\). Absorbing the score and applying \hyperref[eq:R3]{(R3)} with summable time rows gives
\[
\|\mu\|^2+|\log J|\le C\bar M+o_m(1)B_\omega.
\tag{R9}\label{eq:R9}\]

\Needspace{3.3\baselineskip}
\subsubsection{Change of measure}\label{unit:chain:4.3}

For \(k=\mathrm{KL}(\nu_{\rm a}\Vert\nu)=E_{\nu_{\rm a}}\log J-\log N\), entropy duality bounds \(E_{\nu_{\rm a}}B_\omega\le C(Z'+k)\). Thus \hyperref[eq:R8]{(R8)}--\hyperref[eq:R9]{(R9)} and \(\log^-N\le CZ'\) give \(k+\log^+N\le CZ_0+o_m(1)k\). Now \hyperref[eq:R6]{(R6)},\hyperref[eq:P3]{(P3)},\hyperref[eq:S3]{(S3)} prove neutral \hyperref[eq:R5]{(R5)}. For small fixed \(\tau>0\), \(D=E_{\nu_{\rm a}}J^\tau\) satisfies
\(D\le e^{CZ_0}(E_{\nu_{\rm a}}e^{\tau o_m(1)B_\omega})^{1/2}\le e^{C'Z_0}(DN^{-\tau})^{1/(2+2\tau)}\)
by \hyperref[eq:R8]{(R8)}--\hyperref[eq:R9]{(R9)}, then H\"older in \(\nu\) and \hyperref[eq:S3]{(S3)}, since \(E_\nu(J/N)^{1+\tau}=DN^{-\tau}\). Absorb and transfer by H\"older.

\Needspace{3.3\baselineskip}
\subsubsection{Label directions}\label{unit:chain:4.4}

For \(D_i=\rho_{k(i)}-p_0,\ E_i=M_i-\rho_{k(i)}\), \hyperref[eq:I8]{(I8)}, polarization and \hyperref[eq:S6]{(S6)} bound nominal quadratic tests by \(CZ'\), omissions costing \(Cb_*\). At four fixed probes \(b=(\pm a,0),(0,\pm a)\) of \hyperref[eq:I9]{(I9)}, put \(L_b=F_\omega(u+b_1D+b_2E)\). By \S 4.1,
\(E_\nu L_b\le e^{Cb_*}H^0(b)/H^0(0,0)\).
Add \(\log^+H^0(b)\) to \(Z\) by \hyperref[eq:I4]{(I4)}, giving \(\log E_\nu e^{\log^+ L_b}\le CZ_0\). By \hyperref[eq:S5]{(S5)} at both signs, \(|\mu^\top D|+|\mu^\top E|\le C(A+Z'+\sum_b\log^+L_b)\). Use this enlarged cost in \hyperref[eq:S15]{(S15)},\hyperref[eq:R4]{(R4)}, retaining \hyperref[eq:R5]{(R5)} by H\"older and \S 4.3 before choosing windows, omissions and complex radius in pivot interpolation (Section~\ref{sec:pivots}) \S 2.

%% file: a-interpolation.tex
\section{From permutation weights to neutral coefficients}\label{sec:interpolation}

Use Section~\ref{unit:algorithm:1}, \(p=1/d,q=1-p,p_0=1/(d+1)\). Bare paths stop on missing or repeated arrivals, ignoring side deletions. Live paths also avoid those deletions. Keep original masses, extending by zero on failure.

A charge \(Z\ge1\) satisfies \(\mathbb E_{\rm bare}e^{cZ}\le(2n+2)^C\). Summable positive combinations with common bounds qualify by Jensen. Until \S 4 charges depend only on the slot path. With \(v_1,\ldots,v_t\) departed, \(J_j^{(r)}\) indicating possible bare failure within \(r+1\) moves after step \(j\), put
\[
R_t^{(r)}=\sum_{j<t}(D^+(v_{j+1})+J_j^{(r)}),\qquad
 U=\prod_{j<t}(1-D^+(v_{j+1})/2)^\beta 2^{-\beta J_j^{(r_b)}} .
\]
By Section~\ref{unit:scale:6} each fixed-radius \(R=R_t^{(r)}\) has a fixed exponential moment, uniformly in admissible upper approximations. Increase \(r_b\ge r,\beta\) as needed for \(U\le e^{-\beta R/2}\), preserving earlier charge rates.

\Needspace{3.3\baselineskip}
\subsection{The two parameters}\label{unit:interpolation:1}

Independently at each uniform departure choice draw \(\rho_j\) by interior positive Gauss--Legendre quadrature on \([0,1]\) exact through degree \(\max(2,d-1)\). Indeed the monic orthogonal polynomial of degree \(m\) has \(m\) interior sign changes by testing against their root polynomial. Division gives interpolatory exactness through \(2m-1\), integrating squared cardinal polynomials gives positivity, and reflection gives symmetry. Draw independent bits \(M_i\) given priority, of mean \(\rho_{k(i)}\) at unchosen slots owned by departure \(k(i)\). A specified pattern with \(b\) ones has probability \(\int_0^1z^b(1-z)^{d-1-b}dz=1/(d\binom{d-1}b)\), so uniformly ordering ones before and zeros after the choice recovers the raw law.

Set \(D_i=\rho_{k(i)}-p_0,E_i=M_i-\rho_{k(i)},u_i=p_0+xD_i+wE_i\), \(X_r=(1-\sigma_r)/q-1,\ell_a=1+aX_r\). Keep original addresses \(r(i)\) with multiplicity, even after deletion, assigning spin zero to initially missing slots. For departed set \(P\) put
\[
H(x,w)=Uq^{-t}\mathbb E_G\left[\mathbf1_{\sigma_P=0}\prod_i\ell_{u_i}(\sigma_{r(i)})\right].
\tag{I1}\label{eq:I1}\]
On live paths \(H(1,1)=UA\), since each marked occurrence contributes \(q^{-1}\) and their vacancies together with \(P\)'s give the deleted-set vacancy ratio. At fixed critical activity we prove for suitable damping and \(c>0\), in augmented bare mass,
\[
\sup_{\operatorname{dist}(x,[0,1])\le c,\ |w|\le c}\|H(x,w)\|_2+
 \sup_{|w|\le1+c}\|H(1,w)\|_2\le(2n+2)^C .
\tag{I2}\label{eq:I2}\]
Zeros of \(H\) are allowed.

\Needspace{3.3\baselineskip}
\subsection{Real moments above two}\label{unit:interpolation:2}

\Needspace{3.3\baselineskip}
\subsubsection{A compensated moment}\label{unit:interpolation:2.1}

Give each chosen edge constant label \(m\) in a compact subinterval of \((0,1)\), others \(m+\xi_i\in[0,1]\) with deviations centered given past and current choice only. Include \(\xi_I=0\) for chosen child \(I\). For conditional \(B=\sum\mathbb E\xi_i^2,V_0=\mathbb E(\sum\xi_i)^2\) suppose
\[
A_m+B-hV_0\ge c_0>0,\qquad A_m=\tfrac{d-1}2(1+(d-3)m+2m^2).
\tag{I3}\label{eq:I3}\]
Let \(L_j\) be \hyperref[eq:I1]{(I1)} without damping after \(j\) moves, using all issued labels including selected ones, retaining only actual targets outside departed pivots. For fixed \(0<s<h,C_0\ge0\), sufficiently strong damping gives
\[
\mathbb E(UL_t)^s e^{C_0R}\le C_s.
\tag{I4}\label{eq:I4}\]

Restore the current pivot's critical activity in this tilt. Denote its angle error from \(\operatorname{artanh}\sqrt p\) by \(a\), its children's after deleting it by \(Y_i\), their mean and variance by \(M,V\). Except initially or on \(J_j^b=J_j^{(r)}\), all errors are arbitrarily small for large fixed \(r\). Indeed excluding failure within \(2l+6\) moves ensures full unchanged recursion through depth \(l\). Colliding branches give a repeat by reversing one branch, a modified field leads to an earlier pivot, and missing slots fail directly. Restoring removes the sole incoming label. By Section~\ref{sec:angles} Lemma 1 radial integration bounds parent error for child RMS error \(u\) by \(u\int_0^1\sqrt{1-cr^2u^2}\,dr\le u-c'u^3\), iterating from bounded errors with \(c'\) small.

Write \(B_j^*\) for the sibling supremum in Section~\ref{sec:clocks} \hyperref[eq:C3]{(C3)}, \(\pi_-\) for the pivot-deleted tilt before new labels. Tilting child \(k\) by \(\ell_v\) changes another occupancy by \(-v\operatorname{Cov}(\sigma_i,\sigma_k)/(q\pi_-\ell_v)=O(B_j^*)\), also successively, including vacancy conditioning. Indeed activities only decrease, vacancy probabilities are bounded below, and unchanged critical sites have occupancy bounded below by first vacating neighbors. Hence next restored error \(a'=Y_I+O(B_j^*)\), while ordered vacancy recursion gives
\(a=-M+O(B_j^*+V+|M|^3)\)
by symmetry and derivatives \(-1,0\) of \(\operatorname{arsinh}(\sqrt{\lambda_c}\operatorname{sech}^d y)\) at the fixed point.

Put \(s_i=s(Y_i)=\tanh^2(\operatorname{artanh}\sqrt p+Y_i)-p\), \(r_i=s_i/(q-ms_i)\). Separating the pivot and factoring successive means as above yields
\[
\begin{aligned}
 \frac{L_{j+1}}{L_j}&=
 \frac{\pi_-\prod_i\ell_{m+\xi_i}}{q[1+m/(d-1)+\lambda_c(1-m)\pi_-(\text{children vacant})]}
 \\ & =\frac{\prod_i(1-ms_i/q)\prod_i(1-r_i\xi_i)}
 {1+\frac{1-m}{d}(\prod_i(1-s_i/q)-1)}e^{O(B_j^*)}.
 \end{aligned}
\]
Elsewhere increments are bounded by imposing vacancy at boundedly many changed targets under the common tilt, or zero on failure.

With \(b=s'(0)/q=2/\sqrt d,\ L=b(1-(d+1)m)\), the deterministic fraction's log is
\(LM-b^2A_m M^2/2+O(V+|M|^3)\)
by symmetry and \(s''(0)=2q(1-3/d)\). Conditional on \(I\), the log moment of the random product at power \(h\) has quadratic
\(\tfrac12(h^2\mathbb E(\sum r_i\xi_i)^2-h\sum r_i^2\mathbb E\xi_i^2)\),
hence equals
\(hb^2(hV_0-B)M^2/2+O_h(V+|M|\sqrt V+|M|^3)\)
by bounded support.

Take \(T(a)=e^{-hLa/2-Ka^2}\). For \(K\max(|a|,\max|Y_i|)\le1\), the log of \(\mathbb E_I T(Y_I)\) is at most \(-hLM/2-K(M^2+V)+C_hV\) by bounded slope of the exponent. The exponent's upper tangent at \(Y_I\) costs \(O_h(B_j^*)\) at \(a'\), and \(K|a^2-M^2|\le2|a+M|\). Thus linear terms leave \(hL(a+M)/2\). Absorbing the mixed error via \hyperref[eq:I3]{(I3)}, the log conditional moment of \((L_{j+1}/L_j)^h T(a')/T(a)\) is at most
\(-cM^2+(C_h-K)V+C_h(|M|^3+B_j^*)\).
Fix \(K>C_h+1\), then shrink the angle range. Since \(a^2\le C(M^2+V+B_j^*)\), iteration with predictable costs yields
\(\mathbb E L_t^h e^{c\sum a_j^2-C\sum(B_j^*+J_j^b)}\le C'\).
Retain power \(\alpha=s/h\) by H\"older. Apply \hyperref[eq:C3]{(C3)} with \(A=\alpha C/(1-\alpha)\) to the remainder, taking \(r_b\) covering its radius and those of \(R,J^b\), \(s\beta/2\ge\alpha C+C_0+(1-\alpha)C_A\). This proves \hyperref[eq:I4]{(I4)}.

\Needspace{3.3\baselineskip}
\subsubsection{Exceptional slots}\label{unit:interpolation:2.2}

Here \(m=p_0+x(1/2-p_0)\) and \((B,V_0)=(d-1)((1,d-1)x^2/12+(1,1)w^2/6)\). At \(x=w=1\), \hyperref[eq:I3]{(I3)}'s left side equals \((3-h)(d^2-1)/12\). On \(0\le x\le1,w=0,h=3\), multiplying by \(12/(d-1)\) gives
\(6+6(d-3)m+12m^2-(3d-4)x^2\ge4\)
for \(d\ge3\) by \(m\ge x/2\), and positive for \(d=2\) by completing the square. Thus a surrounding real rectangle admits compact interior labels even with small independent symmetric sign perturbations. At neutrality arbitrary fixed \(h\) works after shrinking.

Exclude ends, missing rows, extra pivot adjacencies, terminal contacts and multiply attached exterior targets with all participants. These obstacles and any fixed path enlargement number \(O(1+R^{\rm obs})\), \(R^{\rm obs}=\sum J_j^{(1)}\), independently of damping. From the later pivot one fails directly or through the shared neighbor, with bounded multiplicity. Nonnatural shared pivot neighbors entail extra edges. Remaining unselected slots have distinct ordinary exterior sites. Their factors agree in both expressions, and only the terminal selected label survives in \(L_t\). Adding or dropping \(k\) real factors costs \(e^{Ck}\) either way by simultaneous vacancy under the common tilt. Hence \hyperref[eq:I4]{(I4)} transfers to \(H\) and path-prescribed exceptional replacements or omissions numbering \(O(1+R)\). Generate signs everywhere before removing unused ones to respect conditioning.

\Needspace{3.3\baselineskip}
\subsection{Endpoint disk}\label{unit:interpolation:3}

From ordinary sites keep \(Y\) at distance greater than three in \(G-P\) from every other root of \(X=N(P)\setminus P\), also avoiding terminal neighbors. Loss is \(O(1+R_t^{(4)})\), since connecting paths with attachment edges give failures within five moves from the later pivot, with bounded multiplicity. Include these costs in \(R,Z\). Prescribe path-dependent binary labels on \(X\setminus Y\), replacing exceptional factors. Write the resulting \hyperref[eq:I1]{(I1)} as \(KF(u)\), \(K\) its value at zero ordinary labels, \(z=\nabla\log F\) there and throughout the cube. At binary labels, Section~\ref{sec:clocks} \hyperref[eq:C39]{(C39)} gives for arbitrarily small \(\eta>0\) some \(r>0\) with
\[
\sum_{A\subseteq Y}r^{|A|}|\partial_AF/F|^2\le2e^{\eta(Z+\|z\|^2)}.
\tag{I5}\label{eq:I5}\]
Indeed normalization cancels and omitted scores cost \(O(1+R)\) by Section~\ref{unit:scores:1}.

\Needspace{3.3\baselineskip}
\subsubsection{Weighted scores}\label{unit:interpolation:3.1}

On the rectangle tilt independent signs by \(L=F(u+\tau\epsilon)/F(u)\) for small \(\tau>0\). Multiaffinity gives mean one and tilted means \(\tau z_i\). Jensen and entropy subadditivity give
\(\log\mathbb E L^h\ge(h-1)\mathbb E L\log L\ge(h-1)\tau^2\|z\|^2/2\)
since binary relative entropy against fair signs has second derivative at least one in the mean. Multiply by \((KF)^h\), use \S 2 with \(2<h<3\), then decrease \(h\) slightly by H\"older for
\[
\mathbb E(KF(u))^h e^{c(Z+\|z(u)\|^2)}\le(2n+2)^C .
\tag{I6}\label{eq:I6}\]
This allows arbitrary fixed \(h>2\) at neutrality and any fixed exponential of \(R\) with stronger damping. Separation is unnecessary here, allowing all basic ordinary sites and actual exceptional soft factors with multiplicities.

Condition on path and priorities. For \(X_1=\|z(M)\|^2,T=Z+\|z(\rho)\|^2\), \hyperref[eq:B9]{(B9)} gives \(\mathbb E_M e^{\delta X_1}\le e^{CT}\). On \(X_1>C_1T\) the restricted half-rate moment is thus bounded for large \(C_1\), giving \hyperref[eq:I6]{(I6)} there by H\"older with \S 2 at \(h'<3\), reducing to \(2<s<h'\). Elsewhere write \(s=\alpha+(1-\alpha)h'\). Conditional interpolation bounds the \(s\)-moment by
\((KF(\rho))^\alpha(\mathbb E_M(KF(M))^{h'})^{1-\alpha}\)
by multiaffinity. Include \(e^{c'T}\) in the first factor and average by H\"older with weights \(\alpha/h,1-\alpha,\alpha(1-1/h)\), using \hyperref[eq:I6]{(I6)} at priorities and \S 2. This extends \hyperref[eq:I6]{(I6)} to marks.

\Needspace{3.3\baselineskip}
\subsubsection{Orthogonality}\label{unit:interpolation:3.2}

In independent-bit Fourier space substitution \(\rho+w(M-\rho)\) multiplies component \(A\) by \(w^{|A|}\). Projecting onto components containing \(S\) gives \(K\partial_S F(M)\prod_{i\in S}(M_i-\rho_{k(i)})\) by subtracting each bit mean. Summing squared norms with weights \(r^{|S|}\) gives weights \((1+r)^{|A|}\), controlling \(|w|\le\sqrt{1+r}\). By \hyperref[eq:I5]{(I5)} this costs at most \(2\mathbb E_M(KF)^2e^{\eta(Z+X_1)}\), controlled after averaging by \hyperref[eq:I6]{(I6)} for small \(\eta\).

Expand exceptional complex factors as \((1-u)\ell_0+u\ell_1\), collapsing repeated vacancies. By Cauchy--Schwarz squared modulus costs at most \(e^{C(1+R)}\) times the fair coin average of squared pinned expressions, even for mark-dependent coefficients. Each coin table fixed by path qualifies above and below with stronger damping.

\Needspace{3.3\baselineskip}
\subsection{From neutrality to priority}\label{unit:interpolation:4}

Use Section~\ref{sec:sparse} with breadth-first forest from \(X\), observing endpoints of chords within fixed large spacing of another chord. Drop roots within one edge of observations \(\omega\) at cost \(O(1+R)\) by its \S 2. Under real exterior tilt \(\pi\) at \(x\in[0,1],w=0\) with prescribed exceptions put \(Y_i=X_i/(1+u_i X_i),\mu_i=\pi[Y_i\mid\omega]\), \(T=Z+\|z(u)\|^2\). For small \(v'=v_1D+v_2E\), \hyperref[eq:S4]{(S4)}--\hyperref[eq:S5]{(S5)} give with branch zero at origin and signed sum \hyperref[eq:S1]{(S1)}
\[
\log L_\omega(v)=\log\pi[\prod(1+v_i'Y_i)\mid\omega]
 =\langle\mu,v'\rangle+\tfrac12(v')^\top Nv'+O(\|v'\|_\infty^2 B_\omega).
\tag{I7}\label{eq:I7}\]
Take \(B_\omega\ge A_\omega\) with \(\pi e^{cB_\omega}\le e^{CT}\) by \hyperref[eq:S3]{(S3)} and Section~\ref{sec:cuts} \hyperref[eq:P3]{(P3)}, since scores are bounded affine spins with means \(z_i\), ordinary activities bounded below and others critical or zero.

For \(r'=D,E,D+E\) enlarge \(Z\) now by mark charges so
\[
|(r')^\top N r'|\le CZ.
\tag{I8}\label{eq:I8}\]
Indeed on all basic ordinary sites the mean costs \(CZ_{\rm path}\) by \hyperref[eq:S2]{(S2)},\hyperref[eq:S6]{(S6)}, since cross-departure means are constant. Departure differences cost \(C\sum_{k(i)=j}k_i^*\), squared sum \(O(Z_{\rm path})\) by \hyperref[eq:S6]{(S6)}. The bounded differences inequality thus bounds conditional absolute exponential moments by \(2e^{C(a+a^2)Z_{\rm path}}\) at rate \(a\), sufficient for small \(a\). Further omissions cost \(O(1)\) each by absolute row sums. Polarize for complex combinations. H\"older preserves \hyperref[eq:I6]{(I6)} at slightly reduced power above two.

Include \(Z\) in \(B_\omega\). Test \hyperref[eq:I7]{(I7)} at \(\mathcal B=\{(\pm a,0),(0,\pm a)\}\) inside the real rectangle for fixed small \(a>0\). Choosing signs bounds each linear coefficient by \(\max_b\log^+ L_\omega(b)/a+CaB_\omega\), so for arbitrarily small \(\epsilon>0\), uniformly near zero,
\[
|\log L_\omega(v)|\le\epsilon(B_\omega+\sum_{b\in\mathcal B}\log^+L_\omega(b)).
\tag{I9}\label{eq:I9}\]
Writing \(H_b=KF(u+b_1D+b_2E)\), average with H\"older weights \(\theta=1-4\epsilon,\epsilon,\ldots,\epsilon\). Jensen at \(\epsilon/\theta\le c\) and \(\pi L_\omega(b)=H_b/H_0\) give
\(|H_v|\le e^{C\epsilon T}H_0^\theta\prod_b(H_0+H_b)^\epsilon\).
Square and apply the same weights using \hyperref[eq:I6]{(I6)} at the real base for \(2C\epsilon/\theta\) sufficiently small and \hyperref[eq:I4]{(I4)} at tests. Taking the nearest real base point and restoring exceptions proves \hyperref[eq:I2]{(I2)}.

%% file: a-pivots.tex
\section{Local spin coefficients}\label{sec:pivots}

From Section~\ref{sec:interpolation} retain notation at fixed critical activity. Move \(u=(\zeta,x,w)\) along
\((0,0,0)\to(1,0,0)\to(1,1,0)\to(1,1,1)\),
introducing pivot vacancies, priorities, then marks. On a bare simple path with \(t\ge1\) write \(a_i=\sigma_{v_i}\), \(F_i=p(1-a_i)-a_{i+1}\) for \(i<t\). At each unselected slot \(s\) owned by \(i=k(s)\) set \(Y_s=p(1-a_i)-\sigma_{r(s)},v_s'=xD_s+wE_s,w_s=v_s'/(1-p_0)\), retaining dummy and repeated addresses.

\Needspace{3.3\baselineskip}
\subsection{Polynomial and conditional law}\label{unit:pivots:1}

Take independent Bernoulli bits of parameter \(\zeta\) on \([1-R,t]\), \(R\ge1\), using polynomial weights also for complex parameters. Let \(B_i\) indicate all ones on \([i-R+1,i]\), \(0\le i<t\), leaving the last bit unused. Set
\[
c_i=B_i+(1-B_i)p_0B_{i-1}+
 \sum_{r=1}^{i-1}(-p)^{i-r}(a_r-p_0)(1-B_{r-1})
 \left(\prod_{j=r}^{i-1}B_j\right)(1-B_i).
\tag{V1}\label{eq:V1}\]
Averaging bits and original Gibbs spins put
\[
\begin{aligned}
 \mathcal C(u)&=E\left[\left(1+B_0\frac{p_0-a_1}{1-p_0}\right)
 \prod_{1\le i<t}(1+c_iF_i/q)\prod_s(1+u_s^BY_s/q)\right],\\
 u_s^B&=B_{k(s)-1}(p_0+v_s')+(1-B_{k(s)-1})w_s .
 \end{aligned}
\tag{V2}\label{eq:V2}\]
Then \(\mathcal C(0)=1\). At \(\zeta=1\) successive factors force vacant pivots with multiplier \((1-p_0)^{-1}q^{1-t}=q^{-t}/c_*\), \(c_*=(1-d^{-2})^{-1}\), leaving \(Y_s/q=X_{r(s)}\). Thus
\[
c_*U\mathcal C(1,x,w)=H(x,w).
\tag{V3}\label{eq:V3}\]
Use zero on failure and \(\mathcal C=c_*^{-1}\) for \(t=0\).

For fixed bits the initial and transition factors alone transform the formal stationary law of Section~\ref{unit:chain:2} into
\[
a_i=(1-B_{i-1})I_i
\tag{V4}\label{eq:V4}\]
for a single independent stationary chain \(I\). Indeed the initial factor masks a Bernoulli of mean \(p_0\). After occupancy vacancy remains forced, and after vacancy occupancy becomes \(p(1-c_i)\), preserving row sums. Thus \(B_i=1\) masks the next site, consecutive zeros use ordinary transitions, and exiting a forced stretch gives occupancy \(p_0+(-p)^{i+1-r}(a_r-p_0)\) for the last unforced site \(r\), the unique possible summand in \hyperref[eq:V1]{(V1)}, or \(p_0\) without one. This iterates the chain update \(z\mapsto p(1-z)\), proving \hyperref[eq:V4]{(V4)} inductively.

An ordinary attachment indicator times its side factor equals \(q^{a_i}\ell_{y_s}(\sigma_{r(s)})\), where
\[
y_s=p_0+v_s'+(1-w_s)(1-B_{i-1})(I_i-p_0).
\tag{V5}\label{eq:V5}\]
Indeed occupancy gives \(y_s=1\) and \(q\ell_1=1-\sigma\), vacancy gives \(y_s=u_s^B\).

\Needspace{3.3\baselineskip}
\subsection{Simultaneous tube}\label{unit:pivots:2}

For any \(\delta>0\) and sufficiently large \(R\), choose omission radius \(m\), then \(\tau>0\), so
\[
\sup_{\operatorname{dist}(\zeta,[0,1])<\tau,\ |x|,|w|<\tau}
 |\mathcal C(u)|\le\Phi e^{\delta(Z+\mathcal Y)+C_\delta(1+R_t)} .
\tag{V6}\label{eq:V6}\]
Here use Section~\ref{unit:chain:4.4} with both priority directions. For \(N_*=2n+2\), \hyperref[eq:R5]{(R5)} gives augmented bare moments \(\mathbb E e^{\kappa Z},\mathbb E\Phi^{16}\le N_*^C,\Phi\ge1\), with \(Z,\kappa\) fixed before \(\delta,R,m\). Use \(R_t=R_t^{(r_f)}\) with fixed radius chosen after \(m\), and \(\mathcal Y\) from \S 3.

\Needspace{3.3\baselineskip}
\subsubsection{Complex Bernoulli weights}\label{unit:pivots:2.1}

For \(b\sim{\rm Bernoulli}(s_0)\), \(0<\epsilon<1/2\), \(|\zeta-s_0|\le\epsilon^D/(8D)\), couple
\[
|\widetilde b-b|\le\epsilon,\qquad E Q(\widetilde b)=(1-\zeta)Q(0)+\zeta Q(1)
 \quad(\deg Q\le D).
\tag{V7}\label{eq:V7}\]
Only on the likelier value \(v\) of mass \(a\ge1/2\) add \(\epsilon e^{i\phi}\), weighting \(2D+1\) equally spaced phases by
\(1+2\Re\sum_{h=1}^D(\zeta-s_0)((1-v)^h-(-v)^h)e^{-ih\phi}/(a\epsilon^h)\).
Perturbation is at most \(4D|\zeta-s_0|/\epsilon^D\le1/2\), and orthogonality gives the desired moments about \(v\).

First apply \hyperref[eq:V4]{(V4)} on binary strings. Use chain \S 4.1's auxiliary graph, omitting also interpolation \S\S 2--4 exceptions, costing \(b_*\le C_m(1+R_t)\) including ends. Transfer ordinary \(q^{a_i}\) into pivot weights and insert \(q^{m_i a_i}\), \(m_i=d+1-\deg_{\rm aux}(v_i)\). These weights on path edges give the stationary law times \(q^{-t}/c_*\) by chain \S 4.1. Hence the Gibbs average in \hyperref[eq:V2]{(V2)} becomes
\[
\frac{q^{-t}}{c_*Z(G)} E_I
 \sum_{\sigma'\ {\rm independent\ on}\ G-P}\lambda_c^{|\sigma'|}
 \mathcal R(I,B,\sigma')\prod_{s\ {\rm ordinary}}\ell_{y_s}(\sigma'_{r(s)}),
\]
where \(\mathcal R\) contains \(q^{-m_i a_i}\), pivot chords, omitted edge indicators and exceptional side factors, each once, using \hyperref[eq:V4]{(V4)}. This factors on the pivot density's support without dividing by indicators.

Interpolate each elementary pivot dependence affinely per binary spin. Now each raw bit has degree at most \(D=C_d(R+1)\) from bounded uses per window, irrespective of \hyperref[eq:V1]{(V1)}. Apply independent \hyperref[eq:V7]{(V7)} at nearest \(s_0\in[0,1]\), so \(|\widetilde B_i-B_i|\le R(1+\epsilon)^{R-1}\epsilon\). The exceptional product is bounded by \(C_R^{b_*}\). Expand on its \(O(b_*)\) exterior sites in tensor basis \(1,\ell_{\epsilon_0}\) for small fixed positive \(\epsilon_0\). Determinant modulus \(\epsilon_0/q\) gives total absolute coefficients \(e^{O_R(b_*)}\), depending only on chain and bit data for fixed labels.

\Needspace{3.3\baselineskip}
\subsubsection{Emissions}\label{unit:pivots:2.2}

For each basis choice chain \S 4 gives scalar \(q^{-t}Z_{\rm e}/(c_*Z(G))\le e^{Cb_*}/N\). Condition exterior spins on sparse observations before taking modulus, leaving \(E_\nu E_{I,b,\phi}|F_\omega(\widetilde y)|\). Relative to \(Y_s^0=p_0+(1-B_{i-1})(I_i-p_0)\),
\[
\widetilde y_s-Y_s^0=v_s'A_1+\epsilon A_2,\quad
 A_1=1-\frac{(1-\widetilde B_{i-1})(I_i-p_0)}{1-p_0},\quad
 A_2=\frac{(B_{i-1}-\widetilde B_{i-1})(I_i-p_0)}{\epsilon}.
\]
Real and imaginary parts of \(D_sA_1,E_sA_1,A_2\) are six uniformly bounded emissions for fixed \(R\), with means \(D_s,0,E_s,0,0,0\) by independence. The stationary queue of bits and perturbations couples after \(R\) shared entries, and chain mismatch after \(l\) steps is at most \(p^l\). Thus Section~\ref{sec:sparse} \hyperref[eq:S15]{(S15)}--\hyperref[eq:S17]{(S17)} with chain \S 4.4 directions and \hyperref[eq:R4]{(R4)} give for \(\gamma=1-s_0^R\)
\[
E_{I,b,\phi}|F_\omega(\widetilde y)|
 \le J^\gamma\exp\{(C/R+o_{m,R}(1)+C_R(\epsilon+|x|+|w|))A_\omega\}.
\]
Enlarge \(A_\omega\) after \hyperref[eq:R4]{(R4)}. Make the coefficient below small \(\xi>0\) choosing \(R,m,\epsilon,\tau\) successively, respecting \hyperref[eq:V7]{(V7)}. Since \(d\nu_{\rm a}=Jd\nu/N\), H\"older and \hyperref[eq:R5]{(R5)} at reduced rate yield
\(E_\nu J^\gamma e^{\xi A}\le N^\gamma(E_\nu e^{\xi A})^{1-\gamma}(E_{\nu_{\rm a}}e^{\xi A})^\gamma\le N^\gamma e^{C\xi(Z+b_*+\mathcal Y)}\)
with uniform \(C\), so initially take \(C\xi\le\delta\). Restoring scalar and summing basis costs proves \hyperref[eq:V6]{(V6)} since \(N^{\gamma-1}\le\Phi e^{Cb_*+C(1+R_t^0)}\) by \hyperref[eq:R5]{(R5)}, taking \(r_f\) covering its earlier radius and omissions.

\Needspace{3.3\baselineskip}
\subsection{Taylor coefficients}\label{unit:pivots:3}

Let \(L_s=\log(N_*/s)\), \(0<s<1/2\), \(T=C_T L_s\), and with original marginals set
\[
y_i=\sum_{x\in N_G[v_i]}(\mathbb E_G\sigma_x-p_0)^2,\quad
 \mathcal Y=\sum_i y_i,\quad M_T=\mathbf1_{\sum_i\lceil(n+1)y_i\rceil\le(n+1)T}.
\]
For any sufficiently large fixed window and subsequent sufficiently strong damping, uniformly over directed inputs, admissible upper weights and horizons, weights \(0\le\gamma_{abe}\le1\) depending only on \(n,s\) and fixed constants with sum at most \((1+C_dL_s)^3\) give
\[
\begin{aligned}
 v_{abe}(T)&=M_T c_* U\mathbb E_{\rho\mid{\rm letters}}[[\zeta^ax^bw^e]\mathcal C(u)],\\
 \left\|UA-\sum_{a+b+e\le C_dL_s}\gamma_{abe}v_{abe}(T)\right\|_{L^2(\mu_t)}&\le s .
 \end{aligned}
\tag{V8}\label{eq:V8}\]
Use scalar one for empty paths.

\Needspace{3.3\baselineskip}
\subsubsection{Damping and mask}\label{unit:pivots:3.1}

By Section~\ref{sec:static} for \(0<c_9\le1\),
\[
\mathbb E_{\rm live}(UA)^2 e^{c_9\mathcal Y}\le N_*^{C_9}.
\tag{V9}\label{eq:V9}\]
Take \(\delta=\kappa/4\) in \hyperref[eq:V6]{(V6)}, then \(r_b\ge r_f,\beta\ge2C_\delta\) also meeting \hyperref[eq:I2]{(I2)},\hyperref[eq:V9]{(V9)}, leaving \hyperref[eq:R5]{(R5)} unchanged. Choose \(C_T=(C_9+3)/c_9\). Rounding adds less than one since \(t\le n\), so rejected squared mass is at most \(e^{c_9}N_*^{-3}s^{C_9+3}\le(s/4)^2\) for \(N_*\ge4\). On the tube \(|M_T c_*U\mathcal C|\le c_*e^{C_\delta+\delta T}\Phi e^{\delta Z}\), of augmented live norm \(B_3\le e^{O_d(L_s)}\) by Cauchy--Schwarz. A witness-only counter translated by each rounded integer increment and killed above \(\lfloor(n+1)T\rfloor\) implements the mask by contractions with final all-ones norm square root of dimension.

\Needspace{3.3\baselineskip}
\subsubsection{Tube substitution}\label{unit:pivots:3.2}

For vector polynomial \(f\) bounded by \(B\) within \(\nu\) of \([0,1]\), put \(h=\nu/3,\alpha=1-e^{-1/h},\phi(z)=-h\log(1-\alpha z),\varrho=(1+1/\alpha)/2\). On \(|z|\le\varrho\), \(1-\alpha z\) has positive real part and modulus between \(e^{-1/h}/2\) and two, hence \(\phi\) stays inside the tube. Since \(\phi(0)=0,\phi(1)=1\), Cauchy on \(f\circ\phi\) gives
\[
\left\|f(1)-\sum_{j=0}^K\ell^{(\nu)}_{K,j}[z^j]f\right\|
 \le B\varrho^{-K}/(\varrho-1),\qquad
 \ell^{(\nu)}_{K,j}=\sum_{l=0}^K[z^l]\phi(z)^j\in[0,1]
\]
by nonnegative coefficients summing to one.

\Needspace{3.3\baselineskip}
\subsubsection{Three truncations}\label{unit:pivots:3.3}

Use augmented live norms and \hyperref[eq:I2]{(I2)} with bound \(N_*^{C_2}\), radius \(c\le1\). Truncating \(H(1,w)\) through \(E=O_d(L_s)\) costs \(N_*^{C_2}(1+c)^{-E}/c\le s/4\). On the \(x\)-tube Cauchy bounds \([w^e]H\) by \(N_*^{C_2}c^{-e}\). Apply \S 3.2 at radius \(c\) to error \(s/(4(E+1))\) apiece, then mask contractively. By \hyperref[eq:V3]{(V3)} remaining terms evaluate \([x^bw^e]M_Tc_*U\mathcal C\) at \(\zeta=1\). On its radius \(\tau/2\) tube these cost \(B_3(2/\tau)^{b+e}\) by Cauchy. Apply \S 3.2 there to error \(s/(4(E+1)(K_x+1))\) apiece. Both orders \(K_x,K_\zeta=O_d(L_s)\) suffice successively by taking logarithms. Thus
\(\gamma_{abe}=\ell^{(\tau/2)}_{K_\zeta,a}\ell^{(c)}_{K_x,b}\mathbf1_{e\le E}\),
zero outside retained orders, satisfy both claims by counting and summing four quarter budgets, since posterior averaging preserves \(UA\) and contracts norms.

\Needspace{3.3\baselineskip}
\subsection{Local choices and priorities}\label{unit:pivots:4}

Discard intersecting long choices \([r,i],[r',i']\) of \hyperref[eq:V1]{(V1)} with \(i<i'\) before expanding switches, since they require opposite \(B_i\). Each surviving monomial costs raw degree \(a\) equal to requested windows' union size, hence \(\sum(i-r)\le a\) by distinct right endpoints. The side coefficient is \(p_0B_{i-1}+v_s'(1-p_0B_{i-1})/(1-p_0)\). Short, initial and side choices require a window with bounded multiplicity or a unit of \(x,w\)-degree. Thus \(O_d(k)\) factors occur for \(k=a+b+e\).

Pad backwards through both switches and earliest spin or bit, adding at most \(R+1\) per factor beyond long distances. Retain negative raw positions, clipping only path spans. Read \(a_{i+1}\) in the outgoing star. Insert initial and terminal sentinels before merging overlaps and gaps shorter than Section~\ref{sec:words}'s \(g\). Keeping internal unused positions costs at most \(g\) per merge, hence total length \(O_d(1+k)\) before separate obstacle enlargement and Section~\ref{sec:cover} padding. Modulo translations, finite letters encode options, signs, names, boundaries and disjoint long brackets by endpoints, determining scalar powers. Thus description counts and total absolute costs are exponential in \(1+k\). Separate spans have disjoint bit unions. Anchor the initial factor left and forbid \(F_t\) right, allowing merged ends.

Split each row's \((\rho_j-p_0)^b\prod_{s\in S_j}(M_s-\rho_j)\), \(b+|S_j|\le d-1\), once into centered part and bare mean, zero for nonempty \(S_j\), otherwise \(\int_0^1(z-p_0)^b dz\). Use true names for centered rows. Else share one uniform formal-to-actual side bijection including dummies, permuting the symmetric assignment sum. At the last used position of a free interval, earlier factors read at most its pivot. Distinct selected outgoing children are formally independent given it with mean \(p(1-a_i)\), centering the product as required in words \S 1.1.

Given raw order with \(b\) preceding slots, node \(r_l\) of mass \(\pi_l\) has posterior \(d\binom{d-1}b\pi_l r_l^b(1-r_l)^{d-1-b}\) by \S 1 of interpolation. Liveness is already determined. Mix by direct sum without gauge loss over independent entries per physical site and raw type, sharing each priority across all reads and factors. Public proposals can list bounded types and check agreement independently.

Thus for Section~\ref{sec:combination} \hyperref[eq:B25]{(B25)}'s posterior function \(\Phi_{\rm rep}\), distinct from \hyperref[eq:V6]{(V6)}'s majorant, finite averaging gives \([\zeta^ax^bw^e]\Phi_{\rm rep}(u,1,1)=v_{abe}(T)\) with the same window and mask. Three-circle Cauchy extraction at fixed allowed radius \(r<1\) therefore amplifies uniform errors by at most \(r^{-C_dL_s}(1+C_dL_s)^3\) in Section~\ref{sec:readout}.

%% file: a-static.tex
\section{Original occupancy biases}\label{sec:static}

Put \(p=1/d,\ q=1-p,\ p_0=1/(d+1),\ y(v)=E_G\sigma_v-p_0\). For departed pivots \(P=(v_1,\ldots,v_t)\) set \(Y_0=\sum_i y(v_i)^2,\ \mathcal Y=\sum_i\sum_{v\in N[v_i]}y(v)^2\). We prove pivot estimate (Section~\ref{sec:pivots}) \hyperref[eq:V9]{(V9)},
\(E_{\rm live}(UA)^2e^{c\mathcal Y}\le(2n+2)^C\),
for actual vacancy ratio \(A\), sufficiently strong fixed damping and every horizon, retaining original masses. Write \(Z\) for varying nonnegative bare charges with fixed positive exponential moment polynomially bounded. Summable mixtures with common constants qualify by Jensen. Uniform conditional remaining expectation gives such a charge for predictable costs by clock restart (Section~\ref{sec:clocks}) \S 1, also for forecasts at any fixed offset \(j\), since \(E_h\sum_{i\ge h}E_i X_{i+j}=E_h\sum_{i\ge h}X_{i+j}\). Continue beyond the horizon until failure, then use zero.

\Needspace{3.3\baselineskip}
\subsection{Static recursion}\label{unit:static:1}

For fixed \(l\), deterministic \(0\le f\le1\),
\[
\sum_i\sum_{v:\operatorname{dist}(v,v_i)\le l}f(v)\le C_l\sum_i f(v_i)+Z.
\tag{Y1}\label{eq:Y1}\]
Charge possible short failures. Forward extensions of length \(j\le l\) cost \(d^j E_i f(v_{i+j})\). For \(j>0\) sum forecasts by residue modulo \(j\), using \(E_i e^{(1-e^{-1})E_i X-X}\le1\) for \(0\le X\le1\), paying last \(j\) separately. Initial reversals backtrack to an earlier pivot before extending, with bounded multiplicity. Thus \(\mathcal Y\le CY_0+Z\).

Let \(h(v)\) count deficiency once plus maximum absolute covariance between distinct neighbors after deleting \(v\) and any subset of remaining neighbors. Then \(\mathcal G h\le C\) for simple path kernel of weights \(d^{-l}\) by \hyperref[eq:C40]{(C40)} and failure probability \(\ge1/d\) at deficient heads. For \(0<\eta<1,\ T(z)=\operatorname{sgn}(z)|z|^{1-\eta/2}\), the following has uniformly bounded conditional remaining expectation,
\[
\sum_i\left(|y(v_i)|^3+\sum_{w\sim v_i}|T(y(w))+T(y(v_i))|^2\right).
\tag{Y2}\label{eq:Y2}\]
Indeed put \(x_{uv}=\log[(1-E_{G-u}\sigma_v)/q]\), \(x_i=x_{v_{i-1}v_i}\), retaining repeats and setting missing values zero. For \(i\ge2,\ m=E_i x_{i+1}\),
\(x_i=f(m)+O(h(v_i)),\ f(z)=-\log(q+pe^{dz})\).
Restore earlier siblings in ordered recursion, each deletion changing occupancy by minus covariance divided by vacancy.

Convex \(b(z)=-z\) for \(z\le0\), \(-f(z)\) otherwise, satisfies \(b(z)-b(f(z))\ge c(z_-)^3\) by two-step angular contraction (Section~\ref{sec:angles}) \S 4 and local equivalence near criticality. Thus \(E_i b(x_{i+1})-b(x_i)\ge c(x_i)_+^3-Ch(v_i)\), while \(E_i(x_{i+1})_+^3\ge(m_+)^3\ge c(x_i)_-^3-Ch(v_i)\). Telescope with one bounded terminal value. Similarly Jensen gaps for \(b^{2-\eta}\) have bounded expected sum. By curvature each dominates \(cM^{-\eta}\operatorname{Var}_i x_{i+1}\), \(M=\max|x_{i+1}|\), hence \(cE_i|T(x_{i+1})-T(m)|^2\). Use derivatives for same-sign magnitudes above \(M/2\), otherwise variance \(\ge c_dM^2\), with zero trivial. Since \(f(m)=-m+O(m^2)\), differentiation and H\"older continuity give \(|T(m)+T(x_i)|^2\le C(|m|^{4-\eta}+h^{2-\eta})\le C(|x_i|^3+h)\).

Exactly \(y_i=-py_{i-1}-q(1-E_G\sigma_{v_{i-1}})(e^{x_i}-1)\), writing \(y_i=y(v_i)\). Geometric convolution gives the cubic sum. Set \(z_i=(-1)^iy_i,\ b_i=-(-1)^iq(1-p_0)x_i/(1-p)\). Then \(z_i=b_i+p(z_{i-1}-b_i)+O(M_i^2)\), \(M_i=\max(|b_i|,|z_{i-1}|)\). The unperturbed update contracts distance to \(T(b_i)\) in transformed coordinates by \(\rho<1\), normalizing \(|z_{i-1}-b_i|=1\) and using strict monotonicity and limiting ratio \(p\) at infinity. Allow factor \((1+\rho)/2\) and additive \(CM_i^{3/2}\). Indeed for small \(M_i\) and difference \(\le M_i/4\) differentiation costs \(O(M_i^{2-\eta/2})\), otherwise perturbation \(O(M_i^{2-\eta})\) is absorbed against distance \(\ge cM_i^{1-\eta/2}\). Insert \(T(b_{i-1})\) and convolve geometrically in squared norm using the transformed \(x\) increments and cubic sums. This proves \hyperref[eq:Y2]{(Y2)} on traversed edges, hence all by averaging forward slots.

\Needspace{3.3\baselineskip}
\subsection{Reports}\label{unit:static:2}

Independently report each occupied \(z\) at rate \(t_z=\epsilon y(z)^2\), writing \(\pi\) for report law. Use augmented interior priorities and basic ordinary unselected slots of Section~\ref{sec:interpolation} \S\S 1--2, each singly attached and distinct from the terminal. Let \(H\) be the law on \(G-P\) with just ordinary factors \(\ell_{\rho_{k(r)}}(\sigma_r)=1+\rho_{k(r)}((1-\sigma_r)/q-1)\), extending by vacant pivots. Set \(I=\mathrm{KL}(\pi_H\Vert\pi_G),\ \Delta_z=E_H\sigma_z-E_G\sigma_z,\ D_0=\sum_{r\ {\rm ordinary}}(E_H\sigma_r-(1-\rho_{k(r)})/d)^2\). Uniformly for small \(\epsilon\),
\[
E_{\rm live}(UA)^2\exp\{c[D_0+(I-C_0\epsilon\mathcal Y)_+]\}\le(2n+2)^C.
\tag{Y3}\label{eq:Y3}\]

\Needspace{3.3\baselineskip}
\subsubsection{Fixed reports}\label{unit:static:2.1}

For feasible reports \(B\) let \(A^B\) use conditional vacancy probabilities. Set \(c_i=t_{v_i}+\mathbf1_{\{\operatorname{dist}(v_i,B)\le l\}}\). For fixed large \(l\), short-failure and cycle cost \(R_t\) as in \hyperref[eq:I4]{(I4)}, \(h_1=5/4\),
\[
E_{\rm live}(A^B)^{h_1}e^{-C(1+R_t+\sum_i c_i)}\le C.
\tag{Y4}\label{eq:Y4}\]
Use activities zero on \(N[B]\), otherwise \(\lambda_c(1-t_z)\). This only increases the ratio if reports are erased and leaves it unchanged otherwise. Test liveness on original slots.

For uniform ordered children write \(x,x_j\) for parent and child log vacancies relative to \(q\), \(m\) their child average, order independent by telescoping. Write \(B_i^*\) for maximum log child vacancy change on deleting a sibling after arbitrary other sibling deletions. Off flags, \(x=f(m+d^{-1}\log(1-t_v))\), and the log increment at position \(J\) is \(x+\sum_{j<J}x_j\). All \(|x_j|\le\delta\) by taking full depth large via angular contraction, then \(\epsilon\) small by finite-depth continuity. Indeed missing slots, repeats or sibling erasures there give short failures, appending an edge to the erasing pivot if needed. Pay initial and flagged rows by constants.

Add \(P(x_J)-P(x)\), \(P(x)=(3-d)x/4-a x^2\), to obtain \(L\). For \(V=E_{\rm order}\operatorname{Var}_j x_j\),
\[
\begin{aligned}
 EL&\le-(d^2-1)m^2/8-aV+O_a(\delta m^2+B_i^*+t_v),\\
 EL^2&\le(1+\alpha)(d^2-1)m^2/12+C_\alpha V+O_{a,\alpha}(\delta(m^2+V)+t_v).
 \end{aligned}
\]
Indeed restoring siblings gives expected prefix \((d-1)m/2+O(B_i^*)\). Expand \(f(m)=-m-(d-1)m^2/2+O(m^3)\). Linear part on constant children is \((J-(d+1)/2)m\), with deviations controlled by Young. For \(h_2=3/2,\ (1+\alpha)h_2<3\), choose \(a\) large then \(\delta,\epsilon\) small. Higher terms cost \(O_a((\delta+\epsilon)EL^2)\), giving \(Ee^{h_2L}\le e^{C(B_i^*+t_v)}\). We show for each fixed \(b>0\), stopping at failure or horizon,
\[
E\exp\{b\sum B_i^*-C_b(1+\sum_i[D(v_i)+c_i])\}\le C_b,
\tag{Y5}\label{eq:Y5}\]
where \(D\) counts simple cycles with nominal weights.

For occupancies \(p_v,p_j\) use \(w_j=d\sqrt{p_vp_j},\ \delta_i=1-E_jw_j^2\), centered parent angle \(X_i\), vacant at failure. By angular variance (Section~\ref{sec:angles}) Lemma 1, \(E_j(w_j-1)^2+1-E_jw_j\le C\delta_i\), with fixed deficit at possible failure. Lowering activity scales weights by \(\theta\le1\), giving deficit \(1-\theta^2+\theta^2\delta_{\rm crit}\). Also \(\operatorname{Var}_j w_j\le C(E_jX_{i+1}^2-X_i^2+C'c_i)\). Indeed for centered child angles \(z\), critical weights \(g\) at \(uz,\ 0\le u\le1,\ r=\langle g,z\rangle\) in uniform norm,
\(\|z-rg\|^2+r^2\|g-1\|^2\le C(\|z\|^2-r^2)\)
by the deficit and Cauchy--Schwarz. This controls variance of \(z\), hence weights by Lipschitz continuity. Integrate using critical angle \(-\int r\,du\). Lowering activity reduces variance and changes squared angle by \(O(c_i)\).

Continue to failed arrival \(T\), writing \(W_{i,j}\) for weight product on \([i,j)\). Before order at \(i\) forecast \(N_i=E_i[\mathbf1_{\{v_T=v_i,T\ge i+3\}}W_{i+1,T-1}^2]\). Then \(B_i^*\le C\sqrt{D(v_i)N_i}\). Prescribe earlier siblings and first compared child at constant cost. Expand influence to the other by vacancy telescoping (Section~\ref{sec:angles}) \S 3. Subsequent occupancy products are within bounded endpoint factors of nominal mass times angular product for nonzero terms. Append return to parent at cost \(d\), then use Cauchy--Schwarz on first-return cycles.

End blocks when accumulated \(c_i\) reaches one, or at failure or horizon. From any block prefix \(h\) until end \(\tau\), expected summed row variances are bounded by telescoping. Put \(R_j'=\max_{h\le k\le j}W_{k,j}\). Drift of \((R_j'-1)_+^2\) at \(r=R_j'\) is at most \(-r^2\delta_j+2r(1-Ew)\le-r^2\delta_j/2\) above a fixed threshold, otherwise \(\le C\operatorname{Var}w\) by Taylor around \(rEw\). Thus \(E_h[(R_\tau')^2+\mathbf1_{T=\tau}(R_{T-1}')^2]\le C\), using fixed deficit at possible failure. Beyond the block \(E_\tau W_{\tau,T-1}^2\le CE_\tau\sum_{\tau\le j<T}W_{\tau,j}^2\delta_j\le C\) by squared-product telescoping. Block membership precedes the order, so replace forecasts by realizations in \(E_h\sum_{h\le i<\tau}N_i\). Only one pivot matches, with product bounded by \(R'_{T-1}\) or \(R'_\tau W_{\tau,T-1}\), giving bounded expectation. Restart yields \(E_h e^{\kappa\sum N_i}\le K\) within block. Multiply normalized factors over at most \(1+\sum c_i\) blocks and use \(bB_i^*\le\kappa N_i+C_bD(v_i)\), proving \hyperref[eq:Y5]{(Y5)}. Telescope bounded \(P\) in the compensated \(h_2\) estimate and apply H\"older with weight \(h_1/h_2\), using \hyperref[eq:Y5]{(Y5)} with large \(b\) to cancel sibling costs. This proves \hyperref[eq:Y4]{(Y4)}.

\Needspace{3.3\baselineskip}
\subsubsection{Entropy}\label{unit:static:2.2}

Put \(A_\rho=q^{-t}E_G[\mathbf1_{\sigma_P=0}\prod_r\ell_{\rho_{k(r)}}]\). Restrict exceptional marks to zero at probability \(\ge e^{-C(1+R_t)}\) by interior quadrature. All remaining histories are live and averaging ordinary marks gives \(E_{M_{\rm ord}}A^B=A_\rho\pi_H(B)/\pi_G(B)\) by conditioning spins. Apply Jensen in marks, integrate \hyperref[eq:Y4]{(Y4)} over \(\pi_G\), change one likelihood factor to \(\pi_H\), then apply Jensen there. By \hyperref[eq:Y1]{(Y1)} expected nearby reports cost \(C\epsilon\mathcal Y+Z\), giving
\(E_{\rm bare,\rho}A_\rho^{h_1}e^{(h_1-1)I-C(1+R_t)-C\epsilon\mathcal Y-Z}\le C\).

Soft \hyperref[eq:I6]{(I6)} on all ordinary sites gives polynomial moment of \((U_1A_\rho)^{h'}e^{c'D_0}\) for preliminary damping and \(h'>2\), since score is \((1-\rho-dE_H\sigma_r)/[(d-1+\rho)(1-\rho)]\). Use H\"older weights \(\theta,(1-\theta h_1)/h'\) respectively on entropy and soft bounds. For small \(\theta\) remaining weight absorbs bare costs. This gives the first moment with \hyperref[eq:Y3]{(Y3)} exponent, taking \(C_0\ge C/(h_1-1)\) and adding the bound without entropy. Bounding exceptional factors by \(1/q\) then dropping liveness gives \(E_M[\mathbf1_{\rm live}A]\le e^{C(1+R_t)}A_\rho\). Increase damping to absorb this and interpolate with \hyperref[eq:I4]{(I4)} at power \(h'>2\), reducing that power if necessary, proving \hyperref[eq:Y3]{(Y3)}.

\Needspace{3.3\baselineskip}
\subsection{Linear test}\label{unit:static:3}

For arbitrary \(0\le L_z\le t_z\) at fixed path and priorities,
\[
S=\sum_z L_z\Delta_z^2\le C(I+\sum_z L_z^2).
\tag{Y6}\label{eq:Y6}\]
Test entropy by \(W=\alpha\sum_{t_z>0}(L_z\Delta_z/t_z)(\mathbf1_{z\in B}-t_zE_G\sigma_z)\), of \(\pi_H\)-mean \(\alpha S\). Conditional Bernoulli noise costs \(C\alpha^2 S\) in log moment since \(\sum L_z^2\Delta_z^2/t_z\le S\). Apply positive comparison (Section~\ref{sec:positive}) \hyperref[eq:F3]{(F3)} to conditional mean with \(h_z=\alpha L_z\Delta_z,\ \tau=L\). By \hyperref[eq:F1]{(F1)}, \(|h|^\top U^\tau|h|\le\sup_f\sum_z(2|h_z|f_z-cL_z f_z^2)\le C\alpha^2 S\). Use \(\alpha S\le I+\log E_{\pi_G}e^W\) with small fixed \(\alpha\).

\Needspace{3.3\baselineskip}
\subsection{Branches}\label{unit:static:4}

Take \(b>2\) from \hyperref[eq:C5]{(C5)}, \(u=b/(b-1),\ \beta=1/u,\ \nu=(2-u)/4,\ \eta=1-\nu/2,\ \delta=\nu/8\). Drop exceptional pivots and \(|y_i|\ge a_0\) at cost \(Z\) by \hyperref[eq:Y2]{(Y2)}. Ignore zeros. Choose one ordinary side neighbor \(r_i\), dyadic \(a=a_i\le|y_i|<2a,\ a^{-\delta}\le s=s_i<2a^{-\delta}\), \(E_a=\{a/4\le|y|\le4a\}\). From \(W_{-1}=v_i,W_0=r_i\) follow uniform nonreverse slots. Average over \(s\le l<2s\) the summed endpoint masses at \(W_{l-1},W_l\), retaining simple routes with \(W_0,\ldots,W_l\in E_a\) off the backbone including terminal. Call this row \(B_i\), \(B_*=\sum_iB_i\). Then
\[
\sum_zB_*(z)^2\le Z+C\sum_i d^{-s_i}/s_i.
\tag{Y7}\label{eq:Y7}\]
Each length-\(k\) route costs \(Cd^{-k}/s_i,\ s_i\le k\le2s_i\). Identical pairs give the displayed remainder. Within one row split after common prefix \(j\), cutting at first intersection of suffixes. This gives a simple cycle at divergence with \(O(s_i)\) possible cuts, remaining joint tails costing \(C\) by \hyperref[eq:C1]{(C1)}. Squared prefixes thus cost \(C\sum_jd^{-j}\mathcal G_j D(v_i)\), of bounded potential by \hyperref[eq:C1]{(C1)} and \(\mathcal G\mathcal G_j\le C(1+j)\mathcal G\).

Distinct rows meeting have comparable scales. First intersection gives a simple off-backbone connection of length \(k\le Cs_i\) from later pivot \(i\), costing \(Cd^{-k}/s_i\) by \(k+1\) cuts and \hyperref[eq:C1]{(C1)}. It realizes first failure at the earlier pivot, uniquely identifying that row. Bound by \(C/s_i\) times forecast of failure within \(Cs_i\) with every live bias magnitude comparable to \(a_i\), dropping future restrictions. On realization all witnessing scales are comparable by the last live site, hence reciprocal scales sum to \(O(1)\) over the last \(Cs_i\) positions. Restart proves \hyperref[eq:Y7]{(Y7)}.

\Needspace{3.3\baselineskip}
\subsubsection{Two descents}\label{unit:static:4.1}

Compare angles at \(r_i\) in \(G-v_i\) and \(H\) restoring that root to critical, using common orders. Denote difference in modulus by \(e_i\). Restoration takes target \((1-\rho)/d\) to \(p\) by odds scaling, uniformly Lipschitz. Since \(E_{G-v_i}\sigma_{r_i}-p=(y(r_i)+py_i)/(1-E_G\sigma_{v_i})\), \hyperref[eq:Y2]{(Y2)} and Lipschitz \(T^{-1}\) give
\[
|y_i|\le C(e_i+d_i),\qquad \sum_i d_i^2\le CD_0+Z,
\tag{Y8}\label{eq:Y8}\]
with \(d_i\) the sum of absolute target error and \(|y(r_i)+y_i|\).

Let \(F_{i,h}\) be nominal probability within \(h\) steps of unavailability, noncritical activity or after root hitting backbone or its neighborhood in either descent. Uniformly for \(h\ge1\),
\[
\sum_iF_{i,h}\le ChZ_h.
\tag{Y9}\label{eq:Y9}\]
Prepend first edge, append if needed an edge to erasing or attached pivot. This gives failure or an off-backbone connection oriented from later pivot, hence first bare failure within \(h+2\) with bounded multiplicity by orientation and appended edge. Include terminal. Forecasts count at most last \(h+2\) positions, so restart applies uniformly after division by \(h\).

At every level zero through \(l\) stop first for obstruction or angular deviation from critical exceeding \(1/s\) at current site or child in either graph, then for leaving \(E_a\). First-rule stops cost probability \(Cs^2 F_{i,Cs^2}\). Indeed complete critical branches at obstructions to depth \(J=\lceil C's^2\rceil\), matching surviving bottom inputs. Completed deviation is \(\le C/\sqrt J\le1/(2s)\). Squared discrepancy costs at most constant times obstruction mass by row Cauchy--Schwarz and \hyperref[eq:C5]{(C5)}. Prescribe detected child at cost \(d\) and sum disjoint prefixes. Before stopping interpolated derivatives are \(\le(1+C/s)/d\), so through \(2s\) levels root error costs constant times nominal average stopped error.

Let \(P_i\) count probability of second-rule exit by \(2s\) before first rule. Truncate remaining trees at \(m=\lceil a^{-2\nu}\rceil\), matching bottom inputs at cost \(O(m^{-1/2})\). First obstructions of remaining mass \(r\) cost \(Cr^\beta\) by interpolating their angles. Indeed products of normalized derivatives have nominal \(b\)-moment at most one on prefix-free paths by \hyperref[eq:C5]{(C5)}, so apply H\"older. Concavity bounds exit contribution by \(C(a^\nu P_i+F_{i,Cm}^\beta)\). Also
\[
\sum_{i:a_i=a}P_i\le Cs^2 a^{\eta-2}Z_a.
\tag{Y10}\label{eq:Y10}\]
The magnitude of \(T(y)\) changes by \(\ge ca^{1-\eta/2}\), whose square costs \(Cs\) times summed alternating squared differences. Forecast \hyperref[eq:Y2]{(Y2)} at \(O(s)\) offsets on bare extensions, prescribing first edge at cost \(d\), including level-zero exits.

\Needspace{3.3\baselineskip}
\subsubsection{Successful endpoints}\label{unit:static:4.2}

At success \(w=W_{l-1},z=W_l\), compare angles in \(G-w,H-w\). Difference costs \(C(|\Delta_z|+|\Delta_w|)\) by edge conditioning and positive occupancy bounds. Further removals in either descent are earlier sites or erased siblings, including initial pivot on first side. Restoration has disappeared. Each replacement costs \(C(b')^\beta\) as above for nominal probability \(b'\) of hitting further removals before failure in the larger descent. Let \(L_i\) average summed probabilities over \(l\) and successful routes with nominal masses. Then
\[
\sum_{i:a_i=a}L_i\le CsZ'_a.
\tag{Y11}\label{eq:Y11}\]
Append from a sibling to its erasing pivot unless already repeating. This gives first repeat at \(W_k,\ -1\le k<l\). For fixed \(k,l\) the continuation from \(W_k\) is a simple oriented cycle, \(z\) at offset \(l-k\), with only final edge optional, costing \(CD(W_k)\). Forecast cycle costs along bare prefixes at \(O(s)\) offsets then average over \(l\). Combining stops by Jensen gives
\[
e_i\le C(s^2F_{i,Cs^2}+a^\nu P_i+F_{i,Cm}^\beta+L_i^\beta+\sum_z B_i(z)|\Delta_z|).
\tag{Y12}\label{eq:Y12}\]

\Needspace{3.3\baselineskip}
\subsection{Absorption}\label{unit:static:5}

Square \hyperref[eq:Y8]{(Y8)},\hyperref[eq:Y12]{(Y12)} capping each term at \(a^2\). By \(\min(a^2,z^2)\le az,\ \min(a^2,z^{2\beta})\le a^{2-u}z\), \hyperref[eq:Y9]{(Y9)}--\hyperref[eq:Y11]{(Y11)} charge the first four terms
\(C(as^4+a^{1+\nu}s^2a^{\eta-2}+a^{2-u}(m+s))\widetilde Z_a\).
Powers \(1-4\delta,\nu/4,2\nu,2-u-\delta\) are positive, so
\(Y_0\le C(D_0+Z+\sum_{i,z}a_i B_i(z)|\Delta_z|)\)
with outside constant independent of \(\epsilon,a_0\).

Where \(B_*\le t_z\) use \(a_i|\Delta_z|\le\xi a_i^2+C_\xi\Delta_z^2\), otherwise \(a_i\le4|y(z)|\) gives total at \(z\) at most \(t_z\Delta_z^2+4B_*^2/\epsilon\). By \hyperref[eq:Y6]{(Y6)} with \(L=\min(B_*,t)\), the sum costs \(2\xi Y_0+C_\xi I+(C_\xi+4/\epsilon)\sum B_*^2\). Absorb successively choosing \(\xi\) small, then \(\epsilon\) small for \(C_\xi C_0\epsilon\mathcal Y\) by \hyperref[eq:Y1]{(Y1)}, finally \(a_0\) small since \(d^{-s}/s=o(a^2)\) in \hyperref[eq:Y7]{(Y7)}. Thus \(\mathcal Y\le C(D_0+Z+(I-C_0\epsilon\mathcal Y)_+)\). H\"older with weights \(1/2,1/h',1/2-1/h'\) on \hyperref[eq:Y3]{(Y3)}, higher actual moment and bare charge proves \hyperref[eq:V9]{(V9)}. Integrate out priorities since actual history determines both quantities.

%% file: a-words.tex
\section{Local identities for the spin coefficients}\label{sec:words}

\Needspace{3.3\baselineskip}
\subsection{Statement}\label{unit:words:1}

Use Section~\ref{unit:pivots:4} on a simple bare path with departures \(1,\ldots,t\) and terminal \(t+1\) (subtract one for zero-based indices). Write \(p=1/d,\ q=1-p,\ p_0=1/(d+1)\), \(V_u=1-\sigma_u,\ Y_{u,x}=pV_u-\sigma_x,\ F_i=Y_{v_i,v_{i+1}}\). For forward slots \(r_i(j)\) and choice \(J_i\), the direction
\[
M_i=E_i-(d-1)F_i=\sum_{j=1}^d(d\mathbf1_{\{J_i=j\}}-1)(\sigma_{r_i(j)}-p_0),
 \qquad E_i=\sum_{x\ {\rm side}}Y_{v_i,x}
\tag{W1}\label{eq:W1}\]
is centered given spins and arrival, averaging all slots including failures with missing spins zero. This centering precedes fixing the slot path.

Fix the unused gap \(g\ge6,\ g>4B_{\rm buf}+4\) of Section~\ref{unit:cover:1}. Make permanent both ends, missing-slot departures and both participants in any chord or shared neighbor except a natural path middle, testing the terminal too. Their set \(\Pi\) has size \(N\le C_d(1+R^{\rm obs})\), counting in \(R^{\rm obs}\) arrivals allowing failure within two bare moves, including missing slots. Chords and shared exterior neighbors witness possible bare failure within two moves from the later vertex, with bounded multiplicity by degree. Shared path neighbors imply a chord nearby. Terminal incidents cost \(O_d(1)\). This fixed-radius count is independent of damping. Spans avoiding \(\Pi\) thus have complete stars, induced pivot path and distinct leaves including outward neighbors. Edges between leaves are allowed.

Include backward bit and spin dependencies, clipping spans but counting the full requested bit union. Insert end sentinels and merge across gaps below \(g\). Fix spans meeting \(\Pi\) or separated from it by fewer than \(g\) unused positions. These and \(\Pi\) are obstacles. Fill their short gaps for exclusion only. Keep internal unused positions throughout. Apply interval padding \([s,e]\mapsto[s-1,e+g-1]\) once at the end to enforce the gap.

Inside Gibbs expectation each \textbf{whole coefficient} of \hyperref[eq:V8]{(V8)}, before mask and damping, equals a signed placement sum with these gaps, decorated obstacles and free words
\[
O:\ Y_{u,x}Y_{v,y}f,\qquad D:\ M_i,\qquad P:\ Y_{u,x}f .
\tag{W2}\label{eq:W2}\]
Spins lie in span stars. The displayed side leaves are distinct and omitted by \(f\), possibly with common parent. Only \(P\) among free words carries a nonempty product of centered priority factors at distinct named times. Obstacles may carry spin and priority factors. Idle sites have weight one. A \(D\) scalar and issuing offset depend only on the description, before any placement or slot tests.

Retain multidegrees. For total degree \(k\), positive per free word, and \(l\) continuations including repeats, paid positions number at most \(C(1+k)+l\). For every \(\eta>0\) description counts with multiplicities and summed absolute prices (coefficients times sup norms) for words or ordered lists, excluding translations and permanent witnesses, are bounded respectively by
\[
C_\eta^{1+k}e^{\eta l},\qquad
 C_\eta^{1+k}e^{\eta l}\theta^l,\qquad \theta<d^{-1/2}.
\tag{W3}\label{eq:W3}\]

\Needspace{3.3\baselineskip}
\subsubsection{Side names}\label{unit:words:1.1}

Mark the centered part of a departure's whole priority monomial, keeping true slot names there. Elsewhere average independent uniform bijections from formal labels to unchosen slots. This permutes the signed assignments preserving windows, degrees and priority means, even with dummies. At unmarked rows break ties by formal label. Every read shares the row's bijection and the physical spin configuration. Retain repeated factors, exposing one occurrence by removal without division. At one unmarked parent each injection of \(b\) exposed labels has probability \((d-1-b)!/(d-1)!\). Average remaining names conditionally.

\Needspace{3.3\baselineskip}
\subsection{Projection onto leaves}\label{unit:words:2}

On \(m\) formal pivots of activity \(\lambda_c\) make all exterior neighbors distinct leaves of activity \(p/q\). Messages give vacancy \(q\) since \(\lambda_c q^d=p/q\). Allow one pivot fixed vacant with some leaves deleted. For mean-zero \(W\) and single-site conditional expectations \(P_v\),
\[
W=\sum_{v\ {\rm unfixed}}(I-P_v)h_v,\qquad \max_v\|h_v\|_\infty\le C_d\|W\|_\infty.
\tag{W4}\label{eq:W4}\]
Use all \(m+L-1\) clipped length-\(L\) pivot blocks including their leaves, with multiplicity. Of their conditional updates \(P_B\), \(L\) coalesce a one-spin discrepancy. Only the two blocks bordering a disagreeing pivot can create disagreements. Couple from that end with common uniform draws until agreement. Occupancy is at most \(\lambda_c/(1+\lambda_c)\), so expected new discrepancies including leaves are bounded by \(C_d\) geometrically. Feasible flip distance equals Hamming distance by removing before adding. Thus the uniform update contracts the largest flip difference by factor at most \(1-(L-2C_d)/(m+L-1)\). Fix \(L>2C_d+1\). Poisson averaging gives decay \(e^{-t}\) for generator \(\mathcal L=\sum_B(P_B-I)\). Hence \(h=\int_0^\infty e^{t\mathcal L}W\,dt\) converges by zero mean and finite diameter, solves \(-\mathcal Lh=W\) and has flip differences bounded by \(2\|W\|_\infty\). Solve \(\sum_{v\in B}(I-P_v)g_B=(I-P_B)h\) conditionally with zero mean. Flip connectivity gives invertibility, bounded block diameter bounds the right side and finitely many conditional systems give uniform inverse bounds. Take \(h_v=\sum_{B\ni v}g_B\), a sum of \(L\) terms. These fixed linear solves cost \(e^{O(m)}\) arithmetic operations.

For an unmarked span \([s,e]\) expose \(L=Y_{u,x}\) with \(f\) omitting side \(x\), or \(L=F_i,M_i\) with \(f\) using only earlier arguments and possibly \(v_i\). Pin the parent vacant, deleting \(x\) on \([s,e]\) or all forward leaves on \([s,i]\), respectively. For formal mean \(c\) of \(f\), apply \hyperref[eq:W4]{(W4)} to \(f-c\). In true expectation with outside factors omitting integrated pivots,
\[
fL\equiv cL+\sum_{y\ {\rm remaining\ leaf}}LY_{u(y),y}f_y,\quad
 |c|\le\|f\|_\infty,\quad\|f_y\|_\infty\le C\|f\|_\infty.
\tag{W5}\label{eq:W5}\]
Indeed \(L\) vanishes at parent occupation and omits all other working pivots, whose formal conditionals are exact by complete stars. Leaf terms factor pointwise with \(f_y=h_y(0)-h_y(1)\), zero for occupied parent or infeasible remainder, omitting \(y\) and deleted leaves. Hence pivot updates integrate to zero without any true leaf update. The isolated side term averages to \(cE_i/(d-1)\) since \(c\) is formal and exterior factors ignore that bijection.

\Needspace{3.3\baselineskip}
\subsubsection{Singleton and difference}\label{unit:words:2.1}

Use
\[
D_i^0=E_i+F_i+dF_{i-1},\quad T_i=F_i-F_{i-1},\quad
 F_i=(D_i^0-M_i)/(2d)+T_i/2,\quad E_i=M_i+(d-1)F_i .
\tag{W6}\label{eq:W6}\]
Combine coincident direction coefficients. For the \(d+1\) neighbors \(S\), summing pivot fillings of \(D_i^0\) with unnormalized weights gives \(q+\sum_S(p-\sigma_z)-(d-1)\lambda_c\prod_S V_z\). Expanding \(V_z=q+(p-\sigma_z)\) cancels degrees zero and one since \((d-1)\lambda_c q^d=1\). Thus
\[
D_i^0\equiv -(d-1)\lambda_c\sum_{B\subseteq S,\ |B|\ge2}q^{d+1-|B|}\prod_{z\in B}Y_{v_i,z},
\]
as each product vanishes on pivot occupation. Select two factors, sides in label order first, then predecessor then successor, absorbing the rest.

Translating the whole span with fixed pivot offset through its allowed range gives
\[
\sum_{i=a}^b T_i=F_b-F_{a-1}.
\tag{W7}\label{eq:W7}\]
Join right at right gap \(g\) for the positive term, left at left gap \(g\) for the negative, both if \(a=b\). Retain span and joined gap, preserving the opposite test. See \S 5.1 for multiplicities.

\Needspace{3.3\baselineskip}
\subsection{Outward incidences}\label{unit:words:3}

Orient \(u,x,y\) along a selected outward incidence, other factors omitting \(x\) and sites beyond. For sides \(S\) at \(x\) put \(\rho=(1+\sqrt{1+4\lambda_c})/2,\ \theta=(p/q)/(1+(\rho-1)q^{d-1}),\ A(S)=\theta(1+(\rho-1)\prod_S V_z)\). Then \(\theta<1/(d-1)<d^{-1/2}\) for \(d\ge3\), and \(\theta=2/(1+\rho)<1/\sqrt2\) for \(d=2\). We have
\[
Y_{u,x}\equiv -V_u A(S)Y_{x,y}
 +V_u\sum_{\varnothing\ne B\subseteq S}c_B(V_y)\prod_{z\in B}Y_{x,z}.
\tag{W8}\label{eq:W8}\]
The first term continues and the sum records success. Both sides vanish at occupied \(u\). Otherwise summing at \(x\) after subtracting the continuation gives \(p-q\lambda_c V_y\prod_S V_z+A(S)(p-\sigma_y)\). Expanding as above gives zero constant and \(c_B=q^{d-1-|B|}[\theta(\rho-1)(p-\sigma_y)-q\lambda_c V_y]\). On success expose each \(z\in B\) with share \(1/|B|\), absorbing the others.

\Needspace{3.3\baselineskip}
\subsubsection{Integrated run}\label{unit:words:3.1}

Along \(x_0=u,x_1=x,\ldots\) put \(Q_a=\prod_{j=1}^a A(S_j)/Z_a\), using sides \(S_j\) and path partition function on sites \(1,\ldots,a\) with vacant ends, blocked by occupied sides. Success after \(a\) continuations gives \((-1)^aV_uQ_a\) times \(\sum_{\varnothing\ne B\subseteq S_{a+1}}c_B(V_{x_{a+2}})\prod_{z\in B}Y_{x_{a+1},z}\). Indeed the ends must be vacant, and conditioning on all remaining spins replaces \(\prod_{j=1}^a V_{x_j}\) by \(1/Z_a\). Exhaustion gives \((-1)^a V_uQ_{a-1}A(S_a)Y_{x_a,x_{a+1}}\) for \(a>0\), integrating only through \(a-1\) since the last parent must be vacant. Keep the original incidence for zero exhaustion. Each unblocked segment contributes at least \(\rho^b\) for length \(b\) by \(Z_b=Z_{b-1}+\lambda_c Z_{b-2}\), since \(1+\lambda_c\ge\rho,\ \rho^2=\rho+\lambda_c\). Exactly unblocked sites have \(A=\theta\rho\), others \(\theta\). Hence \(Q_a\le\theta^a\). Use these integrated formal tables costing \(C\theta^a\) in all later projections.

\Needspace{3.3\baselineskip}
\subsubsection{Room}\label{unit:words:3.2}

With \(b\) unused span positions beyond the parent and outside gap \(n\), allow \(b+n-g\) steps. Success requires \(n\ge g+\max(0,a+1-b)\), exactly the gap test after extending by \(\max(0,a+1-b)\). Exhaustion fixes \(a\ge b,\ n=g+a-b\) and joins across that gap. Each neighbor reads at most one reserved position. By clean stars opposite runs omit each other's integrated spins and retained sides even sharing a fixed parent. Perform both before joining, left then right.

\Needspace{3.3\baselineskip}
\subsection{Termination}\label{unit:words:4}

Process the rightmost unfinished word, with untouched original or obstacle left, completed word or obstacle right. Forms 1 and 2 are the side and last forward cases of \hyperref[eq:W5]{(W5)}. Form 3 retains an earlier side and final \(M_i\) with both omissions. Initially expose the least selected side at the last used pivot if present, otherwise its transition. Other slots are distinct and \hyperref[eq:V1]{(V1)} uses only earlier arguments besides the pivot.

Project unmarked forms 1 and 2 by \hyperref[eq:W5]{(W5)}, completing scalar directions as \(D\), resolving scalar \(E,F\) by \S 2.1 and opening forward factors of pairs by \hyperref[eq:W1]{(W1)}. Open the last direction directly in unmarked form 3. Marked forms retaining a side complete as \(P\). In marked form 2 open the forward factor directly. Apply \S 3 to selected path incidences. Multiply by each joined word, keeping all marks at their original times and absorbing the entire left word as multiplier. An obstacle absorbs the result permanently, including double attachments, keeping older decorations separate.

Count retained and successful sides plus exposed sides acquired on the right, preferring those then newest sides. With marks one suffices for \(P\), without marks two for \(O\). One unmarked side gives form 3 if acquiring a right \(D\), otherwise form 1. With none, all incidences exhausted. They include the forward leaf of form 2 or the forward member of a singleton path pair. Thus the right neighbor is \(D\), giving form 2. In \hyperref[eq:W7]{(W7)} left joins give form 2 ending at \(a-1\), right joins retain \(O,P\) or reopen \(D\) as form 2. Reserved gaps keep acquired earlier arguments strictly before new forward factors and preserve all side omissions.

Without joins every unmarked pair or marked opening completes. Thus unfinished count never increases and its sum with free count drops strictly. For a piece from \(r\) free originals there are at most \(2r-1\) stages and \(4r-2\) runs. Indeed each completion without joining is final or consumed by a distinct right join among \(r-1\) absorptions. An attachment replaces final completion.

\Needspace{3.3\baselineskip}
\subsection{Counts and placements}\label{unit:words:5}

\Needspace{3.3\baselineskip}
\subsubsection{Signed translations and replay}\label{unit:words:5.1}

At each stage pair \(+F_i\) whenever right gap exceeds \(g\) with \(-F_i\) at the next translate. Shift all constituent originals, windows, long intervals and internal events together, leaving exterior choices fixed. Earlier spans lie inside current ones by irreversible joins. Thus exterior separation holds throughout, preserving disjoint bit degrees, switch signs and rightmost order. No earlier join crossed this boundary. Earlier outside success tests are just gaps after extension. Internal equalities persist, so shifting back inverts the pairing. No centered row moves. Formal tables in relative coordinates give equal scalar coefficients, with identical exterior spins and priorities. This proves \hyperref[eq:W7]{(W7)} layer by layer.

Record local rightmost histories of each final word or wall including ordered originals, signed branches, labels, run outcomes and joins, forbidding external joins. Given the final origin, recorded run lengths determine extensions and internal gaps by \S 3.2 and \hyperref[eq:W7]{(W7)}, hence all starts by reversing joins. Attachments are measured from touched boundaries in order outwards, bridges from both. Record events themselves, since branch indices can depend on outside gaps. Conversely interleave compatible local histories by the rightmost rule. Earlier exterior gaps dominate final ones, so every success remains legal and all internal equalities hold. Thus each occurrence is recovered once, with arbitrary free type order subject only to final gaps and total multidegree. Spin expectation remains joint.

\Needspace{3.3\baselineskip}
\subsubsection{Span and description bounds}\label{unit:words:5.2}

With original free length at most \(c_1\) per degree, \S 3.2 bounds added length by \(l+\#\mathrm{successes}+g\,\#\mathrm{joins}\). Since \(r\le k\), free spans cost \((c_1+g+4)k+l\), attached or padded ones \((c_1+2g+4)k+l\) allowing two attachments. Concatenated padded length \(m\) minus first-to-terminal mark distance \(G\) satisfies the latter bound since only end portions remain. Wall stretches pay \(\mu_{\rm wall}-f+1\) from padded start \(f-1\) until the mark. Section~\ref{sec:combination} charges every continuation including revisits separately. Together with span cost this contributes at most \(e^{2\nu l+O(\nu k)+\nu G}\) on \(|z|\le e^\nu\).

A variable side position in \hyperref[eq:W5]{(W5)} completes form 1's pair. In form 2 only forward exhaustion can prevent completion, yielding attachment or form 3, which never projects. Acquired \(O,P\) always complete or attach. Thus reopened directions contain no such choice and the pieces at choices are disjoint. Each contains an original. Their at most \(k\) side offsets measured from the working interval starts sum to at most \((c_1+2g+4)k+l\). Besides these and at most \(4k\) run lengths summing to \(l\), originals, stages and list divisions cost \(C^{1+k}\) by the finite alphabet. For \(b\) nonnegative entries summing to at most \(M\) use \(e^{\delta M}(1-e^{-\delta})^{-b}\) by geometric summation. Apply this separately to lengths and offsets with \(\delta=\min(\eta,1)/2\). This gives \hyperref[eq:W3]{(W3)}, even \(C_\eta=C\eta^{-5}\) for \(\eta\le1\). Each multiplier enters once, with bounded stage costs by \hyperref[eq:W4]{(W4)} and run gains \(\theta^l\).

\Needspace{3.3\baselineskip}
\subsubsection{Participating obstacles}\label{unit:words:5.3}

Witness fixed spans \([s,e]\) by the least permanent point in \([s-g,e+g]\), weakly increasing. Offset choices multiply to \(C^{1+k}\) by total original length. First attachments use permanent extremes or known endpoints, later ones relative lengths in spatial order. Bridge flags and partitions cost \(C^{1+k}\). Weakly increasing lists of \(r=O(1+k)\) witnesses or extremes cost \(x^{-r}(1-x)^{-N}\) by multiplicity generating series. Choose \(x>0\) small for these boundedly many lists, giving additional count
\[
C_\eta^{1+k}e^{\eta N}.
\tag{W9}\label{eq:W9}\]

\Needspace{3.3\baselineskip}
\subsubsection{Priority supports}\label{unit:words:5.4}

Fix obstacles and slots, bounding obstacle priorities separately and dropping liveness. With other coefficients independent of priorities, different centered supports \(T\) are orthogonal by independence at an unmatched time. At equal support, marked words partition ordered times in at most \(2^{|T|}\) ways and first times fix translates. Since \(|T|\le Ck\), \hyperref[eq:W3]{(W3)} and geometric summation give \(\sum_{L:T}1/w_L\le1\) over marked lists with \(w_L=D_\eta^{k(L)}e^{2\eta l(L)}\) for large \(D_\eta\), weight one for the sole empty list. Thus \(\left|\sum_{L:T}c_L\right|^2\le\sum_{L:T}w_L|c_L|^2\), identifying whole lists across copies as in Section~\ref{unit:ties:3}.

%% file: a-projection.tex
\section{A separate projection coordinate on each incidence}\label{sec:projection}

\Needspace{3.3\baselineskip}
\subsection{One forward tree}\label{unit:projection:1}

For pivot \(u\) and slot \(x\), put \(p=1/d,\ V_u=1-\sigma_u,\ Y_{u,x}=pV_u-\sigma_x,\ D_z=\sigma_z-\lambda_c(1+\lambda_c)^{-1}\prod_{w\sim z}V_w\). Root the forward tree at \(x\) with parent \(u\). Its induced interior excludes \(u\) and accounts for each nonparent neighbor once. Exterior pins may repeat. Ordered occurrences \(e=(v_e,a_e)\) of site and interior parent remain distinct. Missing slots and returns to \(u\) are fixed vacant since the expansion vanishes at occupied \(u\). An originally empty interior uses \(x\) explicitly. These exceptions are unmarked.

Forward occupancies \(t_v\) given vacant parent use pin spins and update \(\Psi(t)=c/(1+c)\), \(c=\lambda_c\prod_i(1-t_i)\). Fixed pins leave tree interactions. Nested intervals \(I_0=[0,1],\ I_{h+1}=\Psi(I_h^d)\) contain \(p\) and every prediction with no pin strictly before depth \(h\). Their diameters are \(O((1+h)^{-1/2})\) by angular comparison (Section~\ref{sec:angles}) \S 4 after one update.

Lay out each capped tree \(T^0\) of Section~\ref{sec:levels} \S\S 2--3 separately, including separate subtree expansions. Use a regular block exactly when minimum leaf distance in \(T^0\) is at least \(L+b+2\), \(b\ge2\), then recurse at its depth-\(L\) shell. Otherwise take a last piece of depth at most \(B=B_{\rm last}=4(L+b+1)\) by balance (Section~\ref{sec:cuts}) \S 2. Section~\ref{sec:shortening} \hyperref[eq:Z1]{(Z1)} makes stopped regular roots last pieces of depth \(b+1\). Then promote marked leaves to their parents, discarding descendants. Never recompute the layout. Below each continued block root a shortening starts at least \(L\) steps down. Thus even after promotion minimum depth is at least \(L+b\), shell inputs remain in \(I_b\), and promotions affect only last pieces.

\Needspace{3.3\baselineskip}
\subsubsection{A finite shell identity}\label{unit:projection:1.1}

Writing \(\bar s\) for the parent and \(Y^t_{u,v}=t_vV_u-\sigma_v\), we have pointwise
\[
Y^t_{u,v}=\sum_{z\ {\rm strict\ interior}}c_z D_z+
 \sum_{s\ {\rm shell}}A_sY^t_{\bar s,s}.
\tag{K1}\label{eq:K1}\]
With incoming parent occupied take zero coefficients. Otherwise give the shell activities \(t_s/(1-t_s)\), arbitrary positive, keeping critical activities above. Put \(q_j=1-t_j\). Conditioning on vacant root \(v\) gives independent branches under \(E_0\). For branch shell data \(\tau^j\) set \(H_j=E_0[V_j\mid\tau^j]/q_j\). The shell density is \(q_v+t_v\prod H_j\) relative to \(E_0\). Thus for any shell test \(f\),
\[
E[(t_v-\sigma_v)f]=t_vq_vE_0[(1-\prod_j H_j)f]
 =-\sum_j(t_vq_v/q_j)E_0[(t_j-\sigma_j)f\prod_{k<j}H_k].
\]
Recurse with transfer one at height zero. Conditioning off \(s\) gives \(E[aY^t_{\bar s,s} f]=-q_s E[\sigma_s a\Delta_s f]\) whenever \(a\) omits \(\sigma_s\), also under \(E_0\). Hence multiply the child transfer at \(s\) in branch \(j\) by
\[
-\frac{t_vq_v}{q_j}\frac{\prod_{k<j}H_k(\tau^k)}
 {q_v+t_v\prod_k H_k((\tau^{s\leftarrow1})^k)} .
\tag{K2}\label{eq:K2}\]
This cancels the likelihood and preserves omission. Thus \(A_s\) uses shell spins except \(s\), shell probabilities and incoming vacancy.

At fixed shell the remainder is centered. Invert \(\sum_z(I-P_z)\) there as in Section~\ref{sec:words} \hyperref[eq:W4]{(W4)}. Only constants have zero conditional variances by feasible deletions. Then \((I-P_z)h=D_z\Delta_z h\) gives \(c_z\) omitting \(\sigma_z\), taking zero for forbidden flips. Last pieces use this calculation directly with fixed pins.

At neutral inputs each \(t_j=p\) and \(H_j=1+O((1+h)^{-1/2})\) at child height \(h\) by \(I_h\). Hence \(|A_s|\le d^{-L}e^{C\sqrt L}\), and the full block update has \(\partial_s\Psi_v=(-1/d)^L\). For fixed \(\alpha_0<1\) take \(L\) large, then a polydisc of radius \(2r>0\) with \(|A_s|,|\partial_s\Psi_v|\le d^{-\alpha_0L}\). Indeed all denominators are nonzero at neutrality, every shell permits vacant interior and the inverse ignores shell probabilities. Thus all maps including \(c_z\) are holomorphic with bounded first two derivatives on radius \(r\). Choose \(b\) so \(I_b\subset(p-r/8,p+r/8)\).

\Needspace{3.3\baselineskip}
\subsubsection{Along a route and at a stop}\label{unit:projection:1.2}

Multiplying transfers by the final \(c_z\) gives \(C_z\) omitting \(\sigma_z\), since earlier blocks lie above it or omit the selected shell spin. Thus
\[
Y_{u,x}=(p-t_x)V_u+\sum_z C_zD_z.
\tag{K3}\label{eq:K3}\]
At a pin \(x\), \(t_x=\sigma_x\) with empty sum.

Before selecting a summand of \hyperref[eq:W1]{(W1)} prescribe distance \(g\ge1\) along the path at most to the next mark of Section~\ref{unit:cover:1}, exactly that distance on stretch links. Modify only the actual successor. Fix \(0<\omega<1,\ B_{\rm buf}\ge B\). Let \(l\) be the largest positive multiple of \(L\) with \(1+l\le(1-\omega)g-4B_{\rm buf}-4\), or zero.

\begin{itemize}

\item (a) At zero use \(U=t_xV_u-\sigma_x\) and no residuals.

\item (b) If any natural chain root at depth \(kL\le l\) from \(x\), including endpoint \(a\), is nonregular in \(T^0\), keep \hyperref[eq:K3]{(K3)} with \(U=0\). This covers early exit since the simple path follows child slots to interior shells.

\item (d) If shortening stops any such root, including \(a\), likewise keep \hyperref[eq:K3]{(K3)}.

\item (c) Otherwise promotions preserve \(a\). Substitute \(t_a=p\), recomputing every ancestor including coefficients for other branches. Stop the innovation at the actual spin \(\sigma_a\).

\end{itemize}

With hatted recomputed values, \(Q_a\) their transfer product to \(a\), and \(I[a]\) its entire subtree, \hyperref[eq:K1]{(K1)} gives in (c)
\[
\begin{aligned}
 Y_{u,x}&=(p-t_x)V_u+U+\sum_{z\notin I[a]}\widehat C_zD_z,\\
 U&=(t_x-\widehat t_x)V_u+Q_a(pV_{\bar a}-\sigma_a).
 \end{aligned}
\tag{K4}\label{eq:K4}\]
For \(\alpha<\alpha_0\), increasing \(b\) if needed,
\[
|U|\le 2d^{L+4B_{\rm buf}+5}d^{-\alpha(1-\omega)g}.
\tag{K5}\label{eq:K5}\]
Indeed \(t_x-\widehat t_x\) equals \(t_a-p\) times successive divided differences
\(-c/[(1+c(1-v))(1+c(1-\hat v))]\)
with \(c=\lambda_c\prod_{\rm side}(1-t_i)\) and chain inputs \(v,\hat v\). All inputs lie in \(I_b\), so each factor approaches \(-1/d\) uniformly and costs at most \(d^{-\alpha_0}\). Also \(|Q_a|\le d^{-\alpha_0l}\). Use \((1-\omega)g<l+L+4B_{\rm buf}+5\), valid also in (a).

Apart from true pins, \(U\) uses bounded neighborhoods of its chain, totaling \(O(1+g)\) sites. Other branches may read \(\sigma_a\). No retained residual or test continues below \(a\) in (c). In (b),(d) at most \(B\) steps follow entry into a last piece by depth \(l\). Hence natural residual readings precede the stop. Returns after a side exit are nonnatural.

\Needspace{3.3\baselineskip}
\subsubsection{Coefficient bounds}\label{unit:projection:1.3}

Take \(K=C_z\), \(\Gamma=[x,z]\), or take the difference under one terminal promotion \(e\), adding its full route to \(\Gamma\). Count distinct edges, assigning missing terms zero. Then
\[
|K|+|\widehat K|\le C_\alpha d^{-\alpha|\Gamma|},\qquad
 |\widehat K-K|\le C_\alpha d^{-\alpha|\Gamma\cup[x,a]|}
\tag{K6}\label{eq:K6}\]
with the second bound in case (c).

Include \hyperref[eq:Z4]{(Z4)}, where continued roots use \(f_v=(1-w)f_v^0+w\Psi_v((f_s)_s)\), \(f^0\) real before shortening, last pieces exact. Switch both systems. Choose \(\alpha<\alpha_1<\alpha_0<1\) before \(L,b\), then tube width \(\tau\) so \(|w|,|1-w|\le1+\tau\), \((1+\tau)d^{-(\alpha_0-\alpha_1)L}\le1/2\), and every shell vector lies within \(r/4\) by \hyperref[eq:Z5]{(Z5)}, which uses only \S 1.1 and \hyperref[eq:Z3]{(Z3)}.

Write \(\nabla,\Delta\) for the status and switch differences. At piece root \(v\), each first or mixed difference of \(f_v\) is bounded by \(Cd^{-\alpha_1 m}\), with \(m\) the union length from \(v\) to the corresponding endpoints \(v_e,a\), and vanishes unless all relevant paths descend. For a single change start at \(a\) or a bounded last piece. Each higher update transmits one input at cost \(d^{-\alpha_0L}\). After scaling by \(d^{\alpha_1 m}\) this first proves the real estimate. The \hyperref[eq:Z4]{(Z4)} source \((1-w)\nabla f_v^0\) is therefore bounded after scaling, zero for new terminals, and propagation costs at most \(1/2\). Likewise for \(\Delta\).

If \(a\) lies on the terminal route, switched values above it ignore that status. Otherwise at the branching block integrate the mixed partial over two distinct shell increments, obtaining the product of their bounds times a constant. Above it one coordinate has four states \(x_{ij}\). Insert \(y=x_{10}+x_{01}-x_{00}\) and integrate the remaining rectangle to bound the mixed update by
\[
d^{-\alpha_0L}|x_{11}-y|+C|x_{10}-x_{00}|\,|x_{01}-x_{00}|.
\]
All arguments lie within \(3r/4\). The product covers the lower union. Thus scaled propagation contracts as above with bounded source, first for real values and then including \((1-w)\nabla\Delta f_v^0\).

Telescope once or twice. Among \(k\) transfers and one final coefficient, at most two factors change, with \(O((k+1)^2)\) choices. Their bounded derivatives and the same rectangular estimate supply the changed paths below their shells. Unchanged transfers pay \(d^{-\alpha_0L}\) each. Together these cover the union except at most \(B+4L\) edges, absorbing polynomial counts in \(\alpha_1-\alpha\). If promotion alters the final piece or deletes \(z\), its route adds at most \(B\) edges, so bound each status separately, retaining any switch estimate. If \(z\) or the tested terminal lies below \(a\), the switched term or status difference vanishes and the union already includes the switch route.

\Needspace{3.3\baselineskip}
\subsection{Promoting a terminal}\label{unit:projection:2}

Use independent uniform \(u_q\in[0,1]\) per ordered edge and smooth \(h:[0,1]\to[0,1]\) constant near the ends with open zero and one plateaux supporting smooth probability densities \(f_-,f_+\) respectively. Active sites \(z\) have \(h(u_{zv})=1,\ h(u_{vz})=0\) for every neighbor \(v\), hence form an independent set. Given the cube promote each occurrence \(e\) with probability \(h(u_e)\), independently across marks and rows and of spins. Higher cuts prevail. Active terminals promote surely and promoted parents have positive incoming mark, hence surviving pins are inactive except explicit empty roots. The artificial shell has no mark.

Before promotions let \(T_z\) comprise real terminal children of interior \(z\) and \(Q_z\) all directed incidences at \(z\). Average \(C_zD_z\) over statuses, using hats when applicable. Since each promotion from \(T_z\) removes \(z\),
\[
R_z=R_z^0\prod_{v\in T_z}(1-h(u_{vz})),
\tag{K7}\label{eq:K7}\]
where forcing these marks absent leaves \(R_z^0\) independent of \(Q_z\) coordinates since \(z\) is interior. Order \(Q_z\), put \(W_q=1-h(u_q)\) on these terminal incidences and one otherwise, \(L_q=(\int W_q)f_\pm(u_q)\) with plus outgoing. Set \(V_{z,q}=R_z^0\prod_{p<q}L_p\big(\int_0^{u_q}(W_q-L_q)\big)\prod_{p>q}W_p\), zero elsewhere. Components vanish on their own faces. Telescoping gives
\[
\operatorname{div}V_z=R_z-\widetilde R_z,\quad
 \widetilde R_z=R_z^0\prod_{q\in Q_z}L_q,\quad B_z(q,e)=-\partial_{u_e}V_{z,q}.
\tag{K8}\label{eq:K8}\]
Physical outputs require active \(z\), where forced omissions hold surely.

\Needspace{3.3\baselineskip}
\subsection{The determinant identity}\label{unit:projection:3}

Fix the Section~\ref{sec:words} \hyperref[eq:W2]{(W2)}. Use rows \(Y_i=\sum_x a_{ix}Y_{v_i,x}\), one per side incidence of weight one or per direction with \(d\) weights \(1-d\mathbf1_{\{J_i=x\}}\). With conditional status average \(E_S\), define
\[
\begin{aligned}
 b_i&=\sum_x a_{ix}E_S[(p-t_x)V_{v_i}],&c_i&=\sum_x a_{ix}E_SU_{ix},\\
 B_i(q,e)&=\sum_{x,z}a_{ix}B_{ixz}(q,e),&B_i^\circ(q,e)&=\mathbf1_{q\ne e}B_i(q,e).
 \end{aligned}
\tag{K9}\label{eq:K9}\]
Only stopped successors use \(U\). Forecast trees ignore successor designation. Estimate ordinary-position dependence separately.

Independent \(\rho_q=2e^{\mathrm i\varphi}\) at angle density \((1+\cos\varphi)/(2\pi)\) have mean one and higher integer moments zero. By \hyperref[eq:K8]{(K8)},
\(Y_i'=Y_i+\sum_q\rho_qB_i(q,q)=b_i+c_i+\sum_{x,z}a_{ix}(\widetilde R_{ixz}+\sum_q(\rho_q-1)B_{ixz}(q,q))\).
Pointwise for rows \(I\) and multipliers fixed independently of cube and phases,
\[
\prod_{i\in I}Y_i=E_{u,\rho}\sum_{J\subseteq I}\prod_{i\notin J}Y'_i
 \sum_{\substack{(q_i)_{i\in J}\\{\rm distinct}}}
 \det[\rho_{q_i}B_i^\circ(q_i,q_j)]_{i,j\in J}.
\tag{K10}\label{eq:K10}\]
Indeed for commuting \(s_i^2=0\) displace the identity by \(-\sum_{i,x,z}s_i a_{ix}V_{ixz}\). Its Jacobian determinant integrates to one. Each nonempty principal minor of the displacement derivative is the divergence of its first component times its cofactor row, mixed derivatives canceling by antisymmetry. Boundary flux vanishes by the component's face condition or tangential derivatives of another vanishing component. Multiply by \(\prod_i(1+s_iY_i)\) and extract \(\prod_i s_i\). Distinct selected outputs thus receive distinct rows \(i\), giving determinants of \(B_i(q_i,q_j)\). Insert phases and sum permutation fixed points freely into \(Y'_i\), since repeated outputs vanish in expectation. Remaining matrix inputs must match distinct other outputs uniquely with determinant sign. The empty determinant is one.

\Needspace{3.3\baselineskip}
\subsection{Declared arguments and vanishing}\label{unit:projection:4}

An input derivative in \hyperref[eq:K8]{(K8)} is local in \(Q_z\) or tests the exact terminal edge \(e\) with \(a_e\ne z\). The latter takes a coupled status difference times \(h'(u_e)\), nonzero only with both endpoints inactive. Thus \hyperref[eq:K6]{(K6)} applies including bounded local factors. Outside inactive pins, arguments lie near the issuer and in fixed-width neighborhoods of both trajectories, \(O(1+|\Gamma|)\) sites including \(D_z\)'s neighbors and possible active exceptions \(T_z\).

Given inactive spins redraw active spins independently with their conditional laws. The copy has Gibbs law for each cube. Use it for inactive pins, keeping exceptions, empty roots, incoming vacancies and artificial shell spins original. A unique physical input \(D_z\) on active \(z\) or auxiliary input \(\rho_q-1\) integrates to zero if no other factor reads its spin or phase. Indeed its coefficient omits that variable, and conditioning on all others including the redraw preserves centering. Include multiplier, obstacle, scalar and matrix arguments and output phases, allowing deterministic enlargements.

Within an ordinary word \hyperref[eq:N2]{(N2)} excludes multiplier arguments and counterpart roots, with disjoint nonadjacent interiors. Thus neither partner nor multiplier reads a demanded active spin. Equal phase demands or local matches require equal or adjacent centers. Remote matching places the partner at an endpoint of the tested edge whose parent is interior before promotion. This excludes same-word matches. Apply vanishing only to actual real terms before comparisons or interpolation. Directional centering does not persist on fixing future choices.

%% file: a-levels.tex
\section{Predictable corrections to the depth of a cut}\label{sec:levels}

Fix a simple bare path \(P\) and all incidence statuses, including promotion randomness. Spin estimates are uniform under the critical law \(\mu\) of the redraw in Section~\ref{sec:projection} \hyperref[eq:K10]{(K10)}.

\Needspace{3.3\baselineskip}
\subsection{Two path counts}\label{unit:levels:1}

Attach one leaf per real off-backbone slot. For distinct labels let \(h(i,j)\) be attachment lag and \(T_{ij}=\sum_lT_{ij,l}\) sum weights \(d^{-l}\) of simple length-\(l\) paths between images excluding the natural tree route. Include length-zero coincidences. For \(\eta>0\), enlarging the cost \(Z\) of Section~\ref{sec:transport} \hyperref[eq:Q1]{(Q1)} with original survival masses,
\[
\sum_{ij}T_{ij,l}\le C(1+l)^2 Z,\qquad
 \sum_{ij}e^{-\eta h(i,j)}T_{ij}\le C_\eta Z.
\tag{N1}\label{eq:N1}\]

Use vertex starts, dominating dart starts within \((d+1)/d\). Let \(L_{j,s}\) forecast first bare failure exactly \(s\) steps after live arrival \(j\), zero after failure. For fixed \(s\) its conditional remaining sum has expectation at most one by uniqueness. Restart after each two units (overshoot at most one, continuation probability at most half). Hence by convexity \(\sum_{j,s}(1+s)^{-2}L_{j,s}\) is a cost. Direct core alternatives backwards. After \(k\) initial reversed backbone steps the rest must hit the past within \(l-k\) steps. Distinct endpoints give disjoint words even continuing after failure. Summing gives \(C\sum_k d^{-k}\sum_j\sum_{s\le l}L_{j,s}\).

Let \(J_{a,s}\) sum alternatives from \(a\) to \(a+s\) internally avoiding this segment, zero on failure. First arrival bounds it and cycle closure bounds its conditional mean at \(a\) by \(CD(v_a)\). Within each residue modulo \(s\), starts reveal preceding terms, so \(\exp(c\sum_a(J_{a,s}-CD(v_a)))\) has expectation at most one for suitable constants. Since \(\sum D(v_a)\) is a cost, Cauchy--Schwarz and convexity make \(\sum_a J_{a,s}/s\) a uniform cost. First divergence after \(k\) steps, first return ahead and first arrival for suffixes bound alternatives by \(C\sum_{k+s\le h,s\ge1}d^{-k}J_{a+k,s}\). Use convexity with summable weights \(s e^{-\eta s}\).

At a leaf \(y\) prepend its attachment if avoided, or cancel an immediate visit. Nonnaturality persists with bounded multiplicity. A later visit closes a cycle of total initial weight at most \(2dD(v_i)\). Suffixes have bounded mass per length by bounded image multiplicity, or per endpoint by first arrival before discounting. Reduce both ends, shifting length by at most two.

\Needspace{3.3\baselineskip}
\subsection{Geometry before selection}\label{unit:levels:2}

At slot \(x\) of \(v_i\) use the balanced forward tree of Section~\ref{unit:cuts:2} capped at \(R^*=\lceil\log_d(1/V_0(x))\rceil\), independent of outgoing designation. Dummies use constant pins. For \(O,P\) sides use the common word window of length \(m\) and prescribed offset. Compare distinct formal labels against all counterpart sides and protect the closed stars of window pivots and both outward path neighbours regardless of multiplier.

Mark each original interior occurrence at depth \(r\) equal or adjacent to a counterpart interior occurrence at \(s\le r\) (include empty roots), or equal to a protected singleton (\(s=0\)). Stop there and at the new cap, then balance, obtaining nonadjacent disjoint interiors avoiding protected labels. Set
\[
W_i=\min(1,V_0(x)+\sum_{\rm comparisons\ marking}d^{-2r}),
 \qquad R_i=\lceil\log_d(1/W_i)\rceil.
\tag{N2}\label{eq:N2}\]
Directions use \(W_i=V_0(x)\). At fixed length and offset with bounded roles,
\[
\sum_{\gamma\ {\rm leaf}}d^{-2|\gamma|}\le CW_i,\qquad
 \sum_i W_i\le C_\eta e^{\eta m}Z,\qquad W_i\le Ce^{Cm}V_0(x).
\tag{N3}\label{eq:N3}\]
Indeed capping costs \(d^{-R_i}\le W_i\), balancing a constant factor. Splice meeting arms at the first intersection along the first, otherwise retain the joining edge. The simple route is nonnatural since nonempty arms avoid their attachment edge, and a lone joining edge connects distinct sides. For retained lengths \(p,q\), tails \(u=r-p,v=s-q\) give \(Cd^{\min(u,v)}\) choices by shorter-tail enumeration and opposite interior uniqueness. Beyond route weight this leaves \(Cd^{-(r-s)-\max(u,v)}\), summing to \(O(d^{-|p-q|/2})\) over tails and hence bounded over splices. Apply \hyperref[eq:N1]{(N1)} at lag \(\le m+O(1)\). For any simple window the natural route either repeats, giving a nearby short cycle, or first divergence and return bound detours by \(Cd^{m}D(z)\) at divergence \(z\) by closing along the natural segment. First arrival bounds suffixes. Apply \hyperref[eq:P4]{(P4)} and neighbour comparability.

\Needspace{3.3\baselineskip}
\subsubsection{Shared caps}\label{unit:levels:2.1}

Let \(a_i^\pm\) be the first radius \(h\ge1\) whose induced ball at \(v_i\) contains a cycle or a pivot of lag \(>h\), earlier only for minus, default infinity. Excess lag persists until segment inclusion forces a cycle. For large integers \(C_-<C_+\) use
\[
H_i=C_-(1+a_i^-),\qquad F_i=C_+(1+a_i^+),\qquad
 \rho_i=\min(R_i,H_i,F_i).
\tag{N4}\label{eq:N4}\]
An extra breadth-first edge gives stem and cycle lengths \(2k+l\le2h+1\), bounding the indicator by \(d^{2h+1}\sum_{k\le h}G_kD(v_i)\le C(1+h)^6d^{2h+1}V_0(v_i)\) by \hyperref[eq:P4]{(P4)}. Excessive lags give alternatives of length \(\le h\). Thus \hyperref[eq:N1]{(N1)} yields
\[
\#\{i:a_i^\pm\le h\}\le C(1+h)^6 d^{2h} Z.
\tag{N5}\label{eq:N5}\]

Let \(T_r(i,z)\) count simple length-\(r\) arms from \(v_i\) avoiding initial reversal, weighted by \(d^{-r}\), allowing bounded copies or restriction to original routes (entries then \(O(d^{-r})\)). If \(a_i^->2h\) on \(J\), distinct pivots cannot share length-\(h\) endpoints. Both arms and the intervening backbone lie in the later pivot's radius-\(2h\) tree ball by the lag test. The later arm avoids the incoming edge, making the earlier route longer. Reverse the last \(r-h\) steps and use bounded row sums to obtain
\[
\max_z\sum_{i\in J}T_r(i,z)\le Cd^{-h},\qquad
 \|T_r|_J\|_{2\to2}\le Cd^{-h/2},\qquad r\ge h.
\tag{N6}\label{eq:N6}\]
For \(H_i\ge R-O(1)\) take any \(h\le R/(4C_-)\), using \(h=0\) with enlarged constants for bounded \(R\).

\Needspace{3.3\baselineskip}
\subsection{Nested changes}\label{unit:levels:3}

Let \(t_i(r)\) be forward occupancy with vacant predecessor after truncating \hyperref[eq:N2]{(N2)} at slot depth \(r\) and promoting, constant beyond \(R_i\), explicit spin on empty cuts and zero on dummies. Also test subtrees rooted at prescribed original vertices \(y_i\) of pivot depth \(k_i\le g+C_B\), at most \(K_B e^{C_d(1+g)}\) prescriptions per pivot, \(g\ge1\). Compare successive levels via unpromoted caps in three signed nested differences \(S_i\) (shallower minus deeper). Promotion reduces minimum depth by at most one, preserving balance up to constants. For \(A_0\ge4,\ A_0(1+g)\le r<R_i\), \hyperref[eq:N3]{(N3)} puts terminal distances from \(y_i\) between \(c_t r-O_B(1)\) and \(Cr\), \(c_t=1/2-1/A_0\). Omit unavailable comparisons.

For original residuals \(D_z\) of \hyperref[eq:K3]{(K3)}, coefficients omitting spin \(z\), and feasible flip bounds,
\[
S_i=\sum_z c_{iz}D_z+\xi_i,\quad |c_{iz}|\le L_{iz},\quad
 |\xi_i|\le Ce^{-cr},\quad \delta_z S_i\le B_{iz}.
\tag{N7}\label{eq:N7}\]
Let \(Q\) sum both real frontiers with weights \(d^{-l}\) at distance \(l\) from \(y_i\), and \(N_j\) count nonreversing walks weighted by \(d^{-j}\). For any small \(\epsilon>0\),
\[
B\le C_\epsilon e^{\epsilon r}Q,\qquad
 L\le C_\epsilon e^{\epsilon r}Q\sum_{0\le j\le Cr}N_j.
\tag{N8}\label{eq:N8}\]
Branching gives row mass \(\le2\) for \(Q\) and bounded pin multiplicity gives entries \(O_B(d^{-c_t r})\). Each \(N_j\) has bounded row and column sums. Hence \(L,B\) have exponentially small row Euclidean norms and row sums \(O_\epsilon(e^{2\epsilon r})\), likewise column sums at bounded center multiplicity by reversal.

Occupancy and absolute derivative products over \(j\) steps cost \(C_\tau e^{\tau r}d^{-j}\) for any \(\tau>0\). Balance and Section~\ref{unit:angles:4} put all but boundedly many factors near \(1/d\). This gives \(B\). Conditional on the deeper exterior, the shallow forecast averages to the deeper one when the actual predecessor is vacant. Else couple by common uniforms. Disagreement costs the occupancy product to each shallow pin \(b\), multiplied by its derivative cost. Thus the mean error is \(O_\tau(e^{2\tau r}\sum_b d^{-2|b|})\) with depths from \(y_i\). Geodesicity excludes predecessor pins.

Expose parents first. The innovation at \(w\) is \(\sigma_w-t_w V_{\rm par(w)}\) times the difference of continuation means, omitting its subtree. Coupling bounds this coefficient by \(C_\tau e^{2\tau r}\sum_b d^{-|b|-\operatorname{dist}(w,b)}\) over shallow pins inside that subtree. Expand the innovation by \hyperref[eq:K3]{(K3)} at cost \(C_\alpha d^{-\alpha\operatorname{dist}(w,z)}\), choosing auxiliary blocks for \(\alpha\) arbitrarily near one. Both coefficients omit \(\sigma_z\). Sum over \(O(r)\) common ancestors of \(b,z\), using their tree route and absorbing losses into \(\epsilon\).

\Needspace{3.3\baselineskip}
\subsubsection{Long prefixes}\label{unit:levels:3.1}

For fixed \S 3 rows \(J\), \(A_0(1+g)\le r<R_i\), bounded multiplicity per pivot, \(H_i\ge\beta r-O(1)\), \(0<\beta\le1\), write \(K=\mathrm{KL}(\nu\Vert\mu)\) for any feasible law. For \(0\le w_i\le Wd^{-k_i}, W\ge1\),
\[
E_\nu\sum_J w_i^2 S_i^2\le Ce^{-c_1r}\sum_J w_i^2+CW^2e^{-c_2(\beta)r}K.
\tag{N9w}\label{eq:N9w}\]
Taking \(W=d^{g+C_B}\) and \(1\) gives
\[
E_\nu\sum_J S_i^2\le Ce^{-c_1r}|J|+Ce^{Cg-c_2(\beta)r}K,
\tag{N9}\label{eq:N9}\]
\[
E_\nu\sum_J d^{-2k_i}S_i^2\le Ce^{-c_1r}\sum_J d^{-2k_i}+Ce^{-c_2(\beta)r}K.
\tag{N9'}\label{eq:N9'}\]
For small \(\epsilon\) take \(c_1=c_t\log d/2,\ c_2(\beta)=\beta\log d/(8C_-)\). Indeed \hyperref[eq:N8]{(N8)} gives \(\xi_i^2+\sum_z L_{iz}B_{iz}\le Ce^{-c_1r}\). Prefixing each terminal route by its original arm gives \(wQ\le CW\sum_j T_j|_J\), where \(j=k_i+l\ge c_t r-O_B(1)\). Apply \hyperref[eq:N6]{(N6)} with \(h=\min(j,\lfloor\beta r/(4C_-)\rfloor)\). Thus \(\|wL\|\|wB\|\le CW^2(1+r)^3e^{2\epsilon r}d^{-\beta r/(4C_-)}\le C W^2e^{-c_2(\beta)r}\).

Tilt by \(e^{tU}\), \(U=\sum X_i^2,\ X_i=w_iS_i\). Pair \hyperref[eq:N7]{(N7)} against \(w_iX_i e^{tU}\). Given other spins, pairing with \(D_z\) takes flip differences times variance, bounded by the larger-\(U\) end's probability. There the difference of \(X_i e^{tU}\) divided by \(e^{tU}\) costs \((wB)_{iz}+2t|X_i|\sum_j(wB)_{jz}|X_j|\) by convexity of squares. Thus \(E_tU\le(1/4+2t\|wL\|\|wB\|)E_tU+Ce^{-c_1r}\sum w_i^2\). Absorb and integrate to \(t=cW^{-2}e^{c_2(\beta)r}\), then use \(tE_\nu U\le K+\log E_\mu e^{tU}\). For record-selected rows average the first term and replace \(K\) by \(K\) plus record entropy (chain rule).

\Needspace{3.3\baselineskip}
\subsection{Recording rare changes}\label{unit:levels:4}

\Needspace{3.3\baselineskip}
\subsubsection{Entropy inequality}\label{unit:levels:4.1}

Announce occupied sites at rate one independently. At \(0<t\le1\) the posterior \(\pi_t\) fixes announced sites and their neighbours, with activity \(\lambda_c e^{-t}\) elsewhere by nonannouncement likelihood. Uniformly for feasible free flips,
\[
\operatorname{Ent}_{\pi_t} f^2\le Ct^{-B}
 E_{\pi_t}\sum_{z\ {\rm feasible}}(f(\sigma)-f(\sigma^z))^2.
\tag{N10}\label{eq:N10}\]
Continue to fixed \(T>1\) with \(u=\lambda_c e^{-T}\) small. Given the record at \(t\), put \(\Phi(s)=E\operatorname{Ent}_{\pi_s} f^2\). For \(f>0\) let \(p,q\) be free occupancies under \(\pi_s\) and its \(f^2\)-tilt \(\nu_s\). By the entropy chain rule
\[
-\Phi'(s)=E\left[\pi_s[f^2]\sum_z(q_z\log(q_z/p_z)-q_z+p_z)\right].
\]
Singletons in time \(h\) have probabilities \(p_z h,q_z h\) up to \(O(h^2)\), the empty record gives the linear terms and multiple announcements cost \(O(h^2)\) for each finite graph. The sum is \(O_T(\|q-p\|^2)\) by successive vacancies giving \(p_z\ge c_T\).

Under log activity shifts of size \(\le s/2\) coordinatewise the covariance norm is \(O_T(1/s)\). Differentiate occupancies in log activities along the ordered deletion tree. Absolute angular child derivatives \(\sqrt{p_{\rm par}p_j}\) sum to at most one at criticality except at the first row by Section~\ref{sec:angles} Lemma 1. At fixed inputs lowering log activity by \(s/2\) shrinks them by \(e^{-s/(4(1+\lambda_c))}\) since \(\partial_{\log\lambda}\log p=1-p\). Direct log activity derivatives and root factors are bounded. Summing levels bounds absolute covariance row sums, hence the norm by symmetry. Integrate this log partition Hessian to shift \(\alpha s(q-p)\). Entropy duality gives \(\mathrm{KL}(\nu_s\Vert\pi_s)\ge(\alpha-C_T\alpha^2)s\|q-p\|^2\). Small \(\alpha\) gives \(-\Phi'\le B\Phi/s\), hence \(\Phi(t)\le(T/t)^B\Phi(T)\).

At activity \(u\) on induced \(S\), let \(h_S(x)\) be squared difference of conditional \(L^2\) norms of \(f\) at the two values of \(x\), and \(d_S(z)\) the expected feasible squared flip. Binary entropy costs \(\le2h_S(x)\) by \(\operatorname{Ent} X\le\operatorname{Var}(X)/EX\). Starting with \(x\) vacant, delete neighbours \(w_j\) successively, then insert \(x\) occupied. Deletion of \(w_j\) from remaining \(S_j\) costs \(\le u h_{S_j}(w_j)/(1+u)\) by convexity of \((\sqrt a-\sqrt b)^2\) in \(a\) and the occupation bound. Final insertion costs \((1+u)^{d+2}d_S(x)\) by the triangle inequality and conditioning at most \(d+2\) vacancies. Likewise \(d_{S_j}\le(1+u)^{d+2}d_S\). Cauchy--Schwarz over \(d+2\) increments and induction give
\[
h_S\le(d+2)(1+u)^{d+2}\sum_{l\ge0}(\theta\mathsf A)^l d_S,\qquad
 \theta=(d+2)u(1+u)^{d+1}
\]
with original adjacency \(\mathsf A\) and zero extensions. Choose \((d+1)\theta\le1/2\). Expose sites in fixed order. Conditional flips remain feasible, so average and sum matrix columns to bound entropy at \(T\), then average back to \(t\). Approximate \(|f|\) by positive functions.

\Needspace{3.3\baselineskip}
\subsubsection{Large components and short cuts}\label{unit:levels:4.2}

At large \(r\) group \S 3 changes of bounded center multiplicity into classes of \(n_R\) labels, short with \(R=r,m_R=1\), or regular with \(R\ge C_*r\), tree balls of radius \(c_*R\) at centers and \(m_R=\lfloor c_0R/r\rfloor\). Join centers within each class at distance \(\le K_0r\), exceeding twice frontier radii. Choose \(c_0\) small then \(C_*\) large. Mark \(|S_i|>a=e^{-\delta r}\). Count by \(N\) marks in marked components of size \(\ge m_R\). For fixed \(B_0\), small \(\delta\), large \(r\),
\[
\log E_\mu e^{sN}\le Cs\sum_R n_Re^{-B_0R},\qquad
 0\le s\le ce^{-B_1\delta r},\quad B_1=8B+3.
\tag{N11}\label{eq:N11}\]
Use independent ring indicators \(\theta_z\) of mean \(1-e^{-t}\), \(t=a^8\), conditioning only on announcements for \(\pi=\pi_t\). By \hyperref[eq:N7]{(N7)},
\[
|\pi S_i|\le Ce^{-cr}+Ct\sum_z L_{iz}+C(L\theta)_i.
\tag{N12}\label{eq:N12}\]
Indeed given other spins the residual mean is zero at forced neighbours, bounded at announcements and \(O(t)\) otherwise. With \(\epsilon\le\delta/4\) the first two terms cost \(a/4\).

Use increasing linear cutoffs \(u'_i,u''_i\) from zero to one on \((L\theta)_i/a\) between \(1/(8C),1/(4C)\) and on \(|S_i-\pi S_i|/a\) between \(1/4,1/2\). For disjoint connected sets of size \(\ge m_R\) maximize
\(\mathcal D(u)=\max\sum_I|I|(\bar u_I-1/4)_+^2\).
Marks satisfy \(u'_i+u''_i\ge1\), whence \(N\le16(D'+D'')\) for the respective maxima. Maximizing \(D''\), set \(b_i=(\bar u''_I-1/4)_+\) on each set and zero elsewhere. Then \(\|b\|^2=D''\) and flip drops are bounded by \(Ca^{-1}(B_{\rm mat}^\top b)_z\) by supporting slopes, \(B_{\rm mat}=(B_{iz})\). Apply \hyperref[eq:N10]{(N10)} to \(e^{sD''/2}\), orienting flips from larger values with bounded mass ratios. For \(H=\log\pi e^{sD''}\),
\(sH'-H\le Ct^{-B}a^{-2}\|B_{\rm mat}\|^2s^2H'\le C_\epsilon e^{B_1\delta r}s^2H'\)
by \hyperref[eq:N8]{(N8)}. Integrating after division by \(s^2\) gives \(H\le2s\pi D''\). One indicator changes \(D'\) by \(O_\epsilon(a^{-1}e^{2\epsilon r})\) by column sums. Thus under \(e^{sD'}\) conditional success probabilities stay below \(2t\), giving domination by independent trials of mean \(2t\) by sequential sampling. Integration yields \(\log E e^{sD'}\le s E_{2t}D'\). Separate by Cauchy--Schwarz at \(32s\), bounding \(\pi D''\) uniformly before averaging.

In each contributing \(I\), \(>|I|/4\) labels are positive. Split a tree tour into \(\le3|I|/m_R\) intervals of \(m_R\) steps or fewer. By first visits, at least \(|I|/8\) labels lie in connected pieces of size \(\le m_R+1\) with \(\ge m_R/32\) positive labels. Each label admits \(e^{O(rm_R)}\) pieces by tours. On a piece both matrices in \hyperref[eq:N8]{(N8)} have norms \(O(e^{-cr})\). Use row bounds for short classes. Otherwise all routes lie in one tree ball by \(K_0rm_R+O(r)<c_*R\). Weighted distance-\(l\) incidence there has norm \(O((1+l)d^{-l/2})\) by splitting at common ancestors, since downward incidence at depth \(j\) has norm \(O(d^{j/2})\) by row and column sums.

For \(D''\), each signed subsum on a piece has squared flip gradient \(O(e^{-cr}m_R)\). Applying \hyperref[eq:N10]{(N10)} as above gives centered log moment \(\le Ct^{-B}e^{-cr}m_Rs^2\) for all \(s\). At threshold \(cam_R\), optimizing and summing over signs and subsets costs \(\exp(-e^{c'r}m_R)\) for small \(\delta\). For \(D'\) column totals \(p_z\) of \(L\) on the piece satisfy \(\sum p_z^2\le Ce^{-cr}m_R,\ \sum p_z\le C_\epsilon e^{2\epsilon r}m_R\). Terms above \(e^{-cr/2}\) total \(o(am_R)\). The rest have Bernoulli mean \(o(am_R)\) at \(2t\), giving the same tail by exponential Markov at \(e^{cr/2}\) using \(e^v-1\le2v\) for \(0\le v\le1\). Sum over pieces through each label once by disjointness. Since \(rm_R\ge cR\), this proves \hyperref[eq:N11]{(N11)}.

\Needspace{3.3\baselineskip}
\subsubsection{Records off the path}\label{unit:levels:4.3}

Fix window length and offset or use all directions. Treat windows with \(R^*\le C_1(1+m)\) directly in \S 5. Otherwise \(R_i\ge R^*/2\) by \hyperref[eq:N3]{(N3)} for large \(C_1\). Share status and promotion uniforms across depths and windows by issuing vertex, slot, terminal incidence and copy fixed by vertex and slot. Actual slots are distinct.

Test each nested comparison at \(N_g=M(1+g)+N_*\le r<R_i\). Split into \(C_B'e^{C_d'g}\) lists by reverse slot sequence from \(y_i\) and local type, bounding center multiplicity. In dyadic slabs \(R\le R^*<2R\) with \(R<C_*r\) retain every actual static mark before \hyperref[eq:N4]{(N4)}, as a short class. Otherwise use all potential labels throughout the graph, retaining marks in large components as in \S 4.2 per slab and list. Indeed \hyperref[eq:P4]{(P4)} and minimum leaf depth \(R^*/4-O(1)\) from \hyperref[eq:N3]{(N3)} make both caps full forward balls before promotions, giving identical changes with the common uniforms.

For encoding alone, restrict regular centers to distance \(c'R\) from actual issuing slots in that slab. Small \(c'\) gives full tree balls of radius \(c_*R\) and bounded overlap across slabs even enlarged by \(O(r)\), since \(\log_d(1/V_0)\) changes by \(O(1)\) per edge. Choose \(c_0\) small and \(C_*\) large so \(K_0rm_R+g+O_B(1)\le c'R\). Retention persists at actual labels since a connected witness of exactly \(m_R\) suffices. By volume and \(\sum_{P\cup N(P)}V_0\le CZ\), candidate counts are \(Ce^{CR}Z\) per regular slab and \(Ce^{Cr}Z\) for short classes.

Record retained components through \(r\), including list and level. With total size \(|\mathcal R_r|\), Shannon entropy \(H_\nu\), and \(\mathcal H=Z+K\),
\[
E_\nu|\mathcal R_r|+H_\nu(\mathcal R_r)\le Ce^{Cg+B_2\delta r}\mathcal H,\qquad B_2=B_1+1.
\tag{N13}\label{eq:N13}\]
Indeed \hyperref[eq:N11]{(N11)} with large \(B_0\) and entropy duality bound expected size per list at level \(l\) by \(C(Z+e^{B_1\delta l}K)\). Assign each possible component of size \(n\) weight \(e^{-Aln}\). Since \(ln\ge cR\) and tours cost \(e^{O(ln)}\) per root, weights sum to \(O(Z)\) per list for large \(A\). Collection product weights sum to at most \(e^{CZ}\). Comparing to their normalization bounds entropy by \(CZ+A E_\nu\sum ln\). Sum over lists and absorb polynomials into \(e^{\delta r}\).

For distinct fixed labels \(I\) in one list in these regions,
\[
\Pr_\mu(\text{all of }I\text{ are unretained marks})\le\exp(-e^{cr}|I|).
\tag{N14}\label{eq:N14}\]
Induced components must be below threshold. Their frontiers are disjoint within slabs and overlap boundedly across slabs. The piece bound thus gives \(\|B_{I,*}\|\le Ce^{-cr}\). Signed sums have flip bounds \(h\) with \(\sum h^{4/3}\le(\sum h^2)^{1/3}(\sum h)^{2/3}\le Ce^{-c'r}|I|\) by \hyperref[eq:N8]{(N8)}, and mean \(O(e^{-cr}|I|)\) by \hyperref[eq:N7]{(N7)}. Apply Section~\ref{sec:positive} \hyperref[eq:F10]{(F10)} at multiplier \(b=e^{c''r}\), \(0<\delta\ll c''\ll c'\), summing signs to get \(2^{|I|}\exp((Cb^{4/3}e^{-c'r}-ba/2)|I|)\). Among \(n'\le Ce^{Cr}Z\) candidates expand the count exponential at \(s=e^{cr}/2\) over subsets. Its expectation is \(\le(1+e^{-s})^{n'}\), hence expected count under \(\nu\) is \(\le Ce^{-c_{14}r}\mathcal H\) by duality.

\Needspace{3.3\baselineskip}
\subsection{Separating the static value}\label{unit:levels:5}

Let \(\ell=\ell_{ig}\) be the first retained level over comparisons, default \(R_i\). For \(r<R_i\), set \(D_i=t_i(r)-t_i(r+1)\) for each tested forecast and
\[
A_i(r)=(\mathbf1_{\ell\le r}-\mathbf1_{H_i\le r})D_i,\qquad
 E_i(r)=-\mathbf1_{F_i\le r<H_i}D_i.
\]
For each family of \S 4.3 and \(r\ge N_g\),
\[
E_\nu\sum_{i,\ {\rm prescriptions}}(|A_i(r)|^2+|E_i(r)|)
 \le Ce^{-\kappa r}\mathcal H.
\tag{N15}\label{eq:N15}\]
By \hyperref[eq:N5]{(N5)}, \(H_i\le r\) and \(F_i\le r\) count at most \(Ce^{b_-r}Z\) and \(Ce^{b_+r}Z\) with \(b_\pm=3\log d/C_\pm\). Write \(\bar c=\min(c_1,c_2(1))\). Per comparison, suppressing \(Ce^{Cg}\mathcal H\), the following decay rates suffice.

\begin{itemize}

\item For \(F_i\le r<H_i\), \hyperref[eq:N9]{(N9)} at \(\beta=1\) and Cauchy--Schwarz against the count give first-power rate \(\bar c/2-b_+\).

\item For \(\ell\le r<H_i\) the record determines the rows and bounds their number up to bounded multiplicity. Conditional \hyperref[eq:N9]{(N9)} and \hyperref[eq:N13]{(N13)} give \(\bar c-B_2\delta\).

\item For \(r/M_0\le H_i\le r<\ell\) drop the last restriction. Deterministic \hyperref[eq:N9]{(N9)} gives \(\min(c_1-b_-,c_2(1/M_0))\).

\item For \(H_i<r/M_0,\ r<\ell\) changes cost at most \(a\) unless an unretained mark. By \hyperref[eq:N14]{(N14)} and the count the rate is \(\min(c_{14},2\delta-b_-/M_0)\).

\end{itemize}

Fix \(A\ge A_0\) as in Section~\ref{unit:stops:2}, then \(b_-<c_1/4,\ b_-A<(\log d)/2\). Require \(b_+,B_2\delta<\bar c/4\), taking \(\delta\) small for \S 4, then \(b_-/M_0<\delta\). Choose \(M>A\) to absorb all exponential prescription counts even summing absolute values before squaring, retaining half the minimum rate as \(\kappa\). Increasing \(C_+\) only decreases \(|E_i|\). The rates of \S 3.1 allow shrinking \(\epsilon\) for later \(1/M_1\) before choosing \(\omega,\alpha\). Fixed block displacements affect only prefactors and \(N_*\). For unshifted \(g=1\), \hyperref[eq:N5]{(N5)} covers also \(r<N_1\) since \(\ell>r\).

With \(g=1,\ B_i=p-t_i(\ell)\), telescoping gives
\[
p-t_i(\rho_i)=B_i+\sum_{r<R_i}(A_i(r)+E_i(r)).
\tag{N16}\label{eq:N16}\]
Directional \(B_i,A_i\) use hidden data and arrival prefix only. Short windows take \(p-t_i(\rho_i)\) as \(J_i\) at length cost \(O(1+m)\), other terms zero. Else \(J_i=0\). For \(b_0>0,\ 0<\kappa'<\kappa\), over all windows, with \(m_i=0\) for directions,
\[
\log E_\mu\exp\left(c\sum_i e^{-b_0m_i}
 [B_i^2+J_i^2+\sum_{r<R_i}e^{\kappa'r}(|A_i(r)|^2+|E_i(r)|)]\right)
 \le C(Z+\mathcal Y).
\tag{N17}\label{eq:N17}\]
Indeed \(V_i=\max(W_i,d^{-H_i},d^{-F_i})\) satisfies \hyperref[eq:P1]{(P1)} after truncation and promotions costing at most \(d^2\) per promoted leaf. By \hyperref[eq:N3]{(N3)},\hyperref[eq:N5]{(N5)} its sum per family is at most \(C_\eta e^{\eta m}Z\). Since \(s_{v_i x}-p=(y(x)+py(v_i))/(1-\mu\sigma_{v_i})\) in Section~\ref{sec:static}, \hyperref[eq:P2]{(P2)} and duality bound actual forecast squares under \(\nu\) by \(C_\eta(K+\mathcal Y+e^{\eta m}Z)\), dummies charged to degree defects. Weighted Cauchy--Schwarz in \hyperref[eq:N16]{(N16)} costs the displayed corrections since \(|E_i|\le1\). Sum \hyperref[eq:N15]{(N15)} geometrically then sum \(O(1+m)\) offsets with \(\eta<b_0\). Duality at the exponential tilt proves \hyperref[eq:N17]{(N17)}.

\Needspace{3.3\baselineskip}
\subsubsection{Correction tests}\label{unit:levels:5.1}

By \hyperref[eq:N13]{(N13)} for each family at \(g=1\),
\[
E_\nu\#\{i:\ell\le r<R_i\}\le Ce^{Cr}(Z+K).
\tag{N18}\label{eq:N18}\]
Static tests use hidden data and their window. Common \hyperref[eq:N4]{(N4)} tests require cycles or excessive-lag pivots, earlier for \(H_i\), either side for \(F_i\). By \hyperref[eq:N5]{(N5)} and ball volume there are \(O(e^{Cr}Z)\) witnesses including positions. Short windows number \(O(e^{Cm}Z)\) by \(R^*\). Thus weights \(e^{-B(1+r)}\) for levels, additionally \(e^{-Bm}\) for window-specific levels, and \(e^{-B(1+m)}\) for short windows give summed tilted cost \(o_B(1)\mathcal H\), also including \(e^{Cg}\) prescriptions at \(r\ge N_g\).

%% file: a-geometry.tex
\section{Path intersections in a connected component}\label{sec:geometry}

Fix a simple backbone \(P\), put \(Z=Z(P)\), and write \(p(n)=C(1+n)^C\) with varying constants. Use Section~\ref{sec:levels} \hyperref[eq:N1]{(N1)}, \hyperref[eq:N4]{(N4)}--\hyperref[eq:N6]{(N6)}.

\Needspace{3.3\baselineskip}
\subsection{Arms near a pivot}\label{unit:geometry:1}

Count distinct original routes from pivot \(i\) to \(z\) at depth \(r\) (forward root at one), including prefixes once regardless of later caps, with mass \(d^{-r}\). For \(H_i\ge r-O(1)\) their kernel \(T'_r\) has bounded row sums and, with \(\gamma=1/(4C_-)\),
\[
\max_z\sum_iT'_r(i,z)\le Cd^{-\gamma r},\qquad T'_r(i,z)\le Cd^{-r}.
\tag{G1}\label{eq:G1}\]
Indeed use \hyperref[eq:N6]{(N6)} at \(R=r\). Per slot the embedded interior gives bounded terminal multiplicity by counting parents (Section~\ref{unit:cuts:2}). Forward degree bounds completions of an \(s\)-prefix by \(Cd^{r-s}\). Include the unit route at depth zero.

For a distinct pivot \(o\) within \(\delta r+C_0\) of the endpoint append a canonical shortest path there, cancel immediate reversals and require a walk different from the natural segment. Such a witness forces \(F_i\le C_+(2r+C_0+2)\), since in a tree ball without excess lag only the natural segment survives. The witness mass \(K^{(r)}_{io}\), for \(0<\delta<\gamma/100\), satisfies for some \(\kappa>0\)
\[
\begin{aligned}
 \sum_{io}K^{(r)}_{io}&\le p(r)d^{\delta r}Z,\qquad
 \max_o\sum_iK^{(r)}_{io}\le Cd^{-(\gamma-\delta)r},\\
 \sum_i\Big(\sum_{r,o} e^{\kappa r}K^{(r)}_{io}\Big)^2&\le CZ .
 \end{aligned}
\tag{G2}\label{eq:G2}\]
For extension length \(l\) and cancellation \(j\), reinserting the excursion costs \(Cd^jd^{-r}=Cd^{l-j}d^{-(r+l-2j)}\). Count simple walks by \hyperref[eq:N1]{(N1)}. At a first repeat retain the simple stem of length \(k\) and simple cycle, summing the tail at bounded mass since it fixes \(o\). The weighted cycle sum \(D\le CV_0\) gives \(\sum_i(G_kD)(v_i)\le p(k)Z\) by Section~\ref{sec:cuts} \hyperref[eq:P4]{(P4)} and \(\sum_iV_0(v_i)\le CZ\). Sum length choices. \hyperref[eq:G1]{(G1)} on a ball gives the column bound and rows cost \(Cd^{\delta r}\).

Let \(a=\lfloor\gamma r/16\rfloor\), exceeding the allowance for large \(r\). By \hyperref[eq:N1]{(N1)} at most \(p(r)d^{4a}Z\) targets have another pivot within \(4a\) at lag \(>4a\). Multiplying by maximal column and row bounds gives squared row sum at most \(p(r)d^{4a+(2\delta-\gamma)r}Z\) there. After \(r-a\) steps other targets lie within \(2a\), hence within lag \(4a\) of any one. Each allows \(Cd^{\delta r}\) endpoints of bounded multiplicity, giving row bound \(C(1+a)d^{\delta r-a}\). Multiply by total mass. Both decay exponentially, so Minkowski gives \hyperref[eq:G2]{(G2)}.

\Needspace{3.3\baselineskip}
\subsection{Contacts with prefixes}\label{unit:geometry:2}

Use simple arms omitting the predecessor edge (issuer copies are fixed vacancies). Sum \(d^{-r-s}\) over pairs of lengths \(r,s\) from \(i,j\) passing either test, with bounded nonnegative factors, obtaining \(P_{ij}\).

\begin{itemize}

\item For distinct pivots require endpoints within fixed \(D_0\) and a nonnatural simple splice of initial pieces via intersection or connector of length \(\le D_0\).

\item For \(s=0\) shift \(j\) by fixed signed lag, allowing \(i=j\). Require arrival at that pivot or on a prescribed simple offshoot of length \(\le D_0\) omitting both backbone edges. The longest initial run along the forward backbone must end at a different pivot from the shifted base.

\end{itemize}

For any \(0<c<\gamma^2/32\),
\[
\sum_{ij}P_{ij}\le p(r+s)Z,\qquad
 \|P\mathbf1\|_2^2+\|P^\top\mathbf1\|_2^2\le Cd^{-c\max(r,s)}Z.
\tag{G3}\label{eq:G3}\]
Fixed retained lengths \(u,v\) and connector length \(b\) recover both pieces from the splice, with completion mass \(\le Cd^b d^{-(u+b+v)}\). Indeed the discarded continuations have at most \(Cd^{r-u+s-v}\) choices. Apply \hyperref[eq:N1]{(N1)} and sum lengths. For shifts fix also the initial run length. Both translations are injective. Splice the remainder at first intersection with the offshoot. Distinct starts leave a nonempty part departing off both backbone edges, giving the same estimate since the initial run is prescribed and the offshoot bounded.

Take \(r\ge s\) by symmetry when applicable. \hyperref[eq:G1]{(G1)} bounds columns by \(Cd^{-\gamma r}\), rows by \(Cd^{-\gamma s}\), sufficient with total mass for \(s\ge a=\lfloor\gamma r/32\rfloor\). Otherwise take \(a>D_0+1\), relabeling shifted receivers. As in \hyperref[eq:G2]{(G2)}, exceptional receivers at radius \(6a\) have mass \(\le p(r)d^{6a-\gamma r}Z\) by columns, sufficient since rows are bounded. After \(r-a\) steps good receivers lie within \(3a\), giving \(O(1+a)\) choices. Sum each receiving arm at bounded mass, leaving boundedly many arriving endpoints. The resulting row bound \(C(1+a)d^{-a}\) times total mass suffices. Bounded lengths change constants.

\Needspace{3.3\baselineskip}
\subsection{One distinguished row}\label{unit:geometry:3}

Fix modes, lengths, arrows and target choices. Give each label including location nominal measure \(d\mu=d^{-m}\), postponing losses. For scalar demands \(m\) is arm length. Determinant labels retain output route to \(z\) and complete input route through the tested terminal, including its parent, even for newly exposed pins. Local inputs may duplicate the output. Use common original trees, zeroing missing entries. Incidence multiplicity is bounded (Section~\ref{unit:projection:4}). For lengths \(r,s\) sharing \(a\) initial edges put \(m=r+s-a\) in this tree without identifying physical images. Any named \(t\)-prefix on either leg has \(\le Cd^{m-t}\) completions by finishing that leg first, then the other private part. Thus prefix images are dominated by \(C\) times \(d^{-t}\) per distinct prefix including pivot.

A scalar test \(A(\lambda,\lambda')\) against that prefix (shift at \(t=0\)) is majorized by \S 2 on the prefix alone. Keep splice or offshoot and run tests, dropping first-hit and continuation checks (Section~\ref{sec:cover} \S\S 2--4). Hence \hyperref[eq:G3]{(G3)} applies and \hyperref[eq:G1]{(G1)} gives
\[
\sup_{\lambda'}\int A\,d\mu(\lambda)\le Cd^{-\gamma m},\qquad
 \sup_\lambda\int A\,d\mu(\lambda')\le Cd^{-\gamma t}.
\tag{G4}\label{eq:G4}\]
These hold also with prefix measure, giving Schur norm \(Cd^{-\gamma(m+t)/2}\). Incidence matches use the same estimates on previous input and next output lengths by marginalization, since a dart confines endpoints to bounded balls.

Consider \(k\) connected rows with one outgoing arrow each, hence trees into a scalar or determinant cycle (loops only shifted scalar). Put \(M=\sum m_v\). Drop joint restrictions after positive domination by row and edge factors. Fixing a label then separates remaining pieces by finite Fubini. Let \(F_v\) integrate all except \(\lambda_v\), and \(f_v(i)\) integrate also that label at pivot \(i\). With \(c_1=\gamma^2/256,\ c=\gamma c_1/3\),
\[
\|F_v\|_2^2\le C^kp(m_v)d^{-c(M-m_v)}Z,\qquad
 \sum_i f_v(i)^2\le C^kd^{-cM}Z.
\tag{G5}\label{eq:G5}\]
Keep the chain from \(v\) to cycle vertex \(R\), stripping other trees leafwise by \hyperref[eq:G4]{(G4)}. Set \(A=m_R\), \(B=\sum_{w\ne R\text{ on cycle}}m_w\). Integrating that remainder gives
\[
\|F\|_\infty\le C^kd^{-\gamma B/2},\qquad
 \|F\|_2^2\le C^kp(A+B)d^{-\gamma B/2}Z.
\tag{G6}\label{eq:G6}\]
Drop the outgoing scalar test at \(R\) and sum sources. For matrices omit the closing match, summing outputs from the far end back toward \(R\), then reverse traversal using inputs instead. Take geometric mean since \(r+s\ge m\). For \(L^1\) retain one pair (shifted test for loops) by \hyperref[eq:G3]{(G3)}, summing others at bounded cost. Multiply by supremum.

For \(f(i)\) integrating \(F\) at pivot \(i\),
\[
\sum_i f(i)^2\le C^kd^{-c_1(A+B)}Z.
\tag{G7}\label{eq:G7}\]
Keep the outgoing scalar pair or pair on the longer matrix leg. \hyperref[eq:G3]{(G3)} saves exponent \(c'A/2\) for \(\gamma^2/64<c'<\gamma^2/32\). For loops multiply the total bound by the supremum \(Cd^{-A}\) from \hyperref[eq:G1]{(G1)} at fixed shift. Average geometrically with \hyperref[eq:G6]{(G6)} by bounded pivot mass. The averaged exponent \(c'A/4+\gamma B/4\) absorbs the polynomial with the stated rate.

For first chain child \(w\) targeting depth \(t\ge c_1A/2\), Schur on \hyperref[eq:G6]{(G6)} gains \(d^{-\gamma(t+m_w)}\) in squared norm. Otherwise group \(F\) by named prefix with density \(\widehat F\) against \(d^{-t}\). Group masses at each pivot sum to \(f(i)\), so
\[
\|\widehat F\|_2^2\le d^t\sum_i f(i)^2.
\tag{G8}\label{eq:G8}\]
Apply prefix Schur and \hyperref[eq:G7]{(G7)}. The respective exponents in squared norm are at least \(\gamma m_w+\gamma B/2+\gamma c_1A/2\) up to a polynomial, and \(\gamma m_w+c_1B+c_1A/2\). Both pay rate \(c\) throughout. Further edges gain squared rate \(\gamma\) per source length. Bounded pivot integration finishes \hyperref[eq:G5]{(G5)}, using \hyperref[eq:G6]{(G6)}--\hyperref[eq:G7]{(G7)} directly for \(v=R\).

For matrix match \(u\to v\) let \(q_e\) be mass matching at physical dart \(e\). Then
\[
\sum_e q_e^2\le C^k d^{-\gamma M/6} Z.
\tag{G8a}\label{eq:G8a}\]
Output fibers at \(v\) are disjoint with mass \(\le Cd^{-\gamma r_v}\) each by \hyperref[eq:G1]{(G1)}. Fiberwise Cauchy--Schwarz bounds the sum by \(Cd^{-\gamma r_v}\|F_v\|_2^2\), hence \(C^kp(M)d^{-\gamma(M-m_v)/2}Z\) by \hyperref[eq:G6]{(G6)} and tree removal. Input fibers at \(u\) give the same bound with \(m_u\) replacing \(m_v\). Since \(u\ne v\), geometric averaging saves \(\gamma M/4\) before polynomial absorption. Summing norms over distinguished outputs costs at most \(k\), without excluding reuse by separately estimated cycles.

\Needspace{3.3\baselineskip}
\subsection{Absolute and operator bounds}\label{unit:geometry:4}

Ordinary rows designate two-side or priority roles. On ordinary scalar arrivals into another word impose
\[
t\le S(m_{\rm arriving}+K_9),\quad S=\lceil1/\delta\rceil,\quad K_9=\lceil D_c+C_Z\rceil.
\tag{G9}\label{eq:G9}\]
Section~\ref{unit:shortening:1.1} verifies this filter inserted before differences (Section~\ref{unit:cover:4}). Fix \(S\) before block sizes. Only \(K_9\) depends on subsequent displacements. Own-word hits use only a preceding stretch at depth zero with one carrier. Matrix matches need no filter.

Full mass with off-cycle length \(M_{\rm off}\) costs by \hyperref[eq:G4]{(G4)} and the cycle integral
\[
C^kp(M)d^{-\gamma M_{\rm off}}Z.
\tag{G10}\label{eq:G10}\]
On cycles of size \(l\ge3\) retain an adjacent pair of length at most \(2/l\) of cycle total by averaging. Omit the edge into the remaining path and sum sources, or omit one boundary match at a time and average geometrically as in \hyperref[eq:G6]{(G6)}, saving at least \(\gamma M/6\) overall.

Otherwise suppose an ordinary row lies off-cycle. Use its attachment \(R\), first child \(w\) and depth \(t\). After stripping other branches relax the first contact to \S 2 on receiving prefixes. The branch integral \(G\) has supremum \(C^k\) by \hyperref[eq:G4]{(G4)}, integral \(C^kp(M)Z\) by retaining the first pair for \hyperref[eq:G3]{(G3)}. Thus \(\int FG\,d\mu_R=\int\widehat FG\,d\pi\) with prefix measure \(\pi\) saves \(\gamma B/2\) by \hyperref[eq:G6]{(G6)} and image domination. For \(t\le c_1A/2\), Cauchy--Schwarz with \hyperref[eq:G7]{(G7)}--\hyperref[eq:G8]{(G8)} and \(\|G\|_2^2\le\|G\|_1\|G\|_\infty\) saves \(c_1A/4\). For larger \(t\), if \(w\) has a child retain that child's contact for \hyperref[eq:G3]{(G3)}, integrating \(R\) against \(w\) by \hyperref[eq:G4]{(G4)} to save \(\gamma t\). Otherwise \(w\) itself is ordinary scalar and positive depth excludes its own word, so \hyperref[eq:G9]{(G9)} gives \(m_w>c_1A/(2S)-K_9\). Use \hyperref[eq:G10]{(G10)} to save \(\gamma c_1 A/(2S)-\gamma K_9\). Geometric averaging of gains on \(A,B,M_{\rm off}\) gives \(C^kp(M)Zd^{\gamma K_9-\kappa_{\rm geo} M}\), where \(\kappa_{\rm geo}=\gamma c_1/(6S)\) is independent of additive buffers.

For remaining short cycles with ordinary roles all on-cycle, fix one ordinary pivot (vector \(g\)) or both (matrix \(K\)), zeroing unused arrays. For \(0<c<\kappa_{\rm geo}\),
\[
\|g\|_2+\|K\|_{\rm HS}\le C^kd^{-cM}\sqrt Z,\qquad
 \|K\|_{2\to2}\le C^kd^{-cM}.
\tag{G11}\label{eq:G11}\]
Use \hyperref[eq:G5]{(G5)} and positivity for the first. Row sums cost \(C^kd^{-\gamma(M_{\rm off}+m_2/2)}\) by \hyperref[eq:G6]{(G6)}, columns interchange indices. Schur gives \(C^kd^{-\gamma(M_{\rm off}+(m_1+m_2)/4)}\) per shape before restoring losses. Fixed shifts preserve bounds.

\Needspace{3.3\baselineskip}
\subsection{Counting choices}\label{unit:geometry:5}

Mark a vertex. Chain and cycle lengths and ordered forest contours with separators cost \(C^k\) shapes. Excluding distinguished children, divide by \(q!\) for \(q\) children per parent before relaxing distinctness, since disjoint occurrences admit exactly those permutations. Prefix and shift choices cost \([C(1+m+h)]^q/q!\le(C/\epsilon)^qe^{\epsilon(1+m+h)}\) for paid span \(h\), since \(r+s\le2m\) and stretch and star lists have \(O(1+h)\) sites with bounded local choices. Distinguished choices and length splits cost fixed polynomials.

A prescribed natural continuation to partial stop has unique realization, polynomial overlap choices and union length \(m'\ge\max(m,(1-\omega)g-C_B)\). For \(0<\epsilon<\epsilon'<\log d\), factoring off \(e^{-(\epsilon'-\epsilon)m'}\) gives \(d^{-m'}e^{\epsilon m'}\le C_B'd^{-m}e^{\epsilon'm-(\epsilon'-\epsilon)(1-\omega)g}\). This pays both query signs with tilt, charging \(\omega\) only on gaps.

Keep total trajectory loss per edge below \(\kappa_{\rm geo}\log d\), including \((1-\alpha)\log d\) from \hyperref[eq:K6]{(K6)}, \hyperref[eq:U1]{(U1)} slack, \(\beta\) from \hyperref[eq:U3]{(U3)} and continuation losses, \hyperref[eq:U2]{(U2)} queries through \(N_g\), markers, counting, support and \hyperref[eq:A20]{(A20)} rates times footprint slopes. Choose trajectory tolerance after \(S,\gamma\), independently of \hyperref[eq:K5]{(K5)}, then blocks meeting both, then small prices after footprints. Charge intercepts per row and spans by Section~\ref{unit:ties:2}. Even half the squared rates in \hyperref[eq:G5]{(G5)}, \hyperref[eq:G8a]{(G8a)} suffice. Minkowski and polynomial-geometric sums thus cost \(C^k\), also for incoming trees by \hyperref[eq:G4]{(G4)}. Unintegrated \hyperref[eq:G5]{(G5)} needs \hyperref[eq:Z9]{(Z9)}--\hyperref[eq:Z11]{(Z11)} for the distinguished length.

%% file: a-shortening.tex
\section{Shortening the forward tree}\label{sec:shortening}

\Needspace{3.3\baselineskip}
\subsection{Rule and prices}\label{unit:shortening:1}

Before \hyperref[eq:K10]{(K10)} list the selected \(O,P\) issuers of \hyperref[eq:W2]{(W2)} as \(O_*\), once per ordinary role, at most twice per pivot. Test both time directions, excluding the issuing word. All directional slots use the same partners. Omit a coincident partner in formal placements, which then conflict anyway.

Call the listed issuers ordinary pivots. Use the capped tree \(T^0\) of \hyperref[eq:N4]{(N4)}, of height at most \(R=1+\rho_i\) from pivot \(v_i\). Use Section~\ref{unit:projection:1} with \(B=4(L+b+1)\). Choose \(0<\delta<\gamma/100\). For each physical descendant \(w\) at pivot depth \(r\), test witnesses \((w,o)\) of \hyperref[eq:G2]{(G2)} with \(o\in O_*\), distance at most \(\delta r\) and nonnatural reduction. Including equality in descent, put
\[
W_v=d^{3B+3}\sum_{(w,o)\ {\rm witness},\ w\ge v}
 d^{-(1-\lambda){\rm dist}_T(v,w)}.
\tag{Z1}\label{eq:Z1}\]
Draw independent thresholds with smooth distribution \(F\) supported on \([1/2,1]\), independently of spins and incidence data. Stop at the first regular roots whose weights reach threshold, forming \(\mathcal S\). Replace each stopped subtree by a full piece with pins at depth \(b+1\), then promote by \hyperref[eq:K7]{(K7)}, sharing common incidence data across comparisons. Keep the layout of \(T^0\). Continued blocks had minimum pin depth at least \(L+b+2\), retain at least \(L+b+1\) since stops below are at distance at least \(L\), and thus retain \(b\) complete levels below their shells after promotion.

At slot root \(x\) we have
\[
e^{aR}W_x\le b_i^*,\quad \sum_i(b_i^*)^2\le CZ,\quad
 \sum_i e^{aR}W_x\le C|O_*|.
\tag{Z2}\label{eq:Z2}\]
Indeed \(R\le1+C_+(2r+2)\) at a witness. Choose \(0<\lambda,a\) with \(\lambda\log d+2aC_+<\min(\kappa,(\gamma-\delta)\log d)\) in \hyperref[eq:G2]{(G2)}. Its all-target weighted row sum times a constant gives \(b_i^*\) simultaneously over slots and windows. Its column bound gives the last inequality for fixed partners and bounded multiplicity per pivot. At reached roots \(v\), disjoint descent and \(W_y\ge1/2\) give
\[
\sum_{y\in\mathcal S,\ y\ge v}d^{-(1-\lambda){\rm dist}_T(v,y)}
 \le\min(2W_v,2),
\tag{Z3}\label{eq:Z3}\]
since \(W_v<1\) on continuation and a stop contributes one.

\Needspace{3.3\baselineskip}
\subsubsection{Contact lengths}\label{unit:shortening:1.1}

Take \(0<2\delta\le\omega<1/4\). A reached piece root \(y\ne x\) on either retained short leg, even a stop, cannot be a witness. Its preceding block continued despite a potential witness contribution \(d^{3B+3-(1-\lambda)L}>1\). Thus if a tested \(v_k\) is at distance \(s\le\delta r_y\) from \(y\) of pivot depth \(r_y\), reduction is natural. The \(j\le s<r_y\) cancellations preserve the first step, necessarily the successor since the incoming edge is forbidden. Hence \(k-i=r_y+s-2j\ge g\) by Section~\ref{unit:cover:1}. By \hyperref[eq:K4]{(K4)} the bounded-gap successor has no short output. Otherwise both retained legs avoid the artificial subtree or the natural chain reaches a last piece first. In either case the natural prefix to this piece root has length at most \((1-\omega)g-4B_{\rm buf}-4\), yet at least \(r_y-j\). This contradicts \(\omega r_y-(1-\omega)s+(1-2\omega)j>0\).

Every site at depth \(t\) lies within \(h_0=B+1\) of its piece root, hence at distance at least \(\delta t-C_Z\) from \(v_k\), with \(C_Z=(1+\delta)h_0+\delta\) covering also \(x\). For an ordinary scalar arrival at another word, \(\delta t\le m+D_c+C_Z\) by the connector bound. Thus \(t\le S(m+K_9)\) in \hyperref[eq:G9]{(G9)} has slope \(S=\lceil1/\delta\rceil\) independent of blocks, additive parameter \(K_9=\lceil D_c+C_Z\rceil\), and \(t=0\) for shifted targets. Apply this two-record test on genuine terms before \hyperref[eq:U2]{(U2)}, \hyperref[eq:B22]{(B22)}, \hyperref[eq:Z4]{(Z4)} and Fourier expansion.

\Needspace{3.3\baselineskip}
\subsection{Interpolation}\label{unit:shortening:2}

Use the promoted original predictions \(f_v^0\), actual final-piece values \(f_v\), and on continued blocks
\[
f_v(w)=f_v^0+w[\Psi_v(f_{\partial v}(w))-f_v^0].
\tag{Z4}\label{eq:Z4}\]
Use the same \(w\) in every row and these shell inputs in all regular coefficients. Substitute \(p\) at a switch in both predictions. Supports stay fixed and \(w=1\) gives the actual answer.

Take \(0<\sigma\ll\lambda,\ \alpha_0=1-\sigma/8,\ \alpha_1=1-\sigma/4\). By \hyperref[eq:K1]{(K1)} and neutrality choose \(L\) large, a polydisc of radius \(r_0\) with \(|A_s|,|\partial_s\Psi|\le d^{-\alpha_0L}\) and bounded derivatives through order two, then \(b\) with \(s_b={\rm diam}(I_b)<r_0/16\) and \(\tau>0\) with \((1+\tau)d^{-(\alpha_0-\alpha_1)L}\le1/2\). Writing \(l_y={\rm dist}_T(v,y)\), summing over stops below \(v\), for \(|w|\le1+\tau,\ t\in[0,1]\),
\[
|f_v(w)-f_v^0|\le s_b\sum_y d^{-\alpha_1 l_y},\qquad
 |f_v(w)-f_v(t)|\le C|w-t|\sum_y(1+l_y)d^{-\alpha_1 l_y}.
\tag{Z5}\label{eq:Z5}\]
Both values at a stop belong to \(I_b\). Integrating between child vectors costs at most \(d^{-\alpha_1L}\) per child. Thus \hyperref[eq:Z3]{(Z3)} bounds the first difference by \(2s_b\), keeping shell inputs within \(3s_b\) of neutrality and proving holomorphy by induction. Subtracting at \(w,t\) marks one possible source \((w-t)(\Psi_v(f(t))-f_v^0)\) per ancestor, giving the second estimate.

\Needspace{3.3\baselineskip}
\subsubsection{Terminal and switch differences}\label{unit:shortening:2.1}

Fix routes in \(T^0\) before thresholds. Let \(\Gamma\) join the pivot to the heat-bath site \(z\) and, for a derivative outside \(Q_z\) in \hyperref[eq:K8]{(K8)}, to the ordered terminal tested, including potential new pins. Count distinct edges \(m_0=|\Gamma|\). Use zero for missing labels. Write \(K_\Gamma(g)\) for the short coefficient, \(\Delta_\Gamma(g)=K_\Gamma(g)-K_\Gamma(\infty)\) for its successor switch difference, \(P_g\) for the prescribed path to the prospective shell (bounded for small gaps). Write \(D_O\) for shortened minus original at the same cap. For \(\sigma\ll\epsilon\), with \(p(H)=d^{-(1-\epsilon)|H|}\),
\[
\begin{aligned}
 |K_\Gamma(g)|&\le Cp(\Gamma),\quad |\Delta_\Gamma(g)|\le Cp(\Gamma\cup P_g),\quad |U(g)|\le Cp(P_g),\\
 |D_O K_\Gamma(g)|&\le C\sum_{y\in\mathcal S}p(\Gamma\cup[v_i,y]).
 \end{aligned}
\tag{Z6}\label{eq:Z6}\]
The first line holds at both endpoints, the second also for links and forecasts with empty \(\Gamma\).

For a shortened-tree terminal difference \(\nabla_q\) between forced promotion and retention (zero on original predictions for a new terminal), let \(e_v\) count union edges below \(v\). Then
\[
\begin{aligned}
 |\nabla_q f_v|+|\nabla_q f_v^0|&\le Cd^{-\alpha_1 e_v(q)},\\
 |\nabla_q(f_v-f_v^0)|&\le C\sum_{y\in\mathcal S,\ y\ge v}d^{-(1-\sigma)e_v(q,y)} .
 \end{aligned}
\tag{Z7}\label{eq:Z7}\]
The first difference starts in a bounded piece. Its original multiplier is at most \(d^{-\alpha_0L}\). In \hyperref[eq:Z4]{(Z4)} the source \((1-w)\nabla_q f_v^0\) is bounded after scaling by \(d^{\alpha_1 e_v(q)}\) and the scaled propagation ratio is at most half. For \(D=f-f^0\), subtract the integrals along status segments for current and original inputs. With shell child \(s\) toward \(q\),
\[
|\nabla_qD_v|\le d^{-\alpha_1L}|\nabla_qD_s|
 +C|\nabla_q f_s^0|\sum_{u\in\partial v}\max_{\rm status}|D_u|.
\]
By \hyperref[eq:Z5]{(Z5)} the paths below each joining block and propagation above cover the union except at most \(2L\) edges. The exponent slack absorbs the linear number of joins.

The same segment argument with the switch at \(a\) gives the mixed union estimate of \hyperref[eq:K6]{(K6)}. Here \(|1-w|\le2+\tau\) suffices since it multiplies only original sources. At branching use a bounded mixed derivative times both child changes. Above it propagate the mixed change with scaled ratio at most half, adding the product of first changes and the original mixed source times \(1-w\). A deletion at \(a\) already includes its path. Telescoping products twice leaves one mixed or two singly changed factors. Remaining transfers and propagated paths cover the union except bounded blocks, with quadratic multiplicity absorbed by slack. For a status changing the final piece use separate switch estimates since the terminal adds at most \(B+1\) edges. For shortening changing a piece, omissions or terminal list, a stop lies on or within bounded distance of the affected route, so separate endpoint bounds suffice. In particular a new remote pin has a unique prescribed original interior occurrence \(\gamma\) by embedding and its ordered edge. Every contributing stop set contains \(y\preceq\gamma\), so \(|\Gamma\cup[v_i,y]|=|\Gamma|\) with both arms retained. When a last piece blocks the prescribed switch in \hyperref[eq:K4]{(K4)}, both \(\Delta_\Gamma(g)\) and \(U(g)\) vanish. In the bounded-gap case use direct forecast and local factors. If shortening prevents the switch, insert the original unswitched answer since \(P_g\) contains the responsible stop. In \hyperref[eq:K4]{(K4)} both the forecast difference and transfers pay for \(P_g\), which may be dropped after estimating their changes.

\Needspace{3.3\baselineskip}
\subsection{Summing changes}\label{unit:shortening:3}

Write \(D_{i,\Gamma,g}\) for changes of the unswitched coefficient or forecast (charge \(g=0\)), switch difference or link. Keep the original calculation independent of the partner test. Let \(P=\sup|D_{i,\Gamma,g}|\) over disk, admissible inputs, tables and thresholds separately per label. For any \(\eta>0\) and sufficiently small \(c,\epsilon>0\),
\[
\sum_{\Gamma,g}e^{c(m_0+g)}P\le C_\eta e^{\eta R}W_x.
\tag{Z8}\label{eq:Z8}\]
At fixed slot, row type, cap, gap and ordered routes, matrix rows have at most \(2\cdot2(d+1)(2(d+1)+1)\) choices before wiring, counting signs, output in \(Q_z\), and local input or the specified remote edge. There is no multiplicity for depths of survival or terminal statuses. Each label is shared across stop sets of total probability one. A regular root stops with probability \(F(W_y)\prod_{v\prec y}(1-F(W_v))\le\mathbf1_{W_y\ge1/2}\le2W_y\) over strict ancestor blocks. Even for the supremum sum \hyperref[eq:Z6]{(Z6)} over all such potential stops. At each depth their sum of weights \(d^{-(1-\lambda){\rm dist}_T(x,y)}\) is at most \(2W_x\) by disjoint descent.

Nonzero changes require \(g\le(R+C_B)/(1-\omega)\) by \hyperref[eq:K4]{(K4)}. Extend \([v_i,y]\) successively by both arms. Each extension by \(l\) edges has at most \(Cd^l\) choices given its split vertex. All depths, splits and gaps cost a polynomial in \(1+R\). Since \(m_0\le2R\), take \(\epsilon<\lambda\) and \(2\epsilon\log d+c(2+1/(1-\omega))<\eta\) to absorb it.

For fixed partners and bounded slot multiplicity,
\[
\sum_{i,\Gamma,g}e^{c'(R+m_0+g)}(P+d^{m_0}P^2)\le C|O_*|.
\tag{Z9}\label{eq:Z9}\]
Indeed \(d^{m_0}P\le Cd^{2\epsilon R}\) by \hyperref[eq:Z6]{(Z6)}. Take \(\eta,2\epsilon\log d<a/4,\ 0<c'\le\min(c,a/2)\) and use \hyperref[eq:Z8]{(Z8)},\hyperref[eq:Z2]{(Z2)}, obtaining \(Cb_i^*\) per row. Within the gap range above one may assign each partner its contribution to the bound using \(2W_y\) above, scaling all contributions together to cap their sum at \(Cp(\Gamma)\). Indeed \(\sum_{y\text{ at depth }r}W_y d^{-(1-\lambda){\rm dist}_T(x,y)}\le W_x\). Thus \hyperref[eq:Z8]{(Z8)} and \hyperref[eq:Z9]{(Z9)} hold for the sum of scaled contributions, hence also for the separate squares. Restricting partners only increases the common scaling factor.

Use \(m=m_0,|\Gamma\cup P_g|,|P_g|\) for unswitched terms, switch differences and links respectively. For \(D_1>4(1+\log d)/a\), any small \(\tau_1>0\) and sufficiently small \(\tau_2,\epsilon>0\),
\[
e^{\tau_2 R}P\le Cd^{-m}e^{\tau_1 m}
 \begin{cases}1&R\le D_1m,\\ b_i^*&R>D_1m.\end{cases}
\tag{Z10}\label{eq:Z10}\]
Take \(\tau_2\le\min(a/4,\tau_1/(2D_1))\) and \(\epsilon\log d\le\tau_1/2\). Use \hyperref[eq:Z6]{(Z6)} keeping switch differences intact, then \hyperref[eq:Z8]{(Z8)},\hyperref[eq:Z2]{(Z2)} with \(d^m\le e^{aR/4}\) in the second case. Forecasts always use \(Cb_i^*\). Remove products of \(1+b_i^*\le C_\nu e^{\nu(b_i^*)^2}\) before relaxing distinctness.

For connected cyclic pure directional components with a change, fixed ordinary placements and the tilted prices of Section~\ref{unit:ties:2} without activity, the positive sum at \(k\) vertices after removing excess factors is bounded by
\[
C^k\sqrt{Z|O_*|}.
\tag{Z11}\label{eq:Z11}\]
Pair the unintegrated \hyperref[eq:G5]{(G5)} at a distinguished change with \((\sum d^{m_0}P^2)^{1/2}\) by Cauchy--Schwarz. The retained tilt pays for polynomial losses there, with other sums as in Section~\ref{unit:geometry:5}. A changed preceding link instead pairs \hyperref[eq:Z9]{(Z9)} for empty \(\Gamma\) with integrated \hyperref[eq:G5]{(G5)} by injective translation at fixed gaps.

\Needspace{3.3\baselineskip}
\subsection{Taylor reads}\label{unit:shortening:4}

Given the raw interval and cap, follow both arms and the switch, testing membership including ordered pins. At each regular function inspect shell children, using exact last-piece values and expanding remaining inputs in \(f-f^0\). Each recursive call spends one order by \hyperref[eq:Z4]{(Z4)}. At order \(k\), ordered forest contours on \(O(1+R)\) initial factors thus use \(O(1+R+k)\) letters and tests. Cauchy bounds \(C^{1+l}\) at local order \(l\) give total absolute price \(e^{C(1+R+k)}\), since original probabilities are hidden data. Merge repeated tests and reject conflicts. Threshold averaging gives products of \(F(W_v)\) or its complement. The latter extends smoothly from the nonnegative axis with compact support, hence has integrable Fourier transform by two integrations by parts. Each test costs bounded variation and yields unit phases per selected partner by \hyperref[eq:Z1]{(Z1)}. A contiguous path window of radius \(2R+O(1)\) suffices since natural reduction implies time distance at most \((1+\delta)R\).

Fix all potential reads independently of the path up to cutoff. Charge \(l_a\ge1\) for the local description including \(1+R+k\) and word interval. Bounded degree gives at most \(e^{Cl_a}\) receptive labels \(J_a\) (physical vertex and role) and \(e^{Cl}\) charge-\(l\) reads per label. For actual emissions \(D\), distinct reads request \(\prod_{j\in D\cap J_a}u_{aj}\), \(|u_{aj}|\le1\), using one for exclusions. Their joint unbiased evaluation costs
\[
\exp(\epsilon|D|+C_\epsilon\sum_{a\ {\rm read}}l_a).
\tag{Z12}\label{eq:Z12}\]
Independently per potential read take success probability \(p_a=e^{-B'l_a}\), \(q=1-2p_a\). Each receptive emission multiplies by \(\zeta u_{aj}/q\) on success with common uniform circle phase \(\zeta\), otherwise by \(\eta/q\) with common density \((P_q-p_a)/(1-p_a)\) relative to uniform, positive since the Poisson kernel has minimum \((1-q)/(1+q)\). Unread averages are one by its moments \(q^h\). A read multiplies by \(\mathbf1_{\rm success}p_a^{-1}\sum_{h=0}^{|J_a|}q^h\bar\zeta^h\), selecting exactly the emission count. Its modulus is at most \(p_a^{-1}/(1-q)\), and large \(B'\) makes total \(-\log q\) per label below \(\epsilon\). Integrate trials first for norm estimates. Group tests per occurrence, so record charges fit paid length. Implicit intervals only emit.

Only changes require a first witness among all path pivots, since otherwise shortening does nothing. By \hyperref[eq:G2]{(G2)},\hyperref[eq:N5]{(N5)} there are \(e^{O(1+R)}Z\) candidates on the path and by volume \(e^{O(1+R)}\) through each graph site.

%% file: a-stops.tex
\section{Evaluating a directional row}\label{sec:stops}

Work before Section~\ref{sec:shortening}, fixing incidence data on the common sample \hyperref[eq:K10]{(K10)}. Forecast inactive pins on the redraw and keep explicit arguments original. For empty original cuts correct direct pins explicitly at the same depth, charging \hyperref[eq:P1]{(P1)}. Directional emptiness means \(R^*=0\), known before slot sampling.

\Needspace{3.3\baselineskip}
\subsection{Terminal coefficients}\label{unit:stops:1}

Fix a directional or long-window family of Section~\ref{unit:levels:4.3} at one span and offset. On common labels with absent values zero let \(A(r)\) at cap \(r\) be \(K_\Gamma(\infty)\) or \(\Delta_\Gamma(h)\) of \hyperref[eq:Z6]{(Z6)}, the latter zero off the successor. Respectively put \(m=|\Gamma|\) or \(|\Gamma\cup P_h|\), \(g=1+m+C_B,\ N_g=M(1+g)+N_*\). For \(B_m=C_\epsilon d^{-m}e^{\epsilon m}\) and shifted predictions \(t_y\) of Section~\ref{unit:levels:3},
\[
\begin{aligned}
 |A(r)|&\le B_m,\\
 |A(r)-A(r+1)|&\le B_m\sum_{|y|\le g}|t_y(r)-t_y(r+1)|
 \quad (N_g\le r<R_i).\end{aligned}
\tag{U1}\label{eq:U1}\]
Use \hyperref[eq:K6]{(K6)} for size after choosing the block loss below \(\epsilon\). Take \(C_B\) covering block displacements, \(M>A_0\) large and \(N_*\) absorbing fixed costs. By \hyperref[eq:N3]{(N3)} minimum depth is at least \(r/2-O(1)\), hence all route blocks are regular with shells through depth \(g\) and \(b\) spare levels. Remote terminal tests vanish at both caps by inclusion of the second arm. Local factors and switch deletions agree. Interpolate \textbf{one} depth-\(g\) vector for both switch states inside \(I_b\). Updates stay there, including substitution of \(p\). By neutrality arrange derivative per edge and transfer per \(L\) edges at most \(u=d^{-1}e^{\epsilon/4}\) and \(u^L\) respectively. Differentiating one factor leaves prefix transfers and suffix update derivatives down to the chosen input, losing at most \(L+1\) edges. Thus each partial costs \(C(1+m)u^{g-L-1}\le B_m\). Integration gives \hyperref[eq:U1]{(U1)}.

For \(S_i=\min(R_i,H_i),\ \rho_i=\min(S_i,F_i),\ \ell=\ell_{ig}\) of \hyperref[eq:N15]{(N15)} with every descendant through \(g\), telescope with \(G_r=\mathbf1_{\rho_i\le r}-\mathbf1_{\ell\le r}\),
\[
\begin{aligned}
 A^\circ&=\begin{cases} A(S_i)&S_i<N_g,\\A(\ell)&\text{otherwise},\end{cases}
 \qquad C^{\rm lo}=\mathbf1_{\rho_i<N_g}(A(\rho_i)-A^\circ),\\
 C^{\rm hi}_r&=\mathbf1_{\rho_i\ge N_g}G_r(A(r)-A(r+1)),\\
 A(\rho_i)&=A^\circ+C^{\rm lo}+\sum_{N_g\le r<R_i}C^{\rm hi}_r .
 \end{aligned}
\tag{U2}\label{eq:U2}\]
Reference queries only predictable survival through \(N_g\), low terms both caps through \(N_g\), high terms additionally through \(r+1\). For arbitrarily small \(\beta>0\), common across labels,
\[
|C^{\rm lo}|+\sum_r e^{\kappa r}|C^{\rm hi}_r|\le B_m e^{\beta m}d_i,\qquad
 \log E_\mu e^{c\sum_i d_i^2}\le CZ.
\tag{U3}\label{eq:U3}\]
Low changes need \(F_i<N_g\), so use \(d_{i,0}^2=4\sum_m e^{-2\beta m}\mathbf1_{F_i<N_{1+m+C_B}}\), summing to \(O(Z)\) by \hyperref[eq:N5]{(N5)} for \(b_+M<\beta,\ b_\pm=3\log d/C_\pm\).

For high levels set \(L_{ig,r}=|G_r|\sum_{|y|\le g}|t_y(r)-t_y(r+1)|\), zero outside range. Each signed summand equals \(-A_{iy}(r)-E_{iy}(r)\) before absolute values. For any law \(\nu,\ K={\rm KL}(\nu\Vert\mu)\), \hyperref[eq:N15]{(N15)}, \(|E|\le1\) and Cauchy--Schwarz give \(E_\nu\sum_i L_{ig,r}^2\le Ce^{-\kappa_N r}(Z+K)\), increasing \(M\) before blocks to absorb \(Ce^{C_dg}\) counting observations. Take \(d_i=d_{i,0}+C(\sum_{g,r} e^{\kappa_1r}L_{ig,r}^2)^{1/2}\), \(0<2\kappa<\kappa_1<\kappa_N\). Cauchy--Schwarz in \(r\), \(g\le r\) and entropy duality prove \hyperref[eq:U3]{(U3)}. Increase \(C_+\) after \(M\) before \hyperref[eq:Z2]{(Z2)}. For \(C_Q(1+r)\) query letters choose rate \(\epsilon_Q C_Q<\kappa/2\) with \(\epsilon_Q C_Q M\) inside remaining length slack of Section~\ref{unit:geometry:5}.

\Needspace{3.3\baselineskip}
\subsection{Scalar to the next mark}\label{unit:stops:2}

For \hyperref[eq:K4]{(K4)} use actual gap \(g\) to the next mark or prescribed \hyperref[eq:B22]{(B22)} alternative. Include every descendant through \(g\) in \hyperref[eq:N15]{(N15)}. With \(\ell\) defaulting to \(R_i=R^*\),
\[
B_{ig}=U_{ig}(\ell),\quad E_{ig,r}=G_r(U_{ig}(r)-U_{ig}(r+1)),\quad
 U_{ig}(\rho_i)=B_{ig}+\sum_{r<R_i} E_{ig,r}.
\tag{U4}\label{eq:U4}\]
The reference needs only the stretch through arrival including incoming dart. Below \(N_g\), \(\ell>r\) for \(r<R_i\). Split \(G_r=\mathbf1_{S_i\le r}+\mathbf1_{F_i\le r<S_i}\), disjoint with identical \(z^{1+r}\), first test predictable. Above and at \(N_g\) retain the whole gate. With supremum over explicit spins at fixed redraw,
\[
|B_{ig}|\le C_\epsilon d^{-g}e^{\epsilon g},\quad
 T_{ig}^2=\sum_{r<R_i}e^{\kappa(g+r)}\sup|E_{ig,r}|^2,\quad
 \log E_\mu e^{c\sum_{i,g}T_{ig}^2}\le CZ.
\tag{U5}\label{eq:U5}\]
For \(r\ge\max(r_0,A(1+g)),\ A\ge A_0\) sufficiently large, both cuts extend well beyond the switch by \hyperref[eq:N3]{(N3)}. Then
\[
|U_{ig}(r)-U_{ig}(r+1)|\le C_\epsilon d^{-g}e^{\epsilon g}
 \sum_{y\in J_{ig}}|t_y(r)-t_y(r+1)|.
\tag{U6}\label{eq:U6}\]
Use chain through switch \(a\), earlier side children and block shells, \(O_B(1+g)\) shifts through \(g\), just root for bounded gaps. The difference at \(x\) equals \(t_a-p\) times the chain divided differences \(-c/[(1+c(1-v))(1+c(1-\hat v))]\) for original and substituted child values, \(c=\lambda_c\prod(1-t_{\rm side})\). By neutrality each and the chain derivative cost \(d^{-\alpha}<1\), complete transfers \(d^{-\alpha L}\). Recalculated chain changes thus cost a constant times the observation sum. Telescoping either product in \hyperref[eq:K4]{(K4)} loses one block by bounded derivatives, giving multiplier \(C_B'(1+g)d^{-\alpha((1-\omega)g-O_B(1))}\). Choose \([1-\alpha(1-\omega)]\log d<\epsilon\), also giving size at all caps by \hyperref[eq:K5]{(K5)}.

Bound \(E_\nu\sum T_{ig}^2\) by \(C(Z+K)\). High levels use \hyperref[eq:U6]{(U6)} and \(L_{ig,r}\) for \(\kappa(1+1/M)<\kappa_N\). Below \(N_g\), \hyperref[eq:N5]{(N5)} counts \(Ce^{b_-r}Z\) contributing rows. For \(r<A(1+g)\), squaring size gives gap exponent \(b_-A+2\epsilon-2\log d+\kappa(1+A)\) up to polynomials. Further \(r<r_0\) cost bounded multiples of \(Z\). For \(\rho_i<r/M_1\) the count improves to \(Ce^{b_-r/M_1}Z\). Summing to \(N_g\) gives exponent \(b_-M/M_1+2\epsilon-2\log d+\kappa(1+M)\).

Remaining rows \(I\) satisfy \(H_i\ge\rho_i\ge r/M_1\). For each ordinal shift (omit rows lacking it) and each of at most three nested comparisons, \hyperref[eq:N9w]{(N9w)} bounds expected squared observation differences scaled by \(d^{-2g}\) and summed over \(I\) by \(Ce^{-c_1r}d^{-2g}|I|+Ce^{-c_2r}K\), \(c_2=c_2(1/M_1)>0\). Indeed \(d^{-g}d^{-(l-|y|)}\le d^{-l}\) at terminal depth \(l\), allowing unit weight. Summation and Cauchy--Schwarz in \hyperref[eq:U6]{(U6)} cost \(C(1+g)^2e^{2\epsilon g}\). Hence require \(\kappa+(\kappa+2\epsilon)/A<\min(c_1-b_-,c_2)\). Take \(C_-\) before \(M>A\) using uniform \(c_1\), then \(M_1\), ensuring \(2b_-<c_1,\ b_-\max(A,M/M_1)<(\log d)/2\). Small \(\epsilon,\kappa\) make both exponents negative. Increase \(N_*\ge r_0\) after blocks. All polynomial factors are summable by strict slack, since \(g\le r\) in this last range. Entropy duality proves \hyperref[eq:U5]{(U5)}. Corrections use \hyperref[eq:N18]{(N18)} plus \(O(1+g)\) letters.

\Needspace{3.3\baselineskip}
\subsection{Uniform prices and concatenation}\label{unit:stops:3}

Index by span \(h\) (zero for directions), offset \(j\). Window protection uses the entire interval, giving bounded slot multiplicity. The length in \hyperref[eq:N17]{(N17)} is at most \(h+O(1)\). Use \hyperref[eq:U2]{(U2)} for \(R^*>C_1(1+h)\), direct arm queries otherwise at cost \(O(1+h)\). Only forecasts require \hyperref[eq:M3]{(M3)}. For small \hyperref[eq:W3]{(W3)} discount \(\epsilon'=b_0\) in \hyperref[eq:N17]{(N17)}, \(0<2\delta<\kappa'\) there, sum over slots to form
\[
\begin{aligned}W_{i,h,j}/C_0=\sum_\varrho\Big[& E_S\Big(|B_\varrho|+|J_\varrho|+
 \sum_{r<R_i}e^{\delta r}(|A_\varrho(r)|+|E_\varrho(r)|)\Big)
 \\ &+\mathbf1_{\rm empty\ real}+n_{\rm dummy}+b_i^*\Big].\end{aligned}
\]
Use \hyperref[eq:N16]{(N16)}--\hyperref[eq:N17]{(N17)} averaging promotion tables when applicable. This covers bounded slot factors, direct pins and radius-tilted changes by \hyperref[eq:Z8]{(Z8)},\hyperref[eq:Z2]{(Z2)}. Similarly sum \(d_i+(\sum_g T_{ig}^2)^{1/2}+b_i^*\) where applicable as \(d'_{i,h,j}\), using the same averages. Abbreviate the discounted square sum with weights \(e^{-\epsilon'h}\) by \(\sum_i(d'_i)^2\), leaving \(e^{\epsilon'h/2}\) per use with the word. Then
\[
Z+\mathcal Y+\sum_i(d'_i)^2\le C\mathcal E,\qquad
 \log E_\mu e^{c\mathcal E}\le C(Z+\mathcal Y).
\tag{U7}\label{eq:U7}\]
Indeed add the \hyperref[eq:N17]{(N17)} score to the left to define \(\mathcal E\). It dominates \hyperref[eq:M3]{(M3)} and directional tilted first powers of \(|E|\) by weighted Cauchy--Schwarz and \(|E|\le1\). Empty windows contribute \(CZ\sum_h(h+C)e^{-\epsilon'h/2}\) by \hyperref[eq:N3]{(N3)} with half discount. Empty directions have \(V_0=1\), dummies cost degree defects, and \hyperref[eq:Z2]{(Z2)} covers remaining extras. Apply H\"older to \hyperref[eq:U3]{(U3)},\hyperref[eq:U5]{(U5)},\hyperref[eq:N17]{(N17)} with normalized summable family weights (\(O(1+h)\) offsets) and Jensen to table averages since fixed-mask redraws have law \(\mu\).

Thus after small level, gap and radius tilts each preceding link costs \(Ce^{-c'g}(1+d'_i)\) by Cauchy--Schwarz against \hyperref[eq:U5]{(U5)} and \hyperref[eq:Z10]{(Z10)} with \(m\ge(1-\omega)g-C_B\). Positions translate injectively at fixed gaps. Remove excess factors before relaxing distinctness by \(1+x\le C_\xi e^{\xi x^2}\) and \hyperref[eq:U7]{(U7)}.

%% file: a-cover.tex
\section{Which terms survive the spin expansion?}\label{sec:cover}

\Needspace{3.3\baselineskip}
\subsection{Intervals and marks}\label{unit:cover:1}

Fix a placement of \hyperref[eq:W2]{(W2)} on a simple path \(v_0,\ldots,v_t\), shifting indices by one. Let \(B\) bound block, final piece and local spin displacements in \hyperref[eq:K1]{(K1)}--\hyperref[eq:K8]{(K8)}. Choose
\(D_0\ge B,\ D_c=D_0+1,\ B_{\rm buf}\ge B+D_c,\ g\ge6,\ g>4B_{\rm buf}+4\).
After all joins and obstacle enlargements of Section~\ref{sec:words}, pad each specified span \([f,l]\) to \([f-1,l+g-1]\), retaining unused sites. Check sentinels before clipping. Disjointness is exactly \(f'-l-1\ge g\).

Mark each \(D\) issuer, each \(O,P\) word or decorated wall at \(f\) (at \(f-1\) if prescribed), and each permanent position including the terminal. Stop \hyperref[eq:K4]{(K4)} from \(i\) at the next mark \(s_i\), hence by any later word's first issuance, though possibly inside its span. Use \hyperref[eq:N4]{(N4)}, \hyperref[eq:Z1]{(Z1)}, then \hyperref[eq:K10]{(K10)}, with one row per \(D,P\), two distinct roles per \(O\), joint side permutation at a common pivot and the same original forward trees for all \(d\) slots including dummies. Preassign Section~\ref{unit:levels:4.3} and Section~\ref{unit:shortening:1} tables throughout the graph. Index status uniforms by issuer, incoming dart, slot and ordered terminal occurrence, reusing common occurrences across evaluations. Simplicity and distinct simultaneous slots give independent draws given the cube. Shortening thresholds are independent also of spins and cube.

Absorb every maximal run of stopped scalars \(U\) as a \textbf{preceding stretch} into its next terminal word or wall, each link ending exactly at the next mark. Check internal gaps, retain all descriptions and marks and pad the filled hull once. This forbids precisely interruptions and outer gap violations. Free intervals must clear every padded permanent site. At walls join decorations and receiving boundaries across gaps shorter than \(g\) into slices. A slice clears other slices and free intervals, allowing its own obstacles but no obstacle intervening before the receiving mark. Idle permanent sites have unit weight and no stars. Extra \hyperref[eq:B22]{(B22)} windows can overlap and reach the terminal subject to their mark tests.

For a free interval of padded length \(m\), degree \(k\), continuation count \(l\), let \(G\) be the distance from first stretch issuer to terminal mark (zero without stretch). Then \(m-G\le l+(c_1+2g+4)k\). Indeed Section~\ref{unit:words:5.2} gives total constituent length at most \(l+(c_1+g+4)k\), intervening gaps lie within \(G\), and padding adds \(g\le gk\).

\Needspace{3.3\baselineskip}
\subsection{Declared sets}\label{unit:cover:2}

Before any numerical differences use common original labels, zero when absent. Short rows supply a main leg from issuer to heat-bath center and for remote derivatives the full second leg through the tested (pin, parent) edge, including new \hyperref[eq:Z1]{(Z1)} pins on their original routes. Local tests use the main leg. Empty trees give a pin and no short output, with correction \hyperref[eq:U7]{(U7)}.

Declare unions of the following constituents in fixed role, leg and prefix order, distinguishing physical and phase tags.

\begin{itemize}

\item Each short row declares physical radius-\(D_0\) balls along both supplied legs including issuer. Physical and auxiliary scalars demand and declare respectively \(z\) for \(D_z\) and \(q\) for \(\rho_q-1\). A matrix row declares only its output phase besides the balls. Its input derivative reads the cube.

\item Forecasts declare the issuer's closed star independently of slot. Unite all terminal rows of one word, adding for \(O,P\) the closed stars throughout the specified span, carried by its first role. Give each paid wall decoration its own such star union.

\item Each nonempty stretch declares a separate set, listing backbone sites from first issuer through receiving mark \(j\), then endpoints of simple offshoots of length at most \(D_0\) starting along neither path edge at these sites \textbf{except} \(j\). Assign all hits to the terminal's first carrier or receiving wall. Stretches, walls and forecasts demand nothing.

\end{itemize}

Condition on cube, inactive spins and redraw as in Section~\ref{unit:projection:4}. Active spins remain conditionally independent. True inactive pins use the redraw. Explicit transfer and shell arguments lie within block displacement of the routes, including parents and neighboring exceptions \(T_z\) of \hyperref[eq:K7]{(K7)}. A nonzero status derivative requires fractional probability, making both forced dart endpoints inactive. For \(U\), trace each block argument along the chain until its first side exit, necessarily before the stop with bounded remaining displacement. The bounded-gap formula can read the successor itself. Thus no offshoot at \(j\) is needed.

By \hyperref[eq:N2]{(N2)} paired ordinary centers are distinct and nonadjacent, with disjoint incident darts. A remote input has a parent in its interior, excluding a match to the partner's center or incident dart by the same separation. Each union therefore demands each tag at most once. Its multiplier omits the primary leaf, and \hyperref[eq:N2]{(N2)} protects a physical demand from remaining multiplier arguments and partner interior and pins, including an empty root, even if enlarged stars contain the tag.

A ball of radius \(r\) has size at most \(1+(d+1)\sum_{a<r}d^a\le3d^r\). Thus incidences cost linearly in paid spans, stretch and trajectory lengths plus row count, counting shared edges at most twice per row. An implicit interval has at most \(m\) stretch bases and \(m+2\) star centers, hence at most \(C_{\rm tag}m\) incidences for \(C_{\rm tag}=3(d+2)d^{D_0+1}\).

\Needspace{3.3\baselineskip}
\subsection{Arrow identity}\label{unit:cover:3}

Each scalar demand chooses one \textbf{different set} containing its tag, recording the first attaining constituent and prefix or shift. Count distinct sets separately even with identical contents. Incoming capacity is unlimited. Without a destination only the centered factor reads the tag by \hyperref[eq:K10]{(K10)} and \S 2. The original term averages to zero by conditional centering of \(D_z\) on active \(z\), or independence of \(\rho_q-1\).

Independently per tag use a fresh pair with moments
\[
E X^mY^n=c_{mn}=
 \begin{cases}
 1&m=0,\\
 0&m=1,\ n=0,\\
 (m+n-1)^{-m}&m\ge1,\ m+n\ge2 .
 \end{cases}
\tag{A20}\label{eq:A20}\]
Each containing set supplies \(X\) if demanding, otherwise \(Y\), once. The \(m\) demands have \((m+n-1)^m\) assignments for \(m>0\), exactly canceling the moment when covered. Hence summation and averaging yield the coverage indicator.

For \(\epsilon>0\) put \(r=e^{-\epsilon}, C_\epsilon=1+4(1+r)/(1-r)^2\). Take \(X=C_\epsilon e^{\mathrm i u}, Y=e^{\epsilon+\mathrm i v}\) on uniform roots of order \(2M+1\) in each angle with density
\[
1+2\sum_{n=1}^M r^n\cos(nv)
 +2\sum_{m=1}^M\sum_{n=0}^M c_{mn}C_\epsilon^{-m}r^n\cos(mu+nv).
\]
The Poisson kernel is at least \((1-r)/(1+r)\). The double sum including its factor two costs at most half this by geometric summation, as does the omitted tail \(2r^{M+1}/(1-r)\) for large \(M\). Grid orthogonality gives normalization and all required moments through \(M\), chosen above the declaration count. Using both infinite series on uniform circles gives all moments at once. Thus each assignment costs \(C_\epsilon\) per demand and arbitrarily small exponential loss per other incidence. Count assignments separately by Section~\ref{sec:geometry} \S\S 3--5 and \hyperref[eq:R12]{(R12)}.

Matrix rows match input to equal output \(q\) by the \hyperref[eq:K10]{(K10)} permutation without fixed points, signing each length-\(a\) cycle by \((-1)^{a-1}\) at its least output. Scalar hits consume no matrix capacity. Locally require distinct outputs within cycles and attach independent copies \(W_q^{\rm out}\) of the \hyperref[eq:K10]{(K10)} phase by physical dart, shared across all evaluations. For multiplicities \(n_q\), \(\prod_q E[(W_q^{\rm out})^{n_q}]=\mathbf1_{\{\forall q,\ n_q\le1\}}\). Hence before absolute values or squares enforce global output exclusion in \hyperref[eq:B20]{(B20)}--\hyperref[eq:B24]{(B24)}, even across required and optional cycles, separately per copy.

Before tying partners, outdegree one except at forecasts and walls gives one sink or cycle per weak component. Matrix cycles admit only scalar in-trees. By \S 2 same-word arrows can only hit the preceding stretch, always with one carrier, allowing loops but no exchange of roles.

\Needspace{3.3\baselineskip}
\subsection{Geometric filters}\label{unit:cover:4}

Use simple original prefixes through predictable \(H_i\) with \hyperref[eq:G1]{(G1)} displacement. They omit the predecessor, real pins lie outside the interior, and terminal copies of the issuer are fixed vacancies. Write \(n(A)\) for initial natural length. Any continuation leaves along neither path edge. Only successor slots can have positive run. For stop distance \(h=s_i-i\) both retained successor legs satisfy
\[
n(A)\le (1-\omega)h-4B_{\rm buf}-4+B+1\le h-D_c-2.
\]
Indeed \hyperref[eq:K4]{(K4)} gives no bounded-gap residual. Otherwise regular blocks follow the chain to the proposed boundary unless a last piece or shortening intervenes by then, adding at most \(B+1\) including the pin edge. At a switch neither leg can enter the removed subtree since forced evaluations use the same neutral substitution and the artificial shell has no status.

\textbf{Unshifted.} Pair arriving main leg with named ball prefix, forecast issuer or phase main leg. Matrix matches pair input leg with receiving main leg. Endpoints are within \(D_c\) by incidence, including the reversed final remote edge. For earlier and later prefixes \(E,L\) at \(i<j\) require \(n(E)+D_c+2\le j-i\). Different words give gap at least \(g+1\), and for a direction \(s_i\le j\). Splice at the first intersection along \(E\), or trim a shortest connector between ends from its last visit to \(E\) before first reaching \(L\). The simple splice cannot be natural. A natural splice would force \(L\) to start backwards or \(E\) to follow at least \(j-i-D_c\) natural steps.

\textbf{Shifted.} For star hits take actual backbone neighbor as base when immediate, otherwise star center with a possible one-edge offshoot, including chords. For stretch hits use the listed base. Require base \(k\notin[i,i+n(A)]\) for arriving main leg \(A\). Other spans exclude equality by gaps and consecutiveness. Later stars have \(k\ge s_i-1\) for directions and later stretches \(k\ge s_i\), so the run bound suffices. On one's own stretch \(k\le j\le i\), with equality impossible since \(j\) has no offshoot and the center differs from issuer. Splicing after the run with the offshoot at first intersection leaves a nonnatural edge since starts differ. Fixed shifts are injective, giving \hyperref[eq:G3]{(G3)}. These tests use only the named prefixes, surviving removal of extensions in \hyperref[eq:G4]{(G4)}. For loops multiply the total bound of \hyperref[eq:G3]{(G3)} by \(C d^{-|A|}\) from \hyperref[eq:G1]{(G1)} on the bounded endpoint ball to obtain \hyperref[eq:G7]{(G7)}.

\textbf{Ordinary scalar arrivals.} For either receiving leg in another word the issuer was tested in \hyperref[eq:Z1]{(Z1)}. Hence Section~\ref{unit:shortening:1.1} with \(2\delta\le\omega\) gives \(\delta t\le m+D_c+C_Z\) for arriving length \(m\) and receiving depth \(t\), proving \hyperref[eq:G9]{(G9)}, \(t\le S(m+K_9)\) with \(S=\lceil1/\delta\rceil,\ K_9=\lceil D_c+C_Z\rceil\). Shifts have depth zero.

Thus every assignment on genuine nonzero terms passes. By \S 3 we recover \hyperref[eq:K10]{(K10)} in expectation, including the empty placement. Carry the identical filters on whole coefficients through \hyperref[eq:U2]{(U2)}, \hyperref[eq:Z4]{(Z4)}, \hyperref[eq:B22]{(B22)} and Fourier expansions without testing individual summands for actual survival.

\Needspace{3.3\baselineskip}
\subsection{Predictability}\label{unit:cover:5}

For an isolated optional directional component of Section~\ref{unit:placement:3} without \hyperref[eq:Z4]{(Z4)} changes, \hyperref[eq:B22]{(B22)} signs share geometry and markers. Subtracting internal absence indicators selects exactly the next internal mark, leaving no finite stop at last issuer \(j\). Earlier stops still justify \S 4. For each prescribed final slot the tests use only descriptions, numerical positions, common tables and arrival through \(j\). Indeed unshifted inequalities need only the earlier run through later arrival. Shifted bases \(k\le j\) need no reading when \(k<i\), fail at equality and otherwise test the natural segment only through \(k\). Offshoot bases precede their receiving mark. Forecast stars, original labels, \(H_j\) and output conflicts need no departure.

Formal \(D\) coefficients include no external validity tests, which belong to placement deletions or \hyperref[eq:R15]{(R15)}. Thus \(1-d\mathbf1_{\{J_j=x\}}\) has a predictable multiplier for every slot before testing success, without future priorities or departures. This assertion excludes full-path errors. On completed paths Section~\ref{unit:packets:4} checks both forward windows through prefix length plus \(D_c+2\), or path end. Outside them the unshifted inequality is automatic. For shifts reject a visit to the base during the initial run including time zero. Simplicity identifies positions without distant order tests.

%% file: a-ties.tex
\section{Rejoining ordinary roles}\label{sec:ties}

Before ties, absorb preceding stretches into carriers or walls. Each weak arrow component ends at one cycle, forecast or external argument, since following outgoing arrows gives the same outcome across each edge. Determinant rows point only along matches.

\Needspace{3.3\baselineskip}
\subsection{Distinct names}\label{unit:ties:1}

By Section~\ref{sec:words} \hyperref[eq:W2]{(W2)} name each designated ordinary row by word description, translate, role and copy, independently of incoming links, forecasts and arrows. Names are distinct by disjoint spans. The involution \(J\) pairs both \(O\) roles within their copy even at \(u=v\), and identical \(P\) roles across copies (\S 3), retaining marked types. Directions and walls have none.

Suppose selections closed under \(J\) cost at most products of nonnegative component weights. Take \(\mathcal E\ge1,\ 0<a\le1/2,\ C_*=e^{5/2}\). Class 1 components with arbitrary names have total \(\le a\mathcal E\) including \(C_*\) per name. Remaining components carry one name (class 2, total vector \(\|g\|_2\le a\sqrt{\mathcal E}\)) or two (class 3, total matrix \(K\) including both orientations), with
\[
K_{i,Ji}=0,\qquad \|K\|_{2\to2}\le a,\qquad
 \|K\|_{\rm HS}\le a\sqrt{\mathcal E}.
\tag{M1}\label{eq:M1}\]
Unordered selections without repeated occurrences, completing also \(h\) prescribed distinct names, have total at most
\[
C_*^h\exp(4a\mathcal E).
\tag{M2}\label{eq:M2}\]
Groups confined to classes 2--3 are paths or cycles by their degrees. Orient and root, then relax restrictions. Paths with \(l\) intermediate vertices cost \(g^\top J(KJ)^lg\le a^{l+2}\mathcal E\). Cycles cost \({\rm tr}((KJ)^l)\), zero for \(l=1\), otherwise \(\le a^l\mathcal E\) by two Hilbert--Schmidt bounds and remaining operator bounds. Divide by the factorial of group count before dropping distinctness. Both series exponentiate to at most \(e^{4a^2\mathcal E}\).

Fix class 1 and prescribed names together as a distinct set \(S\). Put \(D=\sum_{l\ge0}J(KJ)^l,\ u=Dg\). Paths from \(S\) end at class 2 or back in \(S\), including direct ties. Orient the latter from earlier endpoints, leaving later ones vacant. Hence cost is at most
\(\prod_{i\in S}(1+u_i+\sum_{j\in S}D_{ij})\le e^{\sqrt{|S|}\|u\|_2+|S|\|D\|}\le C_*^{|S|}e^{2a^2\mathcal E}\)
since \(\|D\|\le2\). Now sum unordered class 1 with name charges, costing \(e^{a\mathcal E}\) besides \(C_*^h\). Use \(a+6a^2\le4a\).

\Needspace{3.3\baselineskip}
\subsection{Component prices}\label{unit:ties:2}

At degree \(k\ge1\), continuation length \(l\), span \(h\le Ck+l\), include activity \(t^k\), \(0<t\le1\). Allocate square roots of word prices including activity to both \(O\) roles, full prices to \(P\) per copy. Cauchy--Schwarz on description count and summed price in \hyperref[eq:W3]{(W3)} bounds either role sum by \(C_\epsilon^kt^{k/2}e^{\epsilon l}\theta^{l/2}\). Require \(\epsilon+R_s<\frac12\log(1/\theta)\) where \(R_s\) totals extra rates on \(l\), including span counting, tags, support, markers, forecast discount compensation, polynomials and \(\sqrt{w_L}\) below. The \(Ck\) portion costs constants per degree. The sum tends to zero with \(t\).

After common costs (Section~\ref{unit:combination:1}), each preceding stopped link pays also \(Ce^{-cg}\) in gap \(g\ge1\) by Section~\ref{sec:stops} \hyperref[eq:U5]{(U5)} with level Cauchy--Schwarz and Section~\ref{sec:shortening} \hyperref[eq:Z10]{(Z10)} with \(|P_g|\ge(1-\omega)g-C_B\). Terminal mark, gaps and descriptions determine all translates backwards. Retain a small tilt on enlarged span (sum of spans, gaps and bounded buffers per link). Gap summation costs constants per positive-degree link, giving a geometric string sum with empty term one.

\Needspace{3.3\baselineskip}
\subsubsection{Forecasts}\label{unit:ties:2.1}

Short labels use \(Ce^{\epsilon_m m}d^{-m}\) per mode on complete arm unions under Section~\ref{unit:geometry:5}. Terminal forecasts use common \(W_{i,h,j}\) indexed by pivot, original span and offset, directions taking \(h=j=0\). For small \(\epsilon'>0\),
\[
Z+\sum_{i,h,j}e^{-\epsilon'h}W_{i,h,j}^2\le C\mathcal E.
\tag{M3}\label{eq:M3}\]
Use the score of Section~\ref{unit:stops:3} with integrated moment \hyperref[eq:U7]{(U7)}. Given span and offset, \hyperref[eq:N2]{(N2)} fixes protection with bounded slot versions. In \hyperref[eq:N16]{(N16)} Cauchy--Schwarz with \(2\delta<\kappa'\), \(|E_i(r)|\le1\) bounds squared absolute level sums tilted by \(e^{\delta r}\) by \(C[B^2+J^2+\sum_{r<R_i}e^{\kappa'r}(|A_i(r)|^2+|E_i(r)|)]\). Apply \hyperref[eq:N17]{(N17)} with span discount also on first powers, \hyperref[eq:N3]{(N3)} and degree defect for missing data, \hyperref[eq:Z8]{(Z8)} on empty trajectory and \hyperref[eq:Z2]{(Z2)} for changes bounded by \(Cb_i^*\) uniformly in partners.

\Needspace{3.3\baselineskip}
\subsubsection{Classification and summation}\label{unit:ties:2.2}

For named cyclic components use class 1 with at least three cycle vertices or any off-cycle name by Section~\ref{unit:geometry:4} including \hyperref[eq:G9]{(G9)}. Otherwise apply \hyperref[eq:G11]{(G11)} for one or two names. By Section~\ref{sec:cover} \S\S 2--3 both \(O\) roles and multiplier share one declaration. Scalar demands hit different sets, and own-stretch hits all use one carrier, precluding mutual arrows. Direct matrix matching between roles is forbidden and copies have no cross arrows. Thus retain \(K_{i,Ji}=0\) even when relaxing constraints. Entrywise decrease preserves norm bounds by positivity applied to vector moduli. For fixed descriptions, roles and shifts reindex pivots injectively into names and extend by zero. Sum individual norms after Schur by triangle inequality. Section~\ref{unit:geometry:5} uses enlarged spans and every row pays positive activity power, giving arbitrary smallness even with class 1 charges.

A hit forecast is class 1. Distinguish one arriving child of length \(r\) at fixed target shift. Its mass \(b_i\) has supremum \(Cd^{-\gamma r}\) and sum \(C(1+r)^CZ\) by \hyperref[eq:G1]{(G1)}, \hyperref[eq:G3]{(G3)}. By \hyperref[eq:M3]{(M3)} and Cauchy--Schwarz over translates,
\(\sum_i W_{i,h,j}b_i\le Ce^{\epsilon'h/2}\mathcal E d^{-cr}\).
Strip descendants and other trees by \hyperref[eq:G4]{(G4)}, counting children factorially with one extra polynomial for the distinguished choice. Unhit ordinary forecasts give class 2 directly by \hyperref[eq:M3]{(M3)}. Unhit directions and nameless cycles use the separate directional sum. At fixed external arguments incoming trees cost arbitrarily small \(\eta\) each by \hyperref[eq:G4]{(G4)} including name charges. Summing unordered trees with class 1 at \(h\) arguments costs \(e^{\eta h}\), including empty choice.

\Needspace{3.3\baselineskip}
\subsection{Priority words}\label{unit:ties:3}

Drop priority-dependent survival and exterior damping before conditioning on the bare path and independent data. Fix disjoint obstacle priorities or remove at supremum cost. Split the whole monomial into mean and centered parts once per departure (Section~\ref{unit:pivots:4}). Write \(\sum_L c_L\chi_L\) by chronological list \(L\) of free marked descriptions and translates alone. The product \(\chi_L\) of normalized centered functions on marked times \(T(L)\) has modulus at most one, normalization in prices. Coefficients include remaining placements independently of these draws. Distinct time supports are orthogonal by integrating a departure in their symmetric difference.

For fixed \(T\), disjoint spans partition it into consecutive nonempty groups in \(\le2^{|T|}\) ways. Only inputs mark, so \(|T|\le Ck\) at total marked degree \(k\). First mark fixes each specified translate. For \(b\le k\) groups and total continuation \(l\), degree allocations cost \(2^k\), continuation allocations at most \(e^{\epsilon l/2}(1-e^{-\epsilon/2})^{-b}\) by geometric summation. \hyperref[eq:W3]{(W3)} at \(\epsilon/2\) thus bounds list count by \(C_\epsilon^{1+k}e^{\epsilon l}\). Taking \(w_L=D_\epsilon^ke^{2\epsilon l}\) with large \(D_\epsilon\) gives \(\sup_T\sum_{L:T(L)=T}w_L^{-1}\le2\) by summing both geometric series including the empty list separately. Weighted Cauchy--Schwarz within each support yields
\[
E_{\rm priority}\Big|\sum_L c_L\chi_L\Big|^2
 \le 2\sum_L w_L |c_L|^2.
\tag{M4}\label{eq:M4}\]
Apply signed directional and fixed-position change estimates (Section~\ref{unit:combination:3.1}) before positive bounds in both copies. Include \(\sqrt{w_L}\) per copy, factoring over words within \S 2 allowances. Cross-copy marked ties recover the common list uniquely in chronological order. Histories vary separately. Geometric tests apply pointwise on shared hidden data. Thus \hyperref[eq:M2]{(M2)} applies with within-copy ordinary pairs and these marked ties.

%% file: a-placement.tex
\section{Placement with exclusion intervals}\label{sec:placement}

\Needspace{3.3\baselineskip}
\subsection{Individual conflicts}\label{unit:placement:1}

Each occurrence \(C\) in a finite list \(\mathcal O\) has nonempty finite support \(S_C\). Symmetric conflicts imply intersecting supports. For any site set \(X\), delete any sublist whose members each meet \(X\). Let \(Z\) sum products of complex weights \(a_C\) over conflict-free subsets remaining, including the empty product. For \(\eta>0\) set \(v_C=e^{\eta|S_C|}w_C,\ w_C\ge|a_C|\), \(q_i=\sum_{C:i\in S_C}v_C,\ Q=\sum_i q_i^2,\ \delta=\min(1/8,\eta/4)\), using the full list. Then
\[
|Z|\le\exp\left(\Re\sum_{\mathcal O}a_C+C_\eta Q+\eta|X|\right),
 \qquad C_\eta=4+2/\delta .
\tag{B20}\label{eq:B20}\]
Exceptional items meeting sites with \(q_i>\delta\) have total \(v\)-weight at most \(Q/\delta\). On the complement with loads \(q_i^0\le\delta\), every sublist \(A\) has nonzero sum \(Z_0(A)\) and \(r_C=Z_0(A)/Z_0(A\setminus\{C\})-1\) satisfies \(|r_C|\le v_C\) for \(C\in A\). Induct from the empty list. Selecting \(C\) removes its neighbors successively from the smaller list, dividing by factors \(1+r_{C'}\) whose logarithms cost at most \(2v_{C'}\). Hence \(r_C=a_C e^b,\ |b|\le2s_C=2\sum_{i\in S_C}q_i^0\le2\delta|S_C|\), proving both claims since \(v_C\le\delta\). Now \(|\log(1+r_C)-a_C|\le2v_C^2+2v_Cs_C\le4v_Cs_C\). Telescoping costs at most \(4\sum_i(q_i^0)^2\).

Fix the selected exceptional items \(B\). Restoring the full linear sum costs at most \(Q/\delta+\delta(|X|+\sum_{C\in B}|S_C|)\), since excluded complementary items meet those sites. Absorb support prices into \(v_C\) for \(B\). Summing over exceptional subsets costs at most \(e^{Q/\delta}\), proving \hyperref[eq:B20]{(B20)}.

\Needspace{3.3\baselineskip}
\subsection{Numerical markers}\label{unit:placement:2}

Suppose on the unit polydisk polynomial weights satisfy \(|a_C(s)|\le w_C\) and \(|a_C(s)-a_C(0)|\le w_C\sum_{i\in S_C}\min(1,\alpha D_i^*)\), with \(\alpha>0,\ D_i^*\ge0\). If placement products have degree at most \(D\) per variable, then for \(b_i=\max(1,\alpha D_i^*)\)
\[
\log|Z(b)|\le\Re\sum_{\mathcal O}a_C(0)+(C_\eta+1)Q+
 \eta|X|+(1+D)\alpha^2\sum_i(D_i^*)^2 .
\tag{B21}\label{eq:B21}\]
Indeed the linear variation in \hyperref[eq:B20]{(B20)} costs \(\alpha\sum_i q_iD_i^*\le Q+\alpha^2\sum_i(D_i^*)^2\). Maximum modulus on successive reciprocal polynomials adds \(D\sum_i\log b_i\le D\alpha^2\sum_i(D_i^*)^2\). Take \(D_i^*=0\) off issuing times. Mark each numerical error by \(s_i/b_i\) at issuance, independently of cost \(z\). Its scale becomes \(\alpha^{-1}\min(1,\alpha D_i^*)\). Each marked alternative vanishes at zero and retains one minimum for variation. Only issuances count toward degree.

\Needspace{3.3\baselineskip}
\subsection{First marks}\label{unit:placement:3}

\Needspace{3.3\baselineskip}
\subsubsection{Absence tests}\label{unit:placement:3.1}

Use Section~\ref{sec:cover} with filters imposed on genuine terms before expansion and retained on the common list. Keep \hyperref[eq:A20]{(A20)} local. Averaging \(W_q^{\rm out}\) first enforces distinct physical matrix outputs per copy, leaving scalar tags unrestricted. For a short directional row at \(i\), let \(A_i(h)\) test absence of selected or wall marks in \((i,i+h]\), \(n_i\) the remaining horizon and \(g_*\) the next mark distance, possibly infinite. Since the bracket selects \(g_*=h\),
\[
K_\Gamma(g_*)=K_\Gamma(\infty)+\sum_{h=1}^{n_i}
 \Delta_\Gamma(h)[A_i(h-1)-A_i(h)].
\tag{B22}\label{eq:B22}\]
Use both arms in \(\Gamma\) including new pins, setting missing labels to zero. Keep \(\Delta_\Gamma(h)=K_\Gamma(h)-K_\Gamma(\infty)\) whole through \hyperref[eq:U2]{(U2)} and \(D_O\) with Section~\ref{unit:shortening:2.1} conventions, without actual-stop survival tests. Both signs charge the full window, allowed to reach the terminal despite span sentinels. Preceding scalar links use their prescribed consecutive gaps directly.

\Needspace{3.3\baselineskip}
\subsubsection{Optional components}\label{unit:placement:3.2}

Take weak components of chosen arrows before tying ordinary partners, assigning stretch hits to carriers. Optional components are directional cycles with incoming trees and unhit directional forecasts (unhit even on their stretches). Neither type may contain walls, ordinary roles, priority marks, ordinary-partner emissions or explicit \hyperref[eq:Z4]{(Z4)} changes, including on preceding links. All others are required, fixing \(O_*\).

List each optional history, translate, slot, route, contact, sign and numerical choice separately, using all formal \hyperref[eq:W2]{(W2)} directions with dummy slots and predictable caps. Check internally disjoint padded spans, exact stretch gaps, unique issuances and identifiers, absence tests, prescribed receivers and first witnesses, filters and signed matrix permutations with distinct outputs. Allow own-stretch hits. Ignore external obstacles and future validity.

Write \(P,M,F,I,E\) for original padded times, marks, forbidden times, whole windows and physical output darts respectively. Use \(S=(P\cup I)\sqcup E\). A conflict occurs exactly when one of \(P\cap P',F\cap M',F'\cap M,E\cap E'\) is nonempty. Windows may overlap. Pad \([f,l]\) to \([f-1,l+g-1]\), filling each preceding stretch through its receiving boundary and counting ordinary spans once. Pads meet across fewer than \(g\) unused positions. Delete actual conflicts with compatible required records and permanent obstacle or wall violations. These meet \(X=X_\Pi\cup\bigcup_{\rm required}S_C\), since forbidden stars meet permanent obstacles and fixed margins give \(|X_\Pi|\le C(1+R^{\rm obs})\) by Section~\ref{unit:words:1}.

Splitting a decorated placement leaves compatible items since no chosen arrow crosses components. Conversely merge by disjoint span order. Exact gaps recover histories by Section~\ref{unit:words:5.1}, filled stretches enforce consecutiveness and pair tests preserve all absences. Each declared receiver keeps its internal ordering independently of other receivers by \hyperref[eq:A20]{(A20)}. Distinct outputs preserve disjoint permutation cycles and their signs. This recovers each term once with multiplicative weights conditional on the common sample, before cost extraction, including the empty selection. Overlapping supports alone never force deletion.

\Needspace{3.3\baselineskip}
\subsubsection{Linear cancellation}\label{unit:placement:3.3}

In the restored unrestricted linear sum reverse the first finite query sign whose endpoint misses internal marks. Both tests pass unless an earlier mark excludes both signs. Reversal preserves labels, levels, markers and cost. Thus only positive finite queries at first later internal marks survive beside infinite references, with their separate powers of \(z\). The last issuer has only the reference.

\Needspace{3.3\baselineskip}
\subsubsection{Prices of changes}\label{unit:placement:3.4}

Each changed row or link \(a\) reads all eligible roles \(G_a\) of \hyperref[eq:Z1]{(Z1)}, respecting own-word exclusions. Let \(A_a\) be the smaller of the two bounds \hyperref[eq:Z6]{(Z6)},\hyperref[eq:Z10]{(Z10)} using partner-independent \(b_i^*\), and \(S_a=\sum_{o\in G_a}L_{ao}\) sum the witness prices of Section~\ref{unit:shortening:3}. Then \(|R_a|\le\min(A_a,S_a)=\sum_o p_{ao}\) for change \(R_a\), where \(p_{ao}=L_{ao}\min(1,A_a/S_a)\), zero at \(S_a=0\). Distributing this positive product chooses one paying role per change before grouping. An empty target list gives zero, an empty product one. Chosen edges determine groups uniquely once roles are kept with their owners. Restricting to their roles can only increase retained prices. Instead sum all maps at fixed \(O_*\) before summing positions, using \hyperref[eq:Z9]{(Z9)},\hyperref[eq:Z11]{(Z11)} on a distinguished change and \(A_a\) elsewhere. This counts even repeated targets without tree multiplicity.

\Needspace{3.3\baselineskip}
\subsection{Lengths and positive sums}\label{unit:placement:4}

By \hyperref[eq:Z6]{(Z6)},\hyperref[eq:Z10]{(Z10)},\hyperref[eq:U1]{(U1)},\hyperref[eq:U3]{(U3)}, finite differences use \(m=|\Gamma\cup P_h|\ge\max(m_0,(1-\omega)h-C_B)\), \(m_0=|\Gamma|\). Splitting off \(e^{-(\epsilon'-\epsilon)m}\) for \(0<2\epsilon<\epsilon'<\log d\) gives some \(c>0\) with
\[
d^{-m}e^{\epsilon m}\le C d^{-m_0}e^{\epsilon'm_0-ch}.
\tag{B23}\label{eq:B23}\]
Both signs retain exponential decay after small cost and support tilts. Cover time supports by intervals about issuers \(j\) of radii \(b_{C,j}\) from spans, stretches and windows. For small \(\eta'>0\) put \(p_j=\sum_{C\text{ issuing at }j}v_C e^{\eta'b_{C,j}}\), affordable by \hyperref[eq:W3]{(W3)},\hyperref[eq:U5]{(U5)},\hyperref[eq:B23]{(B23)}. Summing over centers then applying the triangle inequality to translates gives
\[
q_i\le\sum_j e^{-\eta'|i-j|}p_j\quad(i\text{ a time}),\qquad
 Q_{\rm time}\le\left(\sum_{n\in\mathbb Z}e^{-\eta'|n|}\right)^2\sum_jp_j^2 .
\tag{B24}\label{eq:B24}\]
For \(Q_{\rm dart}\) distinguish the unique incoming matrix match to each output. Its two distinct rows share the physical dart even for remote tests. At fixed shape, targets and lengths \hyperref[eq:G8a]{(G8a)} bounds squared nominal loads by \(C^k d^{-\gamma M/6}Z(P)\) for \(k\) rows of total length \(M\). Absorb \(k\) choices and \(e^{\eta k}\) into \(C^k\), then sum norms by Section~\ref{unit:geometry:5} for \hyperref[eq:B27]{(B27)}. Unhit forecasts contribute no darts.

%% file: a-combination.tex
\section{Summing and truncating the expansion}\label{sec:combination}

Fix \hyperref[eq:V8]{(V8)}, \(t\ge1,T\ge0\). Draw independent uniform slots \(J_j\) from time zero, with bare success \(\mathcal S\) meaning no missing slot or repeat, and independent priority experiments \(\pi\) of Section~\ref{unit:interpolation:1}. Live words survive earlier deletions too and retain raw mass \((d!\,d)^{-t}\). Independently sample \(y\) comprising Gibbs spins, cube and phases \hyperref[eq:K10]{(K10)}, status and retention tables, conditional redraw, tags \hyperref[eq:A20]{(A20)}, thresholds \hyperref[eq:Z1]{(Z1)} and uniform permutations of unchosen ranks. Use the prescribed conditional laws, so operating spins given the cube retain Gibbs law. Preassign tables for all potential continuations, sharing each label and drawing separate statuses given the cube for distinct prescribed copies, directions indexed by pivot and slot. Average auxiliary output phases and \hyperref[eq:Z12]{(Z12)} trials out first.

On a simple path \(P\) sum \hyperref[eq:W2]{(W2)} over all degrees with \(u=(\zeta,x,w)\), decorations, centered factors and joint relabelings at unmarked rows, keeping true slots at marked rows. Use \hyperref[eq:K10]{(K10)} for both roles of each \(O\), one per \(P\) word (together the list \(O_*\)), and one per \(D\). Use Section~\ref{sec:cover} with distinct physical outputs, links stopped at their next mark and \hyperref[eq:B22]{(B22)} on short directions. Hold declarations and filters fixed, using zero at absent labels. Add to each original answer its explicit change \hyperref[eq:Z4]{(Z4)} with parameter \(v\), taking the change of a finite difference as a whole. Only changes read ordinary partners. Never test survival of an original term after shortening. Split originals by \hyperref[eq:U2]{(U2)}, \hyperref[eq:U4]{(U4)}, \hyperref[eq:N16]{(N16)}, including short-window conventions.

Weight by \(z^{\rm cost}\). Count each degree, continuation step including retraversals, row, paid padded position including filled gaps and wall additions, and each distinct trajectory edge per row including remote and artificial routes. Add \(1+h\) on either finite sign, \(1+r\) per level correction, \(1+\rho_i\) per change and \(N_g\) per initial \hyperref[eq:U2]{(U2)} query or the short window length. Untouched walls and static table heights are free.

Call this sum \(F\), zero on bare failure. Condition \(M_Tc_*UF\) on raw letters to obtain \(\Phi\), using Section~\ref{unit:pivots:4}. It is polynomial in \(u,z\), holomorphic on the fixed tube \(\mathcal D\) of \hyperref[eq:Z5]{(Z5)}. For some \(\rho,\nu>0\),
\[
\begin{aligned}
 \Phi(u,1,1)&=M_Tc_*U\mathcal C(u)\quad\text{on live words},\\
 \sup_{\|u\|_\infty\le\rho,\ |z|\le e^\nu,\ v\in\mathcal D}
 \|\Phi\|_{2,\mathrm{live}}&\le C(2n+2)^C e^{CT}.
 \end{aligned}
\tag{B25}\label{eq:B25}\]
Indeed telescope numerical corrections and select first marks by \hyperref[eq:B22]{(B22)} before applying \hyperref[eq:A20]{(A20)}, genuine filters, \hyperref[eq:K10]{(K10)} and \hyperref[eq:W2]{(W2)} in expectation, recovering \hyperref[eq:V2]{(V2)} with the same conditioning. Use \hyperref[eq:V8]{(V8)} directly at zero horizon.

\Needspace{3.3\baselineskip}
\subsection{Common envelopes}\label{unit:combination:1}

By Section~\ref{unit:words:1} the permanent count satisfies \(|\Pi|\le C(1+R^{\rm obs})\), counting departures admitting failure within two steps. Testing greedily at least two steps apart gives \(E\mathbf1_{\mathcal S}e^{aR^{\rm obs}}\le C\) for small \(a>0\), since each complete test risks failure with probability at least \(d^{-2}\) and covers at most two counted departures. Take \(\mathcal E_0\) from \hyperref[eq:U7]{(U7)},\hyperref[eq:M3]{(M3)}, averaging separate scores if needed by convexity. It includes \(Z+\mathcal Y\), directional and discounted window squares and tilted directional first powers \hyperref[eq:N17]{(N17)}. Put \(\mathcal E=\mathcal E_0+C_0(1+R^{\rm obs})\), \(I=\mathbf1_{\mathcal S}M_T\). Since \(E_y e^{c_U\mathcal E_0}\le e^{C_U(Z+\mathcal Y)}\) and \(\mathcal Y\le T\) on the mask, conditional Jensen and H\"older with \hyperref[eq:Q1]{(Q1)} give
\[
E_{P,y} I e^{c_0\mathcal E}\le C(2n+2)^Ce^{CT},\qquad
 c_0=\tfrac13\min\{c_U\min(1,c_Q/C_U),a/C_0\}.
\tag{B26}\label{eq:B26}\]

\Needspace{3.3\baselineskip}
\subsubsection{Prices}\label{unit:combination:1.1}

Use actual contact components before ties. Optional components are pure directional cycles with trees and unhit directional forecasts, excluding every explicit change even on absorbed links. Mark numerically their \(C^{\rm lo},C^{\rm hi}_r\) in \hyperref[eq:U2]{(U2)} and link errors \hyperref[eq:U4]{(U4)}. Only for \(r<\min(N_g,R_i)\), split the latter gate as \(\mathbf1_{S_i\le r}+\mathbf1_{F_i\le r<S_i}\), since \(S_i=\min(R_i,H_i),\ell_{ig}>r\). Keep \(z^{1+r}\) on both but mark only the second. Disjointness preserves \hyperref[eq:U5]{(U5)}. The unmarked part sums to \(O(e^{-cg})\) by \hyperref[eq:K5]{(K5)} over \(O(1+g)\) levels. Forecasts retain \(W_i\).

Allow small cost and support rates \(\nu,\eta\) and \hyperref[eq:A20]{(A20)} footprint prices. Remove required excess factors \(1+d'_i\) once before relaxing distinctness using \(1+x\le C_\lambda e^{\lambda x^2}\), reversing window discounts on spans. Multiplicity at most two costs \(e^{C\lambda\mathcal E}\) and constants per row. By \hyperref[eq:U1]{(U1)}--\hyperref[eq:U3]{(U3)},\hyperref[eq:Z10]{(Z10)},\hyperref[eq:B23]{(B23)} short rows then cost \(C_\epsilon d^{-m_0}e^{\epsilon m_0}\) on the full union, retaining \(e^{-ch}\) for either finite sign by pricing \(|\Gamma\cup P_h|\) first. Links cost \(Ce^{-cg}\) by \hyperref[eq:U5]{(U5)}, since
\(\sum_r e^{\nu(1+r)}|E_{ig,r}|\le C e^{-\kappa g/2}T_{ig}\)
by Cauchy--Schwarz for \(2\nu<\kappa\), and by \hyperref[eq:Z10]{(Z10)} with \(|P_g|\ge(1-\omega)g-C\) for changes. Static links retain \(C_\epsilon d^{-g}e^{\epsilon g}\). Gaps sum geometrically and determine translates from the endpoint, with filled length bounded by total gaps plus paid spans. By \hyperref[eq:W3]{(W3)} and Section~\ref{unit:ties:2} the price per role summed at degree \(k\), continuation length \(l\), is at most \(C_\epsilon^k\rho^{k/2}e^{\epsilon l}\theta^{l/2}\), splitting ordinary pairs by square roots. This absorbs small span tilts.

\Needspace{3.3\baselineskip}
\subsection{Optional choices}\label{unit:combination:2}

Fix \(P,y\) on bare success. Use the unrestricted list of Section~\ref{unit:placement:3.2} with own spans, internal tests and closed arrows, no external or future-validity tests. Support \(S_C\) includes padded spans, filled stretches, query windows and physical output darts. Keep separate signed and numerical alternatives.

Multiply marked factors by \(s_i/b_i\), \(b_i=\max(1,\alpha D_i^*)\), where \(D_i^*=C d'_i\), \(\sum_i(D_i^*)^2\le C_D\mathcal E\). At fixed issuing data \hyperref[eq:U3]{(U3)},\hyperref[eq:U5]{(U5)} bound marked prices by \(\sum_a p_a\le D_i^*H\) with \(H\) the \S 1.1 trajectory or gap price including cost tilt. Use \(w_a=p_a/(\alpha D_i^*)\), zero at zero. Then \(\sum_a w_a\le H/\alpha\) and \(p_a/b_i=w_a\min(1,\alpha D_i^*)\). Form \(w_C\) by products with unmarked prices, allowing \(d\) per \hyperref[eq:K9]{(K9)} multiplier. Restoring any one minimum proves the difference hypothesis of \hyperref[eq:B21]{(B21)}, since marked entries vanish at zero. Compatible sets issue at most once per time. For fixed small \(\eta,\alpha>0\), any \(\xi>0\) and sufficiently small \(\rho\),
\[
v_C=e^{\eta|S_C|}w_C,\quad q_i=\sum_{C:i\in S_C}v_C,\quad
 Q=\sum_{i\ {\rm time}}q_i^2+\sum_{e\ {\rm dart}}q_e^2\le\xi\mathcal E.
\tag{B27}\label{eq:B27}\]
Indeed at degree \(k\), total trajectory length \(M\), \hyperref[eq:G5]{(G5)} bounds the cyclic carrier load in Euclidean norm by \(C^k d^{-cM}\sqrt Z\) at fixed data. Shift for links and extend to windows by \hyperref[eq:B24]{(B24)}. For darts \hyperref[eq:G8a]{(G8a)} gives the same gain using input and output at different rows of a match. Sum by Section~\ref{unit:geometry:5}, ordering distinct children before relaxation so \(q!\) pays receiving offsets via \(a^q/q!\le\epsilon^{-q}e^{\epsilon a}\). Thus the cyclic norm costs \((C_{\eta,\alpha}\rho)^k\sqrt Z\). Unhit forecasts cost the same with \(\|W\|_2\) replacing \(\sqrt Z\) by summing strings at fixed terminal. Sum over \(k\ge1\) by \hyperref[eq:M3]{(M3)}.

\Needspace{3.3\baselineskip}
\subsubsection{The linear sum}\label{unit:combination:2.1}

In \(Z_1=\sum_C a_C(0)\) of \hyperref[eq:B21]{(B21)} restore even permanently forbidden entries, also with no required records. Keep the infinite reference. In \hyperref[eq:B22]{(B22)} signs cancel at identical costs before the first later internal mark. Only the positive difference there survives. Without such a mark all finite terms cancel. By \hyperref[eq:N17]{(N17)} and the string bound, terminal two-sided corrections cost \(C\rho\sum_{j,x,r}e^{\delta r}|E_{jx}(r)|\le C'\rho\mathcal E\) for small \(\delta\). Thus \(|Z_1-\sum_j L_j|\le\varepsilon_1\mathcal E\) on shrinking \(\rho\), grouping the remainder by last issuance \(j\).

\Needspace{3.3\baselineskip}
\subsubsection{Conditional means}\label{unit:combination:2.2}

Extract \(L_j=\sum_x(1-d\mathbf1_{J_j=x})l_{jx}\) by \hyperref[eq:K9]{(K9)}. At prescribed slot \(x\), \(l_{jx}\) depends only on \(y,t\) and arrivals through \(j\). Indeed formal directional margins test no future departures. The last issuer cannot be a link and uses the unswitched predictable reference or \hyperref[eq:N16]{(N16)} without two-sided corrections, declaring the entire forecast star. Earlier switches and links including low unmarked gates read only through arrival at their marks. Internal contacts are known then by Section~\ref{unit:cover:5}, with no offshoot at the last mark.

Keep all slots including dummies and failing choices, zeroing increments only after failure. On every bare success each surviving entry occurs in the full load at \(j\), hence
\[
B_j=d\sum_x|l_{jx}|\le d q_j,\qquad V=\sum_j B_j^2\le d^2\xi\mathcal E.
\tag{B28}\label{eq:B28}\]
With \(L_0^*=\Re\sum_j L_j\), conditional uniformity gives mean zero and \(|\Re L_j|\le B_j\). Iterating Hoeffding yields \(E e^{2pL_0^*-2p^2V}\le1\) on all draws for each \(p>0\). Cauchy--Schwarz against the masked factor and \hyperref[eq:B26]{(B26)} give, for \(2p^2d^2\xi+2\xi_0\le c_0\),
\[
E I e^{pL_0^*+\xi_0\mathcal E}\le(E I e^{2p^2V+2\xi_0\mathcal E})^{1/2}
 \le C(2n+2)^Ce^{CT}.
\tag{B29}\label{eq:B29}\]

\Needspace{3.3\baselineskip}
\subsection{Required choices and priority square}\label{unit:combination:3}

For any set \(X\) of times and darts delete any sublist whose entries each meet \(X\). At \(s=b\) the signed sum over compatible surviving subsets, including the empty product, satisfies by \hyperref[eq:B21]{(B21)},\hyperref[eq:B27]{(B27)} and \S 2.1
\[
|Z_{\rm opt}|\le\exp\left(L_0^*+
 [\varepsilon_1+(C_\eta+1)\xi+2C_D\alpha^2]\mathcal E+\eta|X|\right).
\tag{B30}\label{eq:B30}\]
The same \(L_0^*\) works for every deletion, including none. Fix legal required records. By Section~\ref{unit:placement:3.2} their completions correspond exactly to compatible subsets after deleting actual conflicts. Original gap, forbidden mark and output conflicts meet the union \(X\) of padded permanent sites and enlarged required supports. Window overlap alone is harmless. Thus \(|X|\le C_\Pi\mathcal E+\sum_{A\ {\rm required}}|S_A|\), charging wall additions to the latter and paying their support prices by \S 1.1.

\Needspace{3.3\baselineskip}
\subsubsection{Changes at fixed ordinary positions}\label{unit:combination:3.1}

Remove the pure directional cycles with trees and unhit directional forecasts required solely by explicit changes. The remaining data determine all ordinary positions \(O_*\) of multiplicity at most two. In extending directional sums omit partners at the issuer as required in \hyperref[eq:G2]{(G2)}.

Each change reads its entire eligible list. In the positive estimate Section~\ref{unit:placement:3.4} chooses one paying role per change before grouping. At fixed positions and actual contact records the map determines every additional grouping. Summing these maps returns exactly \(\prod_a\min(A_a,\sum_o L_{ao})\), including one empty product, so no tree multiplicity remains. Apply \hyperref[eq:Z9]{(Z9)} here before summing ordinary translates. Indeed the square of each minimum is bounded by \(A_a\sum_o L_{ao}\) on the full union including a new terminal route. Each label counts once across stopping outcomes and the weighted ancestor sum costs at most \(W_x\) per depth by \hyperref[eq:Z8]{(Z8)}.

Distinguish one change, pricing others by \hyperref[eq:Z10]{(Z10)}. At degree \(k\) a removed cycle costs \((C\rho)^k\sqrt{Z|O_*|}\) by \hyperref[eq:Z11]{(Z11)}. The \(d^{m_0}\)-weighted square pairs with unintegrated \hyperref[eq:G5]{(G5)}, or for a link use the empty trajectory and shifted integrated bound. The retained \hyperref[eq:Z9]{(Z9)} tilt pays lengths, costs, supports and multiplicities. The distinguished change uses no additional \hyperref[eq:U3]{(U3)} loss. For a changed forecast terminal sum first powers by \hyperref[eq:Z9]{(Z9)} at cost \(C|O_*|\). If only the string changes, its first change is at a fixed shift of terminal \(j\) given gaps and descriptions. Pair \hyperref[eq:Z9]{(Z9)} against \(W_j\) by Cauchy--Schwarz at cost \(C\sqrt{|O_*|\mathcal E}\). String and history sums retain \((C\rho)^k\).

Since \(k\ge1\), shrinking \(\rho\) bounds the single-component sum by \(\varepsilon_2(\mathcal E+|O_*|)\). Order distinct removed components and divide by their factorial before relaxing constraints, giving the exponential of this bound. Pay \(e^{\varepsilon_2}\) per remaining name. All remaining prices are independent of partners by \hyperref[eq:Z10]{(Z10)},\hyperref[eq:M3]{(M3)}. Hit directional forecasts remain here even with no ordinary roles.

\Needspace{3.3\baselineskip}
\subsubsection{Two copies}\label{unit:combination:3.2}

Conditional Jensen and \(|U|\le1\) give \(\|\Phi\|_{2,\mathrm{live}}^2\le c_*^2 E_{P,y} I E_\pi|F|^2\), dropping liveness before orthogonality. Fix wall decorations and bound their priorities outside this norm. Split each whole priority monomial once. Unequal free centered time sets are orthogonal by independence. At equal support apply \hyperref[eq:M4]{(M4)} to full lists of marked descriptions and translates, the first mark fixing each translate. Remaining coefficients are priority independent.

In each copy of the squared coefficient apply \hyperref[eq:B30]{(B30)} at fixed required records, then \S 3.1. Remove the common \(e^{L_0^*}\) per copy. Include \(\sqrt{w_L}\) of \hyperref[eq:M4]{(M4)} per copy, using only constants per degree and small continuation tilts. Sum jointly with identical marked names tied across copies and ordinary pairs tied internally, including equal parents. Names precede arrows and strings and are distinct within each selection.

For \hyperref[eq:M1]{(M1)}, cycles with ordinary names have the absolute estimate of Section~\ref{unit:geometry:4} at length at least three or with an ordinary name off-cycle. Otherwise use \hyperref[eq:G11]{(G11)}. No cross-copy arrow or direct match between paired roles is allowed, and own-stretch hits use one carrier, excluding paired two-cycles. Thus \(K_{i,Ji}=0\). For hit forecasts pair one incoming Euclidean bound with \hyperref[eq:M3]{(M3)} over translates and use supremum bounds on other children. Unhit ordinary forecasts give \hyperref[eq:M3]{(M3)} vectors. At fixed wall arguments nonempty trees cost arbitrarily little by Section~\ref{unit:ties:2}, as do strings ending there.

Apply \hyperref[eq:M2]{(M2)} retaining ties. Single-edge tie loops vanish and two Hilbert--Schmidt factors with operator norms elsewhere charge longer cycles only one \(\mathcal E\). After square root this costs \(Ce^{\varepsilon_3\mathcal E}\) plus small occupied-wall tilts. Sum decorations by triangle inequality using \hyperref[eq:W9]{(W9)}, and string-only attachments by ordered subsets of permanent positions. Each occupied position uses positive degree, so \hyperref[eq:W3]{(W3)} and gap summation cost \(C e^{\varepsilon_4\mathcal E}\) on decreasing \(\rho\).

\Needspace{3.3\baselineskip}
\subsubsection{Rates}\label{unit:combination:3.3}

Fix \(\max(\theta,1/d)<\vartheta<d^{-1/2}\), then moment orders \hyperref[eq:R21]{(R21)}--\hyperref[eq:R23]{(R23)} and static loss tolerances. Keep combined span losses below \(\frac12\log(1/\theta)\). Choose balance fractions and slope \(A\) of \hyperref[eq:U6]{(U6)}, then \(C_-\) for \hyperref[eq:N9]{(N9)},\hyperref[eq:N15]{(N15)} and \(b_-A<(\log d)/2\). Fix retention rates, \(M_0,M\) in \(N_g=M(1+g)+N_*\) by prefix rates, then \(M_1\) by \hyperref[eq:U5]{(U5)}. Take \(\omega\) small for \hyperref[eq:U5]{(U5)} and static losses, then \(2\delta\le\omega\) small for \hyperref[eq:G2]{(G2)}. The slope \(S=\lceil1/\delta\rceil\) in \hyperref[eq:G9]{(G9)} fixes \hyperref[eq:G10]{(G10)}'s gain independently of additive buffers. Take \(\beta\) of \hyperref[eq:U3]{(U3)} below geometric gains, enlarge \(C_+\) for \(b_+M<\beta\), then choose \hyperref[eq:Z2]{(Z2)} rates. Choose \hyperref[eq:K6]{(K6)} loss for geometry, \hyperref[eq:Z6]{(Z6)}--\hyperref[eq:Z10]{(Z10)},\hyperref[eq:U1]{(U1)},\hyperref[eq:B23]{(B23)} independently of \hyperref[eq:K5]{(K5)}'s static loss. Fix blocks meeting both, then buffers, \(N_*\), gaps, padding, tube and small cost rate \(\nu\).

Set \(\chi=\min(1/2,c_0/24)\). Make each of \(C_\Pi\eta,2C_D\alpha^2,(C_\eta+1)\xi,\varepsilon_1,C\lambda,\varepsilon_2,\varepsilon_3,\varepsilon_4\) at most \(\chi/8\), with \(\lambda\) from \S 1.1 and \(\xi\le c_0/(16d^2)\). Choose \(\rho\) last, still before quadrature and input. Thus \(\|F\|_{2,\pi}\le C e^{L_0^*+\chi\mathcal E}\). Apply \hyperref[eq:B29]{(B29)} with \(p=2,\xi_0=2\chi\), since \(8d^2\xi+4\chi\le c_0\), to prove \hyperref[eq:B25]{(B25)}.

\Needspace{3.3\baselineskip}
\subsection{Two cutoffs}\label{unit:combination:4}

For \(L_s=\log((2n+2)/s), T\le C_0L_s\) and arbitrary fixed \(C_1>0\), approximate \hyperref[eq:V8]{(V8)} within \(e^{-C_1 L_s}\) in live norm. Its three continuations have total absolute weight \(O((1+L_s)^3)\). By Cauchy extraction in \(u\) and \hyperref[eq:B25]{(B25)}, truncating at \(z\)-degree \(H=\lceil C_2L_s\rceil\) before evaluating at one costs \(e^{O(L_s)-\nu H}\) uniformly on the tube. Choose \(C_2\) for half the error. The remaining norm is \(e^{O(L_s)}\). Compose in \(v\) with \(\phi\) of Section~\ref{unit:pivots:3} on a disk of radius greater than one. Cauchy gives the other half at order \(N=\lceil C_3L_s\rceil\) for large fixed \(C_3\). Taylor coefficient \(j\) receives common weight \(\sum_{a\le N}[w^a]\phi(w)^j\in[0,1]\) by positivity and \(\phi(1)=1\). Paid ranges, changes and total Taylor order are \(O(L_s)\), giving at most \(e^{O(L_s)}\) order allocations.

%% file: a-packets.tex
\section{Reading verified portions of a path}\label{sec:packets}

Use \hyperref[eq:A2]{(A2)} of Section~\ref{sec:algorithm} on simple bare paths with \(L=\log((2n+2)/s)\), \(H,T=O(L)\) and mask \(M_T\) of \hyperref[eq:B26]{(B26)}. Append a dummy terminal departure at the last real step with independent trials. Its site and incoming edge are known, the last real letter supplied directly to strict-past queries, costing a bounded neighbor sum in \hyperref[eq:A2]{(A2)}. At \(t=0\) use a starting scalar.

\Needspace{3.3\baselineskip}
\subsection{Simultaneous requests}\label{unit:packets:1}

A length-\(q\) request at a departure uses \(O(q)\) letters over a fixed alphabet and queries \(O(q)\) sites within distance \(O(q)\). Count in \(I_q\) all strings over all departures passing an upper test on replies, current letter and hidden data. For prescribed \(c_0\) and sufficiently large \(B\) we require
\[
E[{\bf1}_{\mathcal S}M_T\exp(c_0\sum_{q\ge1} B^{-q}I_q)]\le e^{C(L+T)}.
\tag{R10}\label{eq:R10}\]
At each departure use independent tables in order \(T_{13f},T_{13o},T_{14},T_{\rm rec}\) for flags, early openings, late instructions and records. Each samples a set of distinct requests of its kind. Give every nonempty set of length \(q\le CH\) in canonical delimited order mass \(B^{-q}\), the balance to empty. There are at most \(C_1^q\) spellings. Concatenate addresses, averaging whole transitions including counters conditionally on identical tuples. Publicly enumerate strings and walk the port prefixes extracting marked addresses, ignoring invalid walks and privately rejecting malformed requests. Integer \(B\) gives common denominator \(B^{O(H)}\) and \(e^{O_d(L)}\) bit cost. In \hyperref[eq:A2]{(A2)} the majorant \(\sum_q(C_1 e^{Ca_*}/B)^q{\bf1}_{\{\operatorname{dist}(u,v)\le Cq\}}\) has bounded row and column sums.

Count a hit for each nonempty draw passing all upper tests. Grouping sets by first member of length \(r\), summed conditional hit probabilities are bounded by \(\sum_r I_r\sum_{q\ge r}(C_1/B)^q\). Given path and hidden data, independence bounds the exponential moment of total hits \(N\) by exponentiating this times \(e^{c_1}-1\). Hence \hyperref[eq:R10]{(R10)} gives for any fixed \(c_1\), enlarging \(B\),
\[
E[{\bf1}_{\mathcal S}M_T e^{c_1N}]\le e^{C(L+T)}.
\tag{R11}\label{eq:R11}\]
To the default contraction add on hits the simultaneous transition times \(B^q y^q\). Reject conflicting writes, keeping untouched defaults. Each selected set has one draw cancelling its inverse probability, while defaults average with mass one. Given norm bound \(C_2^q\) before weighting, use for auxiliary \(y\) a shift truncated at \(CH\) scaled by \(0<\rho_{\rm aux}<(BC_2)^{-1}\), separately from the finitely many degree shifts. Restoring powers and extracting costs \(e^{C'L}\), giving scalar bound \(e^{C'L}2^N\). Divide \textbf{both branches} by two per hit, advancing a counter through \(M=\lceil C_3L\rceil\), killing overflow. These contractions restore \(2^N\) at endpoint cost \(e^{O(L)}\). For \(c_1>p\log2\) the masked \(p\)-th error moment is at most \(e^{pC'L-(c_1-p\log2)M+C(L+T)}\) by \hyperref[eq:R11]{(R11)}. Choose \(C_3\) last for any \(e^{-DL}\) error in \(L^p\).

\Needspace{3.3\baselineskip}
\subsection{Connected records}\label{unit:packets:2}

Group pieces by intersecting physical supports. A component of charge \(q\) has a connected cover of \(O(q)\) sites (\S 4). Issue at its last required site, demanding all other required labels in strict past. Outgoing steps certify consecutive bands and endpoint flags handle clipping. Encode a canonical spanning tree rooted at the issuer by port contour, marking required sites and support separately on first visits. Connecting walks alone impose no exclusions. Append boundedly many fields per vertex in visit order, total length \(O(q)\), with exponentially many allocations by compositions.

At tag \(z\) let \(m_z,n_z\) count demands and receiving incidences. Demands of charge \(\le b\) start within \(Cb\), hence number at most \(C_0^{1+b}\) by bounded roles. The more expensive half thus pay \(m_z\log m_z\) up to constants. Since \(\sum n_z=O(q)\),
\[
\sum_{z:m_z>0}m_z\log(m_z+n_z)\le\sum_{z:m_z>0}m_z\log m_z+\sum_z n_z\le Cq .
\tag{R12}\label{eq:R12}\]
Use delimited binary ranks by physical owner and role. Scalar arrows choose declared sets with first attaining constituent fixing prefix, base and carrier. Matrix inputs choose incidences matching physical output darts. Check bijection, distinct words per match and distinct outputs per cycle. Count permutations once, locating each even cycle's minus at its least physical output dart. This survives reordering. Cross-cycle repetitions vanish by the separate output average of Section~\ref{unit:cover:3}.

Per record multiply once per site in the support union by the common independent \(W_a=2e^{it_a}\) with density \(1+\cos t_a\) relative to uniform angle. First moment one and higher positive moments zero enforce disjointness between records. Use separate families for correction keys, read identifiers and consumed descriptors. Records sharing an issuer cannot survive, so only singleton record draws are needed.

\Needspace{3.3\baselineskip}
\subsection{Absence registers}\label{unit:packets:3}

For required \(i\), test earlier or full products of raw factors \(u_i(x)\) of modulus at most one, equal to one beyond radius \(r\). Merge identical physical descriptors, rejecting contradictions. Include nearby windows in required sites. Write \(b(x)=u_i(x)-1,\ B_0=2r+3\). Expanding by first selected \(b\), then first beyond its window, gives
\[
\prod_{x<i}u_i(x)=1+\sum_{j<i}b(j)\prod_{j<x\le\min(j+B_0,i-1)}u_i(x)
 +\sum_{j+B_0<k<i}b(j)b(k)\prod_{j<x\le j+B_0}u_i(x)\prod_{k<x<i}u_i(x).
\tag{R13}\label{eq:R13}\]
Registers start and end empty. Before tables transpose open and frozen at \(i\), elsewhere multiply open by \(u_i(x)\). For a single with \(i-j>B_0\) create a flag from empty at \(i\). For a pair open from empty at \(k\). Both requests verify \(j,\dots,j+B_0\) in strict past and apply all displayed factors except the final open product in the pair, requiring nonzero \(b\)'s. Distances between \(j\) and issuer are at most \(2r\) at lag exceeding \(B_0\), giving \hyperref[eq:N5]{(N5)}. At record consumption take empty to empty with weight one plus the nearby singles, frozen or flag to empty with weight one, killing open. Only openings before \(i\) can freeze, precluding a flag even for consumption at \(i\). Thus every remote term occurs once.

For full products include \(i\) through \(i+B_0\) clipped at the end. On \(I=\{x:x>i+B_0\}\), expand by first and last,
\[
\prod_{x\in I}u_i(x)=1+\sum_{k\in I}b(k)+\sum_{k<j\ \mathrm{in}\ I}b(k)b(j)\prod_{k<x<j}u_i(x).
\tag{R14}\label{eq:R14}\]
Late singles, openings and closings verify that central band in strict past, paying \(b(x)\ne0\), again giving \hyperref[eq:N5]{(N5)}. On a separate register use respectively empty to empty, empty to open and open to empty. Multiply open by \(u_i(x)\) only on untouched coordinates of \(T_{14}\), never at closing. A single or opening pays an independent uniform unit phase \(v\) per descriptor. Multiply early consumption by the central product times \(1+\bar v\), leaving late states unchanged. Averaging permits zero or one start, none without consumption. Final emptiness pairs each opening uniquely regardless of consumption time. For Boolean complements subtract the entire consumption from empty-only consumption of weight one. These tensor operations cost \(e^{O(l)}\) per descriptor of length \(l\ge1+r\), since \(|b|\le2\). Mode, descriptor and verified segment fix one spelling.

\Needspace{3.3\baselineskip}
\subsubsection{Physical tests}\label{unit:packets:3.1}

Use \(u_i(x)={\bf1}_{v_x\notin E}\). At radius two guess path membership, reading positives and testing absence elsewhere. For \hyperref[eq:N4]{(N4)} through \(h\), read the clipped radius-\(h\) consecutive band \(V_h\). Cycles and inside lags are known. Outside, all lags exceed \(h\). For earlier and full products guess first occupancy among nested \(E_j=B(v_i,j)\setminus V_h\), testing occupancy there and absence one radius earlier, or absence through \(h\). Require full first radius no later than earlier. For full positives, including possible change partners, read the least physical witness and exclude smaller ones. Thus even earlier violations have visible full evidence.

Privately index sets per center, radius and time convention by least description price. Use price \(1+r\), adding issuing window length for changes using \hyperref[eq:N2]{(N2)}. Through price \(b\) there are \(e^{O(b)}\) sets since band and word walks, flags, offsets, slot, depth, role and witness walk determine marks, cut and partner tests of Section~\ref{unit:shortening:4}. Radius-two masks have bounded cost. Hence unary radius, binary rank and canonical walk from auxiliary issuer to center cost \(O(b)\) at every realization.

\Needspace{3.3\baselineskip}
\subsection{Records for \hyperref[eq:B25]{(B25)}}\label{unit:packets:4}

Cut cost, three original degrees and Taylor order at \(H\). In each summand leave \textbf{implicit} every free terminal word with entire preceding stretch using only static \(B_i,B_{ig}\) of \hyperref[eq:N16]{(N16)},\hyperref[eq:U4]{(U4)}, without change or incident arrow even at its separate stretch set. Keep its \hyperref[eq:A20]{(A20)} factors and \hyperref[eq:Z12]{(Z12)} emissions. Record all other intervals, including wall decorations and strings stopping there. Bare permanent obstacles, including end sentinels, remain marks without multipliers or receiving sets.

\Needspace{3.3\baselineskip}
\subsubsection{Supports and certificates}\label{unit:packets:4.1}

Take \(g\ge6,\ g>4B_{\rm buf}+4\) as in Section~\ref{sec:words}. Pad \([f,l]\) to \([f-1,l+g-1]\), filling preceding stretches. Disjoint pads mean exactly \(f'-l-1\ge g\). Pad each permanent position separately, checking ends before clipping. In recorded supports include pads, marks, level segments and on either sign the \textbf{whole} \hyperref[eq:B22]{(B22)} segment \([i+1,i+h]\), forbidden through \(i+h-1\) on plus and \(i+h\) on minus. Include both supplied legs, offered tag vertices, receiving marks and shifted bases. Require raw labels on the path segments, marks and bases with \(g+2\) margins and radius-two membership tests. Include all required sites in support, also row bands, positive witnesses and \(2r+3\) register windows. Apply these enlargements once without iteration, likewise to correction pads (\S 5). Thus overlapping windows unite records even across disjoint pads. Implicit intervals stay separate.

\begin{enumerate}

\item A permanent witness is an end, defect or nonnatural identification. Two steps of margin distinguish excess lag from a bounded cycle, costing \(CZ\) by \hyperref[eq:N5]{(N5)} and endpoint and degree charges. At walls take occupied attachments including joined gaps, fixed-span witnesses \hyperref[eq:W9]{(W9)} and any stretch receiving boundary. Coalesce across fewer than \(g\) unused positions. Each slice contains a permanent witness, even an otherwise empty stop. Only the first receives the stretch, whose individual pads clear permanent obstacles with no intervening permanent mark. The attached span and exact join gap determine a touched boundary, its extremality checked within the margin. Idle wall lengths need no encoding.

\item For contacts read through trajectory lengths plus fixed buffer once per pivot, taking maxima. For unshifted arrivals test \textbf{both} forward bands for the other pivot inside the forbidden initial natural run with buffer. If neither band reaches it, either ordering passes. For shifted arrivals exclude the issuer and its forward natural run as bases. A backbone neighbor supplies its own star base, a chord a one-step offshoot. Use prescribed lengths for \hyperref[eq:G9]{(G9)} as in Section~\ref{unit:cover:4}. The unshifted route between distinct pivots is nonnatural of length \(\le r+s+C\) by \hyperref[eq:G3]{(G3)}. For shifted arrivals append the reversed offshoot. A natural reduction would end along its first edge off both backbone directions or would reach the base in the arriving initial natural run, both excluded. In a tree ball of the combined radius without excess lag, the unique reduced path would be natural. Thus \hyperref[eq:N5]{(N5)} counts these contacts, including own-stretch hits. Every short row has a demand or required match, also certifying a purely static receiver.

\item On a \hyperref[eq:Z1]{(Z1)} difference only, require the least all-path witness of \hyperref[eq:Z12]{(Z12)}, giving \hyperref[eq:G2]{(G2)}. Without one the difference vanishes. Include word or link and both directions through \(2(1+\rho_i)+B_{\rm buf}+2\), checking cap by \S 3.1. Group tests per occurrence, merging repeats before threshold integration. Index \hyperref[eq:Z12]{(Z12)} reads by physical issuer, role, slot, routes, stop data, cap, window and ordered prescription. Distinct reads have distinct issuing incidences. Distinguish both emitting roles at one pivot. Ordinary issuers exempt their own word, directions exempt none. The \hyperref[eq:Z4]{(Z4)} Taylor prescriptions through order \(k\) cost \(e^{C(1+R+k)}\) in number and absolute price by Section~\ref{sec:shortening} \S\S 2,4.

\item In \hyperref[eq:N16]{(N16)}, \(A_i(r)\ne0\) requires \(H_i\le r<\ell\) or \(\ell\le r<H_i\), and \(E_i(r)\ne0\) requires \(F_i\le r<H_i\). In \hyperref[eq:U4]{(U4)} require a dynamic cap \(\le r\) or \(\ell_{ig}\le r<R_i\), the latter impossible below \(N_g\). Use full-path evidence for dynamic tests, hidden \hyperref[eq:N18]{(N18)} for static ones. The \(J_i\) test requires \(R^*\le C_1(1+m)\), hence \(V_0(x)\ge d^{-C_1(1+m)}\), costing \(Ce^{Cm}Z\) per offset by the backbone sum. Empty pins obey this or \(R^*=0\) for directions. Dummies are defects.

\item Include full \(N_g\) on reference and low terms of \hyperref[eq:U2]{(U2)}, through \(r+1\) on high terms. Shifts cost at most supplied lengths plus stop distance and a constant. Include \(C_1(1+m)\) even on direct short-window faces. Take maxima with change and cap ranges. Only two terminal rows can charge a word span. Links pay their gaps and extensions. Static table heights require no query.

\end{enumerate}

Charge cost plus Taylor order and correction lengths in unary. For charge \(q\), \hyperref[eq:W3]{(W3)} costs \(O(k+l)\) letters per history with both counts paid. Bands, supplied routes, bounded paths to tags and shortest walks to the boundedly many remote witnesses per test give a connected cover of \(O(q)\) sites. Wires meet at tags or matched darts via both legs when needed. Receiver paths and common labels are used once. Enforce linear code bounds even on guesses. By \hyperref[eq:W3]{(W3)},\hyperref[eq:V8]{(V8)},\hyperref[eq:A20]{(A20)},\hyperref[eq:R12]{(R12)}, bounded blocks and the Taylor estimate, total absolute price including alternatives is \(e^{O(q)}\). Indeed \hyperref[eq:Z12]{(Z12)} costs at most \(1/(2p_a^2)\) per read, exponential in its length, and extra collision factors cost two each. This gives \(C_2\) in \S 1.

\Needspace{3.3\baselineskip}
\subsubsection{Successful requests}\label{unit:packets:4.2}

Require positive evidence on reported data before absence tests or cancellations. By \S 4.1 and \hyperref[eq:N5]{(N5)}, geometric certificates including auxiliary ones number at most \(C^q Z(P)\) with all strings and issuers, since potential issuers lie within \(Cq\). Their \hyperref[eq:R10]{(R10)} exponent is \(\le\epsilon_B Z\), with \(\epsilon_B\to0\). For the remaining exponent \(F\) fix path and incidence data. Under any tilt \(\nu\) of the static sample \(\mu\), \hyperref[eq:N18]{(N18)} gives at most \(C^q(Z+K)\) expected successes, \(K={\rm KL}(\nu\Vert\mu)\), since levels, shifts, window lengths and offsets are \(O(q)\) and only individual slots and windows enter. Thus \(E_\nu F\le\epsilon'_B(Z+K)\), \(\epsilon'_B\to0\), and \(\log E_\mu e^F=\sup_\nu(E_\nu F-K)\le\epsilon'_B Z\) for large \(B\). The cube-determined redraw preserves conditional law. Integrate, using H\"older for boundedly many copies and taking rates below \hyperref[eq:B26]{(B26)}, proving \hyperref[eq:R10]{(R10)}.

\Needspace{3.3\baselineskip}
\subsection{Excluding implicit intervals}\label{unit:packets:5}

For the disjoint implicit product of Section~\ref{sec:readout}, anchor class \(S\) at the last padded site and \(D\) at the terminal directional pivot. A key \(a\) specifies physical anchor, class, padded length \(m_a\), anchor offset from padded start, terminal and stretch marks and ordered core boundaries with margins relative to anchor. Use bounded bits per position, omitting slot, leaves, degrees, continuation counts and histories. On a simple path the anchor and offset locate the pad uniquely. Histories sharing a key contribute with multiplicity but cannot coexist. A directional multiplier needs no slot or verification of unused future margin to name its key.

Given an arrow-closed recorded list, forbid a key if its pad meets a permanent or recorded pad, a mark falls in a forbidden \hyperref[eq:B22]{(B22)} segment or its terminal mark is a recorded arrow target. Use independent uniform phases \(\xi_a\) for all possible physical and numerical spellings. Give implicit choices \(1+\xi_a\) and allow \textbf{one} correction \(-\bar\xi_a\) per forbidden key, regardless of reasons or histories. Corrections carry only auxiliary length, creating no marks, targets, \hyperref[eq:A20]{(A20)} sets or emissions. At retained degrees actual implicit keys \(D\) satisfy \(\sum_{a\in D}m_a\le H\) by \hyperref[eq:B25]{(B25)}. Hence
\[
E_\xi\Bigg[\prod_{a\in D}(1+\xi_a)
 \sum_{\substack{F\ \mathrm{forbidden,\ disjoint}\\\sum_{a\in F}m_a\le H}}
 \prod_{a\in F}(-\bar\xi_a)\Bigg]
 =\sum_{\substack{F\subseteq D\\F\ \mathrm{forbidden}}}(-1)^{|F|}
 ={\bf1}_{\{D\text{ has no forbidden member}\}} .
\tag{R15}\label{eq:R15}\]
Average \(\xi\) \textbf{before interpreting correction records}. Repeated negatives or keys outside \(D\) vanish individually. For surviving subsets all lengths and pad disjointness hold, giving the binomial sum. A verified consecutive segment through the anchor with these offsets must be the actual one. The record never tests scheduling or a remote timestamp.

\Needspace{3.3\baselineskip}
\subsubsection{Issuance and translation}\label{unit:packets:5.1}

Require a connected candidate with internal arrows and at least one internal cause per correction, counting their Boolean union. Corrections alone require permanent evidence on their pads or margins. Privately tabulate occurrences on simple paths realizing the record alone with fixed obstacles, without counting completions, schedules or histories for corrections. Index by issuer, labelled reports and canonical string specifying contour, relative sections, marks, rows, supplied legs, terms, read identifiers, keys and distinct guessed claims. Local history choices can be specified or summed. At each index take \textbf{all occurrences on one realizing path} in fixed order, zero for absent indices. Still enforce \S 4.2 directly on reports.

Compare such a path to the actual path with matching reports, true guessed claims and supported negative keys. Match required positions by physical vertex. Simplicity gives injection preserving letters and incoming darts. Strict past forces the issuer last on both paths. Outgoing steps give translations on checked bands, consistent on overlaps and clipped identically by end flags. Disconnected bands may reorder.

\begin{enumerate}

\item Radius-two masks and neighboring letters fix permanent tests, wall witnesses and slice boundaries. Pad conflicts, marks and either \hyperref[eq:B22]{(B22)} exclusion are intersections of reported sets. Filled stretches check exact next marks including permanent ones. This covers correction segments too. Shared right overhangs already share the terminal site.

\item Translate original factors, formal side names, joins, run lengths, signs and offsets within each span. By Section~\ref{sec:words} \S\S 3--5 exhaustion checks an exact internal gap, success requires only the final exterior gap and each surviving \hyperref[eq:W7]{(W7)} extreme records a join. An outside participant would have been joined permanently. Replay the rightmost unfinished input in the new order. Its earlier internal operations have run and exterior gaps still contain final gaps, since growth consumes space only up to final boundaries. Thus each step is legal by induction, rebuilding global neighbor ranks. Reversing translations restores every choice. Common physical data preserve spin and centered factors, with joint permutation weights for two leaves at one pivot.

\item Transport rows by pivot, role, slot, owner and routes. Receiving incidences and within-declaration order preserve first attaining prefixes, bases, carriers and matching up to relabelling. Cycle signs, two-band filters and hits on the same nonempty preceding stretch persist. Cap comparisons agree by \S 3.1. An ordinary change uses the minimum including word-dependent static depth, hence an allowed depth of the original slot tree. A directional change checks equality to actual cap. Unused depths may differ. Static windows, arguments, threshold prescriptions and \hyperref[eq:Z12]{(Z12)} addresses coincide, preserving every coefficient.

\item Verified masks, first radii and least witnesses reconstruct the same required windows, supports, descriptors and canonical code. Inverse translation therefore yields a bijection even for forgotten choices of equal value. Conversely every actual nonzero occurrence issues once at its last required site with true claims and passes \S 4.2. This proves equality of sums at fixed common data, retaining all support and typed tests.

\end{enumerate}

\Needspace{3.3\baselineskip}
\subsubsection{Multiplicity and truncation}\label{unit:packets:5.2}

After physical and typed collision averages each descriptor is consumed at most once, since repeats inside records were merged and a shared center forces intersection. Auxiliary histories then uniquely prescribe simultaneous sets at each departure, even on identical queried segments because coordinates distinguish strings. Conversely these sets implement \hyperref[eq:R13]{(R13)}--\hyperref[eq:R14]{(R14)}. Already after phase tests and final empty projections each descriptor uses at most one early instruction and a late single or opening and closing, unused descriptors none, at \(O(l)\) letters per instruction. Thus before cancelling false claims each surviving spelling has length at most \(C'(\sum_{\rm recorded}(\text{cost}+\text{Taylor order})+\sum_{a\in F}m_a)\), including delimiters and guessed verification. Choose the \S 1 cutoff to cover both contributions with encoding overhead, at least \((C+1)H\) for \(CH\) ordinary instructions and \(H\) correction lengths. The projections kill individual histories, independently of cancellations across lengths. Hit clipping comes later.

Count recorded occurrences directly, including empty once. Deleting arbitrary implicit sublists would overcount. For each recorded list and forbidden correction subset form maximal support components. Arrows and all nonpermanent causes share sites with their receivers or conflicts. Each component alone is legal by \S 5.1. Conversely unite internally valid disjoint records. A cross-conflict of pads, interrupted stretch, forbidden mark, repeated owner or missing destination would force intersection or fail internally. Histories combine uniquely by rightmost replay. Maximal components recover exactly this family even when a correction joins several pieces. Addressing contours may cross.

Among otherwise implicit intervals exactly the arrow participants are recorded. After \hyperref[eq:R15]{(R15)} implicit insertions obey all exclusions, have no outgoing arrows or stop windows and receive no arrow. Unchosen potential destinations give no multiplicity. At fixed common data retain every \hyperref[eq:A20]{(A20)} factor and \hyperref[eq:Z12]{(Z12)} emission. Integrating \hyperref[eq:Z12]{(Z12)} recovers selected-partner weights and the independent output average enforces global dart distinctness. With \hyperref[eq:R16]{(R16)}--\hyperref[eq:R17]{(R17)} and the other averages of \hyperref[eq:B25]{(B25)}, this proves \hyperref[eq:R24]{(R24)} before clipping.

%% file: a-readout.tex
\section{Evaluating the translates of implicit intervals}\label{sec:readout}

\textbf{Theorem.} The approximation hypothesis of Section~\ref{unit:algorithm:2} holds. For every directed problem on \(N\le n\) vertices, \(t<N,\ 0<s<1/2\), we obtain \(\|F-UA\|_t\le s\) at gauge \(e^{O_d(L)}\), \(L=\log((2n+2)/s)\).

\textbf{Proof.} Take \(F=1\) at \(t=0\). Otherwise apply \hyperref[eq:V8]{(V8)} and Section~\ref{unit:combination:4} with error \(s/4\) each. It remains to read \([u^\alpha z^h v^r]\Phi\) of \hyperref[eq:B25]{(B25)} for \(|\alpha|,h,r\le H=O_d(L)\), where \(u=(\zeta,x,w)\), with rounded mask \(M_T,\ T=O_d(L)\). Discard individual terms exceeding these bounds by nonnegative degrees. Cost includes every continuation and every padded position of an implicit interval of Section~\ref{unit:packets:4}. Use \(|u_i|=t_0\) sufficiently small, \(|z|=1\), keeping \(v\)-orders on records. Share hidden spins, redraw, incidence and comparison tables, \hyperref[eq:A20]{(A20)}, \hyperref[eq:Z12]{(Z12)}, \hyperref[eq:R15]{(R15)} variables and posterior priorities indexed by physical site and raw type as in Section~\ref{unit:pivots:4}. Use physical read identifiers of \hyperref[eq:Z12]{(Z12)} without timestamps. All tables of hidden data can be sampled before the path.

\Needspace{3.3\baselineskip}
\subsection{Schedule and trial}\label{unit:readout:1}

Reserve the end sentinels for records. Independently at every time put a hidden start with probability \(\xi\), drawing length \(m\ge1\) with mass \(\xi(1-\xi)^{m-1}\), a uniform offset and equiprobable class \(D\) or \(S\). The offset designates the terminal directional pivot for \(D\). For \(S\) (types \(O,P\)) require the last padded site. Check numerical bounds and reject if another start occurs within the remaining \(m-1\) positions, counting even discarded starts. Retained intervals are disjoint. A prescribed admissible one occurs with probability
\[
p_m=\xi^2(1-\xi)^{2m-2}/(2m).
\tag{R16}\label{eq:R16}\]
These probabilities multiply for disjoint lists by disjoint draws. Thus sum alternatives per retained interval, including \(1+\xi_a\) per selected name of \hyperref[eq:R15]{(R15)}, divide by \(p_m\) and multiply one plus these increments. Expansion and averaging sum exactly disjoint lists, allowing overlapping query regions.

Independently at each departure give every simple reverse path of length \(1\le b\le H\) from there public mass
\[
q_b=c\kappa^b d^{-b}.
\tag{R17}\label{eq:R17}\]
Choose rational \(\kappa<1\) near one, then rational \(c>0\) with \(c(1+1/d)\kappa/(1-\kappa)<1\), leaving unused mass empty. Verify outgoing edges of returned labels. Simplicity forces precisely the actual suffix at each available length, including its initial incoming dart. For \(0<a_*<-\log\kappa\), \hyperref[eq:A2]{(A2)} follows with majorant \(c\sum_b(\kappa e^{a_*})^b\sum_{j=1}^b N_j\), since prefixes have at most \(d^{b-j}\) extensions. Here \(d^jN_j(x,y)\) counts nonreversing paths of length \(j\) from \(x\) to \(y\). The row and column sums of \(N_j\) are at most \(1+1/d\) by reversal.

\Needspace{3.3\baselineskip}
\subsection{Static estimates}\label{unit:readout:2}

Pad \([f,e]\) to \([f-1,e+g-1]\) as in Section~\ref{sec:cover}, filling absorbed gaps. Write \(k,l\) for degree and continuations, \(G\) for summed link distances. For individual span bound \(c_1 k_i+l_i\) one has \(k\ge1,\ 0\le G\le m,\ m-G\le l+Ck\) with \(C=c_1+2g+4\). Indeed links stop exactly at successive marks, giving \(G=\mu-i_1\) from first issuer to terminal mark. Thus \(m-G=(i_1-f)+(e_0-\mu)+g+1\) for first left endpoint \(f\) and terminal span \([f_0,e_0]\). Both differences fit their word lengths since \(\mu\ge f_0-1\). Apply \hyperref[eq:W3]{(W3)}, also sufficient without links where \(G=0\).

At fixed scheduled data and \(k,l,G\), omitting terminal forecasts and before \hyperref[eq:R16]{(R16)} division, total absolute weight per terminal slot choice is at most
\[
(C_\epsilon t_0)^k e^{\epsilon(m+l+G)}\theta^l d^{-G},
 \qquad \theta<d^{-1/2}.
\tag{R18}\label{eq:R18}\]
Indeed positive degrees give at most \(k\) words and at most \(2^k\) compositions. Allocating \(l,G\) costs \(C_\epsilon^k e^{\epsilon(l+G)/4}\) by geometric series, fixing translates given offsets. Use \hyperref[eq:W3]{(W3)} with integrated \hyperref[eq:W8]{(W8)} runs, mass-one relabelings and \hyperref[eq:U5]{(U5)} for the static links, both losses \(\epsilon/4\). Priority and successor factors cost \(C^k\). Polynomial offset and side choices per disjoint span fit \(C_\epsilon^k e^{\epsilon m/2}\). The terminal union and separate stretch have \(O(m)\) tags by fixed radius, counted once per set. Choose \hyperref[eq:A20]{(A20)} overhead to cost \(e^{\epsilon m/2}\). There are no \hyperref[eq:Z12]{(Z12)} reads and at most two emissions, costing a constant. The shared name factor costs two.

\Needspace{3.3\baselineskip}
\subsubsection{Ordinary and priority words}\label{unit:readout:2.1}

At the last padded site use a hit of length \(m-1\) divided by \(q_{m-1}\), zero otherwise, reading directly for \(m=1\). Test only internal validity of \hyperref[eq:N2]{(N2)}. For a scheduled interval \(I\) let \(W_{i,m}\) be the maximum absolute static side forecast within this window starting at \(i\), zero for absent choices. Fixed protected stars and outward neighbors give \(O(m^3)\) subinterval, offset and role choices. For every \(b_0>0\), with bare success \(\mathcal S\),
\[
E[\mathbf1_{\mathcal S}M_T\exp(c_S\sum_{i,m}e^{-b_0m}W_{i,m}^2)]
 \le (2n+2)^C e^{CT}.
\tag{R19}\label{eq:R19}\]
Bound maxima squared by sums. Each length \(h\) subinterval costs \(\sum_{m\ge h}m e^{-b_0m}\le C e^{-b_0h/2}\). Apply \hyperref[eq:N17]{(N17)} integrating hidden spins, reducing its exponent by Jensen until \(C(Z+\mathcal Y)\) fits \hyperref[eq:Q1]{(Q1)} with \(\mathcal Y\le T\), as in \hyperref[eq:B26]{(B26)}.

Choose \(\max(\theta,1/d)<\vartheta<d^{-1/2}\). After \hyperref[eq:R16]{(R16)} division before trial the bounds become
\[
Ct_0\vartheta^m W_{i,m}\ (P),\qquad
 Ct_0\vartheta^m W_{i,m}^2\ (O).
\tag{R20}\label{eq:R20}\]
Indeed absorb \(m\le C_\epsilon e^{\epsilon m}\), choose \(\vartheta'=\vartheta e^{-2\epsilon}(1-\xi)^2>e^\epsilon\max(\theta,1/d)\), then sum \hyperref[eq:R18]{(R18)} geometrically using \((\vartheta')^{-m}\le(\vartheta')^{-G-l-Ck}\) and small \(t_0\).

Choose \(p_S>2\) near two and \(\kappa\) near one so \(\vartheta^r(d/\kappa)^{r-1}<1\) for \(r=2,p_S\). Given bare slot path, schedule and nonpriority hidden data the increment including trial satisfies for some \(b_0>0\)
\[
|Ez_I|+E|z_I|^2+E|z_I|^{p_S}
 \le Ct_0 e^{-b_0m}W_{i,m}^2.
\tag{R21}\label{eq:R21}\]
Indeed forecasts are bounded and power \(r\) costs \(q_{m-1}^{1-r}\) with \(q_0=1\). Raw letters enter only through slots and priority data. Averaging order-specific posteriors restores the prior before erasure survival, so the nonempty centered priority product on distinct departures kills the \(P\) mean. Disjoint intervals give conditional independence. Taylor near zero and the triangle inequality elsewhere give \(|1+z|^r\le1+r\Re z+C_r(|z|^2+|z|^r)\) for \(r\ge2\). Hence \(E|1+z_I|^{p_S}\le\exp(Ct_0e^{-b_0m}W_{i,m}^2)\). By \hyperref[eq:R19]{(R19)} with \(Ct_0\le c_S\), restricting afterwards to live histories gives \(\|S\|_{p_S}\le e^{O(L)}\) for \(S=\prod_I(1+z_I)\). Norms include all auxiliary data and \(M_T\,d\mu_t\).

\Needspace{3.3\baselineskip}
\subsubsection{Directional words}\label{unit:readout:2.2}

Fix \(2<p_1<p_S\), finite \(a>2\) with \(1/p_1+2/a\le1/2\), and \(p_D=4a\). For a proposal starting at \(i\) with terminal pivot \(j\) let \(B_{jx}\) be each static \hyperref[eq:N16]{(N16)} slot difference. The bounded \(R_j^0=\sum_x|B_{jx}|^2\) satisfy \hyperref[eq:R19]{(R19)} with exponent \(c_D\sum_jR_j^0\) by directional \hyperref[eq:N17]{(N17)}, charging dummies to defects and direct pins to unit terminal weights.

Remove \(B_{jx}(1-d\mathbf1_{\{J_j=x\}})\), keeping the \hyperref[eq:K9]{(K9)} vacancy in remaining coefficients \(c_{IGx}\) grouped by gap. All use just the \(G\) preceding steps, initial dart and arrival. The directional copy depends only on pivot and slot. Indeed \hyperref[eq:W2]{(W2)} coefficients are formal, \hyperref[eq:U4]{(U4)} stops at arrival, the stretch has no final offshoot, and \hyperref[eq:N2]{(N2)}, the terminal closed neighborhood and name phase ignore \(J_j\). Leave all placement and future tests to \hyperref[eq:R15]{(R15)}.

For \(0<b<-\log\theta\) and small prescribed \(\epsilon'>0\),
\[
|c_{IGx}|/p_m\le Ct_0 e^{-b(m-G)+\epsilon'm}d^{-G}.
\tag{R22}\label{eq:R22}\]
Multiply \hyperref[eq:R18]{(R18)} by \(e^{b(m-G)}\le e^{b(l+Ck)}\) and sum in \(k,l\) with \(\theta e^{b+\epsilon}<1,\ 2\epsilon-2\log(1-\xi)<\epsilon'\) and small \(t_0\), absorbing \(m\) by strict slack. Use \(\widehat c_{Ix}=(c_{I0x}+\sum_{G=1}^{j-i}\mathbf1_{\{\text{hit }G\}}c_{IGx}/q_G)/p_m\). Given arrival history, schedule and nonpriority data,
\[
E\widehat c_{Ix}=\sum_G c_{IGx}/p_m,\qquad
 E|\widehat c_{Ix}|^{p_D}\le Ct_0^{p_D}.
\tag{R23}\label{eq:R23}\]
Separate the deterministic term. At most one hit occurs, costing \(q_G^{1-p_D}\), so the exponents are
\(-p_D(b-\epsilon')(m-G)+[-\log d-(p_D-1)\log\kappa+p_D\epsilon']G\).
After fixing \(p_D\), take \(\epsilon'\) small and \(\kappa\) near one so both coefficients are negative, then choose \(c,\epsilon,\xi\), prescribing \hyperref[eq:U5]{(U5)} loss before blocks and taking \(t_0\) last within \hyperref[eq:B25]{(B25)}.

Put \(w_j=\sum_x(1-d\mathbf1_{\{J_j=x\}})B_{jx}\widehat c_{Ix}\) at assigned times, zero elsewhere and after bare failure. Given the arrival history, schedule and nonpriority data, reveal only the reverse trial at \(j\), excluding request outcomes and current or later priorities. All slots remain uniform including failures. Thus \(E_{j-}w_j=0\) and before trial \(E_{j-}|w_j|^r\le Ct_0^2R_j^0\) for \(r=2,p_D\) by \hyperref[eq:R23]{(R23)}. Taylor and successive conditioning give \(E[|D|^{p_D}e^{-Ct_0^2\sum_jR_j^0}]\le1\) for \(D=\prod_j(1+w_j)\) on unrestricted bare draws. Cauchy--Schwarz on the mask with \(Ct_0^2\le c_D\) gives \(\|D\|_{2a}\le e^{O(L)}\).

\Needspace{3.3\baselineskip}
\subsection{Coefficient identity}\label{unit:readout:3}

Let \(Q_r\) be the unclipped record calculation (Section~\ref{sec:packets}) at \(v\)-order \(r\). Negative corrections have zero \(u,z,v\) degrees. Allow auxiliary length at least \((C+1)H\) for \(CH\) instructions plus all corrections, enlarging for encoding. On live letters
\[
[u^\alpha z^h v^r]\Phi=[u^\alpha z^h]M_Tc_*U E[Q_rDS].
\tag{R24}\label{eq:R24}\]
Indeed independent proposal averages remove inverse probabilities, using distinct implicit processing times and \hyperref[eq:R16]{(R16)}. Selected names are distinct by disjoint anchors and total padded length is at most \(h\), so every correction subset fits. Average \(\xi_a\) first. Each positive factor cancels at most one negative key, so surviving keys form a subset of selected names and determine their segments without timestamps. The register and disjointness identities in Section~\ref{sec:packets} \S\S 2--5 give unique maximal records including correction supports. One correction per forbidden name gives exactly \hyperref[eq:R15]{(R15)} at unchanged degrees. Contacts, walls and changes force records, leaving precisely static implicit intervals. Average \hyperref[eq:Z12]{(Z12)} on surviving placements, retaining common \hyperref[eq:A20]{(A20)} tags, obtaining \hyperref[eq:B25]{(B25)}.

Extract by discrete Fourier averages before clipping, using more than \(C(t+1)H\) points per circle since each simultaneous transition has degree \(O(H)\). Total absolute weight including \(t_0^{-|\alpha|}\) and both analytic truncations is at most \(e^{C_F L}\).

\Needspace{3.3\baselineskip}
\subsection{Contractions}\label{unit:readout:4}

For \(Q=Q_r\), use \hyperref[eq:R11]{(R11)} at \(4a\log2\) on total hits \(N'\), quadrupling this exponent per table before choosing the sampling base and auxiliary scale. Thus \(|Q|\le e^{CL}2^{N'}\) including restored counters (a degree shift scaled by \(\rho\in(0,1)\) costs \(\le\sqrt{K+1}\rho^{-K}\) through \(K=O(H)\)), and \(\|Q\|_{2a},\|D\|_{2a},\|S\|_{p_S}\le e^{C_M L}\). Kill overflow above \(M\) hits, halving every branch per hit and restoring \(2^i\) at endpoint \(i\). This costs additional gauge \((\sum_{i\le M}4^i)^{1/2}\) with \(a\)-error at most \(e^{C_ML}(e^{CL}2^{-4aM})^{1/(2a)}\) by H\"older.

For either product \(Y=\prod y_j\) in \(S,D\) use \(Y\chi(\log|Y|-B)\) with smooth \(0\le\chi\le1\) equal to one below zero and zero above one. Fourier inversion of \(e^x\chi(x)\), with integrable transform by two integrations by parts, gives gauge \(Ce^B\) using local phases \(y_j|y_j|^{\mathrm i\omega-1}\) after trial, taking zero at zero factors. The \(L^r\) error for \(r<r'\) is at most \(e^{-B(r'-r)/r}\|Y\|_{r'}^{r'/r}\). Pass from \(p_S\) to \(p_1\) and \(2a\) to \(a\). With \(B,M=O(L)\) all errors are at most \(e^{-D_1L}\) for arbitrary fixed \(D_1\). Telescoping, H\"older and conditional Jensen with \(M_T^2=M_T\) give additional error \(3c_*e^{(C_F+2C_M-D_1)L}\le s/2\) for large \(D_1\), completing the error budget.

Tensor before averaging, including local \hyperref[eq:11]{(11)} and \hyperref[eq:V8]{(V8)} mask shifts with terminal norm \(\sqrt{1+\lfloor(n+1)T\rfloor}\). Compactness and realification preserve the claimed gauge. Compose dummy terminal trials at the last departure supplying its type directly, costing adjacency times the majorant in \hyperref[eq:A2]{(A2)}. Listing reverse prefixes and request strings uses \(e^{O_d(H)}\) choices, \(O_d(H)\) addresses and common denominators of \(O_d(H)\) bits per table. Integer multiples of \(1+\lceil\log_2((2n+2)/s)\rceil\) suffice for public cutoffs. Thus listing is deterministic within \(e^{O_d(L)}\) bit operations. The lists ignore all hidden data and evaluation points. The proposition of Section~\ref{sec:algorithm} proves the FPTAS.

%% file: assembly.tex
\section{Proof of Theorem~\ref{thm:hc}}\label{sec:assembly}
\input{coupling}

\subsection{From the representation to the answer}

\begin{proof}[Proof of Theorem~\ref{thm:hc}]
Fix the choices just made. For \(n>0\) put \(m=\lceil1/\varepsilon\rceil\) and take \(s,\delta\) as in Section~\ref{unit:algorithm:5}. For each directed query with \(N\) remaining vertices and every \(t<N\), apply the theorem of Section~\ref{sec:readout} at the adjusted tolerance \(\sigma\). Its trial lists satisfy \eqref{eq:A2}. Their lengths are logarithmic in \(m(n+1)\), and their enumeration time and the gauge of the witness are bounded by fixed powers of \(m(n+1)\).

Use the counter and the next-level construction of Section~\ref{unit:algorithm:3}. This gives simultaneous feasible approximants to \(DA\) and \(DAz\), each within \(s\) in the corresponding live norm, with the exact root normalization. The true pair satisfies \eqref{eq:A3}, so the minimum squared residual is at most \(2K^2Ns^2\). The algorithm uses the public lists and a fixed polynomial radius containing the feasible approximants. Section~\ref{unit:algorithm:4} finds a fit within \(\delta\) of this minimum in polynomial bit complexity. Write \(K_W\) for a uniform bound on \(\|W\|_t\) from Section~\ref{sec:scale}. Then \eqref{eq:A4} gives a directed vacancy error of at most
\[
 q^{-d}\sqrt{d+1}\,K_W\sqrt{N(2K^2Ns^2+\delta)}
 \ \le\ \frac{1}{2m\lambda\Delta n}.
\]
Multiplying the deletion factors in Section~\ref{unit:algorithm:5} gives relative error at most \(1/m\le\varepsilon\), using at most \(n\Delta\) queries. The product is rational with polynomial bit length. For \(n=0\) return one. All choices defining the algorithm depend only on the fixed degree bound, and \(m\le 1+1/\varepsilon\), as required.
\end{proof}

%% file: coupling.tex
\subsection{Choosing the constants together}\label{sec:coupling}

Fix \(d\). We check that a single set of choices works for every directed problem, horizon and tolerance. Two different requirements constrain the construction. The analytic estimates allow large fixed losses on exceptional departures, paid by \(U\). Reading an interval requires a strict exponential saving in its length, even when the interval meets no exceptional departure.

\paragraph{Damping and the mask.}
First fix the rational scale factors of Section~\ref{sec:scale} and the priority rule of Section~\ref{sec:interpolation}. Use the real moments of \eqref{eq:I4} with the powers needed for \eqref{eq:I2} and \eqref{eq:V9}, including the separate neutral comparison in \eqref{eq:R5}. In the latter comparison denote the random majorant by \(\Phi_0\), to distinguish it from the generating function in \eqref{eq:B25}. The bound on its sixteenth moment and the exponent \(c_Z>0\) in \eqref{eq:Q1} for the charge \(Z\) of \eqref{eq:R5} are available before the window in \eqref{eq:V6} is chosen.

Take \(4\delta\le c_Z\) in \eqref{eq:V6}, then fix its window, separation and complex radii. Choose the radius of the failure test in \eqref{eq:11} to include all the fixed neighborhoods used so far. Increasing this radius or the integer damping exponent decreases \(U\). In particular, take the exponent at least \(2C_\delta\) to absorb the path-dependent part of \(C_\delta(1+R_t)\) in \eqref{eq:V6}, increasing it also to meet the preceding real and complex estimates. Writing \(E_{\mathcal S}\) for integration on bare success with the original masses, we obtain on the domains of \eqref{eq:V6}
\[
 \|M_T U\mathcal C\|_{2,\mathrm{live}}^2
 \le e^{2C_\delta+2\delta T}
       (E_{\mathcal S}\Phi_0^4)^{1/2}
       (E_{\mathcal S}e^{4\delta Z})^{1/2}
 \le (2n+2)^C e^{C(1+T)}.
\]
This follows before averaging the auxiliary priorities, so conditional Jensen gives the same bound afterwards. The choice of \(T\) in \eqref{eq:V8} comes later. The obstacle count in \eqref{eq:B26} uses only the two-move test, whose exponent is independent of this damping choice.

\paragraph{The common reverse trial.}
For the rate \(\theta\) of \eqref{eq:W3}, choose
\(\max(\theta,1/d)<\vartheta<d^{-1/2}\).
At \(r=2\) the number
\(u_r=-r\log\vartheta-(r-1)\log d\)
is positive. Choose \(p_S>2\) close enough to two that \(u_{p_S}>0\), then \(2<p_1<p_S\), \(1/p_1+2/a\le1/2\) with \(a\ge2\), and \(p_D=4a\). Fix \(0<b<-\log\theta\) in \eqref{eq:R22}. A single rational \(\kappa<1\) sufficiently close to one satisfies
\[
 0<-\log\kappa<
 \min\left\{u_2,\frac{u_{p_S}}{p_S-1},
                          \frac{\log d}{2(p_D-1)}\right\}.
\]
Taking \(0<\epsilon'<\min(b,(\log d)/(2p_D))\) leaves both exponents of \eqref{eq:R23} negative and both trial moments of \eqref{eq:R21} summable. Fix the rational prefactor in \eqref{eq:R17} and an address exponent \(0<a_*<-\log\kappa\). Now \(\epsilon,\xi\) in \eqref{eq:R20} and \eqref{eq:R22} can be chosen sufficiently small. This prescribes an upper bound on the static loss in \eqref{eq:U5} independently of any block size or padding. The forecast moment in \eqref{eq:R19} is available at every positive span discount. Its exponent need not coincide with the one in \eqref{eq:B26}.

\paragraph{Lengths and degrees.}
Apply Section~\ref{sec:combination} with this extra upper bound. The slope \(M\) of \(N_g\) and then \(M_1\) give a strictly positive level rate in \eqref{eq:N9w} at fraction \(1/M_1\). Thus the loss for a stopped link in \eqref{eq:U5} can be made as small as required before choosing \(\omega\). The distance fraction in \eqref{eq:Z1} then fixes \(S\) in \eqref{eq:G9} and the trajectory rate \(\kappa_{\rm geo}\log d\) of Section~\ref{sec:geometry}. Choose the exponent for \eqref{eq:K6} within this latter allowance. Size the blocks to meet both this exponent and the stopped-link requirement in \eqref{eq:K5}. The resulting \(K_9\) affects only the prefactor in the trajectory estimate. Likewise \(N_*\) costs a fixed factor in the low-level counts.

To account for shared losses, use the remaining strictly positive margins on each of the span, trajectory, gap and level sums. A price \(e^{\tau(C_0+C_1 m)}\) uses \(C_1\tau\) of the corresponding length margin and a factor \(e^{C_0\tau}\) per occurrence. Choose the free rates after fixing their multiplicities. Explicitly, for residual margins \(b_j>0\) and multiplicities \(n_{ji}\) of the remaining prices, taking each rate below \(\min_j b_j/(1+\sum_i n_{ji})\) suffices. Thus a counting or tag price can act on both span and trajectory, and the cost variable can mark a continuation inside an already paid span. For \eqref{eq:A20} also impose the bound per tag in \eqref{eq:R18}. The costs per word or row enter constants to the power of the original degree. Choose the small coefficients of the score in \eqref{eq:B29} before the radius in \eqref{eq:B25}, and take the final evaluation radius \(t_0\) smaller still for \eqref{eq:R20}--\eqref{eq:R23}.

\paragraph{Order of the cutoffs.}
Given the desired tolerance \(s\) for the scaled coordinates, first choose the cutoff \(H_0\) in Section~\ref{sec:algorithm} for transferring \(UA\) to \(DA\). Write \(C_v\) for the constant \(C\) used in the two-coordinate approximation there. The dyadic tolerance \(\sigma\) requested for \(UA\) satisfies
\[
 \log\frac{2n+2}{\sigma}
 \le \log\frac{2n+2}{s}+\log(4C_v)+c(H_0+1)\log 2
 = O_d\left(\log\frac{2n+2}{s}\right).
\]
Use this new logarithmic scale for the mask, the three original Taylor orders, the cost cutoff and the final Taylor order, successively. A fixed decrease in the circle radius costs at most an exponential in the retained order. For \eqref{eq:R11} require the exponent \(16a\log 2\) for each of the four tables, giving \(4a\log 2\) for their total hits by H\"older. Choose the integer sampling base also large enough for \eqref{eq:A2} at \(a_*\), then the auxiliary shift scale. This fixes all extraction and moment costs before choosing the clipping thresholds in Section~\ref{sec:readout}. Only the arguments of the logarithms depend on the input. All public upper cutoffs may use fixed integer multiples of the corresponding binary lengths.